\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=157mm,top=26mm,bottom=26mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}
\usepackage{booktabs,array,enumitem,xcolor,fancyhdr}
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={Exact products, dimension and recovery for real flags and self-affine measures},pdfauthor={Axel Hu (sponsor)},pdfsubject={Stationary measures, conditional information and affine recursions},
  bookmarksopen=true,bookmarksopenlevel=0}
\newcommand{\runningtitle}{Exact products, dimension and recovery for real flags and self-affine measures}
\newcounter{division}
\counterwithin{section}{division}
\counterwithin{equation}{division}
\counterwithin{table}{division}
\counterwithin{figure}{division}

\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\fancypagestyle{main}{%
\fancyhf{}\fancyhead[L]{\small\sffamily\color{ink}\runningtitle}%
\fancyhead[R]{\small\sffamily\color{ink}\thepage}}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[division]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\paperhead}[1]{%
  \thispagestyle{plain}
  \begingroup\centering
  {\LARGE\bfseries\color{ink}#1\par}
  \vskip 7pt
  {\normalsize Sponsored by \textbf{Axel Hu}\enspace\textperiodcentered\enspace
    29 December 2026\par}
  \vskip 3pt
  {\small\sffamily\color{ink}Research, writing and Lean formalization by OpenAI Codex\par}
  \endgroup\vskip 1.5mm}

\newcommand{\E}{\mathbb E}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\pr}{\mathbb P}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\lf}[1]{\lfloor #1\rfloor}

\newcommand{\N}{\mathcal N}
\newcommand{\cS}{\mathcal S}
\newcommand{\lie}{\mathfrak n}
\newcommand{\low}{\operatorname{low}}
\newcommand{\Fur}{h_{\mathrm F}}
\newcommand{\base}{https://github.com/AxelHu/entropy-and-tensors}
\newcommand{\pinned}{718c7450b1c71325da75f55ed386fa8d35541c4d}

\newcommand{\proofsrc}[2]{\href{\base/blob/\pinned/#1}{#2}}

\newcommand{\Pj}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\law}{\operatorname{law}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\mat}{\mathfrak{sl}_d}
\newcommand{\cL}{\mathcal L}
\newcommand{\cF}{\mathcal F}
\newcommand{\cO}{\mathcal O}

\newcommand{\cQ}{\mathcal Q}

\newcommand{\KL}{\mathsf{D}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\hm}{h_{\mathrm{aff}}}
\newcommand{\hp}{h_{\mathrm{lin}}}

\newcommand{\Hd}{\dim_{\mathrm H}}
\newcommand{\Vol}{\mathcal V}
\newcommand{\cf}[1]{\lceil #1\rceil}

\newcommand{\B}{\mathcal B}

\newcommand{\past}{\mathcal P}

\newcommand{\envmarks}{\mathcal M}
\newcommand{\tail}{\mathcal T}
\newcommand{\Cref}{\mathcal C}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\spanof}{\operatorname{span}}
\newcommand{\AAh}{\mathcal A_{\gamma,a}(h)}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}

\makeatletter
\renewcommand*\toclevel@part{0}
\renewcommand*\@pnumwidth{2.3em}
\renewcommand*\@tocrmarg{3.3em}
\renewcommand*\l@part[2]{%
  \addpenalty{-60}\addvspace{4pt plus 1pt}%
  \@dottedtocline{0}{0pt}{2.2em}{\sffamily\bfseries\color{ink}#1}{\bfseries #2}%
  \nobreak}
\renewcommand*\l@section[2]{%
  \@dottedtocline{1}{2.2em}{3em}{#1}{#2}}
\makeatother
\newcommand{\division}[3]{%
  \clearpage
  \renewcommand{\runningtitle}{#2}%
  \refstepcounter{division}\label{ch:#1}%
  \addcontentsline{toc}{part}{\protect\numberline{\thedivision}#3}%
  \noindent{\large\sffamily\bfseries\color{link}Chapter \thedivision}\par
  \vspace{4pt}
  {\raggedright\LARGE\bfseries\color{ink}#3\par}\nobreak
  \vspace{8pt}\noindent\ignorespaces}
\newcommand{\readingmap}{%
  \clearpage
  \renewcommand{\runningtitle}{Contents}%
  \pdfbookmark[0]{Contents}{contents}
  \begingroup\linespread{0.952}\small\tableofcontents\endgroup}
\begin{document}

\renewcommand{\runningtitle}{Exact products, dimension and recovery}
\paperhead{Exact products, dimension and recovery\\[2pt]for real flags and self-affine measures}

\begin{abstract}
For Zariski dense random matrix products with an exponential
moment we compute the dimensions of stationary measures on
real partial flags. For affine maps we assume the corresponding
density and moment conditions, contraction on average and
no common fixed point. The Lyapunov dimension uses the entropy
rate of the exact projective or affine products. There is no
separation assumption. For general Borel steps we use the
first-step information of the position tail. The formulas
extend to conditioning on an entire sequence of marks when
the pairs of maps and marks are iid.

Below full dimension the affine point determines the limiting
linear flag. We quantify agreement between two flags sampled
given one observation and compute sharp information costs for
tests of two copies. We obtain conditional dimension formulas
on configurations, including affine planes, and dimensions
of analytic images. For finite systems of invertible strict
contractions under the density and fixed point assumptions
we compute attractor dimension by singular-value pressure
counting each distinct affine product once per length.

For singular affine products we identify the position tail
by returning to a plane of least possible rank. This gives a
point dimension formula for finite systems of strict contractions
of minimum rank one on the affine hull. In higher rank we
impose density and moment conditions on the return walk.
For similarities with infinite mean logarithmic contraction,
the point can have dimension zero yet generate the position
tail. We give a finite-word criterion for recovering the point
from a projection and the linear tail when the kernel has
finite orbit.

We vary the resolution of one flag block and distinguish
arbitrarily close products by their action on a short
continuation. A separate dimension addition formula under
logarithmic moments allows stationary ergodic inputs and
repeated exponents.
\end{abstract}

\subsection*{A guide to the formulas}
Fix a list of positive costs $v_1\le\cdots\le v_N$. To
compute a dimension with entropy $h$, pay for the coordinates
in this order. A partially paid coordinate contributes
the fraction paid, and the sum stops at $N$. For example,
for a walk in dimension three with Lyapunov exponents
$\lambda_1>\lambda_2>\lambda_3$ the lists are
\[
\begin{array}{ll}
\text{limiting line} & \lambda_1-\lambda_2,\ \lambda_1-\lambda_3,\\
\text{limiting plane} & \lambda_2-\lambda_3,\ \lambda_1-\lambda_3,\\
\text{complete flag} & \text{all three pairwise differences, sorted}.
\end{array}
\]
The same projective product entropy applies to all three.
If the plane law has dimension less than two, the plane
determines the line almost surely. For an affine recursion
in this dimension the costs are the absolute values of the
three negative exponents. A point law of dimension less
than three determines both the line and the plane.

\medskip
Theorems~\ref{ff:full} and~\ref{ff:every} give the flag formulas,
Theorem~\ref{ff:affine} the affine formulas, and
Theorem~\ref{ff:exact} identifies the entropy in both settings.
See Theorems~\ref{ff:jointthm} and~\ref{ff:augformula} for
affine flags, Theorems~\ref{ff:analyticflag}
and~\ref{ff:analyticpoint} for analytic images, and
Theorem~\ref{ff:set} for attractors.

\clearpage
\subsection*{Recovery and information loss}
A quantitative question is how close two flags drawn
independently given the same point must be when recovery
almost holds. Chapter~\ref{ch:stability} bounds their angular
moments and the probability of agreement to a given
accuracy. Theorem~\ref{rec:envelope} gives a sharp information
bound for general tests on two samples. For the geometric
consequences see Theorem~\ref{rec:flag}. For exact
constants see Theorem~\ref{rec:code} on common continuations
and Theorems~\ref{rec:fixed} and~\ref{rec:outside} on
contractions. Theorem~\ref{rec:extremes} computes the worst disagreement for a single walk on the
projective line, with and without access to a past state.

For singular affine maps, Section~\ref{rec:increments}
gives a different kind of recovery. A single exact guess
with positive probability can yield an almost surely exact
decoder at a finite stopping time. For iid words of finite
letter entropy, Theorem~\ref{sg:offset} evaluates the cost
of undoing a singular prefix, even at a stopping time.
Theorems~\ref{rec:inverse} and~\ref{rec:sample} identify
the corresponding conditional entropy and give a pathwise
identity for general stationary inputs with a record.
Theorem~\ref{sg:boundary} identifies the position tail as
the stabilized plane and the tail of a walk on that plane.
Theorem~\ref{sg:main} computes the point dimension when the
minimum rank is one, and in higher rank under hypotheses
on the return maps. See Example~\ref{sg:axes} for a linear
image with two different local dimensions.

In particular a point of dimension zero can generate
the entire position tail. For the infinite-mean result in
any dimension see Theorem~\ref{nh:main} and
Corollary~\ref{nh:boundary}. They separate the exact linear
product from the remaining translation.
There is a geometric consequence as well. At each small scale,
on a compact set of mass tending to one, relative distances
avoid any prescribed compact subinterval of $(0,\infty)$.
Consequently only finitely many translates can share a fixed
positive amount of mass with a given finite measure. In the
iid case Theorem~\ref{nh:deformations} gives a corresponding
result for polynomial changes of coordinates.
In Example~\ref{nh:squarelaw} a projection of a measure with
square support is almost surely invertible at every fixed
irrational slope and has nonatomic conditional laws at every
rational slope. Theorem~\ref{nh:criterion} gives the finite
word test when the projection kernel has finite orbit.
For ergodic series without inverse moments,
Theorem~\ref{sg:general} adds the local dimension on the
fibres lost in finite time to the contribution of the finite
exponents. Example~\ref{sg:threeprices} separates these terms
from information kept at superexponentially small scales.

\subsection*{What is observed?}
The table gives starting points for different conditioning
questions. A point or a flag is always formed from the same
steps as the object to be recovered.

\medskip
\begingroup
\small
\renewcommand{\arraystretch}{1.17}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
Given & Quantity of interest & Page\\
\midrule
An affine point & The limiting linear flag & \pageref{ff:affine}\\
A stationary record & Information lost on undoing a step & \pageref{rec:inverse}\\
Two conditional samples & The price of a prescribed test & \pageref{rec:envelope}\\
An affine plane & Dimension along the plane & \pageref{ff:augformula}\\
An analytic observation & Ranks seen by the differential & \pageref{ff:analyticflag}\\
A projected point and linear tail & A hidden translation & \pageref{nh:criterion}\\
A rational slope on the square & Point estimation at fixed precision & \pageref{nh:squareaccuracy}\\
The past and finite blocks & The dimension on the remaining fibres & \pageref{sg:general}\\
An entire sequence of marks & The residual position tail & \pageref{mk:results}\\
\bottomrule
\end{tabular*}\par
\endgroup
\readingmap

\division{results}{The dimension and recovery problems}{The dimension and recovery problems}
How much can one infer about a product of matrices from
its action on one random future? First we give the formulas
for the limiting flag and the affine point. Chapter~\ref{ch:decoder}
isolates the probability argument behind recovery.
Chapter~\ref{ch:stability} quantifies it.
Chapter~\ref{ch:dynamical} explains
the passage from information to dimension. Chapters~\ref{ch:charts}--\ref{ch:pressure}
then evaluate the information. To read the formulas with
marks observed, turn to Sections~\ref{mk:results} and~\ref{mk:config}.

\section{Stationary flags and affine points}\label{ff:intro}
Let $\omega_i$ be independent letters with a common Borel
law on the invertible real $d$-by-$d$ matrices, $d\ge2$.
Write $A_{\omega_i}$ for the letter matrix and form
$G_n=A_{\omega_1}\cdots A_{\omega_n}$ with the first
letter on the left. Normalize each matrix by dividing it
by the $d$th root of the absolute determinant. This affects
neither flags nor exponent differences. We assume that
\begin{itemize}
\item the positive-determinant words in the normalized
support are Zariski dense in $\SL_d(\R)$,
\item for some $\tau>0$ the normalized letter $A$ satisfies
$\E(\|A\|+\|A^{-1}\|)^\tau<\infty$.
\end{itemize}
All products and exponents below use this normalization.
Let $\lambda_1>\cdots>\lambda_d$
be the Lyapunov exponents. We use logarithms to base two.
Write $F$ for the limiting flag of the leading left singular
spaces, $\nu$ for its stationary law and
\[
                        \Fur=I(\omega_1;F)
\]
for the Furstenberg entropy. Conditioning on a first letter $A$ gives output law
$A_*\nu$. Hence the displayed mutual information is the
average relative entropy of $A_*\nu$ with respect to $\nu$. All mutual informations
are defined by relative entropy. One may equally use a
general standard Borel alphabet with a measurable matrix
map. The observation given the first letter depends on
it only through the normalized matrix.

Use the index set
\[
  \Phi=\{(a,b):1\le b<a\le d\},\qquad
                      w_{ab}=\lambda_b-\lambda_a .
\]
Let $v_1\le\cdots\le v_N$ be these positive costs with
multiplicities, where $N=d(d-1)/2$.

\begin{thm}\label{ff:full}
The measure $\nu$ is exact dimensional with
\begin{equation}\label{ff:main}
      \dim\nu=\sum_{l=1}^N
            \min\{1,(\Fur-\textstyle\sum_{q<l}v_q)_+/v_l\}.
\end{equation}
\end{thm}

Ledrappier and Lessa \cite[Theorems~1.3 and 1.4]{LL}
proved exact dimensionality and the upper bound in
\eqref{ff:main} for discrete walks in their class $M(d)$.
They discuss the question of equality in \cite[\S1.2]{LL}.
We use their theory of configurations, in particular
the single-step dimension theorem in \cite{LLD}.
The proof below does not require the countable support
hypothesis of their dimension addition theorem. The budget in \eqref{ff:main}
is the information of the complete flag. In particular we
do not assume an identification of this budget with random
walk entropy. In dimension two there is just one cost and
the equality is the one-step formula. The problem in higher
dimension is the order in which the available information
fills the different directions. For comparison,
Li, Pan and Xu \cite[Theorems~1.7 and~1.8]{LPX} treat
the projective problem in dimension three for finite
walks with a separation hypothesis.

The following result gives the general form of the formula. Let $\xi$ be an
independent inverse stationary flag. Relative to its ordered
orthonormal covectors, $F$ has a lower unitriangular matrix
$x$, almost surely. For $D\subseteq\Phi$ with transitive
complement let $H_D$ be the lower unitriangular subgroup
with zeros on $D$. Write
\[
 B_D=x H_D,\quad s_D=I(\omega_1;B_D\mid\xi),\qquad
              p(D)=\sum_{\alpha\in D}w_\alpha .
\]
An ordinary partial flag corresponds to a set $P$ of all
pairs with indices in different blocks of a partition into
consecutive intervals. We include both the empty and the
complete flag. For these $P$, $s_P$ is the ordinary
Furstenberg entropy of that partial flag.

\begin{thm}\label{ff:every}
For every configuration $D$ as above,
\begin{equation}\label{ff:threshold}
                          s_D=\min\{\Fur,p(D)\}.
\end{equation}
If $p(D)\ge\Fur$, then $\xi,B_D$ determine $F$ almost
surely. For an ordinary partial flag the partial flag
alone suffices in this case.
\end{thm}

For a finite set $T$ of positions let $\mathcal L_T(h)$
be the right side of \eqref{ff:main} formed with the weights
in $T$ in increasing order and budget $h\ge0$.
An empty sum is zero.

\begin{cor}\label{ff:fibre}
For nested configurations $A\subseteq D$, given $\xi,B_A$
the law of $B_D$ is almost surely exact dimensional of
dimension
\begin{equation}\label{ff:nesteddim}
               \mathcal L_{D\setminus A}((\Fur-p(A))_+).
\end{equation}
For ordinary partial flags this gives the dimension of
the conditional measures in the usual flag manifolds.
In particular, on the Grassmannian of $k$-planes the
stationary dimension is $\mathcal L_{T_k}(\Fur)$ with
$T_k=\{(a,b): b\le k<a\}$.
\end{cor}

For example, in dimension four the plane uses the four
costs $\lambda_i-\lambda_j$ with $i\le 2<j$. If the
complete flag has entropy at most their sum, the limiting
plane determines the limiting line and hyperplane as
well. If the budget exceeds the sum, the two remaining
costs $\lambda_1-\lambda_2,\lambda_3-\lambda_4$ apply to
the excess in increasing order. The formula for conditional
dimensions does not require dimension conservation in
arbitrary projection order.

When $d=3$, if the plane law has dimension less than two,
the plane therefore determines the line. Indeed its two
costs cannot have been exhausted. This gives the factorization
proposed in the remark following \cite[Theorem~1.22]{RA}
in the Zariski dense setting.

At dimension two, recovery can still occur. In
Section~\ref{ap:phase} we give a singular example in which the
limiting plane even determines the infinite word.

\subsection{Affine recursions}
There is a related problem when a point replaces a flag.
From here on in the affine statements use the actual
matrices, \emph{without} determinant normalization.
Take i.i.d.\ affine steps $f_i(x)=A_i x+b_i$ on $\R^d$,
$d\ge 2$, with invertible linear parts. We assume that
the normalized positive linear words from the support
are Zariski dense in $\SL_d(\R)$, there is no common
fixed point, and
\begin{equation}\label{ff:amoment}
              \E(\|A_1\|+\|A_1^{-1}\|+\|b_1\|)^\tau<\infty
                          \quad\text{for some }\tau>0 .
\end{equation}
Assume also that the top linear exponent is negative.
Write the exponents as $-c_1>\cdots>-c_d$ and put
\[
   X=\lim_n f_1\cdots f_n(0),\qquad s=I(f_1;X),
   \qquad S_r=\sum_{a=1}^r c_a .
\]
The variable $F$ is now the limiting linear flag of this
same sequence. For an independent inverse flag $\xi$ let
$X_{\le r}$ be the first $r$ coordinates of $X$ in its
row frame, the projection to the corresponding quotient.
Write $\mathcal L_{\rm aff}$ for the function in
\eqref{ff:main} using just $c_1,\ldots,c_d$.

\begin{thm}\label{ff:affine}
Under these hypotheses $0<s\le S_d$ and
\begin{equation}\label{ff:affmain}
            s=\min\{S_d,I(f_1;X,F)\},\qquad
          \dim\operatorname{law}(X)=\mathcal L_{\rm aff}(s)=:D.
\end{equation}
If $D<d$ then $F$ is a Borel function of $X$ almost surely.
For each $0\le r\le d$,
\begin{align*}
 I(f_1;X_{\le r}\mid\xi)&=\min(s,S_r),\\
 \dim\operatorname{law}(X_{\le r}\mid\xi)&=\min(D,r),&
 \dim\operatorname{law}(X\mid\xi,X_{\le r})&=(D-r)_+ .
\end{align*}
All these laws are exact dimensional, almost surely in the
conditional statements. If $r<D$, the conditional law of
the remaining coordinates together with $F$ is Zariski
dense in the entire fibre in the charts of
Section~\ref{ff:aug}. If $r\ge D$, the projection and the
reference flag determine $X$ almost surely.
\end{thm}

For finite systems of strict contractions with Zariski
dense linear parts, the dimension and projection formulas
in terms of $s$ are due to Li, Pan and Zhang
\cite[Theorems~1.2 and~1.3]{LPZ}. See Feng \cite{Feng}
for the exact-dimensionality and conditional-dimension
theory for finite affine systems. Rapaport
\cite[Theorems~1.22 and~1.24]{RA} establishes recovery
of a particular subspace under dimension hypotheses.
Theorem~\ref{ff:affine} includes all ranks, even those
beyond the dimension of the point, and admits general
driving laws. Its proof does not use these affine results.

\subsection{Exact products and the position tail}\label{ff:position}
For the flag problem take $g_i$ to be the projective class
of $A_{\omega_i}$ and $Y=F$. For the affine problem take
$g_i=f_i$ as an actual affine transformation and $Y=X$.
Use the notation
\[
 W_n=g_1\cdots g_n,\quad
 \mathcal T=\bigcap_{n\ge1}\sigma(W_n,W_{n+1},\ldots),
 \qquad h_{\rm t}=I(g_1;\mathcal T).
\]
Complete sigma fields throughout. This number uses only
exact products. For arbitrary step laws an equivalent
definition is
\begin{equation}\label{ff:limitinfo}
           h_{\rm t}=\sup_{\pi}\lim_{n\to\infty}
                                   I(\pi(g_1);W_n),
\end{equation}
over finite measurable partitions of the transformation
group. Indeed, for fixed $n$ the position history from $n$
on is equivalent to $W_n$ and the independent later steps.
Use reverse martingale convergence on each finite partition,
then approximation of information by finite partitions.
For finite Shannon entropy of the step this reduces to
\begin{equation}\label{ff:walk}
               h_{\rm t}=\lim_{n\to\infty} H(W_n)/n ,
\end{equation}
since $H(W_n)-H(W_{n-1})=I(g_1;W_n)$ and the error in
approximating the latter information by a finite partition
is at most the remaining letter entropy.

\begin{thm}\label{ff:exact}
Under the hypotheses of Theorem~\ref{ff:full} or
Theorem~\ref{ff:affine} respectively, one has
\begin{equation}\label{ff:tails}
 \begin{array}{c|c|c}
   \text{observation}& I(g_1;Y)&\dim\law(Y)\\ \hline
    F & \Fur=\min\{h_{\rm t},p(\Phi)\}
                   &\mathcal L_\Phi(h_{\rm t})\\
    X & s=\min\{h_{\rm t},S_d\}
                   &\mathcal L_{\rm aff}(h_{\rm t}) .
 \end{array}
\end{equation}
If $h_{\rm t}$ is at most the indicated cap, then
$\mathcal T=\sigma(Y)$ modulo null sets. If the law of $g_1$
has a non-atomic part of positive mass, the corresponding
measure is full dimensional.
\end{thm}

In particular, the dimension on \emph{every} partial flag
is given by the costs of that flag and $h_{\rm t}$. In
\eqref{ff:nesteddim} retain the cap $p(\Phi)$ when computing
the budget. We use the usual convention that an infinite
budget pays every cost. On the affine side, when different
words of equal length give different affine maps, one may
use the full step entropy in \eqref{ff:tails} for a countable
alphabet, even if infinite. In the finite-entropy case, add the probabilities of all
words giving the same map before taking entropy in
\eqref{ff:walk}. When step entropy is infinite and collisions
occur, use \eqref{ff:limitinfo}, as Example~\ref{ff:inftail}
illustrates. No estimate on distances between distinct
products is required.

For a linear walk of finite letter entropy one may even
use the unnormalized matrix products in \eqref{ff:walk}.
Given the projective product, it is enough to specify
the product of the absolute determinants and one sign.
For a fixed finite set of letters, the counts cost
$O(\log(n+1))$ bits. Giving the exceptional letters with
their positions costs at most $n$ times the entropy of
one letter with that finite set collapsed, which tends
to zero per letter on exhaustion.

The proof of Theorem~\ref{ff:exact} builds on the information
tests of \cite{PR} for $\SL_2(\R)$ and \cite{Plane} for planar
affinities. The additional ingredients here are full flag
recovery, tests acting on flag manifolds and a uniform estimate
for radial motion with arbitrary determinant factors. The
last estimate is important for step laws with infinite entropy.

\subsection{Proof strategy}
We first prove the following reduction.
\begin{prop}\label{ff:minimum}
For every $D$ as above,
\begin{equation}\label{ff:minformula}
                 s_D=\min_{P}\{s_P+p(D\setminus P)\}.
\end{equation}
One can choose a minimizing ordinary partial flag $P$ for
which the conditional law of $F$ over that partial flag is
Zariski dense in almost every fibre.
\end{prop}

Sections~\ref{ff:closure} and~\ref{ff:escape} enlarge any
observation by what it already determines and prove
quantitative escape for the remaining variables.
Changing the opposite flag produces a small displacement
in observable directions. In Sections~\ref{ff:change}--\ref{ff:gain}
we remove one coordinate at full information cost, unless
the observation is already an ordinary partial flag.
Two features of this argument are the common conditioning
event that separates tied roots and the choice of different
depths for the entries of a triangular matrix.

For \eqref{ff:threshold} it suffices to exclude a minimal
partial flag with a deficit. We record each rectangular
block of its coordinates at its own resolution. At the
budget threshold, short prefixes convey negligible extra
information about the observation, whereas slightly
longer prefixes reveal which directions fill their local
grids. Different prefixes sampled conditionally on the
same observation need not align these directions. We
compare their intersections and spans in each block.
This will contradict the freedom to vary the resolution
of a block across an adjacent pair of indices.

In Sections~\ref{ff:aug}--\ref{ff:propagate} we adjoin one
coordinate to handle translations. The removal of a
coordinate is still possible in every active linear
direction. The resulting projection formula gives
quantitative nonconcentration in any unobserved simple
direction. It is precisely this fact that will allow us
to recover the rest of the flag from a single known
subspace.

Sections~\ref{ff:coarse}--\ref{ff:tailend} pass from
the geometric observation to the position tail. Under a
strict deficit the observation gives a relative approximation
to the whole product at sublinear extra cost. A tree of finer
approximations is controlled by the information in a single
short piece of future, even when two different products
are closer than any prescribed exponential scale.

\subsection{Further consequences}
In Sections~\ref{ff:analytic}--\ref{ff:obsend} we treat observations
which need not intertwine the walk. For a real analytic
map on the flag variety, the costs to be used are the
Lyapunov differences at which the generic rank of the
differential on the corresponding tangent spaces increases.
In the affine problem every fixed analytic observation
of maximum rank $r$, including fixed projections and
the rank-one example of squared distance from a fixed centre, has
image dimension $\min(r,D)$. To prove the lower bound
we use a different record at each time, continuing
prediction until the last direction becomes invisible.
For flags the key is to move within a fibre of the
observation before comparing the input coordinates.

For finite systems of strict affine contractions we show
in Section~\ref{ff:sets} that the Hausdorff and box dimensions
of the attractor agree. This holds also for every analytic
image of the attractor, with the appropriate rank bound.
The pressure determining the answer sums over distinct
affine maps at each length. Thus it recovers the affinity
dimension in the absence of exact overlaps. The main
issue is to control new coincidences across block
boundaries. Theorem~\ref{ff:blocksapprox} approximates any
ergodic letter process by independent blocks of a prescribed
large length while retaining both linear and affine product
entropy rates as well as all Lyapunov exponents. Its proof
uses no dimension formula or separation hypothesis.
Section~\ref{ff:ex} gives an example with computable entropy
loss in which actual coincidences coexist with arbitrarily
close distinct products.

Two formulas describe these consequences succinctly.
Write $b$ for the Furstenberg entropy of the linear flag
and $j=I(f_1;X,F)$. Theorem~\ref{ff:jointthm} gives
\[
 \dim\law(X\mid F)=\mathcal L_{\rm aff}(j-b),\qquad
 \dim\law(F\mid X)=\mathcal L_\Phi(j-s).
\]
It also determines the joint dimension. Even when both marginals
are full dimensional, $j$ is the smaller of the affine
position-tail information and $S_d+b$. For finite
alphabets the former is the affine product entropy rate. Theorem~\ref{ff:jointread} gives a
two-budget formula also for simultaneous analytic readings,
using a common prefix for both and a longer prefix for the flag.

For example, consider the random affine plane $X+L_k$
through the limiting point in the direction of the leading
$k$-space. It determines the pair $(X,F)$ precisely when
\[
              j\le \min\Big(b,\sum_{h\le k<i}(c_i-c_h)\Big)
                                 +\sum_{i>k}c_i ,
\]
where the first sum uses $1\le h\le k<i\le d$.
Corollary~\ref{ff:movingplane} gives the dimensions of both
conditional laws also when this inequality fails. To see
why the costs of the last $d-k$ coordinates enter, we use
the same small angular fluctuation with two possible
positions on the plane.

For a finite family as in Theorem~\ref{ff:affine} consisting
of strict contractions, let $\Gamma_n$ be the set of
distinct affine products of length $n$. Write $A_g$ for
the linear part and $\varphi^u$ for the product of the
largest $u$ singular values, using geometric interpolation.
Theorem~\ref{ff:set} gives the dimension of the attractor $K$ as
\[
 \sup\left\{u\in[0,d]:
        \lim_n \frac1n\log\sum_{g\in\Gamma_n}
                                \varphi^u(A_g)\ge0\right\}.
\]
For an analytic image of maximum rank $r$ on a connected
neighbourhood, take the smaller of this number and $r$.

\division{decoder}{Recovery from one letter}{Recovery from one letter}
If observing a partial flag leaves no additional
one-step information in the full flag, successive letters
give no further information either. The same principle
identifies what can be read from arbitrarily late positions,
even for steps of infinite entropy.

\section{One letter and the whole future}\label{rec:record}

Which information equality implies measurable recovery? How
concentrated is a conditional law just before recovery sets
in? We work first without a group or a metric. Throughout this
chapter information is in \emph{nats}. For the applications we
convert back to bits. All the spaces of observations and letters
are standard Borel. Identities involving random variables hold
almost surely, and all information quantities are defined by
relative entropy. Write $\mathcal L$ for law in this chapter.

Let $T$ preserve a probability, $a$ be a letter and $Y,Z$ two
observations of the sample. A prime denotes composition with $T$.
Put $W_n=(a,a',\ldots,a\circ T^{n-1})$, and write $W_\infty$
for the full sequence. Suppose
\begin{equation}\label{rec:push}
 Y=F_0(Y',a),\qquad Y'=B_0(Y,a),\qquad
 Z=H(Y',a,Z')
\end{equation}
with measurable maps. Suppose also that the law of $a$ given the
shifted sample is a kernel $k_{Y'}$. In the simplest application
this is the original letter law. An auxiliary state in $Y$ can
make the kernel depend on $Y'$.

\begin{thm}\label{rec:one}
With $\delta=I(a;Z\mid Y)$, one has
\begin{equation}\label{rec:sub}
                  I(W_n;Z\mid Y)\le n\delta.
\end{equation}
There is equality if $Z'$ can be read from $(Y,Z,a)$. If
$(Y,W_\infty)$ determines $Z$, the following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $\delta=0$.
\item Almost every conditional law of $Z$ given $Y$ is a point mass.
\item There is a Borel function $b$ with $Z=b(Y)$ almost surely.
\end{enumerate}
Neither the entropy of a letter nor its information about $Y$
has to be finite.
\end{thm}

\begin{proof}
Test the shifted sample with any observation $U'$. Given $Y'$,
the letter is conditionally independent of $(Z',U')$.
Since $(Y,a)$ and $(Y',a)$ generate the same information,
\[
 \begin{split}
 I(a,U';Z\mid Y)
 &=\delta+I(U';Z\mid Y',a)\\
 &\le\delta+I(U';Z'\mid Y',a)
 =\delta+I(U;Z\mid Y).
 \end{split}
\]
The inequality is data processing at the fixed parameter
$(Y',a)$, and becomes an equality under the additional
readout hypothesis. Apply this successively to shorter words.
All terms are nonnegative, so the reasoning includes infinite
values.

If $\delta=0$, the conditional law of $Z$ given $Y,W_n$ agrees
with the law given $Y$. Test on a countable generating algebra
and let $n$ tend to infinity by martingale convergence.
The conditional law given $Y,W_\infty$ is the mass at the
actual value of $Z$. A point mass has a measurable inverse
under the map $z\mapsto\delta_z$ on any standard Borel space.
This proves the implications from (i) to (ii) and (iii).
Property (iii) immediately implies (i).
\end{proof}

Ledrappier and Lessa \cite[Proposition~6.8]{LL} prove the
zero-entropy point-mass conclusion for their configuration
extensions. Here the test uses only the update of the
observations and conditional independence. In particular, the
target update in \eqref{rec:push} may lose information.

\begin{rem}\label{rec:cofinal}
Even without a shift, if $Z$ is determined by $Y,W_\infty$,
it suffices to know that
$I(W_n;Y,Z)=I(W_n;Y)<\infty$ along an unbounded sequence of
prefix lengths. The chain rule gives conditional independence
for these lengths, hence for every shorter length. The last
paragraph of the proof still applies. Conversely, recovery
gives equality of the two informations for every test of the
entire sequence. The formulation with $\delta$ avoids trying
to deduce anything from equality of two infinities.
\end{rem}

\subsection{The inverse state}
Let a sequence of independent, identically distributed letters
have law $p^{\mathbb N}$. Take an independent state $\xi$ of
law $\sigma$ and use
\[
        T(\xi,\omega)=(R(\xi,\omega_1),\theta\omega),
         \qquad R_*(\sigma\times p)=\sigma ,
\]
where $\theta$ shifts the sequence. If $Y$ contains $\xi$, then
$Y'$ contains $\xi'=R(\xi,a)$. Given the shifted sample the
law of $a$ is exactly its law given $\xi'$, by independence
of the unused letters. In this argument $a$ need not be
independent of $\xi'$. Every measurable target on the product
space is determined by $Y,W_\infty$.

A typical visible record consists of the state, all marks
$(m(\omega_i))_{i\ge1}$ and one configuration. To apply
Theorem~\ref{rec:one}, verify the forward and backward maps
on this record, and the forward map on the target. When the
additional visible data and the target can both be read
intrinsically from the sequence, an independent state can
also be dropped from a decoder. Indeed if $Z=b(\xi,U)$ with
$(U,Z)$ independent of $\xi$, Fubini gives the desired
identity for almost every fixed value of $\xi$.

\section{An exact product after conditioning}\label{rec:product}

Retain the independent state model. Write $C$ for the state and
the entire mark sequence, and $V_n$ for the exact product of
the first $n$ letters in a measurable monoid acting measurably
on the target space. The first letter is on the left. The
target $Z=z(\omega)$ is a function of the sequence with
\[
          Z=L(a)Z',\qquad V_n=L(a_1)\cdots L(a_n).
\]
Suppose $Y$ determines $C$ and can itself be read from $(C,Z)$.
We need no separation of the words in the monoid. The marks
need not be readable from the product.

\begin{prop}\label{rec:retain}
Under these assumptions
\begin{align}
 I(W_n;Y\mid C)&=I(V_n;Y\mid C),\label{rec:first}\\
 I(W_n;Z\mid Y)&=I(V_n;Z\mid Y).\label{rec:second}
\end{align}
If $Y$ and $C$ both update in both directions given the letter,
the first line equals $nI(a;Y\mid C)$. If $Y$ does so, the
second line is at most $nI(a;Z\mid Y)$. It equals that value
when the action comes from a measurable group action with
measurable inversion.
\end{prop}

\begin{proof}
Split the product sample into $W_n$ and the independent pair
consisting of the initial state and the unused letters. The
statistic
\[
           S_n=(m(a_1),\ldots,m(a_n),V_n)
\]
of the word, together with this independent pair, determines
$C$, $Z$ and $Y$. Indeed $Z=V_n z(\theta^n\omega)$.
Consequently the conditional law of $W_n$ given any of
\[
             (C,V_n),\quad (Y,V_n),\quad (Y,V_n,Z)
\]
is the same kernel evaluated at $S_n$. To see this, test a
bounded function of $W_n$ first against the larger record
consisting of $S_n$ and the independent pair. The conditional
expectation one obtains is already measurable for each of the
three records, since each determines $S_n$. This reasoning
also works when a point value of the statistic has probability
zero. In particular,
\[
 I(W_n;Y\mid C,V_n)=I(W_n;Z\mid Y,V_n)=0 .
\]
Adding $V_n$ to $W_n$ does not change the input information.
The chain rule now gives the two identities. For the rates
apply Theorem~\ref{rec:one}, first to the visible record $C$
and target $Y$, then to the visible record $Y$ and target $Z$.
\end{proof}

\begin{cor}\label{rec:exacttest}
Under the monoid assumptions above, suppose the visible
record updates in both directions given a letter. Fix \emph{any one} $n\ge1$. Then
\[
 I(V_n;Z\mid Y)=0
 \quad\Longleftrightarrow\quad
 \mathcal L(Z\mid Y)\ \text{is almost surely a point mass}.
\]
\end{cor}

\begin{proof}
The information of the word lies between that of its first
letter and $n\delta$, by the chain rule and
Theorem~\ref{rec:one}. Use \eqref{rec:second}. Thus vanishing
at one positive length is equivalent to $\delta=0$, which
is the one-letter recovery criterion. Neither the individual
letters nor an inverse action need be computed from $V_n$.
\end{proof}

The distinction between \eqref{rec:first} and \eqref{rec:second}
is useful. When the two relevant informations over $C$ are
finite, the residual information can be computed by subtraction.
That argument would fail, for example, for a visible record
carrying infinite information over $C$. The resampling
argument proves \eqref{rec:second} directly.

For partial flags a typical $Y$ consists of the reference
flag, the marks and some observable coordinates of the full
flag. In the affine problem one may take $Z=(X,F)$ and retain
the point $X$ in $Y$. The group is then the affine group
acting on the point and, by its linear part, on the flag.
A null exceptional set in a chart causes no problem. Extend
the coordinate maps measurably off their domains and use the
almost sure identities at the countably many shifts.

\section{Information lost at a drop in rank}\label{rec:increments}

The group case has a constant information gain per letter.
What replaces that statement if a linear part is singular?
There is a short answer for affine actions. The information
is linear up to a bounded correction, and the correction
approaches its limit exponentially fast. Moreover, if one
can guess the target exactly with \emph{any} positive chance
after finitely many letters, one can recover it almost surely
at a stopping time with an exponential tail.

\subsection{Decreasing gains}
Start with just the stationary hypotheses of \eqref{rec:push},
including the conditional law of the letter. Write $a_j=a\circ
T^{j-1}$ and put
\[
 J_n=I(W_n;Z\mid Y),\qquad
 d_n=I(a_{n+1};Z\mid Y,W_n),\qquad d_0=\delta .
\]
These definitions make sense even when the increments cannot
be obtained by subtraction.

\begin{prop}\label{rec:decreasing}
One has $J_n=\sum_{j<n}d_j$ and $d_{n+1}\le d_n$. In particular
\[
             J_{n+1}+J_m\le J_n+J_{m+1}\qquad (m\le n).
\]
Under the assumptions of Proposition~\ref{rec:retain}, with
both updates for $Y$, the same holds with
$J_n=I(V_n;Z\mid Y)$.
\end{prop}

\begin{proof}
Use the chain rule. To compare successive terms, remove the
\emph{first} letter, keeping it in the conditioning. Then
\begin{align*}
 d_{n+1}
 &=I(a_{n+1}';Z\mid Y',W_n',a)\\
 &\le I(a_{n+1}';Z'\mid Y',W_n',a)
 = I(a_{n+1}';Z'\mid Y',W_n')=d_n.
\end{align*}
The first equality uses both updates of the record. The
inequality uses just the forward update of the target. The
conditional law of $a$ given the shifted sample depends only
on $Y'$, which justifies dropping $a$. Use
\eqref{rec:second} for products.
\end{proof}

\subsection{Inverting a prefix}

The excess over the limiting rate has a direct meaning. It
counts the ambiguity left when trying to undo the prefix.
We use conditional entropy in the sense
$H(U\mid V)=I(U;U\mid V)$, allowing continuous variables
and infinite values. Write $Z_n=Z\circ T^n$.

\begin{thm}\label{rec:inverse}
In the stationary setting of Proposition~\ref{rec:decreasing}
suppose that $Z$ is a measurable function of $(Y,W_\infty)$
and $\delta<\infty$. Put $\lambda=\lim_n d_n$. Then for
every $n\ge0$
\begin{equation}\label{rec:exactloss}
      J_n=n\lambda+ H(Z_n\mid Y,W_n,Z).
\end{equation}
In particular the conditional law of $Z_n$ given $(Y,W_n,Z)$
is countably supported almost surely, even if the letter law
is continuous. The identity $\lambda=\delta$ is equivalent
to the existence of a measurable inverse update
$Z'=B(Y,a,Z)$ almost surely.
\end{thm}

\begin{proof}
Set $V_m=W_m\circ T^n$. Given $W_n$, the two records $Y$
and $Y\circ T^n$ determine each other. The conditional law of
$W_n$ given the shifted sample depends only on $Y\circ T^n$.
Indeed one can sample the letters of the prefix backwards
using the forward record update after each draw. Consequently
$I(V_m;Z_n\mid Y,W_n)=J_m$. Since $Z$ can be reconstructed
from $(Y,W_n,Z_n)$, the chain rule gives the finite identity
\[
 J_n+J_m=J_{n+m}+I(V_m;Z_n\mid Y,W_n,Z).
\]
Now $J_{n+m}-J_m$ is a sum of $n$ consecutive gains and
tends to $n\lambda$ for fixed $n$. The last information
increases to the indicated conditional entropy, by the
coding assumption on $Z$ applied at time $n$ and convergence
of relative entropy along increasing fields. Finite entropy
forces a purely atomic conditional law, and zero entropy a
point mass. Apply the latter assertion at $n=1$.
\end{proof}

In particular $J_n-n\lambda$ increases to
$\sum_{i\ge0}(d_i-\lambda)$, possibly infinite. We first
show how the same excess enters individual trajectories, then
give a geometric condition ensuring summability.

\subsection{The identity along a trajectory}\label{rec:along}

There is also a sample-by-sample version. It separates a
stationary sum from a single error at the right end of the
word. In particular the latter is small even when the gains
approach their limit arbitrarily slowly.

For standard Borel variables use the information density
\[
 \imath(U;V\mid C)=
 \log\frac{d\mathcal L(V\mid C,U)}{d\mathcal L(V\mid C)}(V).
\]
We use this notation when the conditional mutual information
is finite. The density exists almost surely, and its logarithm
is integrable since the negative part has mean at most $1/e$.
See \cite{Barron} for the density formulation of the
Shannon--McMillan--Breiman theorem. For conditional word
information with an observation which need not be invariant,
compare \cite[Propositions~4.10 and 4.12]{FHproj}. In particular
their partition criterion uses equality of the two fields
after adjoining the current symbol. Here only the record
has to update in both directions. The alphabet need not have
finite entropy or even be countable.

Write $R_n=(Y,W_n)$ and set
\[
 U_n=-\log\mathcal L(Z_n\mid R_n,Z)\{Z_n\},\qquad
 D_n=\imath(W_n;Z\mid Y),\qquad
 \phi=D_1-U_1 .
\]
Thus $U_0=D_0=0$. The variables $U_n$ are finite and
integrable by Theorem~\ref{rec:inverse}.

\begin{thm}\label{rec:sample}
Under the hypotheses of Theorem~\ref{rec:inverse},
simultaneously for all $n\ge0$,
\begin{equation}\label{rec:pointloss}
        D_n=\sum_{i=0}^{n-1}\phi\circ T^i+U_n
                \qquad\text{almost surely}.
\end{equation}
If $\mathcal I$ is the invariant field of $T$, then
\[
 \frac{U_n}{n}\longrightarrow 0,\qquad
 \frac{D_n}{n}\longrightarrow \E(\phi\mid\mathcal I)
          \quad\text{almost surely and in }L^1 .
\]
In the ergodic case the second limit equals $\lambda$.
\end{thm}

\begin{proof}
For the next letter $a_{i+1}$, the information density
about $Z_i$ conditional on $R_i$ equals $D_1\circ T^i$ by
the conditional independence used in Theorem~\ref{rec:inverse}.
The corresponding density in logarithmic units for $Z$ is
$D_{i+1}-D_i$. Since $Z$ is a function of $(R_i,Z_i)$,
subtracting the latter from the former gives
\[
 D_1\circ T^i-(D_{i+1}-D_i)
 =\log\frac{\mathcal L(Z_i\mid R_{i+1},Z)\{Z_i\}}
                 {\mathcal L(Z_i\mid R_i,Z)\{Z_i\}} .
\]
Indeed disintegrate the likelihood ratio for $Z_i$ first
over $Z$ and then on its countable inverse fibre. The
numerator here uses a finer conditioning, which still
concentrates on the same countable fibre. Given $R_{i+1}$,
$Z_{i+1}$ determines $Z_i$, which in turn determines $Z$.
Consequently
\[
 U_{i+1}=-\log\mathcal L(Z_i\mid R_{i+1},Z)\{Z_i\}
                     + U_1\circ T^i .
\]
The second term uses that the conditional law of $Z_{i+1}$
given $R_{i+1},Z_i$ is the one-step law restarted at time
$i$. Adding the resulting identities proves
\eqref{rec:pointloss}.

We have $\E U_n=J_n-n\lambda=o(n)$. To get the almost
sure statement, we use a prediction on blocks of arbitrary
fixed length $k\ge1$. From $R_n,Z$ predict the target at
time $k$ using only $R_k,Z$. Use that prediction, the
record at time $k$ and the next $k$ letters to predict
the next target, and continue, using a shorter final block
if necessary. Denote the resulting distribution at time
$n$ by $Q_n$. It is measurable in $R_n,Z$, since all the
intermediate records are known. For $n=mk+r$, $0\le r<k$,
the probability assigned to the true sequence of targets
gives
\[
 -\log Q_n\{Z_n\}
 \le \sum_{j=0}^{m-1} U_k\circ T^{jk} + U_r\circ T^{mk}.
\]
For \emph{any} such predictor, conditionally on $R_n,Z$,
\begin{equation}\label{rec:predictmass}
       \Pr\{U_n>-\log Q_n\{Z_n\}+t\mid R_n,Z\}\le e^{-t}
                    \quad(t>0).
\end{equation}
Sum the true masses of those atoms where the proposed mass
is more than $e^t$ times the true one. Apply Borel--Cantelli
with $t=2\log(n+1)$. For fixed $r$, integrability and
stationarity give $U_r\circ T^{mk}/m\to0$ almost surely
by the same lemma. Therefore
\[
 0\le\limsup_n U_n/n
       \le k^{-1}\E(U_k\mid\mathcal I_{T^k})
\]
by the ergodic theorem for $T^k$. The expectation on the
right, including the factor $1/k$, tends to zero as
$k\to\infty$. This proves the claim for $U_n$. Apply the
ergodic theorem once more in \eqref{rec:pointloss}.
\end{proof}

\begin{cor}\label{rec:stoploss}
Let $\sigma$ be an almost surely finite stopping time for
the records $R_i$, with
$\E\sum_{i<\sigma}|\phi\circ T^i|<\infty$ and
$I(W_\sigma;Z\mid Y)<\infty$. Then
\[
 I(W_\sigma;Z\mid Y)
    =\E\sum_{i<\sigma}\phi\circ T^i
       +H(Z_\sigma\mid Y,W_\sigma,Z).
\]
If the first letter is independent of the shifted sample
and $\sigma$ is an integrable stopping time for the letters
alone, both finiteness conditions hold and the first term
on the right is $\lambda\,\E\sigma$.
\end{cor}

\begin{proof}
Include the length in $W_\sigma$. On $\{\sigma=n\}$ the
likelihood and inverse mass in the stopped problem are
exactly those at $n$, since this event is determined by
$R_n$. Thus one can take expectations in the path identity
directly. In the last case the shifted sample at $i$ is
independent of the event $\{i<\sigma\}$, so summing first
for $|\phi|$ and then for $\phi$ gives the assertion about
the sum. Proposition~\ref{rec:stopped} gives the information
bound. Its proof uses only the forward update of the target
for this bound.
\end{proof}

\subsection{An effective bound in finite dimension}
For the rest of this section the sample is a one-sided iid
sequence with letter law $p$, and $T$ deletes the first letter.
Both $Y$ and $Z$ are measurable functions of this sequence.
The two updates of $Y$ are as in \eqref{rec:push}. Suppose
$Z=L(a)Z'$ for a measurable action of a measurable monoid,
with $L$ measurable. The exact product $V_n$ is taken in
the order of Section~\ref{rec:product}, with $V_0=1$.
The information $J_n$ here is that of the \emph{word}.
We do not require that $Y$ be readable from $Z$.

Let $r$ be a measurable nonnegative integer on the monoid
such that
\begin{equation}\label{rec:rank}
 \begin{split}
 r(ub)&\le\min\{r(u),r(b)\},\\
 r(ub)=r(b)&\quad\Longrightarrow\quad
 \text{there is a Borel $f$ with } f(ubz)=bz\text{ for every }z .
 \end{split}
\end{equation}
For affine maps on a finite-dimensional real vector space
use the rank of the linear part. Indeed the outer map is
then injective on the affine image of the inner map if the
rank stays the same. Invert there and extend affinely. Rank
is measurable by minors when the linear part is measurable.
There is no need to select $f$ measurably in $(u,b)$.

Define
\[
 k=\min\{i:\Pr(r(V_j)=i)>0\text{ for some }j\ge1\},\qquad
 \tau=\inf\{j\ge0:r(V_j)=k\}.
\]
Write $q_j=\Pr(\tau>j)=\Pr(r(V_j)>k)$. Choose any $m\ge1$
with $q_m<1$. Thus $k$ ignores exceptional products lying in a
null set at each length.

\begin{thm}\label{rec:rankrate}
Suppose $\delta<\infty$ and \eqref{rec:rank} holds. Put
$\lambda=\lim_n d_n$. Then
\begin{equation}\label{rec:incbound}
 0\le d_n-\lambda\le\delta q_n,\qquad
 q_n\le q_m^{\lfloor n/m\rfloor}.
\end{equation}
There is a constant $C$ with
\begin{align}
 0\le C&\le \delta\,\mathbb E\tau\le \frac{m\delta}{1-q_m},
 \label{rec:offset}\\
 0\le n\lambda+C-J_n&\le\delta q_n\,\mathbb E\tau.
 \label{rec:tailgap}
\end{align}
In particular $n\lambda\le J_n\le n\lambda+C$ at every length.
\end{thm}

\begin{proof}
Independence on disjoint blocks gives $q_{n+j}\le q_nq_j$,
since either block reaching rank $k$ suffices. For a fixed
element $b$ of the monoid set
\[
              e(b)=I(a;bZ\mid Y).
\]
It is a measurable function of $b$. For instance form the
two laws in the defining relative entropy using the
conditional law of $Z$ given $Y$ and the joint law of
$(Y,a,Z)$, applying $b$ in their last coordinates. They are
kernels in $b$. Relative entropy is the supremum of its
values on an increasing sequence of finite partitions
generating the observation space, by the variational formula
and bounded martingale approximation. In particular this
description works for nondiscrete products.

At a fixed prefix $W_n$, the record $Y$ and the shifted record
$Y\circ T^n$ determine each other. The remaining tape has
its original law. Conditional information, integrated over
prefixes, therefore gives
\begin{equation}\label{rec:ib}
                         d_n=\mathbb E e(V_n).
\end{equation}
For arbitrary $u,b$ one has $0\le e(ub)\le e(b)\le\delta$.
Equality $e(ub)=e(b)$ holds if $r(ub)=r(b)$, by data
processing in both directions. Now put $j$ fresh letters
\emph{before} a block of length $n$. The two values of $e$
agree whenever the block of length $n$ already has rank $k$,
up to a null event. Hence $0\le d_n-d_{n+j}\le\delta q_n$.
Let $j$ tend to infinity. Summing gives
\[
 C=\sum_{i\ge0}(d_i-\lambda),\qquad
 n\lambda+C-J_n\le\delta\sum_{i\ge0}q_{n+i}
 \le\delta q_n\sum_{i\ge0}q_i .
\]
This proves the assertions.
\end{proof}

A useful interpretation of \eqref{rec:ib} is to grow the
product by successively multiplying on the left, in reverse
order of arrival. It has the same law at each fixed length.
On this path $e$ decreases only when rank decreases. Its last
value, reached in finite time almost surely, has expectation
$\lambda$. The decoder below uses the usual order of arrival.

\subsection{An exact guess and a finite stopping time}
Write $\pi_y=\mathcal L(Z\mid Y=y)$. Use the conditional
entropy
\[
 H(Z\mid Y)=I(Z;Z\mid Y)
           =\mathbb E\log\frac1{\pi_Y\{Z\}},
\]
with value $+\infty$ allowed. The identity follows by conditioning
on $(Y,Z)$ and comparing the point mass at $Z$ to $\pi_Y$.
On a countable fibre this gives the usual Shannon entropy.

\begin{thm}\label{rec:atoms}
In the setting of Theorem~\ref{rec:rankrate}, the following are
equivalent.
\begin{enumerate}[label=(\roman*)]
\item $\lambda=0$.
\item $H(Z\mid Y)<\infty$.
\item $\pi_y$ is purely atomic for almost every $y$.
\item $\Pr(\pi_Y\{Z\}>0)>0$.
\item For some finite $n$ there is a measurable $b$ with
      $\Pr(b(Y,W_n)=Z)>0$.
\end{enumerate}
In this case $H(Z\mid Y)=C$. There is a \emph{single}
measurable $D$ such that almost surely, simultaneously for
all $n\ge0$,
\begin{equation}\label{rec:hit}
  r(V_n)=k \quad\Longrightarrow\quad
       Z=D(V_n,Y\circ T^n).
\end{equation}
In particular $(Y,W_\tau)$ suffices for exact recovery.
At length $n$ the probability of error can be made at most
$q_n$. In the other case the conditional laws have no
atoms almost surely, and every finite-length exact guess has
success probability zero.
\end{thm}

\begin{proof}
First, $J_n\uparrow H(Z\mid Y)$ since the tape determines
$Z$. For an explicit justification, relative entropy on an
increasing sequence of observation fields tends to its value
on the field they generate. In the variational formula test
each bounded measurable function by its conditional
expectations under the average of the two probabilities.
Bounded convergence applies also to its exponential. Here
one compares the actual law of $(Y,W_\infty,Z)$ with the law
obtained by resampling $Z$ from $\pi_Y$. The first $n$ letters
give exactly $J_n$. Theorem~\ref{rec:rankrate} now gives the
equivalence of (i) and (ii) and identifies $C$ when
$\lambda=0$. The implications (ii)$\Rightarrow$(iii)$\Rightarrow$(iv)
follow from the entropy identity.

\emph{Seeing one atom.}
Let $A=\{\pi_Y\{Z\}>0\}$. This is measurable by integrating
the indicator of equality against a kernel. Finite $\delta$
implies $\mathcal L(Z\mid Y,a)\ll\pi_Y$ almost surely.
But the former is precisely $L(a)_*\pi_{Y'}$, since
$(Y,a)$ and $(Y',a)$ determine each other and the first
letter is independent of the remaining tape. Hence
$T^{-1}A\subset A$ modulo null sets. Preservation of probability
makes this equality modulo null sets. The event is thus
independent of every finite prefix, hence of itself.
This proves (iv)$\Rightarrow$(iii). Also, $J_n<\infty$ gives
$\mathcal L(Z\mid Y,W_n)\ll\pi_Y$ almost surely. On the event
of a correct guess, the guessed point must therefore be an
atom of $\pi_Y$, up to a null set. Indeed, condition on
$(Y,W_n)$ and use the singleton of the proposed point.
This proves (v)$\Rightarrow$(iv).

\emph{Exact agreement.}
For (iii)$\Rightarrow$(i) we must work on the diagonal.
Convergence to a point mass in the weak topology alone
would not suffice. Put $\pi_{Y,W_n}=\mathcal L(Z\mid Y,W_n)$
and write $P$ for the law of the tape. On pairs $(w,z)$
use the probability
\[
                       Q(dw,dz)=P(dw)\,\pi_{Y(w)}(dz).
\]
Given $Y,W_n,z$ under $Q$, the law of $Z(w)$ is
$\pi_{Y,W_n}$. Thus
\[
 \int {\bf1}_{t\ne z}\,\pi_{Y,W_n}(dt)
 =\mathbb E_Q[{\bf1}_{Z(w)\ne z}\mid Y,W_n,z]
 \ \longrightarrow\ {\bf1}_{Z(w)\ne z}
 \quad Q\text{-almost surely}.
\]
Under (iii) the graph law of $(w,Z(w))$ is absolutely
continuous with respect to $Q$. We may substitute $z=Z(w)$
in this convergence and take expectations. The resulting
expectation is the disagreement probability of two independent
draws given $(Y,W_n)$. It tends to zero. The same argument
works for any bounded measurable test vanishing on the diagonal.

For a fixed product $b$ set
\[
 h(b)=\mathbb E\iint {\bf1}_{bz_1\ne bz_2}\,
              \pi_Y(dz_1)\pi_Y(dz_2).
\]
Conditioning on the prefix as in \eqref{rec:ib}, the
disagreement probability just computed is $\mathbb E h(V_n)$.
If $r(ub)=r(b)$, then $h(ub)=h(b)$ by \eqref{rec:rank}.
Prepending $j$ letters gives
\[
  \mathbb E[{\bf1}_{r(V_n)=k}h(V_n)]
       \le\mathbb E h(V_{n+j})\longrightarrow0 .
\]
Consequently for almost every product of length $n$ reaching
rank $k$, $b_*\pi_y$ is a point mass for almost every $y$.
Indeed two independent draws from a law coincide almost
surely exactly when that law is a point mass. On such
products $e(b)=0$. Thus $d_n\le\delta q_n$, proving (i).

Finally, $(b,y)\mapsto b_*\pi_y$ is a probability kernel.
Apply the Borel inverse of the point-mass embedding, with a
fixed default elsewhere. This gives $D$ for all products
at once. Independence of the prefix and the remaining tape
now proves \eqref{rec:hit}. The shifted record can be
computed from the initial record and the prefix. The failure
event at time $n$ has probability at most $q_n$, giving (v)
at $n=m$ and completing the proof.
\end{proof}

The argument for \eqref{rec:hit} from (iii) uses no information
bound, and the zero-one assertion (iv)$\Rightarrow$(iii)
uses no rank. Finiteness of $\delta$ matters for the combined
statement. With a constant record and iid random constant maps,
$Z$ is the first random constant. Its distribution can be a
mixture of an atom and a continuous law even though one letter
always suffices and $d_n=0$ for $n\ge1$.

\subsection{Sharpness and the role of finite dimension}
Take a constant record. On $\mathbb R^m$ use the contractions
\[
 (x_1,\ldots,x_m)\longmapsto
      (i,x_1/2,\ldots,x_{m-1}/2),\qquad i\in\{0,1\},
\]
with iid binary letters. The point records exactly the first
$m$ letters. Here $\tau=m$ and $H(Z)=m\delta$. For a random
waiting time take the constant map $0$ with probability
$1-q$ and the two maps $x\mapsto(x+2)/6,(x+4)/6$ with
positive probabilities summing to $q<1$. Their images of
$[0,1]$, including the singleton $\{0\}$, are disjoint.
The point reveals each successive letter through the first
constant map, inclusive. Thus $d_n=\delta q^n$ and
$H(Z)=\delta/(1-q)$. These examples give equality in
\eqref{rec:offset} and \eqref{rec:tailgap}.

\begin{prop}\label{rec:profiles}
Every nonnegative nonincreasing sequence $(d_n)_{n\ge0}$
with $d_0<\infty$ is realized with a constant record by iid
letters of finite entropy acting by contractions of ratio
at most $1/2$ on a compact metric space. The alphabet may
be taken countable.
\end{prop}

\begin{proof}
For $j\ge1$ use an independent stream of iid symbols with
one-symbol entropy $b_j=d_{j-1}-d_j$. Use one more stream
with $b_\infty=\lim d_n$. Such entropies are realized on
finite sets by continuity between a point mass and the
uniform law on a sufficiently large set. A letter contains
one symbol of each stream. The probability of a symbol other
than a most likely one is at most its stream entropy, since
$1-p_{\max}\le-\log p_{\max}$. The sum of the entropies is
$d_0$. Thus almost surely a letter differs in only finitely
many places from a fixed letter, and the letter entropy
is $d_0$ by independence and exhaustion.

Keep the first $j$ symbols of stream $j$ and the entire last
stream. The target space is the product of these lists.
A letter acts by prepending its symbol in each list and
truncating the finite lists. Give coordinate $i\ge1$ of
list $j$ weight $w_j2^{-i}$ in the sum of disagreement
indicators, where the $w_j$ are positive and summable,
including $w_\infty$. This gives a compact product metric
and the asserted contraction. The retained symbols of the
next letter are independent of the previous letters.
Consequently its gain at step $n+1$ is
$b_\infty+\sum_{n<j<\infty} b_j=d_n$. The monoid of finite
products can be given the discrete sigma field. By
\eqref{rec:second} the same profile is obtained from
information in the exact products.
\end{proof}

For example, take independent binary streams with probabilities
$\epsilon_j=j^{-2}$ of the rarer symbol for $j\ge2$, making
the other streams deterministic. The letter entropy is finite
and $\lambda=0$, but the maximum mass of a point is at most
$\prod_{j\ge2}(1-\epsilon_j)^j=0$. With
$\epsilon_j=(j\log j)^{-2}$ for $j\ge3$ instead, only finitely
many retained symbols differ from the most likely ones almost
surely, yet the target entropy is infinite. Indeed
$\sum j\epsilon_j<\infty$ whereas
$\sum j\epsilon_j\log(1/\epsilon_j)=\infty$. Thus even strict
contraction on a compact space does not replace the rank
hypothesis.

\section{The position tail and rare disclosures}\label{rec:late}

Here there is no initial state. The letters $a_i$ are iid on a
standard Borel space with law $p$. Let $\mathcal M$ be the
$\sigma$-field of all their marks $m(a_i)$. For measurable
products $V_n=L(a_1)\cdots L(a_n)$ as in Section~\ref{rec:product}
put $V_0=1$ and
\[
 \mathcal T_m=\bigcap_{n\ge0}(\mathcal M\vee
      \sigma(V_n,V_{n+1},\ldots)),\qquad
 h_m=I(a_1;\mathcal T_m\mid\mathcal M).
\]
Take completions throughout. We call $U$ a tail observation
if for each $n$ there is a measurable version in terms of the
marks and the positions from $n$ onwards. The exceptional set
can depend on $n$. Thus the rate is the supremum of
$I(a_1;U\mid\mathcal M)$ over tail observations. Real-valued
ones suffice, by standard Borel coding, or simply by taking
finite partitions.

\subsection{A test at the first letter}
Suppose $Y$ is a tail observation and the visible record
$(\mathcal M,Y)$ can be updated in both directions given the
letter, as in \eqref{rec:push}. Here and below we can use the
mark sequence as a random variable generating $\mathcal M$.
For example, a limit of estimates formed from the marks and
$V_{n_i}$ with $n_i\to\infty$ is a tail observation. An
equivariant limit for a group action has the two updates.

\begin{prop}\label{rec:tailtest}
With $r=I(a_1;\mathcal T_m\mid\mathcal M,Y)$ one has
\[
 h_m=I(a_1;Y\mid\mathcal M)+r,\qquad
 r=0\quad\Longleftrightarrow\quad
       \mathcal T_m=\mathcal M\vee\sigma(Y).
\]
In particular, equality of the first two information quantities
at a finite value proves generation of the position tail.
\end{prop}

\begin{proof}
For the first assertion adjoin $Y$ to each test of the tail
and use the chain rule. For the second, observe that after
fixing a prefix of length $i-1$, the section of a tail event
belongs to the restarted tail, for almost every prefix. Indeed,
at each subsequent time the original positions are obtained by
multiplying the restarted positions on the left by the fixed
product. Prepend the known marks as well. Fubini applies to
these countably many versions simultaneously.

For a finite tail partition $Q$, condition first on the
prefix. The remaining sequence has its original law before we
supply the visible record. Given the prefix, supplying this
record is equivalent to supplying its shifted version at time
$i-1$. The section observation gives
\[
 I(a_i;Q\mid \mathcal M,Y,a_1,\ldots,a_{i-1})\le r .
\]
Thus $r=0$ gives conditional independence from every prefix,
then from the entire sequence. Since the sequence determines
$Q$, the conditional probabilities of its atoms are zero or
one. The converse is immediate.
\end{proof}

\subsection{One finite product for each tolerance}
Assume from now on in this section that the product monoid is
standard Borel and left cancellative. For any additional mark
$t$ write $\mathcal M_t=\sigma(m(a_i),t(a_i):i\ge1)$. Say that
$t$ is determined off $S$ if $t(a)=t(a')$ whenever $a,a'\notin S$
have the same old mark. We use measurable marks and measurable
sets $S$. The new marks need not be countable valued. They can
reveal the entire letter on $S$.

\begin{thm}\label{rec:walk}
For every $n\ge1$ one has
\begin{equation}\label{rec:increment}
 H(V_n\mid\mathcal M)=H(V_{n-1}\mid\mathcal M)
         +I(a_1;V_n\mid\mathcal M),\qquad
 I(a_1;V_n\mid\mathcal M)\ge h_m.
\end{equation}
For every $0\le b<h_m$ there are $b'>b$ and a finite $D>0$
such that for \emph{all} $n\ge1$ and all $t$ determined off $S$,
\begin{equation}\label{rec:protect}
        H(V_n\mid\mathcal M_t)\ge n(b'-D p(S)).
\end{equation}
Consequently $h_m\le u$ if for every $\eta>0$ some $t,S,n$
as above satisfy
\begin{equation}\label{rec:masked}
     p(S)\le\eta,\qquad H(V_n\mid\mathcal M_t)\le n(u+\eta).
\end{equation}
If also $I(a_1;Y\mid\mathcal M)\ge u$ for the observation of
Proposition~\ref{rec:tailtest} and $u<\infty$, both rates equal
$u$ and the visible record generates the position tail.
\end{thm}

We take $H(V\mid\mathcal M)=I(V;V\mid\mathcal M)$, allowing
infinity. In applications the extra mark is usually blank except
on $S$. The condition in \eqref{rec:masked} does not require a
uniform choice of $n$ or of the set $S$.

\begin{proof}
Given $a_1$, multiplication by $L(a_1)$ retains all the
information of the remaining product. In fact
$(a,x)\mapsto(a,L(a)x)$ has a Borel inverse on its image.
Independence of the remaining letters, followed by conditioning
on their marks, gives the identity in \eqref{rec:increment}.
Given the marks and $V_n$, the unused letters are conditionally
independent of the prefix. They supply all subsequent positions.
Data processing proves the inequality. In particular the same
argument with the enlarged marks gives
$H(V_n\mid\mathcal M_t)\ge n h_{(m,t)}$.

Fix a real tail observation $U$, and write $R$ for the pair of
the mark sequence and $U$. Let $P$ be the law of $(R,a_1)$.
Under $Q$ keep $R$ and redraw the first letter independently
from its conditional law given $m(a_1)$. Then
$I(a_1;U\mid\mathcal M)=D(P\Vert Q)$. For the enlarged marks
use the same $U$, which is still a tail observation. After the
redraw given $(m(a_1),t(a_1))$, forget the extra marks. Write
$Q_t$ for the resulting law on the original space. The true
law after forgetting is still $P$. Thus
\[
                  h_{(m,t)}\ge D(P\Vert Q_t).
\]
For every $0\le g\le C$,
\begin{equation}\label{rec:redraw}
       \left|\int g\,dQ_t-\int g\,dQ\right|\le 2C p(S).
\end{equation}
Indeed generate the original letter $a_1$ and $R$ as usual.
Independently given the old mark, draw another letter
$\widetilde a$ from the old conditional law. Use the refined
conditional kernel first at $(m(a_1),t(a_1))$, then at
$(m(\widetilde a),t(\widetilde a))$. The second procedure gives
$Q$ by disintegration. The kernel values agree unless at least
one of the two letters lies in $S$. Only two letters enter this
error, although extra marks have been supplied at all times.

For clarity, the variational identity we use is
\begin{equation}\label{rec:probe}
 D(P\Vert Q)=\sup_f\left(\int f\,dP+1-\int e^f\,dQ\right)
\end{equation}
over bounded measurable real $f$. A set null for $Q$ of
positive $P$-mass makes the supremum infinite. Otherwise put
$x=dP/dQ$. The expression $xf+1-e^f$ is bounded above by
$x\ln x+1-x$. For $x>0$ take $f=\ln x$ when $|\ln x|\le k$
and zero otherwise, and take $f=-k$ at zero. The resulting
integrands are nonnegative and converge to the upper bound, so
Fatou's lemma proves the identity also at infinite divergence.

Choose $U$ and one bounded $f$ for which the expression in
\eqref{rec:probe} exceeds $b$. Use its value for $b'$ and
$D=2\exp(\sup |f|)$ in \eqref{rec:protect}. This follows by testing
$Q_t$ with the very same $f$ and applying \eqref{rec:redraw}.
The remaining assertions follow by taking $\eta$ small and
applying Proposition~\ref{rec:tailtest}.
\end{proof}

\begin{rem}\label{rec:finiteprice}
There is a short alternative for the qualitative implication
in \eqref{rec:masked}, in the spirit of \cite[\S8]{PR}. Given
the old marks and $t(a_1)$, all later extra marks together are
independent of $a_1$. Thus
$I(a_1;\mathcal T_m\mid\mathcal M,t(a_1))\le h_{(m,t)}$,
by adjoining those marks first to the observation. For a finite
partition $\pi$ of the letter,
\[
 I(\pi(a_1);\mathcal T_m\mid\mathcal M)
     \le h_{(m,t)}+H_2(p(S))+p(S)\ln|\pi|.
\]
Indeed the cost of the indicator of $S$ is at most the binary
entropy $H_2(p(S))$, and off $S$ the new mark is conditionally
constant given the old one. The latter follows by disintegrating
$p$ restricted to the complement of $S$. Let $\eta$ tend to
zero for fixed $\pi$ and take the supremum. The bounded probe
proof gives in addition the linear error in \eqref{rec:protect}.
\end{rem}

\division{stability}{Stability of recovery}{Stability of recovery}
To quantify recovery we follow two samples from the
same conditional law. The first-order change in their joint
law cancels on averaging over a letter. As in
Chapter~\ref{ch:decoder}, information is in nats.

\section{Two conditional samples}\label{rec:pairs}

Return to \eqref{rec:push} and allow the transition to depend
on the visible state. Write
\[
     Q_Y=\mathcal L(Z\mid Y),\qquad
     R_{Y,a}=\mathcal L(Z\mid Y,a).
\]
The quantity to estimate is a cost of two independent draws
from the \emph{same} conditional law. We average also over the
observed data. For bounded Borel $c$ put
\[
 \mathcal D(c)=\E\int c(Y,z,w)\,dQ_Y(z)\,dQ_Y(w).
\]
Allow the cost to depend on $Y$. The operator
\begin{equation}\label{rec:operator}
 Pc(y,z,w)=\int
 c\big(F_0(y,u),H(y,u,z),H(y,u,w)\big)\,dk_y(u)
\end{equation}
uses one common letter for the two samples. The direction of
conditioning in $k_y$ matters.

\begin{thm}\label{rec:pairbound}
Take $0\cdot\infty=0$ for a zero cost bound. For
$0\le c\le M<\infty$,
\begin{equation}\label{rec:linear}
                 |\mathcal D(c)-\mathcal D(Pc)|\le M\delta .
\end{equation}
The coefficient one is optimal, even with independent fair
binary letters, a constant visible record and homeomorphisms
of an interval. For $U_n=\sum_{i=0}^{n-1}P^i c$,
\begin{equation}\label{rec:finite}
  |\mathcal D(c)-\mathcal D(P^n c)|
           \le \delta\sup_{y,z,w} U_n(y,z,w).
\end{equation}
In particular, if the expected total cost starting from each
triple is at most $K<\infty$, then $\mathcal D(c)\le K\delta$.
If $P^m c\le\rho c$ for some $m\ge1$ and $0\le\rho<1$, then
\begin{equation}\label{rec:block}
                  \mathcal D(c)\le\frac{mM}{1-\rho}\,\delta.
\end{equation}
\end{thm}

\begin{proof}
Given $(Y,a)$, we know $(Y',a)$. By conditional independence,
$Z'$ still has law $Q_{Y'}$ given these data. Pushing two
independent copies through $H$ and averaging gives
\[
       \mathcal D(Pc)=\E\int c(Y,z,w)\,dR_{Y,a}(z)\,dR_{Y,a}(w).
\]
Since $\E(R_{Y,a}\mid Y)=Q_Y$, expansion gives
\begin{equation}\label{rec:cancel}
 \mathcal D(c)-\mathcal D(Pc)
    =-\E\int c(Y,\cdot,\cdot)\,d(R_{Y,a}-Q_Y)^{\otimes 2}.
\end{equation}
Let $t$ be the mass of the positive part of $R-Q$, which
equals that of the negative part. The positive and negative
parts of its tensor square each have mass $2t^2$. The absolute
value of the inner integral is thus at most $2Mt^2$.
Pinsker's inequality in nats gives $2t^2\le\KL(R\Vert Q)$,
whose expectation is $\delta$. This proves \eqref{rec:linear}.
The identity also permits one to subtract from the cost a
bounded function of $(Y,z)$ and another of $(Y,w)$ before
measuring its oscillation.

Here is a direct proof of the same constant that uses densities
only. If $\delta$ is finite, $R\ll Q$ almost everywhere.
For $K(x)=x\ln x+1-x$ on $[0,\infty)$ we have
\[
                 \frac{3(x-1)^2}{x+2}\le 2K(x).
\]
The difference has value and derivative zero at one, with
second derivative $2(x-1)^2(x+8)/(x(x+2)^3)$ for $x>0$.
Consequently
\[
       3|(x-1)(y-1)|\le (x+2)K(y)+(y+2)K(x).
\]
Apply this to the two densities $dR/dQ$ at independent
$Q$-samples after subtracting $M/2$ from the cost in
\eqref{rec:cancel}. Each factor $x+2$ or $y+2$ has mean
three. Integration gives $M\KL(R\Vert Q)$, as required.

Apply \eqref{rec:linear} once to $U_n$ and use
$c+PU_n=U_n+P^n c$. This proves \eqref{rec:finite} with the supremum taken
\emph{after} summation. More generally,
if $0\le U\le K<\infty$ and $c+PU\le U+r$ for a bounded
nonnegative Borel $r$, then
\[
                  \mathcal D(c)\le\mathcal D(r)+K\delta .
\]
Taking $U=\sum_{i\ge0}P^i c$ proves the total-cost assertion
by monotone convergence. The block estimate follows from
\eqref{rec:finite} with $n=m$.

For sharpness take $0<\eta<1$, independent fair signs $a_i$,
and the increasing homeomorphisms of $[0,1]$
\[
     B_\pm(t)=t\pm\eta\min(t,1-t),\qquad A_\pm=B_\pm^{-1}.
\]
For each fixed $t$ the sequence $B_{a_n}\cdots B_{a_1}(t)$
is a bounded martingale starting at $t$. Its limit is zero
or one, since the increments tend to zero. On a common set
of probability one use all rational $t$ and all shifts.
By monotonicity the limiting values change from zero to one
at a random cut $Z$. This cut has the uniform law, by taking
expectations and squeezing with rational endpoints. The
convergence holds at every $t\ne Z$ by the same squeeze.
Removing the first sign therefore gives $Z=A_{a_1}Z'$.

The two conditional densities given the first sign take the
values $1+\eta,1-\eta$ on the two halves in opposite orders.
Let $Y$ be constant and let $c$ indicate that the samples lie
in different halves. Then
\[
 \mathcal D(c)-\mathcal D(Pc)=\frac{\eta^2}{2},\qquad
 \delta=\frac{(1+\eta)\ln(1+\eta)+(1-\eta)\ln(1-\eta)}{2}
        \sim \frac{\eta^2}{2}.
\]
This proves sharpness for the general one-step inequality.
\end{proof}

\section{A probability bound at a prescribed resolution}\label{rec:survival}

Even when the supremum in \eqref{rec:finite} grows indefinitely,
one can bound the chance that the two samples agree to a given
accuracy. We need only a predictor from a prefix which works
with high probability under the original law.

\begin{prop}\label{rec:binary}
Let $U$ be any additional observation. For a measurable test
$E$ of $(Y,z,w)$, let $p$ be its success probability for two
conditionally independent copies of $Z$ given $(Y,U)$ and
$q$ that for copies given $Y$. Then
\begin{equation}\label{rec:bern}
 p\ln\frac pq+(1-p)\ln\frac{1-p}{1-q}\le I(U;Z\mid Y)
\end{equation}
with the usual conventions. In particular, for $p>0$,
\[
 q\ge \exp\!\left(-\frac{I(U;Z\mid Y)+h(p)}p\right),
 \qquad h(p)=-p\ln p-(1-p)\ln(1-p).
\]
For $U=W_n$ under \eqref{rec:push} and the conditional
independence assumption, $I(U;Z\mid Y)$ may be replaced by
$n\delta$ on the right.
\end{prop}

\begin{proof}
Use the same joint law of $(Y,U)$ in two experiments. In
both draw $w$ from the true conditional law given $(Y,U)$.
Independently given $(Y,U)$, draw $z$ from that law in
the first experiment and from $Q_Y$ in the second. The
relative entropy of the extended laws in this order is
$I(U;Z\mid Y)$. After forgetting $U$, the second experiment
has independent copies given $Y$, since averaging the law
of $w$ over $U$ gives $Q_Y$. Apply data processing to the
test and drop the nonnegative term $-(1-p)\ln(1-q)$.
The last assertion follows from \eqref{rec:sub}.
\end{proof}

Suppose a measurable set of good triples $(Y,U,Z)$ has
probability at least $1-\varepsilon$ and any two good
points in the same fibre pass the test. Then
$p\ge1-2\varepsilon$ by the two marginal laws. For a metric
target it suffices to predict $Z$ within $r/2$ from $(Y,U)$
except on a set of mass $\varepsilon$ to use the test
$d(z,w)\le r$. The exceptional set is measured under the
original joint law. No uniform estimate over individual
conditional measures is needed.

\begin{cor}\label{rec:depth}
Consider a sequence of systems satisfying
Theorem~\ref{rec:one}. Suppose there is a common $\gamma>0$
such that for each fixed $0<\beta<\gamma$ and every sequence
$n_j\to\infty$ one can predict the target of system $j$
from its visible record and first $n_j$ letters within
$\tfrac12 e^{-\beta n_j}$, with error probability tending
to zero. If $0<\delta_j\to0$ and $Z_j^1,Z_j^2$ are independent given
the visible record of experiment $j$, then
\begin{equation}\label{rec:tail}
 \liminf_{j\to\infty}
 \Pr\{-\delta_j\ln d(Z_j^1,Z_j^2)\ge t\}
                       \ge e^{-t/\gamma}\qquad(t>0).
\end{equation}
At distance zero take the variable to be $+\infty$.
\end{cor}
\begin{proof}
Take $n_j=\lceil t/(\beta\delta_j)\rceil$ and
$r_j=e^{-t/\delta_j}$. Both good points are within $r_j$
of each other. Thus $p_j\to1$, and Proposition~\ref{rec:binary}
gives a lower limit of at least $e^{-t/\beta}$. Let
$\beta$ increase to $\gamma$.
\end{proof}

\section{The sharp bound near certain agreement}\label{rec:polygon}

There is a further restriction on the two probabilities in
Proposition~\ref{rec:binary}. It comes from testing two
\emph{copies of the same target}. It holds for arbitrary
measurable tests, including proximity at a fixed radius,
which need not be a transitive relation.

Write $I=I(U;Z\mid Y)$, let $q$ be the success probability
given $Y$ and let $1-\epsilon$ be the success probability
given $(Y,U)$. In each case average over the data used for
conditioning. The test is the same function of $(Y,z,w)$
in both experiments. It may even have values in $[0,1]$,
giving the probability of success on that input.
Let $G$ be the decreasing continuous polygonal function
on $[0,\infty)$ which interpolates
\[
                         G(\ln n)=1/n,\qquad n\ge1 .
\]
Use $G(+\infty)=0$. For $k\ge1$ set
\[
    B_k=k(k+1)\ln(1+1/k),\qquad A_k=\ln k+B_k/k.
\]
Thus $q\ge G(I)$ means $I+B_kq\ge A_k$ for every $k$.

\begin{thm}\label{rec:envelope}
If $\epsilon=0$ then $q\ge G(I)$. More generally along any
sequence with $\epsilon\to0$ and $\limsup I\le H$ one has
$\liminf q\ge G(H)$. Each segment of this bound is sharp.

There is an exact formula also for small positive errors.
Fix $0<q<1$ and write
\[
               q=(1-\lambda)/k+\lambda/(k+1),
                         \qquad 0\le\lambda\le1.
\]
For all sufficiently small $\epsilon\ge0$ the least possible
$I$ at these two success probabilities is
\begin{equation}\label{rec:frontier}
   (1-\lambda)(\ln k-H(v_k))+
                \lambda(\ln(k+1)-H(v_{k+1})).
\end{equation}
Here $H$ is Shannon entropy in nats. Put $v_1=(1)$ and, for
$n=k,k+1$ with $n\ge2$, take
\[
 v_n=(m_n,x_n,\ldots,x_n),\qquad m_n=1-(n-1)x_n,\qquad
       \ln(m_n/x_n)=2L(m_n-x_n)
\]
on the small positive branch $x_n\sim e^{-2L}$ as
$L\to\infty$. Determine the common $L$ from
\begin{equation}\label{rec:noise}
 \epsilon=(1-\lambda)(1-C(v_k))+\lambda(1-C(v_{k+1})),
                        \qquad C(v)=\sum_i v_i^2 .
\end{equation}
For zero error take $x_n=0$. All these minima are attained
on finite alphabets with equality of the two targets as test.
\end{thm}

At zero error with the equality test on a discrete space
this is the convex bound of Harremo\"es and Tops{\o}e
\cite{HT} averaged over the visible observation. We give
a proof including the discrete step, to keep track of its
equality cases. The passage to arbitrary tests will use
a weight transfer as in the graph argument of Motzkin and
Straus \cite{MSgraph}. An important issue is that after
such a transfer the reference distribution of $U$ is no
longer its marginal.

\subsection{A finite reduction}

Fix the visible value $y$ for now, write $\mu$ and $\nu$
for the two marginal laws of $Z$ and $U$ given $y$, and
suppose their mutual information is finite. Write $r_z(s)$
for the density of their joint law with respect to
$\mu\times\nu$. Thus for $\mu$-almost every $z$,
$r_z$ has integral one against $\nu$, and the conditional
information at this $y$ is the $\mu$-average of
$D_z=\int r_z\ln r_z\,d\nu$. With $c(z,w)$ the test at
$y$, we can symmetrize $c$ without affecting either
probability. For $B,L>0$ consider the quantity
\[
                       I+Bq+L\epsilon .
\]
At $y$, its integrand is the sum of the above information
and the $\mu^2$-average of
\begin{equation}\label{rec:kernel}
   B c(z,w)+L(1-c(z,w))\int r_z r_w\,d\nu .
\end{equation}
The last integral is finite almost everywhere by Tonelli.

\begin{lem}\label{rec:reduce}
For a lower bound on $I+Bq+L\epsilon$ it suffices to give
the same uniform lower bound on
\begin{equation}\label{rec:ensemble}
      \sum_i w_i D_i+B\sum_i w_i^2+
                  L\int\sum_{i\ne j} w_i r_i w_j r_j\,d\nu
\end{equation}
for every finite probability vector $w$ with positive
entries and every family of probability densities $r_i$
against any probability $\nu$, where $D_i=\int r_i\ln r_i\,d\nu$.
\end{lem}

\begin{proof}
Take $N$ independent points with law $\mu$. Use the empirical
average of $D_z$ and the empirical double average of
\eqref{rec:kernel}, replacing all $N$ diagonal entries by
$B$. In expectation the diagonal costs $B/N$, and the
off-diagonal gives $1-1/N$ times the desired average.
Replace each off-diagonal entry by the smaller of $B$ and
$L\int r_i r_j\,d\nu$, where $r_i$ is the density at sample
$i$. None of these changes requires a measurable choice of
a minimizing vector.

Starting at uniform weights, if a cross entry equals $B$,
move the two weights onto one of the two indices. Indeed
the contribution of their square is $B(w_i+w_j)^2$ and
the remaining terms are affine at fixed sum. Some endpoint
therefore costs no more. Iterate until all remaining cross
entries are of the second kind. The result is
\eqref{rec:ensemble}. Take expectations, let $N$ tend to
infinity and integrate over $y$. An infinite information
requires no proof.
\end{proof}

\subsection{Entropy and clipped probabilities}

For every finite probability vector $w$,
\begin{equation}\label{rec:HT}
                 H(w)+B_k C(w)\ge A_k,
\end{equation}
with equality precisely at a uniform law on $k$ or $k+1$
points. To see this, minimize the left side on a fixed
simplex. Vary two positive entries as $s+t,s-t$, keeping
$s$ fixed. At an unequal minimum with $0<t<s$ the
derivative
\[
            D(t)=4B_k t+\ln(s-t)-\ln(s+t)
\]
vanishes. Since $D(0)=0$, Rolle's theorem gives a zero
of $D'$ between zero and $t$. But
$D'(u)=4B_k-2s/(s^2-u^2)$ decreases strictly for
$0<u<s$. Increasing $t$ a little would therefore decrease
the objective. This proves uniformity on the support.
At uniform laws compare $\ln n+B_k/n$ for successive
integers. The slopes $B_n$ increase strictly since
$n<B_n<n+1$ by the two tangent bounds on the logarithm.

Fix $k$ and choose $K>A_k+B_k+1$. Set
\[
 u_i=\min(1,e^K w_i),\qquad
 H_K(w)=\sum_i w_i\ln(u_i/w_i).
\]
Call the indices with $u_i=1$ large and let $W$ be the
sum of the other weights. Then
\begin{equation}\label{rec:clip}
             H_K(w)+B_k C(w)\ge A_k+W .
\end{equation}
Indeed the small entries contribute $KW$ to $H_K$.
On the large entries normalize the weights by $1-W$.
The entropy contribution is at least $1-W$ times the
normalized entropy. The collision term scales by
$(1-W)^2$, losing at most $B_k W$ relative to scaling
by $1-W$. Apply \eqref{rec:HT}. The case $W=1$ is immediate.

In particular, along any sequence with the left side
tending to $A_k$, $W\to0$ and the number $n$ of large
entries is eventually $k$ or $k+1$. Indeed there are at
most $e^K$ large entries, each at least $e^{-K}$. Take
a subsequence with fixed number of large entries, pass
to a limit and use the equality cases in \eqref{rec:HT}.
The same argument gives a strict gap outside any
neighbourhood of those uniform vectors, after permutation.

\subsection{An explicit bound at finite sample size}

Here is a short independent way to prove the limiting
polygon, with a quantitative error for \emph{every}
$0\le\epsilon\le1$. For every integer $N\ge1$,
\begin{equation}\label{rec:explicit}
 A_k\le I+B_k q+N^2\ln^2(N^2)\epsilon+\frac{B_k+2}{N}.
\end{equation}
Stop the empirical proof of Lemma~\ref{rec:reduce} at $N$
samples, taking $B=B_k$ and $L=N^2\ln^2(N^2)$. For every
remaining row $z_i=w_i r_i$, including zero weights, put
$m=z_j=\max_i z_i$. Then
\[
       \sum_i (-z_i\ln z_i+z_i)
                  \le 1+2/N+L\sum_{i\ne j'}z_i z_{j'} .
\]
Indeed the largest coordinate contributes at most one.
For any other coordinate $x$, the tangent at $N^{-2}$
gives $-x\ln x+x\le N^{-2}+x\ln(N^2)$. With
$t=x\ln(N^2)$ one has $t\le N^{-2}+N^2 t^2$, and
$x^2\le xm$. This proves the row estimate. Integrating
it and using $\int r_i\,d\nu=1$ gives
\[
           H(w)\le\sum_i w_i D_i+2/N+
                      L\int\sum_{i\ne j}w_i r_i w_j r_j\,d\nu .
\]
Thus \eqref{rec:HT} bounds \eqref{rec:ensemble} below by
$A_k-2/N$. The artificial diagonal costs $B_k/N$ in
expectation, which proves \eqref{rec:explicit}. First
taking the limit of the experiments, then letting $N$
increase, gives the claimed polygon without solving any
finite-error optimization.

\subsection{A bound uniform up to perfect agreement}

A different estimate is useful when $q$ itself is close to
one. The error in the slope can be charged to $1-q$, even
for arbitrarily small $1-q$. For $K\ge A_k+B_k$ and
$t\ge1$ one has
\begin{equation}\label{rec:tilted}
       A_k-e^{-t}\le I+(B_k-e^{-t})q+
                          4(K+1)(K+t)\epsilon .
\end{equation}
In particular, taking $k=1$ and $K=4$,
\begin{equation}\label{rec:onehalf}
       (2\ln 2-e^{-t})(1-q)\le I+20(4+t)\epsilon .
\end{equation}
We shall use this estimate at a radius decreasing to zero.

\begin{proof}
Use the clipped $u_i$ above. For the present choice of $K$
the normalization argument gives $H_K+B_k C\ge A_k$.
Moreover
\[
       \sum u_i=\sum w_i u_i+\sum (1-w_i)u_i
                        \le 1+e^K(1-C).
\]
Put $D=K+1$, $T=K+t$ and, for $z_i=w_i r_i$, put
$a=\sum z_i$, $m=z_j=\max z_i$, $R=\sum_{i\ne h}z_i z_h$.
For any real $s$ the tangent inequality gives
\[
               z_i(1-\ln(z_i/u_i))\le e^{-s}u_i+s z_i.
\]
We claim that the sum of the left sides is at most
\[
                    1+e^{-t}(1-C)+4DT R .
\]
If $4Dm\ge1$, take $s=0$ at $j$ and $s=T$ elsewhere.
The constant terms sum to at most
$(1-e^{-T})u_j+e^{-T}\sum u_i\le 1+e^{-t}(1-C)$,
and $T(a-m)\le4DT R$ since $R\ge m(a-m)$.
If $4Dm<1$, take $s=D$ throughout. Then the sum is at
most $e^{-1}+Da$, which suffices when $2Da\le1$.
Otherwise $R\ge a(a-m)\ge a/(4D)$ and $T\ge D$.

Integrating the claim gives
$1+H_K-\sum w_iD_i\le1+e^{-t}(1-C)+4DT\int R\,d\nu$.
Use Lemma~\ref{rec:reduce} with $B=B_k-e^{-t}$ and
$L=4DT$ to conclude.
\end{proof}

\subsection{Allowing the marginal to change}

For $n=k,k+1$ with $n\ge2$ let
\[
 d_n=1-C(v_n),\qquad M_n=H(v_n)-L d_n,\qquad
 \tau_n=\ln m_n+2L(n-1)x_n .
\]
For $n=1$ set $d_n=M_n=\tau_n=0$. For large $L$ the
equation for $x_n$ is a contraction on $[0,2e^{-2L}]$
in the form
\[
              x=(1-(n-1)x)\exp(-2L(1-nx)).
\]
Its derivative there is $O_n(Le^{-2L})$. The right side
decreases strictly with $L$, so the fixed point is
continuous and strictly decreasing. Thus $d_n$ decreases
to zero for $n\ge2$, and $M_n,\tau_n$ tend to zero.
Since $q<1$, at least one term of positive weight in
\eqref{rec:noise} has $n\ge2$. This proves existence
and uniqueness of the large parameter for small
positive $\epsilon$.

For a nonnegative vector $z$ let $a=\sum z_i$ and write
\[
  R(z;u,\tau)=
    \sum_i z_i\ln(z_i/u_i)-a+1
      +L\sum_{i\ne j} z_i z_j-\tau(a-1),
\]
where $0\ln 0=0$. With $z_i=w_i r_i$ the integral of
$a$ is one even when $a$ varies. Consequently
\eqref{rec:ensemble} equals
\begin{equation}\label{rec:row}
          H_K(w)+B C(w)+\int R(z;u,\tau)\,d\nu
\end{equation}
for any real $\tau$ independent of the sample from $\nu$.

\begin{lem}\label{rec:rows}
As $L\to\infty$ and $\tau\to0$, one has
$R(z;u,\tau)\ge-o(1)$ uniformly in $z$ and in
$0<u_i\le1$ with $\sum u_i\le e^K$.
For $n=k,k+1$ and all sufficiently large $L$,
\begin{equation}\label{rec:pure}
      \min_{z\in[0,\infty)^n} R(z;\mathbf 1,\tau_n)=-M_n .
\end{equation}
If $u_i$ comes from the clipping above, has $n=k$ or
$k+1$ large entries and $e^K W\le1/2$, then
\begin{equation}\label{rec:smallrow}
 R(z;u,\tau_n)\ge -M_n-W\exp(K+\tau_n-L).
\end{equation}
\end{lem}

\begin{proof}
By the log-sum inequality the part preceding the quadratic
penalty is at least $1-a+a\ln a-Ka$. Thus along a sequence
with $R\le0$ and $L\to\infty$, $a$ stays bounded above
and away from zero. Write $m=\max z_i=z_j$ and $b=a-m$.
Since $\sum_{i\ne h}z_i z_h\ge ab$, we get $b\to0$.
The entropy sum outside $j$ is at least $b\ln b-Kb$.
It follows that
\[
           R\ge 1-m+m\ln m-m\ln u_j-o(1).
\]
Both main terms are nonnegative. Hence $m\to1$, $u_j\to1$
and $\liminf R\ge0$. In particular every such vector
for large $L$ has $m>3/4$ and $u_j>1/2$.

For \eqref{rec:pure} the proposed vector $v_n$ gives
$-M_n$, and a unit coordinate vector gives zero.
The minimum exists by coercivity, and all its entries
are positive since the right derivative at zero is
$-\infty$. For $n=1$ the assertion is immediate.
For $n\ge2$ the stationary equations are
\[
                  \ln z_i+2L(a-z_i)=\tau_n.
\]
After moving the largest entry first, it lies between
$3/4$ and $5/4$ and every other entry is at most
$e^{-L}$, by the equations and the preceding paragraph.
On this box in the positive orthant the Hessian is
positive definite for large $L$. Indeed the diagonal
entries are $1/z_i$, the off-diagonal entries $2L$,
and the block omitting the first row and column has
least eigenvalue at least $e^L-2L$. The squared norm
of the cross row is $4(n-1)L^2$, so the Schur complement
is positive. The vector $v_n$ satisfies the equations
in this same box and therefore is the minimizer.
In particular $M_n\ge0$.

For \eqref{rec:smallrow} it suffices to consider $R\le0$.
The largest component is at a large index, since every
small $u_i$ is at most $e^K W$. Keep all large indices
and apply \eqref{rec:pure} there. For each remaining
component $z_i$, its cross term with the largest one
is at least $Lz_i$. Its total additional contribution
is bounded below by
\[
       z_i\ln(z_i/u_i)+(L-1-\tau_n)z_i
                         \ge -u_i e^{\tau_n-L}.
\]
Sum over the small indices.
\end{proof}

\subsection{The supporting inequalities}

For all sufficiently large $L$ put
\[
 B=B_k-k(k+1)(M_{k+1}-M_k),\qquad
 A=\ln k+B/k-M_k=\ln(k+1)+B/(k+1)-M_{k+1}.
\]
We claim
\begin{equation}\label{rec:dual}
                    I+B q+L\epsilon\ge A .
\end{equation}
Here $A\to A_k$ and $B\to B_k$. By Lemma~\ref{rec:reduce}
it suffices to bound \eqref{rec:ensemble}. If there are
counterexamples with $L\to\infty$, use \eqref{rec:row}
with $\tau=0$, Lemma~\ref{rec:rows} and
\eqref{rec:clip}. The number $n$ of large entries is
eventually $k$ or $k+1$, $W\to0$ and their normalized
law $p$ approaches the uniform law on $n$ points.

For such $p$,
\[
                     H(p)+B C(p)\ge\ln n+B/n .
\]
For $n\ge2$ this follows from the Hessian at the uniform
law, $(2B-n)\operatorname{Id}$, which stays positive
definite for large $L$ since $2B_k>k+1$. The latter
inequality follows from $\ln(1+1/k)>1/(k+1)$.
For $n=1$ the assertion is automatic. Using the
normalization estimate from \eqref{rec:clip} now gives
\[
 H_K(w)+B C(w)\ge \ln n+B/n+
                      W(K-\ln n-B/n-B).
\]
The coefficient of $W$ is bounded away from zero. Apply
\eqref{rec:row} with $\tau=\tau_n$ and
\eqref{rec:smallrow}. The result is at least
$\ln n+B/n-M_n=A$, a contradiction. This proves
\eqref{rec:dual}.

\begin{proof}[Conclusion of Theorem~\ref{rec:envelope}]
For $\epsilon\to0$ first fix $L$ in \eqref{rec:dual},
then let $L\to\infty$, and use all $k$. For the exact
formula take $L$ as in \eqref{rec:noise}. Interpolate
the two expressions for $A$ with weights $1-\lambda$ and
$\lambda$ to obtain \eqref{rec:frontier} as a lower bound.

To attain it, let $Y$ select an alphabet of size $n=k$
or $k+1$ with these probabilities. Given $Y$ let $Z$
be uniform on the alphabet and let $U$ report its value
correctly with probability $m_n$ for $n\ge2$, each other value
having probability $x_n$. Use the identity channel for $n=1$.
The posterior given $Y,U$ is a permutation of $v_n$.
Testing equality gives the required $q$ and $\epsilon$
and the claimed information. For zero error report $Z$
exactly, which also gives every vertex and every segment
of the limiting polygon. The point $q=1,I=0$ is immediate.
\end{proof}

For instance, fix $q<1$ as in the theorem and write
$b=k-1+\lambda>0$. As $\epsilon\downarrow0$ the drop
in the minimum information from its zero-error value is
\[
            \frac{\epsilon}{2}\ln\frac{2e b}{\epsilon}
                     +O_k(\epsilon^2\ln^2(1/\epsilon))
\]
for $b$ bounded away from zero, with the constant also
depending on that lower bound. Indeed
$x_n=e^{-2L}+O_k(Le^{-4L})$, so
$\epsilon=2b e^{-2L}+O_k(Le^{-4L})$. The entropy of
$v_n$ is $(n-1)e^{-2L}(1+2L)+O_k(L^2e^{-4L})$.

\subsection{The depth bound and sharp examples}

Under the hypotheses of Corollary~\ref{rec:depth},
\begin{equation}\label{rec:best}
 \liminf_{j\to\infty}
 \Pr\{-\delta_j\ln d(Z_j^1,Z_j^2)\ge t\}
                       \ge G(t/\gamma)\qquad (t>0).
\end{equation}
Indeed repeat its proof with Theorem~\ref{rec:envelope}
in place of Proposition~\ref{rec:binary}. It suffices that
the two copies given the prefix and the record pass the
test with probability tending to one. The assertion
improves \eqref{rec:tail} strictly between consecutive
points $\gamma\ln n$ and $\gamma\ln(n+1)$, since
$G(t/\gamma)>e^{-t/\gamma}$ whenever $t/\gamma$ is
not the logarithm of an integer.

Here is sharpness at each prescribed argument $h>0$ of
$G$, even for real affine targets. Choose $k,\lambda$ so
that $h=(1-\lambda)\ln k+\lambda\ln(k+1)$.
With independent letters, first choose the alphabet size
$n_i=k$ or $k+1$ with the stated probabilities and then
a uniform digit $D_i\in\{0,\ldots,n_i-1\}$. For an
integer $b>2k+1$ let
\[
              Z=2\sum_{i\ge1} D_i b^{-i}.
\]
The letters act by $x\mapsto (x+2D_i)/b$. Agreement
through place $N$ is equivalent to distance at most
$b^{-N}$. Indeed the diameter is at most $2k/(b-1)<1$,
and a first difference at place $i$ gives distance at
least $(2-2k/(b-1))b^{-i}$.

Choose an independent uniform phase modulo $N$ and
suppress one residue class of digits, recording the
phase, all alphabet sizes and all unsuppressed digits.
On removing a letter shift the phase to keep the same
suppressed positions. This gives a stationary system,
the visible record updates in both directions given the
letter and the letter is independent of the shifted
sample. The one-step residual information is exactly
$\delta_N=h/N$, since the first digit can be read
from $Z$ and is suppressed with probability $1/N$.
The prediction rate can be taken to be $\gamma=\ln b$.
At $t=\gamma h$ there is exactly one suppressed digit
in the first $N$ places, so the probability on the left
of \eqref{rec:best} is exactly $G(h)$ for every $N$.
In Section~\ref{rec:three} we obtain sharpness
simultaneously for one fixed Zariski dense walk, allowing
the record to vary with the desired accuracy.

\section{Concentration near flag recovery}\label{rec:angular}

Use the matrix assumptions of Theorem~\ref{ff:full}. For a
nonempty set $J$ of cuts let $Z=(L_j)_{j\in J}$ be the
corresponding partial flag of the future. Measure distances by
the maximum over $j\in J$ of the sine of the angle between
the corresponding Pl\"ucker lines. This is a metric, since the
sine on lines is the norm of the difference of the orthogonal
projections. Put
\[
     \gamma=(\ln 2)\min_{j\in J}(\lambda_j-\lambda_{j+1}).
\]
In the affine case use the corresponding gaps of the actual
exponents. Normalization cancels out of every gap.

\begin{thm}\label{rec:flag}
Keep the law of the matrices fixed. Let the visible record
obey \eqref{rec:push} and the conditional independence
assumption, with the actual matrix acting on $Z$.
\begin{enumerate}[label=(\roman*)]
\item If the first letter is independent of the shifted sample,
then for every $\alpha>0$ the two conditional copies satisfy
\begin{equation}\label{rec:holder}
   \E d(Z^1,Z^2)^\alpha\le C_\alpha\,\delta .
\end{equation}
For $0<\beta<\gamma$ and $0<r<1$,
\[
   \Pr\{d(Z^1,Z^2)>r\}
    \le\delta\big(\frac{\ln(1/r)}{2\beta\ln 2}+C_\beta\big).
\]
The constants are uniform over the visible records, including
the choice of additional marks sampled with the letters.
\item With or without this independence,
\eqref{rec:best} holds for every sequence of such records
with $0<\delta_j\to0$. For a single record with
$0<\delta\le1/2$ we also have
\[
     \E d(Z^1,Z^2)^\alpha
              \le C'_\alpha\delta(1+\ln(1/\delta)).
\]
\end{enumerate}
\end{thm}

\begin{proof}
We include the product estimate to specify the uniformity.
For every $0<\beta<\gamma$ some $q>0$ and $C<\infty$ give
\begin{equation}\label{rec:contract}
   \E d(G_n z,G_n w)^q\le
           C e^{-q\beta n} d(z,w)^q
                  \qquad\text{for all }n,z,w .
\end{equation}
Fix $j\in J$ and put $B=\bigwedge^jG_n$. For unit
representatives $x,y$ of the two lines the ratio of sines
is bounded above by
\[
            \frac{\|\bigwedge^2 B\|}{\|Bx\|\|By\|}.
\]
For coincident lines the contraction estimate is immediate.
Let $\ell_1>\ell_2$ be the leading two exponents on
$\bigwedge^j\R^d$, expressed in natural units. Then
\[
 \frac1n\E\ln\|\textstyle\bigwedge^2 B\|\longrightarrow
                  \ell_1+\ell_2,\qquad
 \frac1n\E\ln\|Bx\|\longrightarrow\ell_1
\]
with the latter convergence uniform over unit vectors.
For uniformity, any sequence of violating vectors would have
a subsequence converging to some $x_*$. The top right singular
line of $B$ has limiting law the stationary line for the
transpose action. This follows by reversing the order of
the independent transposed letters in distribution. It is
almost surely nonorthogonal to $x_*$ by the exterior-power
facts recalled in Section~\ref{ff:conf}. Thus the logarithm of
the absolute overlap, divided by $n$, tends to zero in
probability along the subsequence. Bounding $\|Bx\|$ between
the top singular value times the overlap and that singular
value proves convergence in probability. The normalized
logarithms are uniformly integrable, by bounding their absolute
values by a fixed multiple of the average of the two log-norm
bounds for the letters.

As $\ell_1-\ell_2\ge\gamma$, choose one sufficiently long
block so that the mean logarithm of the displayed ratio bound
is strictly less than $-\beta$ times the block length,
uniformly in $x,y$ and the finitely many $j$. The exponential
moment supplies an integrable exponential bound on the absolute
logarithm for this fixed block. Taylor's formula at zero gives,
for every sufficiently small common $q>0$, a mean $q$th power
at most $e^{-q\beta n}$ on the chosen block. Condition on the
letters to the right, iterate over disjoint blocks, absorb the
remainder into the constant and sum over $j$. This proves
\eqref{rec:contract}.

For (i), the operator on functions of the pair alone now
uses the ordinary letter law. Its $n$th power averages the
two copies acted on by one product. The order can be reversed
in law. Choose $q\le\alpha$ in \eqref{rec:contract} and
then $m$ with $C e^{-q\beta m}<1$. Apply \eqref{rec:block}
to $d^q$ and use $d^\alpha\le d^q$. For the probability bound fix
$\beta<\beta'<\gamma$ and use \eqref{rec:contract} with
$\beta'$ and some $q>0$. Put $n=\lceil\beta^{-1}\ln(1/r)\rceil$.
Condition on the record and the first $n$ letters. The two
new samples can be drawn by acting with this common product
on two samples from the posterior at time $n$. Indeed the
record at time $n$ and the word determine the initial record
and conversely, and the word is independent of the shifted
sample. Thus the new failure probability for the test $d\le r$
is at most
\[
       C r^{-q} e^{-q\beta' n}\E d(Z^1,Z^2)^q
            \le C'\delta e^{-q(\beta'-\beta)n}.
\]
Use \eqref{rec:onehalf} with $t=n$ and \eqref{rec:sub}.
Since $n e^{-n}$ and $(4+n)e^{-q(\beta'-\beta)n}$ are
bounded, we obtain
\[
    \Pr\{d(Z^1,Z^2)>r\}\le
       \frac{n+O_\beta(1)}{2\ln 2-e^{-n}}\,\delta
         \le \big(n/(2\ln 2)+O_\beta(1)\big)\delta .
\]
The estimate from summing the expected costs of the
indicator in Theorem~\ref{rec:pairbound} alone would give
$n+O_\beta(1)$ in the last parentheses.

For (ii), choose a fixed flag $z_*$ and use $G_n z_*$ as a
predictor. The true target is $G_n Z^{(n)}$ with an independent
tail flag $Z^{(n)}$. Hence the $q$th moment of the prediction
error is $O(e^{-q\beta n})$, under the original law. By Markov's
inequality this gives the hypothesis of Corollary~\ref{rec:depth}
at every smaller rate, hence \eqref{rec:best}. Even after conditioning on $Y,W_n$ and
resampling twice, each copy separately has the same joint
law with the word as the true target. By the triangle
inequality the new expected $q$th power of the distance is
still $O(e^{-q\beta n})$. Apply the calculation in
\eqref{rec:cancel} with $W_n$ as extra data, directly comparing
these two posteriors. The difference in their costs is at most
$I(W_n;Z\mid Y)\le n\delta$. Taking
$n=\lceil(q\beta)^{-1}\ln(1/\delta)\rceil$ proves the claim.
\end{proof}

\subsection{Reading the bound from the dimension formulas}
Return to bits, and write $\Delta=\delta/\ln 2$ and
$g_*=\gamma/\ln 2$. The lower bound in \eqref{rec:best} reads
\[
     \liminf_j\Pr\{d(Z_j^1,Z_j^2)\le 2^{-t/\Delta_j}\}
                   \ge G\big((\ln 2)t/g_*\big)\qquad(t>0).
\]
Take the complete flag as target. If one observes a partial
flag $P$ and the entire sequence of marks, let $b$ denote the
conditional one-step information of the complete flag in bits.
By Theorems~\ref{ff:every} and~\ref{mk:flag},
$\Delta=(b-p(P))_+$. For the affine point together with
the marks, Theorems~\ref{ff:jointthm} and~\ref{mk:aff} give
$\Delta=j-s$. In both cases the visible record updates
in both directions, and part (i) applies to these intrinsic
observations. In particular the moment bound is linear in
the excess in bits, with a change of constant. The probability
estimate concerns two draws from the posterior, averaged over
the data. It does not assert a uniform diameter bound on
the conditional supports.

For the affine point itself, an analogous depth estimate uses
only average contraction. With largest exponent $-c_1<0$ in
bits, approximate $X$ by $f_1\cdots f_n(0)$. The error is
at most $\|A_1\cdots A_n\|\,\|X^{(n)}\|$ with tail points of
one fixed law. Tightness and the almost sure norm exponent
give the prediction hypothesis at every rate below
$c_1\ln 2$. Thus in the last display one may use $g_*=c_1$
for the point target whenever the records satisfy
Theorem~\ref{rec:one}. For the pair $(X,F)$ with the maximum
metric one takes the smaller of this rate and the flag rate.
Only the conversion of the information to a numerical value
needs the geometric dimension results.

\section{The cost of stopping at a resolution}\label{rec:stop}
We again measure information in nats.

When a word already predicts the target to the desired accuracy
there is no need to read further. This gives an estimate in
terms of a \emph{mean} length. It also gives the exact constant
at every fixed resolution for a class of contracting systems.

Suppose in \eqref{rec:push} that the first letter is independent
of the shifted sample. This is stronger than the conditional
independence assumed there. Let $\tau$ be an integrable stopping
time for the letter filtration, allowing zero, and let $W_\tau$ be the
stopped word, including its length.

\begin{prop}\label{rec:stopped}
If $\delta=I(a;Z\mid Y)<\infty$, then
\begin{equation}\label{rec:wald}
               I(W_\tau;Z\mid Y)\le \delta\,\E\tau.
\end{equation}
There is equality when $Z'$ is readable from $(Y,Z,a)$.
If, given $Y,W_\tau$, two independent draws pass a measurable
test of $(Y,z,w)$ almost surely, the success probability
given just $Y$ is at least $G(\delta\,\E\tau)$.
\end{prop}

\begin{proof}
Replace all letters after stopping by a cemetery symbol.
In the chain rule the $i$th term vanishes where $\tau<i$.
On the remaining prefixes condition first on the $i-1$
letters, which decide whether the next one is read.
The shifted sample at time $i-1$ has the original law.
With this prefix given, the visible record and its shifted
version determine one another. The initial target is a
function of the prefix and the shifted record and target.
Thus the information contribution, averaged over the record
at this prefix, is at most $\delta$, with equality in the
stated case. This computation holds for almost every prefix
by disintegration. Summing through time $n$ gives cost at most
$\delta\,\E\min(\tau,n)$. Let $n$ increase, using continuity
of conditional information along increasing observations.
The stopped word determines the padded sequence and conversely.
Apply Theorem~\ref{rec:envelope}.
\end{proof}

If $(Y,W_\infty)$ determines $Z$, Corollary~\ref{rec:stoploss}
also supplies the lower bound $\lambda\,\E\tau$ and the exact
correction to it. The upper bound above requires no such coding.

For related mean-time identities for group actions see
Hartman, Lima and Tamuz \cite[Theorem~1.1]{HLT} on finite-index
returns and Forghani \cite[Theorem~2.9]{Forghani} on stopped
boundary entropy. Here we test the word conditional on an
updating record and allow a noninvertible target update.

Suppose now that $Z$ takes values in a compact metric set $K$,
and $Z=L(a)Z'$ for continuous maps sending $K$ into itself.
Assume joint measurability. Put $K_n=V_n K$ for the image by
the first $n$ maps and $K_0=K$. For two independent conditional
copies given $Y$ put $D=d(Z^1,Z^2)$. For $r>0$, write
\[
             R(r)=\sum_{n\ge0}\Pr\{\diam K_n>r\}.
\]
The diameters are measurable by testing a countable dense set.

\begin{cor}\label{rec:diameter}
If $R(r)<\infty$, then
\begin{equation}\label{rec:dia}
    \Pr\{D>r\}\le 1-G\big(\delta R(r)\big)
             \le\frac{\delta}{2\ln2} R(r).
\end{equation}
For $\alpha>0$ with finite sum on the right,
\begin{equation}\label{rec:moment}
     \E D^\alpha\le \frac{\delta}{2\ln2}
                \sum_{n\ge0}\E[(\diam K_n)^\alpha].
\end{equation}
\end{cor}

\begin{proof}
Stop at the first diameter at most $r$. The images are nested,
so the mean time is $R(r)$. Given the word, both copies lie
in its image. This gives the first bound. The second uses the
first supporting line. Integrate the tail bound with respect
to $\alpha r^{\alpha-1}\,dr$ to obtain \eqref{rec:moment}.
\end{proof}

No separation is involved. This version is useful even for
actions on a small invariant part of a projective space, where
the diameter of the whole space under the products would stay
constant.

\subsection{A common pair of continuations}

There is a case where a single observation uses the entire
allowance in the stopping bound. It is enough to find two
continuations at the desired resolution. This uses no geometric separation
between first pieces.

Let $\Omega$ be the one-sided sequence space on a finite
discrete alphabet with positive iid probabilities. Write
$[w]$ for a cylinder, $p_w$ for its probability, and $wx$
for concatenation of the word $w$ with a sequence $x$.
Suppose $Z=g(\omega)$ for a continuous map to a separable
metric standard Borel space, with a measurable forward
update $Z=F(a,Z')$. Here $a$ is the first letter. Given
$r>0$ put
\[
 \mathcal W_r=\{w:\diam g([w])>r\},\qquad
 R_g(r)=\sum_{w\in\mathcal W_r}p_w .
\]
The empty word is allowed. This is a finite sum by uniform
continuity. Consider all measurable records $Y$ on $\Omega$
with the two updates of \eqref{rec:push} and
$I(a;Z\mid Y)\le\delta$. Write $\Pr_Y,\E_Y$ for the
experiment of drawing two independent copies given $Y$,
including the average over $Y$.

\begin{thm}\label{rec:code}
For every budget, $\Pr_Y\{D>r\}\le\delta R_g(r)/(2\ln2)$.
Suppose there exist two sequences $x,y$ with distinct first
letters such that
\begin{equation}\label{rec:witness}
        d(g(wx),g(wy))>r\qquad(w\in\mathcal W_r).
\end{equation}
Then for every sufficiently small $\delta\ge0$ the maximum
equals this bound. When $R_g(r)>0$, every maximizing record
at such a budget uses the entire budget.
\end{thm}

We first give the coding lemma used below. Its proof follows
the theorem.

\begin{lem}\label{rec:erase}
In an iid sequence on a finite alphabet of at least two
symbols, with positive probabilities, fix two equiprobable
words $U,V$ of length $\ell$ with distinct first symbols.
For any $N$ there are one-sided visible records with the two
updates and the following properties.
\begin{enumerate}[label=(\roman*)]
\item The record specifies a set of starts more than
$\max(N,\ell)$ apart. At every such start the next $\ell$
symbols, including the current one, are reported as the
unordered choice between $U$ and $V$. All other letters are
given exactly. The event of a start at $i$ depends only on
the sequence from $i$ onwards, by the same rule at all $i$.
\item Conditional on the record, the choices in any finite
set of displayed pairs are independent and fair.
\item For some $\rho_*>0$ every $\rho\in[0,\rho_*]$ can
be realized as the probability of a start at
the current position.
\end{enumerate}
\end{lem}

\begin{proof}[Proof of Theorem~\ref{rec:code}]
Stop as soon as the prefix leaves $\mathcal W_r$. All
shorter prefixes of a word in $\mathcal W_r$ also belong
to it, so the mean number of letters read is $R_g(r)$.
Both conditional copies after reading lie in a single
image of diameter at most $r$. Use
Proposition~\ref{rec:stopped} and the first supporting line.
This proves the upper bound with the actual information,
including the assertion on use of the entire budget.

If $\mathcal W_r$ is empty, revealing everything suffices.
Otherwise, by continuity and finiteness, one can fix a
common length $m\ge1$ such that \eqref{rec:witness} holds
throughout the two cylinders of length $m$ about $x,y$.
Call the two prefixes $u,v$. Use the two words
\[
                         U=uv,\qquad V=vu .
\]
The first letters differ, and the probabilities coincide
even for biased letters. The combined words still lie
within the required cylinders.

Use Lemma~\ref{rec:erase} with $N$ larger than every
length in $\mathcal W_r$, and take
$\rho=\delta/\ln2\le\rho_*$. At the present site the letter
is known unless a pair starts here. In this case the two
possibilities are fair, and $Z$ distinguishes them by
\eqref{rec:witness} for the empty word. The information
is therefore $\rho\ln2$.

For each $w\in\mathcal W_r$ consider the event of prefix
$w$ followed immediately by a start. It has probability
$p_w\rho$ by independence of the prefix from the decision.
The events are disjoint by spacing. They are visible,
since a start at $|w|+1$ precludes any earlier one, making
the prefix public. Given this event, two posterior samples
disagree on the pair with probability $1/2$ and then have
distance greater than $r$. Adding the resulting lower
bounds proves the claim.
\end{proof}

\subsection{Choosing an exact erasure frequency}

\begin{proof}[Proof of Lemma~\ref{rec:erase}]
The main point is to publish \emph{all} selected positions,
including the ones where nothing will be hidden. Their future
locations allow us to prescribe the frequency exactly.

Choose two distinct symbols $0,1$. Let $d>\max(N,\ell)$
and write $A=10^d$ for one $1$ followed by $d$ zeros.
A candidate interval has length $b=\ell+1+d$ and contains
one of the words
\[
                            UA,\quad VA .
\]
Two candidates cannot start from one to $d$ places apart,
since the occurrences of $A$ would overlap.

\paragraph{Selection.}
Proceed from right to left. Select a candidate if there is
no later selected start in its interval. This gives a
measurable one-sided rule almost surely. Indeed arbitrarily
far ahead there are runs of $1$'s longer than $2b$, and no
candidate interval crosses the middle of such a run. Processing
backwards from any such cut gives the same decisions to its
left. The decision at site $i$ uses only letters at or after
$i$. Write $S$ for the selected set of sites. Each candidate
contains a selected site, so by stationarity
\[
   \rho_*=\Pr\{1\in S\}\ \ge\
           b^{-1}\Pr\{\text{candidate at }1\}>0 .
\]

\paragraph{Symmetry.}
At any selected start exchanging $U,V$ keeps $S$ unchanged.
Indeed at the start itself we still have a candidate, and
there cannot be another candidate starting inside the changed
word because of the common $A$. Decisions farther to the right
are unaffected. Earlier intervals inspecting any changed letter
contain the selected start and are rejected. Induction towards
the left proves the assertion. This exchange on the event
of selection preserves the iid law by equiprobability, and is
the identity off that event.

\paragraph{Thinning.}
The law of the sequence of future selected positions has no
atoms, even conditional on selection here. Almost surely
there are infinitely many selected sites, since there are
infinitely many candidates. Any fixed possible infinite set of
selected starts requires candidates at its first $n$
specified disjoint intervals, with probability at most
$\Pr\{\text{candidate at }1\}^n$. This tends to zero.
Consequently we can keep any desired fraction of selected
sites. For example, at each selected site form the real number
in $[0,1]$ whose successive binary digits indicate membership
of the following sites in $S$. Its conditional distribution
function is continuous, since binary expansions are at most
two-to-one. Use a common threshold giving conditional probability
$\rho/\rho_*$. The sites passing this test are the starts
in the lemma. They are all determined by $S$.

\paragraph{The record and its updates.}
Report $S$, suppress the first $\ell$ letters of every kept
interval and display all other letters. To shift given the
first letter, drop the first position. If this begins an
erasure, its first letter identifies the word, so restore
the remaining $\ell-1$ letters. All later decisions persist.
Conversely, given the shifted record and preceding letter,
first reconstruct membership of the preceding site in $S$.
If an already selected start lies within its next $b-1$
positions it is rejected. Otherwise all letters needed to
test candidacy are public. Now apply the threshold at the
new site if selected, erasing its word when appropriate.
This proves both updates.

For any finite list of specified erasures the exchanges at
these positions preserve the record as well as the law.
Their action on the choices is transitive, which proves
the conditional assertion. All exceptional sequences in the
construction can be assigned arbitrary measurable defaults.
\end{proof}

\subsection{Exact constants at a fixed radius}

Consider a finite family of strict contractions $g_i$ with
common compact attractor $K$, chosen with positive probabilities
$p_i$ summing to one. We can also allow a hold with probability
$0\le h<1$, so the actual probabilities of the contractions are
$(1-h)p_i$. Call these letters active. The letters are iid. The target is the usual
limit point obtained by omitting holds. Suppose $z_-,z_+\in K$ satisfy
\begin{equation}\label{rec:ends}
        d(g_w z_-,g_w z_+)=\diam g_w K
                       \quad\text{for every active word }w,
\end{equation}
including the empty word. This holds for monotone maps on a
real interval in its usual metric and for similarities in any
dimension. In the first case take the endpoints of $K$, and
in the second take any pair realizing its diameter. Assume
$\diam K>0$.

Let $\mathcal Y_\delta$ consist of visible records on the
one-sided iid sequence satisfying the two updates in
\eqref{rec:push} and $I(a;Z\mid Y)\le\delta$. In particular
the records use no random seed.

\begin{thm}\label{rec:fixed}
For each fixed $r>0$ and all sufficiently small $\delta>0$,
\begin{equation}\label{rec:fixedlaw}
 \max_{Y\in\mathcal Y_\delta}\Pr_Y\{D>r\}
    =\frac{\delta}{2(1-h)\ln2}\!
           \sum_{\diam g_w K>r}p_w,
 \qquad p_w=\prod_{j=1}^{|w|}p_{w_j} .
\end{equation}
The sum includes each word with its probability, even when the
maps have exact overlaps. For every $\alpha>0$,
\begin{equation}\label{rec:sharpmean}
 \lim_{\delta\downarrow0}\frac1\delta
       \sup_{Y\in\mathcal Y_\delta}\E_Y D^\alpha
   =\frac1{2(1-h)\ln2}
         \sum_w p_w(\diam g_w K)^\alpha .
\end{equation}
The coefficient in \eqref{rec:sharpmean} is therefore the
best linear constant valid for all budgets. Both answers stay
the same on enlarging the class to all records with independent
first letter as in Proposition~\ref{rec:stopped},
keeping the law of the maps and the same limit point. In
this larger class one may include marks sampled with each
map in the letter used for the information cost.
\end{thm}

\begin{proof}
Averaging over the number of chronological steps spent
with each active prefix replaces the sums over $n$ in
Corollary~\ref{rec:diameter} by sums over active words
with weights $p_w/(1-h)$. Indeed the mean time to the next
active letter is $1/(1-h)$, independently of the active
letters. Uniform contraction makes the first word sum
finite and the second convergent. This proves the upper
bounds.

Give the observer the activity sequence. On the iid
sequence of active letters the limit code is continuous
and has cylinder images $g_w K$. Choose addresses of
$z_-,z_+$. Their first symbols differ since no first
piece has full diameter. Thus \eqref{rec:ends} gives
\eqref{rec:witness}. Apply Theorem~\ref{rec:code} with
budget $\delta/(1-h)$. Passing to chronological time
leaves the disagreement probability unchanged and
multiplies the information by $1-h$. In fact the
activities are independent of the active sequence, and
the letter is given on a hold. The active record stays
unchanged across a hold and uses its two updates at active
times. This proves \eqref{rec:fixedlaw}.

For the moment, first take all active words up to a fixed
length. Given $\eta>0$, take sufficiently long prefixes
of the two addresses and concatenate them in opposite
orders as before. Whenever two sequences after one of
the listed words $w$ choose opposite members of the pair,
their images have distance at least
$\max(0,\diam g_w K-\eta)$. Keep the two initial images
disjoint. Choose $N$ larger than the length bound in
Lemma~\ref{rec:erase}. Each listed prefix followed by
a start now has probability $p_w\delta/((1-h)\ln2)$
for all sufficiently small $\delta$. Use the same record
for every word in the list, sum, and take the lower limit
as $\delta\downarrow0$. Then send $\eta$ to zero and
the length bound to infinity. This gives
\eqref{rec:sharpmean}.
\end{proof}

\subsection{When different words favour different pairs}

One cannot always maximize all the image diameters on a
single pair. When the letter is identified by the target
together with the record, there is a second way to get an
exact answer. It puts the maximum \emph{outside} the sum.

Keep the finite contracting system, now without
\eqref{rec:ends}. Suppose there are at least two active
letters. Let $c$ be a symmetric lower semicontinuous cost
on $K^2$ with $0\le c(z,z')\le C d(z,z')^\alpha$, for some
$C<\infty$ and $\alpha>0$. Define
\begin{align}
 V_c(z,z')&=\sum_{w}p_w c(g_w z,g_w z'), \label{rec:value}\\
 B_c&=\sup_{i\ne j}\ \sup_{z\in g_i K,\,z'\in g_j K}
                                      V_c(z,z') . \label{rec:cross}
\end{align}
Here only active letters occur. The sum converges uniformly
by contraction. Restrict $\mathcal Y_\delta$ to records for
which the current activity is known and the letter can be
read from $(Y,Z)$. Denote this class by $\mathcal R_\delta$.
Both restrictions are automatic if there are no holds and
the active pieces are disjoint up to null sets for the
limit law.

\begin{thm}\label{rec:outside}
One has
\begin{equation}\label{rec:bestcost}
     \lim_{\delta\downarrow0}\frac1\delta
          \sup_{Y\in\mathcal R_\delta}\mathcal D(c)
                =\frac{B_c}{2(1-h)\ln2}.
\end{equation}
The right hand side is a valid linear coefficient for
every budget. For $c=\mathbf1_{\{d>r\}}$, $r>0$, the
maximum is exactly $\delta$ times this coefficient for
all sufficiently small $\delta>0$.
\end{thm}

\begin{proof}
Let $P$ be the chronological operator \eqref{rec:operator}
on costs independent of the record, so that
$V_c-PV_c=(1-h)c$. Write $\pi_i$ for the posterior
probabilities of the current letter (including any hold)
given the record, and $Q_i$ for the conditional target
laws given the record and that letter. Compare
\[
 \mathcal D(V_c)
   =\E\sum_{i,j}\pi_i\pi_j\int V_c\,d(Q_i\otimes Q_j),
 \qquad
 \mathcal D(PV_c)
   =\E\sum_i\pi_i\int V_c\,d(Q_i\otimes Q_i).
\]
The second identity is the common-letter resampling of
Theorem~\ref{rec:pairbound}. Subtract. The diagonal terms
are nonpositive. Distinct letters of positive weight are
both active, and their respective samples lie in $g_iK$
and $g_jK$. Hence
\[
 (1-h)\mathcal D(c)\le B_c\,\E(1-\sum_i\pi_i^2)
      \le \frac{B_c}{2\ln2}\,H(a\mid Y)
      =\frac{B_c}{2\ln2}\,I(a;Z\mid Y).
\]
The second inequality is the first entropy--coincidence
line. For the last equality we used readability of the
letter. This also proves the upper bound for arbitrary
records with independent first letter subject to the two
restrictions on observations.

For the converse assume $B_c>0$ and fix $0<b<B_c$. Choose
a pair in \eqref{rec:cross} and a finite list of words
giving a sum above $b$. These two points differ. By lower
semicontinuity, on a product of disjoint neighbourhoods
the individual costs for this list have simultaneous
nonnegative lower bounds whose weighted sum exceeds $b$.
Use addresses starting with $i$ and $j$, respectively,
and construct $U,V$ as before. Apply Lemma~\ref{rec:erase}
on the active letters with spacing larger than the longest
word on the list, and reveal all activities. The record
belongs to $\mathcal R_\delta$ since the two images are
disjoint. Taking $\rho=\delta/((1-h)\ln2)$ gives a lower
bound $\rho b/2$ as in Theorem~\ref{rec:fixed}.

For a strict distance test only finitely many words can
contribute. The function in \eqref{rec:value} then takes
only finitely many values. Choose an actual maximizing
pair and preserve each strict inequality in disjoint
neighbourhoods to attain the full bound. If $B_c=0$ the
public sequence attains the asserted value.
\end{proof}

\begin{ex}\label{rec:loss}
Even for invertible affine contractions with strongly
separated pieces, the ratio between the diameter bound
and the optimal coefficient can be arbitrarily large.
Fix $N\ge1$ and $m=2N+3$. In Euclidean space use an
orthonormal basis $(e_v)$ indexed by the words of length
at most $N$ on $m$ symbols, including the empty word.
Let $T_i e_{iv}=e_v$ and let $T_i$ kill all the other
basis elements. Give equal weights to the maps
\[
             g_u(x)=e_u+\tfrac14 T_{u_1}x,
                              \qquad |u|=N.
\]
Each first piece is within $1/3$ of its own basis vector.
Every point of the attractor is supported on at most $N+1$
coordinates, one per word length, with exactly one top
coordinate of value one. This follows by expanding its
address, since every product of $N+1$ of the $T_i$ is zero.

Take $r=4^{-N}/2$. For every prefix of $n\le N$ maps,
some top coordinate survives its linear part and another
one is killed, if $n>0$. The surviving coordinate is sent
to level $N-n$, where no lower level can contribute. Thus
the image diameter is at least $4^{-n}$, also for $n=0$.
Hence $R(r)=N+1$.

On the other hand, a fixed coordinate survives $n$ independent
maps with probability at most $m^{-n}$. For any pair,
the probability that its images are distinct is at most
$2(N+1)m^{-n}$ for $n\ge1$, by the support bound. Hence for
$c=\mathbf1_{\{d>r\}}$,
\[
              B_c\le 1+\frac{2(N+1)}{m-1}=2.
\]
Finally replace each $T_i$ by $T_i+\eta I$, with $\eta>0$
small. The matrices become invertible by nilpotence. The
coded points move uniformly by less than $r/3$, by uniform
contraction or summing the geometric series for the errors.
This comparison includes the points after every common prefix,
by prepending it to both addresses. All the diameter tests
through level $N$ therefore still pass, and a coincident
pair stays within $r$. Strong separation persists, as do both
bounds. The dimensions of these examples grow with $N$.
\end{ex}

\section{Sharpness for one three-matrix law}\label{rec:three}

The distinction between the two cases of
Theorem~\ref{rec:flag} is necessary even for a fixed
finitely supported walk in $\SL_2(\R)$. We compute the
worst probability of disagreement at varying resolutions.
At exponential resolution this also realizes every segment
of the polygon in the flag problem itself.

Take independent letters with respective probabilities
$1/2,1/4,1/4$ on
\[
       I_2,\qquad A_0=\begin{pmatrix}1&1\\1&2\end{pmatrix},
       \qquad A_1=\begin{pmatrix}2&1\\1&1\end{pmatrix}.
\]
Write $J_i$ for the indicator of an active (nonidentity)
letter. Given the activity sequence, each active letter
carries an independent fair bit. In the coordinate $z$
of the line through $(z,1)$, the two active maps send
$D=[1/2,2]$ into $[3/5,3/4]$ and $[4/3,5/3]$,
respectively. Both derivatives are at most $4/9$ there.
The limiting line $Z$ therefore records precisely the
successive active bits, omitting the holding times.
Indeed the nested images shrink almost surely and contain
the limit of the images of the positive line $z=1$,
which is the leading limiting line. The two branches are
disjoint. The walk has the required Zariski density. Powers of
each active matrix are Zariski dense in its split torus,
as follows by restriction of a polynomial to the diagonal
in an eigenbasis. The Lie algebra of the closure contains
both $A_i-\tfrac32 I_2$, which span the traceless symmetric
matrices. Their bracket supplies the skew direction.

Write $d$ for the sine distance. For a word $w$ of product
$G_w$ with bottom row $(c_w,d_w)$ put
\[
 \ell(w)=2\ln(2c_w+d_w),\qquad
 a(s)=-\lim_{n\to\infty}n^{-1}\ln \E e^{-s\ell(W_n)}
                   \quad(s>0).
\]
Here $W_n$ is an ordinary word under the stated law.
For $\delta>0$ let $M_\delta(x)$ be the supremum of
$\Pr\{d(Z^1,Z^2)>e^{-x}\}$ over all visible records as
in Theorem~\ref{rec:flag} with one-step residual information
\emph{at most} $\delta$. The letter is the matrix itself.
The probability space may include the auxiliary state of
Section~\ref{rec:record}. For $M^0_\delta(x)$ require the
observations to be functions of the one-sided iid sequence
and the shift to be the ordinary shift. In particular no
extra randomness is available for this second supremum.
The records may depend on the budget and the resolution.
Write $K$ for the compact attractor of the two active maps on $D$.

\begin{thm}\label{rec:extremes}
Let $\delta\downarrow0$, $L=\ln(1/\delta)$ and
$0<e^{-x}<7/60$. Write $\gamma$ for the gap in natural
units and $B=2\ln 2$.
\begin{enumerate}[label=(\roman*)]
\item If $\delta x\to0$, then
\begin{equation}\label{rec:jointprofile}
  M_\delta(x)\sim\frac{\delta}{B}
                   \inf_{s>0}\frac{L+sx}{a(s)}.
\end{equation}
In particular, at any such fixed radius,
$M_\delta(x)\sim\delta L/(2(\ln 2)^2)$.
For $x\to\infty$ and $\delta x\to0$ one has
\begin{equation}\label{rec:fastprofile}
              M^0_\delta(x)\sim\frac{\delta x}{B\gamma}.
\end{equation}
This last equivalence also holds for the supremum under
the independence assumption of Theorem~\ref{rec:flag}(i).
For fixed $x$ both of these suprema are given, for every
sufficiently small $\delta$, by
\begin{equation}\label{rec:activeexact}
          M^0_\delta(x)=\frac{\delta}{\ln2}
             \sum_{\diam G_w K>e^{-x}}2^{-|w|},
\end{equation}
where the sum is over active words, including the empty word.
\item If $\delta x\to t\in(0,\infty]$, then
\[
          M^0_\delta(x),\ M_\delta(x)
                 \longrightarrow 1-G(t/\gamma).
\]
\end{enumerate}
\end{thm}

In particular the logarithm in the moment bound of
Theorem~\ref{rec:flag}(ii) cannot in general be removed.
At a fixed radius multiply the failure probability by that
radius to the power $\alpha$. This distinction concerns
the class of admissible records. It does not assert sharpness
for a specified configuration or for a specified factor
of the flag.

\paragraph{The fixed radius under independence.}
For a positive unit vector $u$ of slope in $D$ both
$\|A_i u\|$ are uniformly larger than one. Since the
determinants are one, the two maps are strict contractions
for the sine distance as well. They preserve order. All
angles lie in an interval of length less than $\pi/2$, so
the extreme points of $K$, of slopes $(\sqrt5-1)/2$ and
$(\sqrt5+1)/2$, satisfy \eqref{rec:ends}. Formula
\eqref{rec:activeexact} follows from Theorem~\ref{rec:fixed}
with $h=1/2$. The same theorem gives the best linear
constant in \eqref{rec:holder} for this walk.

For example at radius $1/500$ the maximum in
\eqref{rec:activeexact} is $13\delta/(4\ln2)$ for all
sufficiently small $\delta$. To see this, put $H=G_w^tG_w$.
The two endpoint vectors $(z_\pm,1)$ have determinant of
absolute value one and $z_-z_+=1$, $z_-+z_+=\sqrt5$.
Taking their images gives
\[
        (\diam G_w K)^{-2}
              =1+(\operatorname{tr} H+\sqrt5 H_{12})^2 .
\]
All words of length at most two pass the strict diameter test.
For $000,001,010,011$ the pairs $(\operatorname{tr} H,H_{12})$
are respectively
$(322,144),(259,123),(223,105),(259,117)$.
Complementing the bits preserves both entries.
Thus only $010$ and $101$ pass at length three. No longer
word passes, since both surviving diameters are below
$1/250$ and prepending an active map multiplies the sine
distance by at most $1/2$. Indeed $\|A_i u\|^2\ge2$ for
every positive unit vector $u$. This gives $1+1+1+2/8$ in the sum.

\subsection{The cost of a slow word}

The derivative on $D$ of the action of $G_w$ lies between
$e^{-\ell(w)}$ and $16 e^{-\ell(w)}$, since the bottom
row is nonnegative. The lower endpoint is attained at $2$.
Consequently
\begin{equation}\label{rec:length}
  \ell(u)+\ell(v)-\ln16\le\ell(uv)\le\ell(u)+\ell(v).
\end{equation}
For the first inequality evaluate the derivative of the
composition at $2$. Also $2c_w+d_w$ is comparable with
$\|G_w\|$, since the image of $2$ lies in $D$.
Thus $\ell(W_n)/n\to\gamma$ almost surely and in mean.
In particular, if $a_m(s)=-m^{-1}\ln\E e^{-s\ell(W_m)}$,
the limit $a(s)$ exists by subadditivity and
\[
       a(s)\le a_m(s)\le a(s)+s(\ln16)/m.
\]
It is concave and nondecreasing, with $a(0)=0$.
By differentiating the finite sums at zero and then
increasing $m$ we get $a(s)/s\to\gamma$ as $s\downarrow0$.
At the other end $a(s)\uparrow\ln2$. Indeed $\ell$ is
at least $\ln(9/4)$ times the number of active letters,
and the all-identity word has probability $2^{-n}$.

The diameter of the image of $D$ is at most $24 e^{-\ell(w)}$.
Two sequences with common prefix $w$ and different bits
at the next active letter have distance at least
$(7/60)e^{-\ell(w)}$, provided there are only identities
between the prefix and that letter in both sequences.
Here the coordinate gap is at least $7/12$ and conversion
to sine distance loses a factor at most five. More generally
this same lower estimate applies at every starting time in
the prefix if the differing active letter immediately follows
it. In fact erasing an outer map cannot decrease the
coordinate distance on $D$.

\subsection{Upper estimates}

Conditioning also on the first $n$ letters, the failure
probability $\epsilon$ is at most
\[
 \Pr\{\ell(W_n)<x+\ln24\}
                    \le 24^s\exp(sx-a(s)n).
\]
This uses only the two marginal laws and the common prefix.
Fix $s>0$ and $0<b<a(s)$. Choose
$n=\lceil(L+sx)/b\rceil$. Then
$\epsilon\le24^s\delta e^{-(a(s)-b)n}$.
Equation~\eqref{rec:onehalf} with parameter $n$ gives
\begin{equation}\label{rec:holdbound}
           M_\delta(x)\le\delta
                \left(\frac{L+sx}{Bb}+O_{s,b}(1)\right).
\end{equation}
The remainder is uniform in $x$ and in the record.

To see that this suffices, pass to subsequences on which
$x/L\to u\in[0,\infty]$. For finite $u$ put
\[
               V(u)=\inf_{s>0}(1+su)/a(s).
\]
This is continuous, including at zero where it takes
the value $1/\ln2$. Indeed it is a finite concave increasing
function for $u>0$, and at zero take first a fixed large
$s$ and then $u\downarrow0$. For $u\to\infty$ one has
$V(u)/u\to1/\gamma$, by $a(s)\le s\gamma$ and the
small-$s$ limit. For finite $u$ divide \eqref{rec:holdbound}
by $\delta L$, let $b\uparrow a(s)$ and take the infimum.
For infinite $u$ divide by $\delta x$ and use the small-$s$
limit. This proves the upper bound in \eqref{rec:jointprofile}.
The upper bound in \eqref{rec:fastprofile} follows directly
from Theorem~\ref{rec:flag}(i), letting $\beta\uparrow\gamma$.

For $0<t<\infty$ choose $n=\lceil x/\beta\rceil$ with
$0<\beta<\gamma$. The failure probability given the word
tends to zero by the almost sure limit for $\ell(W_n)/n$.
Apply Theorem~\ref{rec:envelope} with information at most
$n\delta$, then let $\beta\uparrow\gamma$. This argument
is uniform in the choice of records, since it applies to
any sequence of them.

\subsection{Records using the past}

First consider $x/L\to u<\infty$. For any $0<v<V(u)$ set
$n=\lfloor vL\rfloor$. We need a family $\mathcal W$ of
length-$n$ words such that
\begin{equation}\label{rec:favourable}
 \ell(w)<x-\ln(60/7)\quad(w\in\mathcal W),\qquad
              \Pr(W_n\in\mathcal W)/(\delta n)\to\infty.
\end{equation}
For $u=0$ take just the all-identity word. For $u>0$ we have
\[
                \sup_{s\ge0}\{a(s)-su/v\}<1/v .
\]
The inequality is strict since $a$ is bounded and the
supremum is attained. Choose $0<z<u/v$ close enough to
$u/v$, and $m$ large enough, to retain the strict inequality
with $a_m(s)-sz$. This follows by the uniform bound
$a_m\le\ln2$ and convergence on compact intervals.

Tilt the original law of an $m$-block by $e^{-s\ell}$,
normalizing to mass one, at a maximizer of $a_m(s)-sz$.
The resulting law has mean length cost at most $mz$
and relative entropy less than $m/v$. Indeed the mean
divided by $m$ is $a_m'(s)$, equal to $z$ at an interior
maximum and at most $z$ at zero. The relative entropy
per letter is $a_m(s)-s a_m'(s)$. Concatenate independent
tilted blocks and use the original law for the fewer than
$m$ remaining letters. By \eqref{rec:length} and the law of
large numbers, with probability tending to one the length
cost is below $x-\ln(60/7)$ and the log likelihood ratio
against the original law is at most $n(1/v-\eta)$ for some
$\eta>0$. Returning to the original law gives
\eqref{rec:favourable}.

On a two-sided iid sequence use an independent uniform phase
to partition time into blocks of size $n+1$. Keep an
independent uniform number in $[0,1]$, unchanged by the
shift, for thinning. Hide the final bit of a block if
its first $n$ letters lie in $\mathcal W$, the final
letter is active and the thinning number passes a fixed
cutoff. The visible record gives the phase, thinning number,
entire past, activity sequence and all future bits except
the hidden ones. It updates in both directions given the
current letter. To reconstruct an earlier record one can
read the masking decision from the preceding $n$ letters
when the current time is a block end. The shifted record
contains the current letter in its past. This gives exactly
the conditional independence required in \eqref{rec:push}.

The hidden future bits are conditionally independent and
fair, because no one of them enters any masking decision.
An active first bit can be read from $Z$. Thus the
one-step information is the probability that the present
bit is hidden times $\ln2$. Without thinning that probability
is $\Pr(W_n\in\mathcal W)/(2(n+1))$. By
\eqref{rec:favourable} we can choose the cutoff to give
information $\delta$. With probability $(n+1)\delta/\ln2$
the block containing the present time ends with a hidden
bit. The two copies then disagree on this bit with
probability $1/2$. Every starting time in that block gives
distance greater than $e^{-x}$ on disagreement, by the
lower estimate above. This proves
$M_\delta(x)\ge(n+1)\delta/B$. Let $v\uparrow V(u)$.
For $u=\infty$ the lower bound will follow already from
\eqref{rec:fastprofile}.

A simpler witness to the logarithm needs neither phases
nor thinning. Hide an active bit precisely when the preceding
$k$ steps were identities. Reveal the entire past and use
the same record for the future as above. Then
$\delta=2^{-k-1}\ln2$. There are $k+1$ disjoint possibilities
for the first active letter to be hidden within the next
$k+1$ steps, each of probability $2^{-k-1}$. This gives
the fixed-radius leading constant along this sequence.

\subsection{Using only the future}

For \eqref{rec:fastprofile} take $x\to\infty$ and
$\delta x\to0$. Reveal the entire future activity sequence.
At each active position $i$ hide its bit if
\[
             U_i=\sum_{j\ge1}2^{-j}J_{i+j}<p,\qquad
                           p=2\delta/\ln2.
\]
Given activity at $i$, $U_i$ is uniform. The record of
activities and unhidden bits can be shifted and reconstructed
using the current letter, and the information is $\delta$.

Take $m=\lfloor(1-\eta)x/\gamma\rfloor$, where $0<\eta<1$.
The probability of a hidden bit among the first $m$ letters
is asymptotic to $mp/2$. Indeed for
$k=\lfloor\ln(1/p)/\ln2\rfloor$ a hidden bit requires the
next $k$ activities to be zero. Two such positions at
distance at most $k$ are impossible. For greater distances
the two required patterns of an active step and $k$ holds
use disjoint coordinates, giving a joint probability
$O(p^2)$. Their total contribution is $o(mp)$.
At each candidate time the event of hiding is independent
of the preceding prefix. Except for a contribution $o(mp)$
the prefix cost before the hidden bit is below
$x-\ln(60/7)$. Indeed the maximum of the first $m$ prefix
costs divided by $m$ tends almost surely to $\gamma$.
Discarding multiple hits, disagreement on the hidden bit
therefore gives probability at least $(1-o(1))mp/4$ of
distance greater than $e^{-x}$. Let $\eta\downarrow0$.

\subsection{All the segments at exponential resolution}

Fix $0<t<\infty$ and let $h=t/\gamma$. We construct records
of cost at most $\delta$ when $\delta x\to t$. They will
leave an uncertainty of about $h$ nats in the active digits
of one long period. Two issues are that the start of a
period must be found from the future, and that the public
message about a block must still make sense after deleting
its first digit.

Take $k\ge1$ and $0\le\lambda\le1$ with
$h=(1-\lambda)\ln k+\lambda\ln(k+1)$. For a uniform
binary word of length $m$ let $D_m$ be its integer value,
with the earliest bit most significant. Report just
$D_m$ modulo $q_m$, with
\[
       q_m/2^m\longrightarrow (1-\lambda)/k+\lambda/(k+1).
\]
Use positive integers $q_m\le 2^m$. The fibres have sizes
differing by at most one. If $0<\lambda<1$, eventually
they have sizes $k$ and $k+1$ and the probability of the
larger size tends to $\lambda$, by counting words.
At an endpoint the size converges in probability to the
corresponding integer. Thus
\[
 \begin{split}
 H_m&=H(D_m\mid D_m\bmod q_m)\longrightarrow h,\\
 \Pr\{\text{two posterior words agree}\}&=q_m/2^m
                                      \longrightarrow G(h).
 \end{split}
\]
The equality counts nonempty fibres, each contributing
$2^{-m}$. The information carried by a single exposed bit
of the hidden word needs care. For $1\le r\le m$ let $b_r$
be the entropy of the first bit of a uniform $r$-bit word
given its residue modulo the \emph{same} $q_m$. Then
$\sum_{r=1}^m b_r=H_m$ by the chain rule, since the already
read prefix subtracts a known quantity from the residue.

Choose a large period $N$ measured in active digits,
$m=\lfloor\sqrt N\rfloor$. Among the active digits put a
marker at one if the number of immediately following holds
is at least $\lceil3\ln N/\ln2\rceil$. The gaps following
successive active digits are iid, so the markers are
independent with probability $\pi_N\le N^{-3}$.
Count the active digits up to and including the next marker,
including the present digit and allowing it to be marked.
Take the residue of this count in $\{1,\ldots,N\}$ as the
phase $r$. Conditional on the present letter being active,
\[
              \Pr\{r=j\}=
          \frac{\pi_N(1-\pi_N)^{j-1}}{1-(1-\pi_N)^N}
                       =\frac{1+o(1)}{N}
\]
uniformly in $j$. All phases are determined by the future
activities. Above phase one they decrease by one per active
digit. Phase one may be followed by a reset.

Keep the activity sequence public. At phases above $m$ report
the bit. At phase $m$ report the residue of the next $m$
active bits including the present one, and resume reporting
after these bits. If reading starts inside such a group,
or a reset starts it at a phase $r<m$, report the residue
of just the remaining $r$ bits. Thus at any starting time
there is only one message for each of the successive groups.
Given the first bit of a group of remaining length $r$,
subtract that bit times $2^{r-1}$ modulo $q_m$ to update
the message. Drop it when $r=1$. To go back, the activity
sequence gives the previous phase, and one reverses this
operation. Holds require no change of message.
These are measurable maps of the one-sided sequence,
with arbitrary definitions on the null sets where markers
run out. Given the activities, disjoint groups use
independent bits and each reported residue conditions
only its own group.

The actual one-step information of this record is
\[
          \delta_N=\tfrac12\sum_{r=1}^m
                  \Pr\{ \text{phase}=r\mid J_1=1\}\,b_r
                    =(h+o(1))/(2N).
\]
Choose $N$ with $\delta_N\le\delta$ and $2N\delta\to h$.
For example take the first such integer beyond a fixed
threshold at which $\delta_N>0$ holds thereafter, using
the asymptotic formula at $N$ and $N-1$.

With probability $1-o(1)$ there is no marker in the
first $2N$ active digits. On that event the phases there
are periodic. For any fixed small $\eta>0$, except with
probability $O(\eta)+o(1)$ there is a full group of $m$
bits completed within the first $(1-\eta)N$ active digits,
by the uniform phase estimate and $m=o(N)$. By the law
of large numbers these digits occur within the first
$\lfloor2(1-\eta/2)N\rfloor$ chronological letters, with
probability tending to one. The maximum prefix cost up
to that time is below $x-\ln(60/7)$ with probability
tending to one, since $x/(2N)\to\gamma$.

Select the first such full group using only the activities.
The conditional probability of disagreement on that group,
averaged over its public message, is $1-q_m/2^m$.
If the two strings first disagree earlier this also suffices.
The prefix cost estimate applies to the first copy by
its marginal law, with no independence from disagreement
required. Consequently the probability of distance greater
than $e^{-x}$ has lower limit at least $1-G(h)-O(\eta)$.
Let $\eta$ decrease to zero. Finally if $\delta x\to\infty$,
compare with $x'=t/\delta$ for every fixed $t$ and then let
$t\to\infty$. This completes the proof of
Theorem~\ref{rec:extremes}.

\division{dynamical}{Conditional dimensions for ergodic inputs}{Conditional dimensions for ergodic inputs}
We now keep the one-step informations as parameters.
This allows repeated exponents and dependence between
letters. The past supplies a coordinate system for the
future. Here a configuration includes this opposite flag.
From Chapter~\ref{ch:charts} onward we usually display the
opposite flag separately in the conditioning.

\section{Affine series and dynamical flags}\label{dy:results}
Write $Z_i$ for a two-sided stationary ergodic sequence
of random variables in a standard Borel space. In the
applications the variables are matrices or affine maps.
Let $\past=(\ldots,Z_{-1},Z_0)$ denote the past and
$W_n=(Z_1,\ldots,Z_n)$. We use base two logarithms, write
$I$ for mutual information defined by relative entropy and
take all conditional laws in the regular conditional sense.
The pointwise dimension of a measure $\mu$ at $y$ is the
limit of $\log\mu(B(y,r))/\log r$ as $r\downarrow0$, when
it exists. Exact dimensionality means that the limit exists
and is constant almost everywhere. We write $\dim\mu$ for
this constant.

Suppose $A_i\in\GL_d(\R)$ is the linear part of $Z_i$,
and assume
\begin{equation}\label{dy:moment}
             \E\log^+\|A_1\|+\E\log^+\|A_1^{-1}\|<\infty.
\end{equation}
Write $G_n=A_1\cdots A_n$, and denote the distinct exponents
and their multiplicities by
\[
       \chi_1>\cdots>\chi_\ell,\qquad r_1,\ldots,r_\ell .
\]
Our order of multiplication makes the subspaces $E_j$ in
the two-sided multiplicative ergodic theorem satisfy
$G_n E_j\circ T^n=E_j$, with $T$ the left shift. Put
\[
       F_j=\bigoplus_{i\le j}E_i,\qquad
       V_j=\bigoplus_{i\ge j}E_i,\qquad V_{\ell+1}=0 .
\]
The increasing flag $F$ depends on the future and the
decreasing flag $V$ on the past. We recall the convention
more explicitly in Section~\ref{dy:linear}. Use orthonormal
coordinates adapted to $V$, chosen measurably from $V$,
with block $j$ spanning $V_j\ominus V_{j+1}$.

\subsection{Random affine series}
Let $Z_i(x)=A_i x+b_i$. Suppose $\chi_1<0$ and
$\E\log^+\|b_1\|<\infty$. Set
\[
          X=\sum_{n=0}^\infty G_n b_{n+1},\qquad G_0=1 .
\]
This converges almost surely by the exponential bound for
$G_n$ and the subexponential growth of $\|b_{n+1}\|$.
Let $X_j$ be its $j$th coordinate block in the frame
just described and $X_{\le j}$ its first $j$ blocks.

\begin{thm}\label{dy:affthm}
Under these assumptions
\[
          a_j=I(Z_1;X_j\mid\past,X_{<j})
                     \le r_j|\chi_j|.
\]
For $0\le i<k\le\ell$, conditional on $\past,X_{\le i}$,
the law of $(X_{i+1},\ldots,X_k)$ is almost surely exact
dimensional of dimension
\[
                         \sum_{j=i+1}^k \frac{a_j}{|\chi_j|}.
\]
If in addition
\begin{equation}\label{dy:memory}
                         I(Z_1;\past)<\infty,
\end{equation}
the unconditional law of $X$ in the original coordinates
is exact dimensional of dimension $\sum_{j=1}^\ell a_j/|\chi_j|$.
\end{thm}

In particular this applies to every i.i.d.\ law satisfying
the moment and contraction conditions. In this case the
condition on the past in the first assertion and in the
formula for $a_j$ can be replaced by conditioning on $V$.
For an ergodic process on a finite alphabet \eqref{dy:memory}
is automatic. Feng \cite{Feng} proves exact dimensionality
and a dimension formula for finite affine systems with
ergodic coding, even allowing noninvertible linear parts.
Here we first treat general driving laws in the
invertible case. Section~\ref{sg:ergodic} then removes the
inverse moment and allows singular maps. For a finite alphabet, $a_j$ reduces by the chain
rule to a difference of conditional entropies of the first
symbol. In general each of those entropies might be infinite.

\subsection{Dynamical flags and configurations}
Now let $Z_i=A_i$. Set $\Phi=\{(a,b):1\le b<a\le\ell\}$.
Give the position $(a,b)$ weight $\chi_b-\chi_a$ and
multiplicity $r_a r_b$. We use the configurations of
Ledrappier and Lessa \cite{LL,LLD}. A set $D\subseteq\Phi$
is admissible if its complement is transitive, that is,
if $(a,b),(b,c)\notin D$ for $a>b>c$ implies $(a,c)\notin D$.
Call a set $J\subseteq\{1,\ldots,\ell\}$ open for $D$
if $b\in J$ and $(a,b)\in\Phi\setminus D$ imply $a\in J$.
The random configuration is the tuple
\[
                    B_D=\left(\bigoplus_{j\in J} E_j
                                  \right)_{J\ \mathrm{open\ for}\ D}
\]
with its product Grassmannian metric. In particular
$B_\varnothing$ contains just the decreasing flag and
constant spaces, and $B_D$ determines $B_A$ if $A\subseteq D$
is admissible.

For admissible $A\subseteq D$, add the positions of
$D\setminus A$ to $A$ in order of nondecreasing weight,
breaking ties arbitrarily. Write
\[
    A=D_0\subset D_1\subset\cdots\subset D_m=D
\]
and denote the successive weights and multiplicities by
$w_j$ and $q_j$. All the $D_j$ are admissible. Indeed
a violation of transitivity for a complement would require
a sum position $(a,c)$ already selected while both summands
are missing. It cannot belong to $A$, and one summand
would have to belong to $D\setminus A$ with strictly
smaller weight.

\begin{thm}\label{dy:flagthm}
Assume \eqref{dy:moment}. For every such pair,
\[
              c_j=I(Z_1;B_{D_j}\mid\past,B_{D_{j-1}})
                           \le q_j w_j.
\]
Given $\past,B_A$, the conditional law of $B_D$ is almost
surely exact dimensional of dimension
\begin{equation}\label{dy:add}
                               \sum_{j=1}^m c_j/w_j .
\end{equation}
For i.i.d.\ steps one may omit $\past$ from these
conditionings. No irreducibility or simplicity is needed.
\end{thm}

If $K\subseteq\{1,\ldots,\ell-1\}$ denotes a set of cuts,
put $D(K)=\{(a,b):b\le k<a\text{ for some }k\in K\}$.
The flag $F_K=(F_k)_{k\in K}$ together with $V$ represents
$B_{D(K)}$. Indeed the smallest open set at $b$ is the
interval from $b$ to the end of the block of $b$.
Its space is $V_b\cap F_e$ for that endpoint $e$.
Every other open space is a sum of these spaces.
All the ranks involved are fixed, so these operations are
locally Lipschitz on this locus by matrix inversion in
suitable charts. The reverse map is a coordinate projection.

\begin{cor}\label{dy:ordinary}
Under \eqref{dy:moment} and \eqref{dy:memory}, the law of $F_K$
is exact dimensional with dimension \eqref{dy:add} for
$A=\varnothing$, $D=D(K)$. For i.i.d.\ steps this is the
dynamical stationary measure on the indicated partial flag
space. The analogous assertion holds in reverse time.
\end{cor}

\subsection{When the step law has a non-atomic component}
The next result allows the observer to see a whole
random environment. Let $(Z_i,M_i)$ be i.i.d.\ pairs,
where $M_i$ takes values in a standard Borel space.
Put $\mathcal M=(M_1,M_2,\ldots)$. There is no independence
assumption within a pair. Say that a step $g$ retains a
non-atomic component given $M$ if on a set of $M$ of
positive probability the law of $g$ given $M$ is not
concentrated on a countable set. We apply this condition
to actual transformations, not to their labels.

\begin{thm}\label{dy:atoms}
For the above i.i.d.\ pairs the following statements hold.
\begin{enumerate}[label=(\alph*)]
\item Under the hypotheses of Theorem~\ref{dy:affthm}, assume
the linear parts act irreducibly over $\R$ and the maps
have no common fixed point. If the affine step $Z_1$
retains a non-atomic component given $M_1$, then
\[
  \dim\operatorname{law}(X\mid\mathcal M)=d,\qquad
  I(Z_1;X\mid\mathcal M)=\sum_j r_j|\chi_j|=:S.
\]
This includes $d=1$.
\item In the linear case assume \eqref{dy:moment} and that
the determinant-one normalizations of positive-determinant
words in the support are Zariski dense in $\SL_d(\R)$.
If the projective class $[A_1]$ retains a non-atomic
component given $M_1$, then
\[
  \dim\operatorname{law}(F\mid\mathcal M)=d(d-1)/2,\qquad
  I(Z_1;F\mid\mathcal M)=\sum_{a>b}(\chi_b-\chi_a).
\]
For every admissible $A\subseteq D$ the law of $B_D$
given $\mathcal M,B_A$ has dimension equal to the
dimension of the fibre.
\end{enumerate}
All conditional dimensions are exact almost surely.
\end{thm}

For constant marks this gives full dimension from any
non-atomic component of positive mass. For example,
in (a) one may also reveal the entire sequence of
linear parts if the translation retains a non-atomic
component given its linear part. The irreducibility
assumption is on the original law. The conclusions do
not assert absolute continuity.

\begin{thm}\label{dy:fullpoint}
Assume (a), including the non-atomic component. Suppose
in addition that at least one of the following holds.
\begin{enumerate}[label=(\roman*)]
\item The affine step retains a non-atomic component
even given $(M_1,[A_1])$.
\item The normalized positive linear words are Zariski
dense as in (b).
\end{enumerate}
Then
\[
 \dim\operatorname{law}(X\mid\mathcal M,F)=d,\qquad
 I(Z_1;X\mid\mathcal M,F)=S.
\]
For every admissible $A\subseteq D$, conditioning further
on $X$ leaves unchanged the dimension of the law of $B_D$
given $\mathcal M,B_A$. All these laws are exact dimensional
almost surely.
\end{thm}

Thus in (ii) even if the mark determines each translation
and the uncertainty lies in the linear part, revealing the
limiting flag in addition to the marks still leaves full
dimension for the point. In (i) one can have repeated
exponents and need only irreducibility over $\R$.

\paragraph{Relation to prior work.}
For i.i.d.\ walks on $\SL_d(\R)$, Ledrappier and Lessa
\cite[Theorems~2.7 and 2.8]{LLD} prove the one-step formula
with a first logarithmic moment and the addition formula
along monotone paths under the additional assumption of
countable support. Their Section~1.3 asks whether the
latter assumption can be weakened. See also
\cite[Theorem~2.2]{LL} for simple spectrum. Theorem~\ref{dy:flagthm}
removes it entirely. Our proof includes the one-step
estimate and derives finiteness of the required information.
The $c_j$ agree in the independent case with the fibre
entropies in \cite[(2.2)]{LLD}, as verified below.
An order constraint on the path remains important
\cite[\S9]{LL}.

The distinction between a single contraction rate and
several rates for general driving measures is discussed by
Brown and Rodriguez Hertz \cite[\S2.12]{BRH}. See also
Mukherjee \cite{Muk} for a single rate for random
diffeomorphisms. Here the linear and flag settings have a
common feature. After conditioning on a suitable past,
each successive block of coordinates has a single rate,
and all blocks admit simultaneous forward estimates.
Section~\ref{dy:tri} isolates this structure. Sections~\ref{dy:one}
and~\ref{dy:multi} prove the two probability estimates and the
dimension formula. Section~\ref{dy:linear} gives the geometric
verification and Section~\ref{dy:forget} removes the past. Section~\ref{dy:diffuse} proves
Theorem~\ref{dy:atoms} by a separate total variation argument.
Section~\ref{dy:together} proves Theorem~\ref{dy:fullpoint}.

\section{A triangular dimension theorem}\label{dy:tri}
All powers and all asymptotic estimates below concern
almost every sample unless otherwise specified. Let
\[
                Y=(Y_1,\ldots,Y_m),\qquad Y_j\in\R^{q_j},
\]
be a measurable function of the two-sided sequence.
Take a standard Borel valued base variable $S$ with
\begin{equation}\label{dy:base}
                 \sigma(S,W_n)=\sigma(S\circ T^n)
                     \quad\text{modulo null sets},\quad n\ge1.
\end{equation}
For instance $S$ may be the past, possibly together
with an observation that can be transported invertibly
across each known letter.
Write $Y^{(n)}=Y\circ T^n$ and $S_n=S\circ T^n$.
Suppose
\[
             Y=f_{S,Z_1}(Y^{(1)})
\]
for a measurable family of triangular bijections. Thus the
first $j$ output blocks depend only on the first $j$ input
blocks and the action in block $j$ at each fixed earlier
input is a bijection of $\R^{q_j}$ with measurable inverse.
All maps and inverses are jointly measurable. We can use
identity maps on exceptional histories. Write
\[
        f^{[n]}=f_{S,Z_1}\circ\cdots\circ
                            f_{S_{n-1},Z_n}.
\]
For $0<w_1\le\cdots\le w_m$ assume the following.
\begin{enumerate}[label=(\roman*)]
\item\label{dy:inv}
Fix the earlier input blocks at $Y^{(n)}_{<j}$. The inverse
of the resulting map in block $j$ for $f^{[n]}$ is Lipschitz
with constant at most $2^{w_j n+o(n)}$.
\item\label{dy:forw}
For every fixed $R<\infty$, on $\|u\|,\|v\|\le R$ we have
\begin{equation}\label{dy:forward}
       \|f^{[n]}(u)-f^{[n]}(v)\|
            \le 2^{o(n)}\sum_{j=1}^m 2^{-w_j n}\|u_j-v_j\|.
\end{equation}
The sublinear error is uniform on this ball and can depend
on the sample and $R$.
\end{enumerate}
Use the maximum norm on coordinate spaces. Constants from
fixed equivalent norms have no effect.

\begin{thm}\label{dy:triangular}
Put $\B_i=(S,Y_{\le i})$, including $\B_0=S$.
Then
\[
    0\le c_j=I(Z_1;Y_j\mid\B_{j-1})\le w_j q_j.
\]
For every $0\le i<k\le m$, the law of $Y_{i+1:k}$ given
$\B_i$ is almost surely exact dimensional of dimension
$\sum_{j=i+1}^k c_j/w_j$.
\end{thm}

The basic conditional identity is
\begin{equation}\label{dy:update}
        \sigma(\B_i,W_n)=\sigma(\B_i\circ T^n)
                   \quad\text{modulo null sets}.
\end{equation}
By \eqref{dy:base}, the shifted base is equivalent to the original
base and the word. With that information, the earlier blocks at the two
ends determine one another by triangularity. Thus given
$\B_i,W_n$ the tail has exactly its usual conditional law
at the updated base. This observation is the reason that
independence of the letters is unnecessary.

\subsection{Cell estimates}
For a countable label $U$ write $p(U\mid B)$ for the
conditional probability evaluated at the sampled label,
and $J(U\mid B)=-\log p(U\mid B)$. If $B'$ determines $B$,
then
\begin{equation}\label{dy:simple}
        \E\frac{p(U\mid B)}{p(U\mid B')}\le 1
\end{equation}
by summing over the labels of positive conditional
probability. Consequently for any such sequences of
variables indexed by $n$,
\[
                 J(U\mid B')\le J(U\mid B)+o(n)
\]
almost surely, by Markov's inequality and Borel--Cantelli.
Throughout, a one-sided estimate with $o(n)$ means that
the positive part of the excess divided by $n$ tends to
zero.

Let $[y]_h$ denote the half-open dyadic cell of side
$2^{-h}$, and $[y]^+_h$ its union with all touching cells.
For a conditional law $\mu$ of a point $y\in\R^q$, the
conditional expectation of
$\mu([y]^+_h)/\mu([y]_h)$ is at most $3^q$, again by
summing over cells. Hence for almost every sample their
negative logarithms differ by $o(h)$ as $h\to\infty$.
The cell lies in a ball of radius $2^{1-h}$ and the
enlarged cell contains the ball of radius $2^{-h}$.
Thus both lower and upper pointwise dimensions can be
tested with cells. Also
\begin{equation}\label{dy:cap}
                 -\log\mu([y]_h)\le qh+o(h)
\end{equation}
almost surely. In each fixed bounded box the probability
of sampling a cell of mass below $2^{-h(q+\epsilon)}$
is $O(2^{-\epsilon h})$. Exhaust by boxes and take
countably many $\epsilon\downarrow0$. None of these
facts requires finite entropy of the unit grid.

\section{Predicting letters from one block}\label{dy:one}
Fix $j$ and put $B=\B_{j-1}$, $U=Y_j$, $w=w_j$.
We first prove
\begin{equation}\label{dy:onebound}
        \liminf_{h\to\infty}\frac1h J([U]_h\mid B)
                           \ge \frac{I(Z_1;U\mid B)}{w}.
\end{equation}
Let $K_b$ be the law of $Z_1$ given $B=b$. Use a bounded
measurable function $\phi(b,u,z)$ uniformly Lipschitz in
$u$ and put
\[
    L(b,u,z)=\frac{2^{\phi(b,u,z)}}
                        {\int 2^{\phi(b,u,z')}\,dK_b(z')}.
\]
Its logarithm is uniformly Lipschitz in $u$, with at most
twice the Lipschitz constant of $\phi$.

We recall why
\begin{equation}\label{dy:dual}
           \sup_\phi \E\log L(B,U,Z_1)=I(Z_1;U\mid B)
\end{equation}
even for infinite information. Let $P$ be the joint law
and $Q$ the law obtained using $K_B$ independently of
$U$ given $B$. Relative entropy is the supremum of
$\int\phi\,dP-\log\int 2^\phi\,dQ$ over bounded measurable
functions. This follows by finite partitions and truncated
log likelihoods, including the case of a $Q$-null set of
positive $P$-mass. The same supremum is obtained with our
test functions. Indeed one can use compatible separable
complete metrics on the standard Borel factors and a
product metric with the Euclidean distance in $u$.
Bounded Lipschitz functions are dense in $L^1(P+Q)$ by
regularity and approximation of closed sets by distance
functions. Clip at the original bound. Jensen's inequality
now gives the lower bound in \eqref{dy:dual}, and applying
the variational inequality to $\log L$ gives the upper
bound since $\int L\,dQ=1$.

\subsection{A predictor for every possible cell}
Choose $\epsilon>0$, $h_n=\lceil(w+\epsilon)n\rceil$.
For a deterministic cell $C$ at this depth, initialize
$\widehat U_0(C)$ at its centre. After observing $W_t$,
pull that centre back by the inverse block map of $f^{[t]}$,
using the true preceding blocks. This is possible given
$B,W_t$ by \eqref{dy:update}. Denote the resulting guess by
$\widehat U_t(C)$. For fixed $C$ the product
\[
       M_n(C)=\prod_{t=0}^{n-1}
           L(B\circ T^t,\widehat U_t(C),Z_{t+1})
\]
has conditional mean one given $B$. Each next factor has
mean one given $B,W_t$. For $C_*=[U]_{h_n}$ this implies
\begin{align}
 \E\big[p(C_*\mid B) M_n(C_*)\mid B\big]
   &=\sum_C p_C\,\E[\ind_{\{C_*=C\}} M_n(C)\mid B]\nonumber\\
   &\le\sum_C p_C=1,\qquad p_C=\pr(C_*=C\mid B).
                                                        \label{dy:guess}
\end{align}
In particular the information in the sampled cell is at
least $\log M_n(C_*)-o(n)$ almost surely. Normalization
took place for each deterministic guess before selecting
the actual one.

By assumption~\ref{dy:inv} the distance from
$\widehat U_t(C_*)$ to $U\circ T^t$ is at most
\[
          2^{-h_n}\,2^{wt+o(t)}\le 2^{-\epsilon n+o(n)}
                               \qquad(t_0\le t<n)
\]
for some finite sample-dependent $t_0$. The maximum of
the positive errors from $t_0$ through $n$ is $o(n)$.
The first $t_0$ terms are harmless since
$|\log L|\le 2\|\phi\|_\infty$. Thus
the log product divided by $n$ converges to
$\E\log L(B,U,Z_1)$ by the ergodic theorem. Use monotonicity
in grid depth and $h_{n+1}/h_n\to1$, take countably many
tests approaching \eqref{dy:dual} and then let $\epsilon$
decrease to zero. This proves \eqref{dy:onebound}. In view of
\eqref{dy:cap}, $c_j\le w_j q_j$, proving in particular its
finiteness without any regularity assumption on $K_b$.

\subsection{The lower bound for several blocks}
For $i<k$, apply the chain rule for sampled probabilities
at depth $h$ and then \eqref{dy:simple} to replace the known
preceding cells by the exact preceding coordinates:
\begin{align*}
 J([Y_{i+1:k}]_h\mid\B_i)
  &=\sum_{j=i+1}^k J([Y_j]_h\mid\B_i,[Y_{i+1:j-1}]_h)\\
  &\ge \sum_{j=i+1}^k J([Y_j]_h\mid\B_{j-1})-o(h).
\end{align*}
With \eqref{dy:onebound} this gives the desired lower
pointwise dimension.

\section{Transferring mass at several scales}\label{dy:multi}
Fix $i<k$ and set
\[
      B=\B_i,\qquad U=Y_{i+1:k},\qquad q=\sum_{j=i+1}^k q_j,
      \qquad c=I(Z_1;U\mid B)=\sum_{j=i+1}^k c_j .
\]
The last equality follows by the chain rule. In particular
$c$ is finite. Denote the conditional laws of $U$ given $B$
and given $B,W_n$ respectively by $\mu$ and $\mu_n$.

\subsection{A likelihood at the sampled point}
There are almost surely densities $\rho_n=d\mu_n/d\mu$
with
\begin{equation}\label{dy:like}
                          \log\rho_n(U)=nc+o(n).
\end{equation}
For $n=1$, absolute continuity follows from finite conditional
information. Here and throughout, take a measurable
Radon--Nikodym derivative first on the joint standard
Borel space relative to the conditionally independent law.
Disintegration gives the required conditional densities,
with a common full measure set for countably many times.
Write $r$ for the log
of the one-step density evaluated at the sampled point.
Its negative tail at $-a$ has probability at most $2^{-a}$
by integration of the density. As $\E r=c$, $r$ is integrable.

Given $B,W_t$, the map on blocks $i+1$ through $k$ in
$f^{[t]}$ is an identified bijection from the tail variables
to the initial ones. The earlier input blocks used for it
are known by \eqref{dy:update}. The two conditional laws
$\mu_t,\mu_{t+1}$, with $\mu_0=\mu$, are images by
this same bijection of the updated law and of that law
conditioned on one more letter. This follows from
\eqref{dy:update} and stationarity. Hence
$\mu_{t+1}\ll\mu_t$ and the log density at $U$ is
$r\circ T^t$. The chain rule for densities and Birkhoff's
theorem give \eqref{dy:like}.

For any deterministic depth $l_n$ let $C^+$ denote a
cell with its neighbours at this depth. Conditional on
$B,W_n$ we have
\begin{align}
 \int\frac{\mu_n([u]^+_{l_n})}
              {\mu([u]^+_{l_n})\rho_n(u)}\,d\mu_n(u)
  &\le\sum_{C: \mu(C)>0}\frac{\mu(C)}{\mu(C^+)}\mu_n(C^+)
       \le 3^q.                                        \label{dy:pay}
\end{align}
We integrate only where the denominator is positive,
a set of full $\mu_n$-measure. Thus by \eqref{dy:like} and
Borel--Cantelli,
\begin{equation}\label{dy:transfer}
 -\log\mu([U]^+_{l_n})\le nc-\log\mu_n([U]^+_{l_n})+o(n).
\end{equation}
This comparison requires no uniform bound on the density
throughout the cell.

\subsection{The rectangular cell}
We prove the upper bound by induction on $k-i$. Put
$t=w_k$, $\gamma_j=c_j/w_j$ and
\[
                 h_j(n)=\lf{(t-w_j)n},\qquad i<j\le k.
\]
At the original sample form the rectangular cell
$R_n(U)=\prod_{j=i+1}^k [Y_j]_{h_j(n)}$. We claim that
\begin{equation}\label{dy:rect}
        -\log\mu(R_n(U))
               \le n\sum_{j=i+1}^k (t-w_j)\gamma_j+o(n).
\end{equation}
Observe the blocks in increasing order. The preceding
cells already observed are at least as fine as cells
at the current depth $h=h_j(n)$. By \eqref{dy:simple}
the current term in the chain rule is at most
\begin{align*}
      J([Y_j]_h\mid B,[Y_{i+1:j-1}]_h)+o(n)
       &=J([Y_{i+1:j}]_h\mid B)
           -J([Y_{i+1:j-1}]_h\mid B)+o(n).
\end{align*}
For $w_j<t$ both prefixes are strictly shorter than
$k-i$, so the induction hypothesis gives
$h\gamma_j+o(n)$, with zero for an empty prefix.
For $w_j=t$ the depth is zero for every $n$. The
sampled unit-cell information is finite almost surely.
This also proves \eqref{dy:rect} in the initial case
$k=i+1$ without any induction hypothesis.

\subsection{Where to apply the estimate}
Choose a measurable set of positive probability on which
$\|Y\|$ is bounded and the upper estimate in \eqref{dy:rect}
is uniform, using Egorov's theorem on the normalized
positive error. The successive returns $n_s$ to this
set satisfy $n_{s+1}/n_s\to 1$ by the ergodic theorem.
We use \eqref{dy:rect} at the shifted point only at these
returns, with the very same index $n=n_s$ in the cell
depths.

By \eqref{dy:update}, $\mu_n$ is the image of the updated
conditional law under the indicated blocks of $f^{[n]}$,
at the true earlier coordinates. Vary $U^{(n)}=U\circ T^n$
over $R_n(U^{(n)})$, holding those earlier coordinates
fixed. Later coordinates can be set to zero since the map
is triangular. All inputs are now in a fixed bounded set.
By \eqref{dy:forward} the image stays within
\[
          2^{o(n)}\sum_{j=i+1}^k 2^{-w_j n-h_j(n)}
                                      =2^{-tn+o(n)}
\]
of $U$. For $0<\epsilon<t$ choose
$l_n=\lf{(t-\epsilon)n}$. Eventually the image is in
$[U]^+_{l_n}$. The tail cell mass, \eqref{dy:transfer} and
\eqref{dy:rect} give
\[
 -\log\mu([U]^+_{l_n})
       \le nc+n\sum_{j=i+1}^k(t-w_j)\gamma_j+o(n)
        =nt\sum_{j=i+1}^k\gamma_j+o(n).
\]
Replace the enlarged cell by the sampled cell at cost
$o(n)$ as in Section~\ref{dy:tri}. Monotonicity and the
return ratios give the upper pointwise dimension bound
$t\sum\gamma_j/(t-\epsilon)$ at all depths. Letting
$\epsilon\downarrow0$ finishes the induction and the proof
of Theorem~\ref{dy:triangular}. In passing from almost sure
statements to almost every conditional law we use
disintegration.

\section{The linear geometry}\label{dy:linear}
We verify the hypotheses of Theorem~\ref{dy:triangular} for
both applications. Use the invertible multiplicative
ergodic theorem \cite{MET} for the cocycle over $T$ with
one-step map $A_1^{-1}$. Its forward product is $G_n^{-1}$
and its exponents in increasing order are $-\chi_j$.
The slow filtration for this cocycle is $F$, obtained
from positive times. The opposite filtration $V$ is the
slow filtration for the cocycle in reverse time. In
particular it is known from $\past$. On $E_j$ all singular
values of the restriction of $G_n^{-1}$ are
$2^{-\chi_j n+o(n)}$. On $V_j$ its smallest singular
value is $2^{-\chi_j n+o(n)}$. These are the usual
restriction statements of the theorem, or follow by
applying it to the invariant subbundles with their
induced Euclidean norms. Integrability on them follows
from \eqref{dy:moment}.

Represent $G_n$ from the frame of $V\circ T^n$ to that
of $V$. Its matrix $L=L_n$ is block lower triangular
with invertible diagonal blocks $\Lambda_j$.
Write $\Lambda=\diag(\Lambda_1,\ldots,\Lambda_\ell)$.
We have
\begin{align}
 \|L|_{\text{block }j}\|&\le 2^{\chi_j n+o(n)},&
 \|\Lambda_j\|&\le 2^{\chi_j n+o(n)},&
 \|\Lambda_j^{-1}\|&\le 2^{-\chi_j n+o(n)}.             \label{dy:diag}
\end{align}
Indeed the norm on $V_j\circ T^n$ is the reciprocal
of the minimum stretch on $V_j$ just given. The bounds
for the inverse diagonal blocks then follow by multiplying
all singular values of all diagonal blocks. Their product
equals $|\det G_n|=2^{n\sum_j r_j\chi_j+o(n)}$, so none
can have a linear shortfall in the logarithmic upper bounds.

\subsection{Affine coordinates}
Take $S=\past$. In these frames $X$ is the image of $X\circ T^n$ by an
affine map with linear part $L$. The one-step map depends
only on the past and the first letter. With earlier
blocks fixed, the action on block $j$ has linear part
$\Lambda_j$. Estimates \eqref{dy:diag} are precisely the
inverse bound and the simultaneous column bound required
for \eqref{dy:forward}, with $w_j=-\chi_j$.
Theorem~\ref{dy:triangular} proves the conditional assertions
of Theorem~\ref{dy:affthm}. For i.i.d.\ steps the joint
law of $Z_1$ and the series in the original coordinates
is independent of the past. The frame only uses $V$,
giving the claimed reduction in the conditioning.

\subsection{Block coordinates for the flag configuration}
In the frame for $V$, represent the subspaces $E_b$ by
the block columns of a lower unitriangular block matrix
$x$. Thus column $b$ has the identity in block $b$.
Such a basis exists since $V_b=E_b\oplus V_{b+1}$.
Writing $x'=x\circ T^n$ gives
\begin{equation}\label{dy:xfm}
                     x=Lx'\Lambda^{-1}.
\end{equation}
We will use that $\|x'\|\le 2^{o(n)}$. Indeed the
$b$th column of $x'$ is obtained by applying $G_n^{-1}$
to the fixed $b$th column of $x$ and multiplying on the
right by $\Lambda_b$. Use the restriction to $E_b$
and \eqref{dy:diag}.

Let $\N$ denote the group of lower unitriangular block
matrices and $H_D$ its subgroup with zero blocks on $D$.
Closure under products and inverses follows by transitivity.
Every $u\in\N$ factors uniquely as
\begin{equation}\label{dy:matrix}
              u=\pi_D(u)h,\qquad h\in H_D,
\end{equation}
where $\pi_D(u)$ has off-diagonal entries only in $D$.
Solve in increasing order of the difference of the indices.
All these operations are polynomial. For fixed $V$ the
configuration $B_D$ is equivalent to $xH_D$, hence to
$x_D=\pi_D(x)$. Indeed a change from $H_D$ preserves
each open span. Conversely, column $b$ of $x_D$ is
recovered inside the space of the smallest open set
containing $b$. Project onto the coordinate blocks of
that set and take the inverse image of the $b$th standard
block basis. The projected basis matrix is triangular
and invertible, and all other blocks in that set vanish
on this column of $x_D$. This inverse and the forward
span construction are locally Lipschitz in the fibre over
$V$. This argument also verifies the metric identification
for the configurations with multiplicities in \cite{LLD}.

\subsection{Simultaneous estimates in a fibre}
Take $S=(\past,B_A)$. Condition \eqref{dy:base} holds since
the configuration transports by the product $G_n$.
Factor $x=x_A u$ with $u\in H_A$ and put $v=\pi_D(u)$.
Then $v\in H_A$, since $H_D\subseteq H_A$. Its possible
off-diagonal entries are exactly the blocks of $D\setminus A$.
Identify their matrix spaces with Euclidean spaces, in
the chosen increasing weight order. This tuple is $Y$.

For fixed $S$, $v$ represents $B_D$ by \eqref{dy:matrix}
and left multiplication by $x_A$. Furthermore $\pi_{D_j}(u)$
is obtained by retaining just the first $j$ of these blocks
of $v$. Indeed if $v_0$ is this truncation, then
$v_0^{-1}v=1+v_0^{-1}(v-v_0)$. Each nonzero block
of $v-v_0$ is outside $D_j$ and has weight at least
$w_j$. Multiplying by any strictly lower entry can
only give strictly larger weight. Since the product
also belongs to $H_A$, it follows that $v_0^{-1}v\in H_{D_j}$.
Thus $(S,Y_{\le j})$ and
$(\past,B_{D_j})$ are equivalent observations.

Write $x'_A,u',v'$ for the variables at time $n$.
By \eqref{dy:xfm} the fibre action is
\begin{equation}\label{dy:fibreaction}
 v=\pi_D(u_0\Lambda v'\Lambda^{-1}),\qquad
 u_0=x_A^{-1}Lx'_A\Lambda^{-1}\in H_A .
\end{equation}
Indeed $u=u_0\Lambda u'\Lambda^{-1}$ and conjugation
by $\Lambda$ preserves each of the subgroups. The
matrix $u_0$ is known from $S,W_n$. Formula
\eqref{dy:fibreaction} defines bijections also away from
the sampled points by the action on cosets. They compose
as stated because the intermediate representatives
cancel modulo right $H_D$.

For clarity, in a position $(a,b)$ of $D\setminus A$,
the dependence of the output on the input is
\[
      v_{ab}=\Lambda_a v'_{ab}\Lambda_b^{-1}
              +\text{a polynomial in strictly lighter
              input blocks}.
\]
In every product of strictly lower block entries the
weights add. Multiplication by $u_0$ and the entry
recursion for $\pi_D$ therefore give the asserted form,
allowing constants in the polynomial. The inverse bound
follows from \eqref{dy:diag}. For the forward bound observe
that
\[
                u_0=u(\Lambda u'\Lambda^{-1})^{-1}
\]
has norm at most $2^{o(n)}$. Indeed $u'$ is polynomial
in $x'$, conjugation contracts its off-diagonal blocks
by \eqref{dy:diag}, and inversion in $\N$ is polynomial.
On bounded input sets the conjugation in
\eqref{dy:fibreaction} acts on each block with norm at most
$2^{-w_j n+o(n)}$. The remaining polynomial map has
Lipschitz constant at most $2^{o(n)}$ there, giving
\eqref{dy:forward}. Theorem~\ref{dy:triangular} and the local
metric identifications now prove \eqref{dy:add}.

\subsection{Identification of the independent-step entropies}
If the steps are independent, $F$ and $Z_1$ are jointly
independent of the past. All the $E_j$ are obtained from
$F$ and $V$ by intersection. Since each configuration
includes $V$, knowing the rest of the past makes no
further difference to its conditional laws, including
when $Z_1$ is observed.

To compare directly with \cite{LLD}, put
$C=B_{D_{j-1}}$, $U=B_{D_j}$ and let $\eta^C$ be the
law of $U$ given $C$. Given $C,Z_1=g$, the law of $U$
is $g_*\eta^{g^{-1}C}$. Indeed the past through time
one is then available if we retain $\past$, the new
coarser configuration is $g^{-1}C$, and the rest of
the updated past can again be dropped. Consequently
\[
 c_j=\E\log \frac{d(Z_1)_*\eta^{Z_1^{-1}C}}{d\eta^C}(U).
\]
This is the fibre entropy of \cite[(2.2)]{LLD} after a
shift of the time origin. Existence and integrability
of the logarithm at the sampled point follow from the
information bound. This completes Theorem~\ref{dy:flagthm}.

\section{Removing the past}\label{dy:forget}
The past need not be independent of the geometric variable.
We give the comparison that is needed in this case.

\begin{lem}\label{dy:words}
Under \eqref{dy:memory}, almost surely
\[
       \log L_n(\past,W_n)=o(n),\qquad
       L_n=\frac{d\law(\past,W_n)}
                       {d(\law(\past)\otimes\law(W_n))}.
\]
\end{lem}
\begin{proof}
Let $\nu$ be the one-letter law, $b=I(Z_1;\past)$
and $b_r=I(Z_1;Z_{1-r},\ldots,Z_0)$ with $b_0=0$.
Then $b_r\uparrow b$ by approximation with finite
partitions, or the variational formula in \eqref{dy:dual}.
With respect to $\nu^{\otimes n}$, the conditional word
density given the past is the product of the successive
full-past one-letter densities. Its logarithm at the
sampled word divided by $n$ tends to $b$, by Birkhoff
and integrability as for \eqref{dy:like}.

Write $D_n$ for the density of the unconditional word
law relative to $\nu^{\otimes n}$. For fixed $r$, build
another probability density $D_{n,r}$ by using just the
most recent $r$ letters of the word at each prediction,
starting with $r$ independent letters of law $\nu$.
Use density one on any exceptional histories where
the predictor was unspecified. The log of $D_{n,r}$
at the actual word, divided by $n$, tends almost surely
to $b_r$ by Birkhoff. Since
$\E[D_{n,r}(W_n)/D_n(W_n)]\le1$, we obtain
\[
            \liminf_n n^{-1}\log D_n(W_n)\ge b_r
\]
simultaneously for all $r$. Thus $\limsup n^{-1}\log L_n$
is at most zero by division of densities. This division
is legitimate since the conditional word densities
vanish almost everywhere on $\{D_n=0\}$ for almost every
past. The reverse inequality follows from $\E[1/L_n]\le1$
and Borel--Cantelli.
\end{proof}

\begin{lem}\label{dy:approx}
Suppose \eqref{dy:memory} holds and a Euclidean random
variable $U$ has approximants $\widehat U_n(W_n)$ with
$\|U-\widehat U_n\|\le 2^{-\alpha n+o(n)}$ almost surely
for some $\alpha>0$. Then
\begin{equation}\label{dy:compare}
      J([U]_h\mid\past)=J([U]_h)+o(h)
\end{equation}
almost surely. In particular, if the conditional law
given the past is almost surely exact dimensional with
constant dimension, so is the unconditional law with
the same dimension.
\end{lem}
\begin{proof}
Take $n=\lceil 2h/\alpha\rceil$, $Q=[U]_h$. For almost
every sample, eventually $Q$ lies in the list $\mathcal C(W_n)$
of the approximant's cell and its neighbours. The list
has uniformly bounded size $M$. Put
$\tau(p,C)=\pr(Q=C\mid\past=p)/\pr(Q=C)$, with zero
for zero denominators. Then
\begin{align*}
 \E\left[\frac{\tau(\past,Q)}{L_n(\past,W_n)}
                      \ind_{\{Q\in\mathcal C(W_n)\}}\right]
 &\le \int\sum_{C\in\mathcal C(w)}\tau(p,C)\,
                  d\law(\past)(p)\,d\law(W_n)(w)\\
 &\le M .
\end{align*}
To obtain the first line bound the numerator with its
indicator by the whole list sum, which depends only on
the past and the word. The reciprocal likelihood then
replaces their joint law by at most the product law.
By Lemma~\ref{dy:words}, $\log\tau(\past,Q)\le o(h)$.
Inequality \eqref{dy:simple} gives the other side.
\end{proof}

\begin{proof}[Proof of the unconditional assertions]
For the affine series take the partial sum through
$b_n$. The error is at most $2^{\chi_1 n+o(n)}$ by
summing the exponential bounds for subsequent terms.
Apply Lemma~\ref{dy:approx} to the original coordinates,
which differ from the adapted ones by an isometry
given the past.

For $F_k$ write $s=r_1+\cdots+r_k$. Use the leading
$s$ left singular space of $G_n$ as approximant.
For every unit vector $v\in F_k$,
$\|G_n^{-1}v\|\le 2^{-\chi_k n+o(n)}$ uniformly by the
multiplicative ergodic theorem on $F_k$. The length of
the component outside the approximant is at most
$\sigma_{s+1}(G_n)\|G_n^{-1}v\|$, hence at most
$2^{-(\chi_k-\chi_{k+1})n+o(n)}$. Use projection matrices
to embed each Grassmannian into Euclidean space and take
the minimum of the gaps at the finitely many cuts.
Theorem~\ref{dy:flagthm} with $A=\varnothing$ and the local
identification before Corollary~\ref{dy:ordinary} give the
conditional dimension. Lemma~\ref{dy:approx} gives the
corollary, with the empty flag immediate.

For time reversal, the relative entropy of the law of
$W_n$ with respect to $\nu^{\otimes n}$ is
$\sum_{j=0}^{n-1}b_j<\infty$ by the chain rule. Reading
in the other direction gives the same sum with the
reverse one-letter informations. Subtraction for
successive $n$ gives equality term by term, so
\eqref{dy:memory} is preserved. Apply the argument to
the reversed sequence of inverses. For i.i.d.\ steps,
stationarity of the increasing flag law follows directly
from equivariance and independence of its shifted copy
from the first step.
\end{proof}

\begin{ex}
A condition for removing the past cannot simply be omitted.
Let $x_i$ be the stationary orbit of an irrational rotation
$u\mapsto\{u+\beta\}$ on $[0,1)$ with Lebesgue law.
Take $0<a<1$ and $Z_i(x)=ax+x_i-a x_{i+1}$.
Then $X=x_1$ by telescoping. The translation is a strictly
increasing function of $x_i$ on $[0,1)$, with one upward
jump, so the past determines $x_1$. The conditional law
has dimension zero and the ordinary law has dimension
one. Here $I(Z_1;\past)=\infty$.
\end{ex}

\section{A non-atomic component forces full dimension}\label{dy:diffuse}
We prove Theorem~\ref{dy:atoms}. In the projective line
case Hochman and Solomyak \cite[after Theorem~1.4]{HS}
ask about continuous driving measures of dimension zero.
For $\SL_2$ with an exponential moment, \cite{PR} treats
this case by an information test using renewal. Here we
use only a first logarithmic moment and a separate argument
based on total variation.

In what follows $Y$ denotes the affine series or the
complete flag on a space of dimension
$q=d$ or $q=d(d-1)/2$ respectively. In the linear case
the spectrum is simple by the Zariski density criterion
recalled in \cite[\S1.1]{LL}. For either determinant sign
one can group the walk at successive first returns to
positive determinant. These blocks have finite mean
length, integrable log norms after normalization and
their support generates all positive words from the
support. The exponents scale by the mean length, up to
a common shift, and the limiting flags agree by passage
to the subsequence. In particular the stationary flag
is transverse almost surely to each fixed opposite
flag. For example the exterior powers are strongly
irreducible by density and the stationary exterior laws
give zero mass to projective hyperplanes. For the latter
fact, otherwise take a smallest dimension of a subspace
of positive mass. Distinct such spaces meet in zero mass,
so a positive maximum mass is attained on a finite
family. By stationarity that family is permuted by
all steps in the support, a contradiction.

Write $g_i$ for the actual affine or projective steps and
$W=g_1\cdots g_n$ for their product. We have $Y=WY'$
with $Y'$ the independent shifted copy. List positive
numbers $b_1,\ldots,b_q$ as follows:
\begin{itemize}
\item for affine maps use $|\chi_j|$ with multiplicity $r_j$,
\item for flags use all $\chi_b-\chi_a$ for $a>b$.
\end{itemize}
All geometric arguments of Section~\ref{dy:linear} still
apply with the marks in the base. Indeed take the letters
to be the pairs $(Z_i,M_i)$ and give their past and
$\mathcal M$ as base, retaining any prescribed initial
configuration as before. This satisfies \eqref{dy:base},
since at the next time the first mark has moved to the
past. The future pair sequence is independent of the
past. Thus in the conclusions for i.i.d.\ steps one can
insert $\mathcal M$ in every conditioning, leaving $Z_1$
as the letter since $M_1$ is already known. For the point
and ordinary flags, use that the original coordinates are
independent of the past jointly with the marks, and changes
from the frame fixed by the past are locally bi-Lipschitz.

Let $s=I(g_1;Y\mid\mathcal M)$. We obtain the same value
with $Z_1$ in place of $g_1$, since the latter acts on
the shifted observation and the remaining pairs are
independent of the first. In particular $s\le\sum b_i$.
For flags the full configuration together with the past
is equivalent to the past and $F$. Equality
forces every increment to equal its individual capacity,
along every admissible increasing-weight chain from the
empty configuration to the full one. Chains through
any specified nested pair can also be used for this
last conclusion: concatenate three increasing-weight
segments and use the one-step bounds on each. Thus it
suffices to prove equality.

\subsection{A uniform deficit across scales}
Assume for contradiction that $s<\sum b_i$. In the flag
case use ambient dyadic grids in the tuple of orthogonal
projectors. Write $Q_h$ for either these or Euclidean
grids at depth $h$.

\begin{lem}\label{dy:inc}
For some $\epsilon>0$, all large integers $L$ and all
$h\ge0$ one has
\begin{equation}\label{dy:incest}
 H(Q_{h+L}(Y)\mid Q_h(Y),\mathcal M)\le(q-\epsilon)L.
\end{equation}
\end{lem}
\begin{proof}
Put $n=\lf{L/\max b_i}$ and write $U=Q_h(Y)$,
$U'=Q_h(Y')$, $Z=Q_{h+L}(Y)$. Condition all the
entropies, informations and sampled surprisals in this
proof additionally on $\mathcal M$. Given the marks the
steps are independent with their respective conditional
laws. The chain rule and invertibility give $I(W;Y)=ns$
in this convention. Indeed after removing a prefix the
later observation uses the shifted marks. Earlier marks
can be dropped since the pairs are i.i.d. Also $U'$
is independent of $W$ conditionally on the marks, and
the sampled $J(U')$ has the same distribution as $J(U)$
after averaging, since $U'$ only uses the shifted marks
in its conditional law. We claim
\begin{equation}\label{dy:incbase}
                  H(Z\mid U)\le ns+H(Z\mid W,U').
\end{equation}
For finite entropies of the coarse grids one could
subtract $H(U)=H(U')$. Here they may be infinite.
Use the following one-sided comparison. If $R,S$ are
identically distributed nonnegative finite random
variables and an integrable function $h$ satisfies
$h\le R-S$, then $\E h\le0$. Indeed put
$d_m=\min(R,m)-\min(S,m)$. The functions $\min(h,d_m)$
converge to $h$, have absolute values at most $|h|$
and have means at most $\E d_m=0$.

With $i(W;Z)$ the sampled log likelihood ratio of the
law of $Z$ given $W$ to its original law, we have
\begin{align*}
 J(Z\mid U)-i(W;Z)-J(Z\mid W,U')
   &=J(U')-J(U)-J(U'\mid W,Z)\\
   &\le J(U')-J(U).
\end{align*}
This follows by multiplying conditional probabilities,
using that $U$ is a function of $Z$ and $U'$ is
independent of $W$ given the marks. The left side is
integrable. The first term uses bounded refinement,
the third uses the integrable log Lipschitz bound on
the word, and the second has finite mean at most
$ns$ with negative part having tail at most $2^{-t}$
at height $t$, by integration of the likelihood ratio
under the comparison law. The one-sided comparison now
gives \eqref{dy:incbase} directly.

Let $\sigma_1\ge\cdots\ge\sigma_d$ be the singular values
of the linear product. In the affine case the possible
images of a cell of $U'$ lie in an ellipsoid with axes
$O(2^{-h}\sigma_i)$. Its log covering cost at depth
$h+L$ is at most
\[
                     \sum_i (L+\log\sigma_i)_++O(1).
\]
For flags use the right singular basis at the input.
Consider flags whose leading projection volumes are
at least $1/n$, meaning that the space of dimension $j$
projects onto the first $j$ axes with absolute determinant
at least $1/n$ for every $j$. The probability of the
exception tends to zero uniformly in the basis by
compactness and transversality, and $Y'$ is independent
of $W$. A good flag is represented by a lower unitriangular
matrix $T$ with its column flag. Its $i$th column is
obtained by inverting projection on the $i$th space
at the vector $e_i$. The least stretch is at least
$1/n$, so this chart has polynomial bounds on size
and Lipschitz constant by the formula for the inverse.
For example, to compare columns for two flags first
project the column orthogonally from the first space
to the second and then correct the first $i$ coordinates
by the second inverse. In the left singular basis the
image has matrix $\Sigma T\Sigma^{-1}$ with
$\Sigma=\diag(\sigma_1,\ldots,\sigma_d)$, still polynomially
bounded. Passing back to projectors has polynomial
Lipschitz cost since the inverse of a unitriangular
matrix is polynomial. Thus on good flags the log count
of output cells given $W,U'$ is at most
\[
         \sum_{a>b}(L+\log(\sigma_a/\sigma_b))_++O(\log(n+1)).
\]
Off this set, use the global Lipschitz bound
$C\sigma_1/\sigma_d$ on the product Grassmannian, by
mapping the distance from a unit vector in one subspace
to the other subspace. This gives log count at most
$O(1+L+\log(\sigma_1/\sigma_d))$.

The normalized log singular values converge in $L^1$.
Indeed their absolute values are bounded by sample
averages of integrable log norms, hence uniformly
integrable. The exception therefore costs $o(L)$ on
average, including one bit for membership. In either case
\[
      H(Z\mid W,U')\le\sum_i (L-n b_i)_+ +o(L)
                    =qL-n\sum_i b_i+o(L)
\]
uniformly in $h$. This proves the lemma by \eqref{dy:incbase}.
\end{proof}

\subsection{Infinitesimal motions from finite information}
Write $\mu$ for the joint law of $(Y,\mathcal M)$ and
let all group elements act just on the first coordinate.
For each $k\ge0$ put
\[
        O_k=(Y,g_2,\ldots,g_{k+1},M_2,M_3,\ldots).
\]
Then
\[
 I(g_1;O_k\mid M_1)
      = I(g_1;Y\mid \mathcal M,g_2,\ldots,g_{k+1})
      \le (k+1)s .
\]
Fix a value of $M_1$ at which the conditional step law
has a non-atomic component, all these conditional
informations are finite and the remaining pairs have
their original law independently of $g_1$. This is
possible by hypothesis. Under that conditional law,
for almost every $g$ the law of $O_k$ given $g_1=g$ has
a density $p_g^k$ relative to the law of $O_k$, by
disintegration of the absolutely continuous joint law
relative to the product of its marginals. Choose versions
simultaneously, measurable as maps to the separable
$L^1$ spaces, for instance by approximation by simple
functions.

Map the restriction of this conditional step law off
its atoms into
\[
                g\longmapsto\big(g,(p_g^k)_{k\ge0}\big).
\]
Almost every image point belongs to the support of this
non-atomic measure on a space with countable base. Thus
there exist distinct steps $g_m$ tending to a step $g$
such that $p^k_{g_m}\to p^k_g$ in $L^1$ for every $k$.
All can be chosen in any prescribed set of full conditional
step measure.

Now disintegrate over the next $k$ transformations and
their marks. Given these data of product $u$, the pair
of $Y$ and the marks \emph{after} those $k$ transformations
has law $(gu)_*\mu$ when $g_1=g$. The mixing distribution
of the data is the same for $g_m$ and $g$. Consequently
\begin{equation}\label{dy:tvmotion}
    \int\| (u^{-1}g^{-1}g_m u)_*\mu-\mu\|_{\rm TV}
                                   \,d\lambda^{*k}(u)\longrightarrow0,
\end{equation}
where $\lambda$ is the \emph{unconditional} step law
and $\lambda^{*0}$ the unit mass at the identity. Indeed
the total variation distance is the integral of the
conditional distances since the data are observed,
and one can then remove $gu$ from both measures.
Pass to a subsequence on which
the integrands tend to zero almost everywhere for all
$k$. Use local exponential coordinates
\[
       g^{-1}g_m=\exp(\delta_m U_m),\qquad
       \delta_m\downarrow0,\quad U_m\to U,\quad\|U\|=1
\]
after further extraction. The Lie algebra here is that of
the real affine group or $\mathfrak{sl}_d(\R)$.

\begin{lem}\label{dy:motions}
There are finitely many such good $u_i$ for which the vector
fields generated by $\operatorname{Ad}(u_i^{-1})U$ span
the tangent space at every point.
\end{lem}
\begin{proof}
Let $M$ be the linear span over all good products, of
all lengths, in the supports of $\lambda^{*k}$. This is
also the span over all support words, by density and
finite dimensionality. Hence $M$ is invariant under
the inverse adjoints of support letters and so under
the group they generate. For flags, invariance extends
by Zariski density to $\SL_d(\R)$. Simplicity of
$\mathfrak{sl}_d(\R)$ gives the entire Lie algebra, and
the action is transitive. Here $d\ge2$ by the non-atomic
assumption.

For affine maps we record why the complex Zariski
closure $H$ of the generated group contains all
translations. Its unipotent radical is invariant under
complex conjugation. Its linear image has a nonzero
common fixed vector by triangularization of unipotent
groups. The fixed space is defined over $\R$ and is
invariant under all linear parts by normality. Hence it
is the whole space. The radical thus consists of
translations. Were it trivial, $H^0$ would be reductive
and the homogeneous representation of $H$ completely
reducible in characteristic zero \cite[\S2.1]{BMR}.
A complementary invariant line to the hyperplane at
infinity then has a vector of first coordinate one fixed
by $H$. Taking real parts contradicts the absence of a
common fixed point. The radical is therefore nontrivial.
It contains the complex line through each of its
translation vectors by taking Zariski closure of the
integer multiples. Again by conjugation and irreducibility,
it contains all translations.

Now $M$ complexified is $H$-invariant. Conjugating a field
$x\mapsto Bx+b$ by real translations and subtracting
shows $M$ contains a nonzero translation when $B\ne0$.
If $B=0$ for $U$ we already have one. Irreducibility
gives all real translations. In both settings choose
a basis of $M$ among the generating fields.
\end{proof}

\subsection{Filling a short interval of scales}
Let $R_{i,m}=u_i^{-1}g^{-1}g_m u_i$ be the transformations
from Lemma~\ref{dy:motions}, for $1\le i\le a$. For independent
uniform integers $j_i\in\{0,\dots,2^L-1\}$ independent of
$(Y,\mathcal M)$, put
\[
                   \widetilde Y_m=R_{1,m}^{j_1}\cdots R_{a,m}^{j_a}Y .
\]
For every fixed $L$, $\law(\widetilde Y_m,\mathcal M)\to\mu$ in total variation
by telescoping, since each factor changes the original
law by $o_m(1)$.

Fix a compact set $K$ with $\pr\{Y\in K\}\ge1-\eta$. At every
$y\in K$ one may select $q$ of the fields with least
stretch at least $\rho>0$ as a frame, using the same
$\rho$ throughout by compactness. The selection may be
made measurably, taking the first successful subset.
Write $v_i(y)$ for the field values in the ambient
Euclidean coordinates. For fixed $L$, uniformly in the
powers and in $y\in K$, the result of applying the product
to $y$ is
\[
            y+\delta_m\sum_i j_i v_i(y)+o_{K,L}(\delta_m).
\]
This follows from the derivative of the action at the
identity, without commutation of the fields. Hold fixed
all powers outside the selected subset. For large $m$ the
$2^{qL}$ outputs are separated by at least
$\rho\delta_m/2$ and lie in a ball of radius
$C_K 2^L\delta_m$ about $y$, with $C_K$ independent of $L$.

Take $h=\lf{-\log\delta_m}-L$. Conditional on $Y=y\in K$,
the marks and the remaining powers, only $O_K(1)$ coarse cells
at depth $h$ occur and each cell at depth $h+L$ is
hit $O_K(1)$ times by packing. Conditioning can only
decrease entropy. Hence
\[
         H(Q_{h+L}(\widetilde Y_m)\mid Q_h(\widetilde Y_m),\mathcal M)
                   \ge(1-\eta)(qL-O_K(1)).
\]
The difference between this conditional entropy and the
same expression with $Y$ is $o_m(1)$ for fixed $L$,
uniformly in $h$. Indeed split off the common part of
the two laws. The remaining mass contributes at most
its size times $L$ times the ambient dimension to the
conditional entropy, plus the binary entropy of the split.
Choose $\eta$ small, then $L$ large and finally $m$ large.
This contradicts Lemma~\ref{dy:inc}, proving Theorem~\ref{dy:atoms}.

\section{Revealing the flag as well}\label{dy:together}
We prove Theorem~\ref{dy:fullpoint}. Throughout this section
$Z_i$ is the affine step. Write $T$ for the sum of all
the flag weights with multiplicities, using $T$ only as a
number in the following argument. Put
\[
 b=I(Z_1;F\mid\mathcal M),\qquad
 j=I(Z_1;X,F\mid\mathcal M).
\]
Thus $b\le T$. We first verify that it suffices to show
\begin{equation}\label{dy:saturate}
                         j-b=S .
\end{equation}

Indeed give the full flag, the past and the marks as base
in the affine dimension argument. The shifted flag and
the original flag are equivalent given the word, so
\eqref{dy:base} is unchanged. The original point, the
flag, the first letter and the future marks are jointly
independent of the past. The sum of the information
increments for the point is $j-b$, and the upper bounds
are $r_i|\chi_i|$. Thus $j-b\le S$ and equality is
equivalent to full conditional point dimension given
$\mathcal M,F$.

If this equality holds, then for every configuration
$B_D$ the point also has full dimension given the past,
$\mathcal M,B_D$. In fact the conditioning here is
coarser than giving the past, $\mathcal M,F$. The lower
pointwise dimension bound transfers by \eqref{dy:simple}
on the grids of the original point, and \eqref{dy:cap}
gives the upper bound. We can use $B_D$ instead of $F$
in the preceding affine dimension argument and conclude
\[
           I(Z_1;X\mid\past,\mathcal M,B_D)=S
\]
where here and below the past may include the past marks.
Subtract this identity for two nested configurations.
By the chain rule
\begin{equation}\label{dy:unchanged}
 I(Z_1;B_D\mid\past,\mathcal M,B_A,X)=
 I(Z_1;B_D\mid\past,\mathcal M,B_A).
\end{equation}
The proof of Theorem~\ref{dy:flagthm} applies also with $X$
in the base since the known affine steps transport the
point invertibly. Hence \eqref{dy:unchanged} for each
increment gives unchanged conditional dimensions.
The rest of the past can be dropped since $B_A$ includes
$V$ and the other data are functions of $V$ and the
future pairs.

In case (i), apply Theorem~\ref{dy:atoms}(a) with enlarged
marks $(M_i,[A_i])$. The projective sequence determines
the flag $F$, since scalar multiples have no effect on the
filtration. Equivalently, the sequence determines all the
leading singular subspaces used at the Lyapunov gaps.
Now transfer the full point dimension to conditioning
on $\mathcal M,F$ as above.

It remains to consider (ii) when (i) fails. Then
$[A_1]$ retains a non-atomic component given $M_1$.
Otherwise for almost every mark the conditional affine
law would be a countable mixture of countably supported
laws. By Theorem~\ref{dy:atoms}(b), $b=T$. It suffices to
exclude $j<S+T$.

\subsection{A conditional estimate in two meshes}
Write $Y=(X,F)$, $\mu=\law(Y,\mathcal M)$ and let
$q$ denote the dimension of the joint space of point and
flag. For depths $h,k$ use the product grid $Q_{h,k}$
of the two grids in Section~\ref{dy:diffuse}. Let $w$
be the largest of the combined weights, including the
absolute affine exponents. For $n=\lf{L/w}$ we have
\begin{align}
 H(Q_{h+L,k+L}(Y)\mid Q_{h,k}(Y),\mathcal M)
                  \le q L-n(S+T-j)+o(L),             \label{dy:twomesh}
\end{align}
uniformly in $h,k\ge0$. In fact the conditional comparison
\eqref{dy:incbase} holds for the pair with cost $nj$,
including when unit-cell entropy is infinite. The affine
map acts separately on the two factors and the log
covering counts in the proof of Lemma~\ref{dy:inc} add.
The exceptional flag estimate uses only the averaged law
of the independent tail and word. Thus no transversality
of the conditional flag laws is needed.

\subsection{Two infinitesimal actions}
Apply the argument of \eqref{dy:tvmotion} to affine steps and
this joint observation. The information bound is $(k+1)j$.
At the fixed value of the first mark use the part of the
conditional step law projecting off the atoms of the
conditional projective law. Thus $g_m,g$ can be chosen
with distinct projections as well, since a single
projective class has zero mass on this part. After
extraction, write
\[
 g^{-1}g_m=\exp(\delta_m U_m),\qquad
 [A_g]^{-1}[A_{g_m}]=\exp(\epsilon_m W_m),
\]
where $\delta_m,\epsilon_m\downarrow0$ and the unit fields
tend to a nonzero affine field $U$ and a nonzero traceless
matrix $W$. No comparison of the two small parameters is
assumed.

For good products $u$ from \eqref{dy:tvmotion} we claim the
pairs
\[
    (\operatorname{Ad}(u^{-1})U,\
                 \operatorname{Ad}(A_u^{-1})W)
\]
span the tangent space at every pair of a point and a
flag. Their linear span in the two Lie algebras is
invariant under the group generated by the affine
support, hence, on complexifying, by its Zariski closure.
Write elements of the span as $(B,v,D)$ where the point
field is $x\mapsto Bx+v$. The projection onto $D$ is
the entire traceless algebra by simplicity and density.
If any $B\ne0$, conjugating by translations and subtracting
gives a nonzero pure translation $(0,v',0)$ by the proof
of Lemma~\ref{dy:motions}. In taking real vectors we use that
the real part of the complex span lies in the real span.
If all $B=0$ and there is no nonzero pure translation,
the span is the graph of a linear map from the traceless
algebra to $\R^d$. It is nonzero since $U\ne0$. Its
kernel is a proper invariant subspace under conjugation
by the linear parts, hence zero by simplicity. This
contradicts $d^2-1>d$, since here $d\ge2$.
Consequently all pure translations are present by
irreducibility. Together with the projection onto $D$
this proves the claim.

Choose finitely many products giving a basis of that
span and apply independent uniform powers exactly as
in Section~\ref{dy:diffuse}. On a compact set of joint
mass at least $1-\eta$, divide the point displacement
by $\delta_m$ and the flag displacement by $\epsilon_m$.
For fixed $L$ the resulting pair is the sum of the
field pairs at $Y$ multiplied by the respective powers,
up to $o(1)$ uniformly. Indeed the flag action only uses
the projective part, so its expansion is in $\epsilon_m$
alone. With
\[
    h=\lf{-\log\delta_m}-L,\qquad
    k=\lf{-\log\epsilon_m}-L,
\]
the selection and packing argument gives a lower bound
$(1-\eta)(qL-O_\eta(1))$ on the left of \eqref{dy:twomesh}
for the perturbed pair. The joint total variation
comparison preserves the marks and costs $o_m(1)$ for
fixed $L$. Taking $\eta$ small, $L$ large and then $m$
large contradicts $j<S+T$. This proves \eqref{dy:saturate}
and Theorem~\ref{dy:fullpoint}.

\begin{ex}
Consider an affine walk with an i.i.d.\ choice among a
finite family of invertible linear parts, acting
irreducibly and contracting on average. Reveal the
whole linear sequence and an arbitrary mark of each
translation, with the marked steps i.i.d.\ and the
translation having a finite logarithmic moment. If for even
one positive-probability linear part a non-atomic
translation component remains on a set of marks of
positive conditional probability, the point still has
full dimension conditionally on everything revealed.
One may for instance use a bounded non-atomic law on a
set of Hausdorff dimension zero in a single fixed line
for that linear part and deterministic translations
elsewhere. The non-atomic component rules out a common
fixed point. No lower bound on its dimension, its
probability or the dimension of its linear span
beyond one is required.
\end{ex}

\division{charts}{An opposite flag and coordinate costs}{An opposite flag and the cost of a coordinate}
Return to the independent letters and the two assumptions
in Section~\ref{ff:intro}. The configuration coordinates
allow us to change the reference while keeping the observations
fixed. We need to know which changes can move a conditional
law, and at which resolutions such changes can be detected.

\section{Configuration coordinates and costs}\label{ff:conf}
Use $\N$ for the lower unitriangular group, $B_+$ for the
invertible upper triangular group and $\lie$ for the strictly
lower triangular matrices. Write $E_{ab}$ for matrix units.
A subset of $\Phi$ is \emph{transitive} if the presence
of $(a,b),(b,c)$ implies that of $(a,c)$. Call $D$
admissible when $\Phi\setminus D$ is transitive. Products
and the finite series for inversion show that $H_D$ is
a subgroup. The union of two admissible sets is admissible.
Each $xH_D$ has a unique representative $x_D$ with zero
entries below the diagonal outside $D$. Indeed factor
\begin{equation}\label{ff:factor}
                         x=x_D u,\qquad u\in H_D
\end{equation}
by solving entries in increasing order of $a-b$. The
product and the inverse coordinate maps are polynomial.
We use the entries of $x_D$ on $D$ as Euclidean coordinates
for $B_D$. At the identity coset these are the components
of the tangent matrix indexed by $D$.

Let $e_1,\ldots,e_d$ be the rows of a measurable orthogonal
frame for $\xi$, ordered so that the common kernel of the
first $j$ rows is the $(d-j)$-plane of $\xi$. Write $L_j$
for the $j$-plane of $F$. For opposite flags the $j$th
column of $x$ in this frame spans
$L_j\cap\bigcap_{i<j}\ker e_i$ and has $j$th coordinate
one. Flags are unoriented and all statements are independent
of the permitted sign choices. These are smooth coordinates
on the open cell. For an ordinary partial flag $P$ the
matrix $x_P$ is its block lower unitriangular representative.
Indeed two $x$ with the same such subspaces differ on the
right by a block diagonal element of $\N$.

More generally this quotient agrees with \cite[\S1.4]{LL},
with $(a,b)$ here corresponding to $(b,a)$ there. The
smallest open set at $b$ in their topology is
$\{b\}\cup\{a:(a,b)\notin D,\ a>b\}$. The configuration
associates to each open set the span of the indicated columns.
It is unchanged by $H_D$, and equality of those spans
forces the change in column $b$ to use only the indices in
its smallest open set. These are exactly the cosets in
\eqref{ff:factor}. The identification is locally bi-Lipschitz
in the fibre over each fixed $\xi$. For the inverse map,
project the space of the smallest open set onto the coordinate
indices in that set. Its triangular basis matrix on those
indices is invertible. The unique vector projecting to the
$b$th coordinate vector is precisely column $b$ of $x_D$.
This also identifies the metrics locally on the
one-dimensional fibres used below.

\subsection{Input from random matrix products}
We recall the facts needed in the argument. After determinant
normalization, the positive words are Zariski dense in $\SL_d$.
The standard representation and its proper exterior powers
are strongly irreducible and proximal, with a simple leading
exponent in each, by the Zariski density criteria
\cite[\S1.1]{LL}, \cite[\S2]{Li}. In particular the spectrum
is simple, both stationary flags are unique, and limits of
leading left singular flags realize them on independent halves
of the Bernoulli sequence. The inverse flag is updated by
$\xi\mapsto A_i^{-1}\xi$ upon removal of letter $i$ in
the forward sequence. The process of this flag and the
remaining coding sequence is a factor of the two-sided
Bernoulli shift. It is stationary and every positive power
of the shift is ergodic. The equivalent process of successive
row spaces is driven by $A_i^{\mathsf T}$.

To justify the use of determinant-one results, split the
walk at successive first returns to positive determinant.
The blocks are independent with exponentially decreasing
length tails. Its product law has an exponential
moment. Indeed, writing $a_i=\log(\|A_i\|+\|A_i^{-1}\|)$,
the contribution at length $k$ to the moment of order
$\gamma$ is at most
$\pr(T=k)^{1/2}(\E 2^{2\gamma a_1})^{k/2}$ by
Cauchy--Schwarz. This is summable for small $\gamma>0$.
Products in the support of the return law generate a
semigroup containing all positive words from the support
of the original normalized law. In fact each positive
word splits at these returns and each such sign pattern
is open. The same holds for inverses and transposes.
Reversal preserves the law of a single return word, since
such a word is one positive sign or two negative signs
enclosing only positive signs. Thus the returned forward
and inverse stationary laws are the original ones, also
seen by passage to the subsequences of singular flags.
All exponent differences per block are the original ones
times the mean return length. This includes steps all of
one sign.

We use the projective hyperplane power bound for each exterior
stationary law, in either direction, by applying
\cite[Proposition~2.56]{Li} to the return walks.
In particular the absolute volume of projection of any
stationary $j$-plane to a fixed $j$-space is below $u$
with probability $O(u^\kappa)$ for some $\kappa>0$,
uniformly in the space. This gives opposition almost surely,
and polynomial upper tails for $\|x\|$ and $\|x^{-1}\|$
by the column construction. Thus simultaneously at the
first $O(n)$ shifts any fixed finite set of polynomials
in these entries is bounded by $2^{o(n)}$ with probability
tending to one.

For a word $G$ and an output flag $\xi_0$, use its row
frame at the output and that of $\xi=G^{-1}\xi_0$ at the
input. The word has a lower triangular matrix $L$ in
these orthogonal frames. Write $\Lambda$ for its diagonal
part. Then
\begin{equation}\label{ff:Lact}
               x\longmapsto Lx\Lambda^{-1}
\end{equation}
is the forward change in flag coordinates. It descends to
each configuration, since right differences are conjugated
by $\Lambda$. These maps have inverses given the word and
the reference flag. In particular
\begin{equation}\label{ff:wordinfo}
 I(\omega_1,\ldots,\omega_n;B_D\mid\xi_0)
       =I(G_n;B_D\mid\xi_0)=ns_D
\end{equation}
for the configuration at the output. To see this use
Proposition~\ref{rec:retain} with constant marks,
$C=\xi_0$, $Y=(\xi_0,B_D)$ and $Z=F$. The update of the
reference and its inverse are given by the matrix action.
Formula \eqref{ff:Lact} supplies both changes of the
observable coordinates. The action on $F$ depends only
on the projective product, so the middle information
is unchanged if $G_n$ is replaced by its projective class.
The common conversion from nats to bits cancels.

Let $\Sigma$ be the singular diagonal of $G_n$ in decreasing
order. For an independent stationary $\xi_0$, with probability
tending to one,
\begin{equation}\label{ff:R}
              L=R\Sigma,\qquad
                 \|R\|+\|R^{-1}\|\le 2^{o(n)} .
\end{equation}
Indeed column $i$ maps into the common kernel of the first
$i-1$ output rows. Projection of that kernel off the first
$i-1$ left axes has minimum stretch bounded below by its
projection volume. The image after that projection has
length at most $\sigma_i$, the $i$th singular value.
This bounds each scaled column, and $|\det R|=1$ gives the
inverse estimate. We can equally take a fixed large bound
at arbitrarily small fixed probability cost uniformly in $n$.

\subsection{The dimension input}\label{ff:diminput}
The quantity $s_D$ equals the configuration entropy of
\cite{LL,LLD} relative to the inverse flag. Indeed given
$\xi_0$ and the first matrix the configuration has the
transported law from the updated reference. Its relative
entropy with respect to the original conditional law,
averaged over the reference and the matrix, is precisely
$I(\omega_1;B_D\mid\xi_0)$. Use extended relative entropy,
with value $+\infty$ in the absence of absolute continuity.
The same argument
with an earlier configuration $B_A$ included in the base
gives the fibre entropy in \cite[(2.2)]{LLD} by the
pullback rule. We justify finiteness before using log densities.

Apply Theorem~\ref{dy:flagthm} to the two-sided extension
of the step sequence. The logarithmic moments follow from
the power moment for the normalized matrices. In the
notation of that theorem the random variable called $B_D$
is represented here by $(\xi_0,B_D)$, by the chart
identification in \eqref{ff:factor}. The inverse flag is
independent of the future and each multiplicity is one.
For an admissible single addition $A\subset A\cup\{\alpha\}$
the theorem gives a finite conditional information at most
$w_\alpha$. Applying the chain rule from the empty set
in increasing weight order proves finiteness of all $s_D$.
The conditional measure on the new fibre is exact
dimensional of dimension
\begin{equation}\label{ff:stepcost}
       \frac{s_{A\cup\{\alpha\}}-s_A}{w_\alpha}\in[0,1].
\end{equation}
This is also the single-addition calculation of
\cite[Theorem~2.7]{LLD} in the determinant-one setting.

For admissible $A\subseteq D$ we may add $D\setminus A$
in nondecreasing order of weight, breaking ties arbitrarily.
A violation of transitivity for a remaining complement
would require a visible sum position with both summands
absent. The sum cannot be in $A$, and one missing summand
would have to be in $D\setminus A$ with strictly smaller
weight. Thus
\begin{equation}\label{ff:cost}
                       0\le s_D-s_A\le p(D\setminus A).
\end{equation}
We will give the passage to several coordinates in
Section~\ref{ff:compare}, with no countability assumption.

\section{Information at a recorded scale}\label{ff:compare}
Use $[X]_h$ for a grid at depth $\lf h$ of mesh $2^{-\lf h}$.
On a compact flag space one can use ambient dyadic grids in
the orthogonal projection matrices. Smooth coordinates on
finitely many relatively compact patches have bounded mutual
grid multiplicities on smaller patches covering the space.
We use conditional surprise $-\log p(Z\mid A)$ at the sampled
value of a discrete variable $Z$, with arbitrary side data
$A$. Exact dimension $b$ of a conditional law gives
\begin{equation}\label{ff:exactgrid}
          -\log p([X]_h\mid A)= b h+o_{\pr}(h)
\end{equation}
by comparison with balls. Indeed the probability that a
neighbour has more than $2^t$ times the mass of the sampled
cell is $O(2^{-t})$ by summing over neighbours. Integrate
the almost sure conditional statements. For grids with
$2^{O(h)}$ cells, \eqref{ff:exactgrid} holds in mean absolute
error as well, since the upper tail of surprise beyond
log cardinality plus $t$ is at most $2^{-t}$.

Throughout a comparison at scales proportional to $n$,
use deterministic bounds $2^{o(n)}$ tending to infinity
sufficiently slowly or rapidly, as appropriate, so that
the stated bounds hold off probability $o(1)$. Such bounds
can be chosen by diagonalization for finitely many estimates.
Use common dyadic cutoffs at all depths for unbounded
coordinates, with an overflow symbol. On their retained
ranges fixed polynomial changes of coordinates have
Lipschitz losses $2^{o(n)}$ and hence multiplicity
$2^{o(n)}$ between comparable grids whenever the inverse
has the same bounds. This convention agrees with bounded
charts at cost $o(n)$ in mean absolute surprise difference.
In fact for two records each determined up to $2^{o(n)}$
possibilities by the other on the good event, their two
conditional entropies given one another are $o(n)$ by first
revealing the event. Subtract the two expansions of joint
surprise. This also justifies the unbounded grid convention
in \eqref{ff:exactgrid}. The same facts apply with additional
side information.

\subsection{Dimension addition for Borel walks}
We give the version of the addition formula in
\cite[Theorem~2.8]{LLD} needed for general Borel walks. Let
$A=D_0\subset\cdots\subset D_m=D$ be the above chain,
with weights $u_j$ and entropy increments $e_j$.
\begin{lem}\label{ff:upperall}
Almost surely the conditional law of $B_D$ given $\xi,B_A$
is exact dimensional of dimension
\begin{equation}\label{ff:addlayer}
       \sum_{j=1}^m e_j/u_j\ \le\ \mathcal L_{D\setminus A}(s_D-s_A).
\end{equation}
In particular if $s_D=p(D)$ then the law of $B_D$ given
$\xi$ has exact dimension $|D|$.
\end{lem}
\begin{proof}
Apply Theorem~\ref{dy:flagthm} to the pair $A,D$,
using the same identification over $\xi$ as for
\eqref{ff:stepcost}. The chain rule gives $c_j=e_j$ in
the notation of that theorem. The metric on the configuration
is locally bi-Lipschitz to the metric on the representative
over the fixed reference. This proves the equality, including
the empty chain. Each $e_j$ lies between zero and $u_j$.
At fixed total $\sum_j e_j=s_D-s_A$, moving mass from a
higher to a lower cost until the latter is filled cannot
decrease the sum of the quotients. This gives the inequality,
and at full cost all coordinates are filled.
\end{proof}

\section{Algebraic closure of a conditional support}\label{ff:closure}
Say that $D$ is \emph{closed for the observation} if the
conditional support of $x$ given $\xi,B_D$ is Zariski
dense in $x_D H_D$ almost surely. We first show how to
reach this situation without spending any information.

\begin{prop}\label{ff:close}
For each admissible $D$ there is an admissible $J\supseteq D$
closed for the observation with $B_J$ determined by $\xi,B_D$.
In particular $s_J=s_D$. Every admissible $A$ for which
$B_A$ is determined by $\xi,B_D$ satisfies $A\subseteq J$.
\end{prop}

\subsection{Diagonal characters}
We record two consequences of the random matrix inputs.
Let $l_i$ denote the diagonal entries in \eqref{ff:Lact}
for a positive return block, at the current inverse flag.
The successive updated reference flags have stationary law.

\begin{lem}\label{ff:tight}
If $m\in\Z^d$ has sum zero and the partial sums over
successive return blocks of
$\sum_i m_i\log|l_i|$ are tight, then $m=0$.
\end{lem}
\begin{proof}
These sums differ by a tight error from the same linear
combinations of log singular values of the corresponding
products, by triangularity and the uniform version of
\eqref{ff:R}. The central limit theorem for the Cartan
projection \cite[Theorem~4.16]{BQ} applies to the returned
law on $\SL_d(\R)$ and gives a nondegenerate Gaussian
limit on the trace-zero hyperplane after centering and
division by the square root of the number of blocks.
Tightness forces the linear drift to vanish, then forces
the linear functional to vanish on that hyperplane.
Since $\sum m_i=0$ this proves the claim.
\end{proof}

\begin{lem}\label{ff:centre}
In every proper exterior power of the original or returned
walk, also for the transposes, the log stretch of each
given unit vector after $n$ steps differs from $n$ times
the top exponent of that walk in that power by
$O(\sqrt n)$ in mean absolute deviation, uniformly in
the vector. The same holds for the log operator norm.
\end{lem}
\begin{proof}
We give the norm cocycle argument of Benoist and Quint
\cite[Proposition~4.9 and the proof of Theorem~4.11]{BQ}.
Write $G$ for one step in the exterior power and $\nu^*$
for the stationary projective law of $G^{\mathsf T}$.
On projective space put
\[
    b(z)=\int\log|\ip{\widehat z}{\widehat y}|\,d\nu^*(y),
        \qquad \sigma(G,z)=\log\|G\widehat z\|
\]
using unit representatives. The function $b$ is bounded
by the hyperplane power estimate. Pairing $G\widehat z$
with $\widehat y$ in two ways gives
\[
 \E_G(\sigma(G,z)+b(Gz)-b(z))
                       =\E_{G,y\sim\nu^*}\sigma(G^{\mathsf T},y).
\]
This is constant in $z$. After subtraction of the constant
the corrected increments form martingale differences
with uniformly bounded second moments by the moment
assumption. Orthogonality gives the stated deviation
around the corresponding drift, since the correction
telescopes. The operator norm is comparable with the
maximum over a fixed orthonormal basis. Hence it satisfies
the same estimate and the singular value limit identifies
the drift. An independent product can be read in either
order. For the determinant the log modulus is zero.
\end{proof}

\subsection{The conditional variety}
\begin{proof}[Proof of Proposition~\ref{ff:close}]
For a sampled $x$ let $S$ be the support of its conditional
law given $\xi,B_D$. In the group $\N$ consider the real
Zariski closure $Z_x$ of $x^{-1}S$. It is contained in
$H_D$. We show that $Z_x$ is almost surely constant.

Indeed condition further on the observed first letter.
The conditional law is then the image under \eqref{ff:Lact}
of the corresponding conditional law at the shifted base.
This is the pullback rule of \eqref{ff:wordinfo}, now for
conditional measures. Its support is contained in $S$
almost surely, by integrating the kernels and testing
a countable basis of open sets.
Since the actual $x$ transforms by the same rule,
\[
                        \Lambda Z_{x'}\Lambda^{-1}\subseteq Z_x
\]
where $x'$ denotes the shifted sample. For each integer
degree $b$ take the linear space of polynomials of total
degree at most $b$ in the strict lower entries vanishing
on the indicated sets. These are measurable random subspaces.
For example use the kernel of the second moment matrix of
monomials on the translated conditional law, with a strictly
positive decaying weight making all entries integrable.
Conjugation by a diagonal matrix preserves degree. Stationarity
makes the dimensions on the two sides equal almost surely.
Thus the inclusion gives equality in every degree.

In the monomial basis this is an equivariant random subspace
for diagonal transformations with weights the corresponding
characters, or their inverses. Its dimension is constant by
ergodicity. The pattern of nonzero Pl\"ucker coordinates of
the subspace is invariant under the shift and therefore
constant almost surely. For any two nonzero coordinates the
partial sums over successive positive return blocks
of the log modulus of their character ratio are tight.
Indeed the one-step relation iterates along every finite
prefix of almost every sample. At the returns the updated
inverse flag has its stationary law and is independent
of the remaining fresh sequence. Thus these sums are
differences of two identically distributed log coordinate
ratios. Each character
of conjugation has total exponent zero. Lemma~\ref{ff:tight}
shows that these two characters are identical. Thus the
subspace is invariant under \emph{every} diagonal conjugation,
even when some characters have multiplicity. It is consequently
shift-invariant and constant almost surely. Taking all
degrees proves the assertion about $Z_x$, and its common
value $Z$ is normalized by the diagonal group.

For two typical points $x,x'$ of the same conditional law,
put $u=x^{-1}x'$. Then $u^{-1}Z=Z$, since both translated
closures equal $Z$. For almost every fixed first point, those
$u$ are Zariski dense in $Z$. The stabilizer under left
translation is Zariski closed, by testing $uZ\subseteq Z$
and $u^{-1}Z\subseteq Z$ pointwise and using polynomial
inversion. Since $I\in Z$, we obtain that $Z$ is a subgroup.

For completeness, any such subgroup is a coordinate subgroup.
For $u\in Z$ the whole curve $\exp(t\log u)$ lies in $Z$
by polynomiality and the integer powers. The set of logarithms
is a closed real vector space, using
$(\exp(X/n)\exp(Y/n))^n\to\exp(X+Y)$ for addition.
It is invariant under diagonal conjugation. Choose a positive
diagonal with all lower ratios distinct. Its invariant
subspaces are spanned by subsets of the corresponding matrix
units. The subset is transitive by taking commutators of
elementary lower matrices. Exponentiation and logarithm on
that transitive support show $Z=H_J$ for an admissible
$J\supseteq D$.

In particular the conditional law is concentrated on a single
coset $xH_J$, and dense in it in the Zariski sense.
The $J$ observation is thus measurable given $\xi,B_D$,
and adding it does not change the conditional law. If
$B_A$ is also known then the same coset must be contained
in $xH_A$, so $A\subseteq J$. This proves the proposition.
\end{proof}

\section{Escape on the unobserved coordinates}\label{ff:escape}
Fix $J$ closed for the observation, put $H=H_J$ and write
$x=x_J u$ as in \eqref{ff:factor}. Denote the base by
$\mathcal B=(\xi,B_J)$. The free entries of $u\in H$
have conditional law with Zariski dense support. We need
a quantitative version for a single scale, uniform over
polynomials. Only a submeasure of high total mass is needed.

\begin{lem}\label{ff:tube}
Fix an integer degree $b\ge1$ and $\epsilon>0$. There is
$\kappa>0$ such that after deleting probability $o(1)$,
the remaining unnormalized conditional laws satisfy
\[
 \sup_{Q,z}\pr_{\rm ret}\{|Q(u)-z|<2^{-\epsilon n}
                     \mid\mathcal B\}\le 2^{-\kappa n}
\]
for almost every base. The supremum is over $z\in\R$ and
polynomials of degree at most $b$ whose vector of nonconstant
coefficients in the free entries has Euclidean norm one.
The deletion does not depend on $Q,z$.
\end{lem}
\begin{proof}
The assertion is vacuous when $H$ is trivial. Otherwise
let $V$ be the vector of nonconstant monomials up to degree
$b$. The conditional affine span of $V(u)$ is full. Over
a known word and base the change from the shifted variable
to the original one is
\begin{equation}\label{ff:affH}
                     u=u_0\Lambda u'\Lambda^{-1},
      \qquad u_0=x_J^{-1} L x'_J\Lambda^{-1}\in H .
\end{equation}
Here $x'_J$ is determined by the base and the word.
The transformation on the free entries is invertible
affine. The same is true in the lifted monomial space,
by substitution and inverse substitution. Along the first
$k\le c n$ letters, the norms of the linear maps and their
inverses in that space are at most
$2^{C_b c n+o(n)}$ with probability tending to one,
simultaneously in $k$. Indeed use \eqref{ff:affH} for the
whole prefix. The log norms of its matrix and inverse
are bounded above by the sum of $a_i$ from
Section~\ref{ff:conf} through $\lf{cn}$, which is
$O(cn)+o(n)$ almost surely by the law of large numbers.
Also use the bounds on $x_J^{\pm1},(x'_J)^{\pm1}$ from
Section~\ref{ff:conf}. This avoids multiplying the one-step
bounds for unbounded translations.

There are $a,p>0$ such that on a set of bases of probability
greater than $9/10$ every affine hyperplane in the monomial
space misses conditional mass at least $3p$ even after
thickening by $4a$. For a single base take small
neighbourhoods of affinely independent support points and
use compactness of the normal directions. Then make the
parameters uniform on a large set. Measurability follows
by testing countably many rational hyperplanes with slightly
enlarged widths, or choosing the neighbourhoods in a countable
basis.

Approximate $V(u)$ to accuracy $a$ by a function of the
base and the next $l$ letters with error probability less
than $p/100$, for a fixed large $l$. Finite-prefix
approximation is possible since the whole coding and base
determine $u$. Require of a good base also that the conditional
error probability be less than $p$. The good bases have
probability greater than $4/5$, and on them the predictor
misses every specified hyperplane by more than $2a$ with
probability at least $2p$.

Choose $c>0$ so small that up to $\lf{cn/l}$ consecutive
blocks of length $l$ the initial tube pulls back to width
at most $a$ under the preceding norm bounds. Delete failure
of the bounds, paths with less than half the block starts
good, and those on which the number of actual prediction
errors is at least $p/2$ times the number of blocks.
The total loss tends to zero by ergodicity of the $l$th
power of the shift. These are common deletions.

Now fix the initial base and a hyperplane. Read successive
blocks. At each start the preceding letters determine the
updated base and the pulled-back hyperplane. The conditional
law of the block is the one at that base, by the invertible
base update and freshness of the original continuation.
Count a success when the base is good and the predictor
misses the new hyperplane by more than $2a$. On a retained
path the sum of conditional expectations is at least $p$
times the number of blocks. On a retained path in the
initial tube each success requires a prediction error.
The lower tail inequality for a martingale with bounded
increments gives the asserted exponential bound. This
applies at each base outside one null set. Indeed the
identities of conditional kernels given the history
hold as identities of measures, by testing on a countable
generating algebra, simultaneously at all integer times.
Disintegrate once more over the initial base. For almost
every such base these identities hold for almost every
history at every block start. One can now fix an arbitrary
initial hyperplane, since evaluation of the kernels on
the pulled-back sets uses the same measure identities.
\end{proof}

\section{A change of the opposite flag}\label{ff:change}
Continue to use $x=x_J u$, $u\in H=H_J$ with $J$ closed
for the observation. We first calculate an infinitesimal
effect on $\N/H$. For an invertible matrix in the large
cell let $\low$ denote its lower unitriangular factor in
the decomposition $\N B_+$. For $Z$ upper unitriangular
near the identity the new coordinates of a flag are
$\low(Zx)$.

\subsection{The affected directions}
At the base $x_J H$ identify tangent coordinates by left
translation by $x_J^{-1}$ and projection onto the entries
in $J$. For $1\le i<d$ put $E=E_{i,i+1}$. Compare
\[
 t\longmapsto\low((I+tE)x_Ju)H,\qquad
 t\longmapsto\low((I+tE)x_J)H .
\]
The difference of the two derivatives at $0$, in these
tangent coordinates, is the polynomial vector
\begin{equation}\label{ff:response}
         D_i(u)_{ab}=-u_{ai}(u^{-1})_{i+1,b},
                                      \qquad (a,b)\in J .
\end{equation}
To verify this, $x_J^{-1}E x_J$ differs from $E$ by a lower
triangular matrix, including its diagonal. The infinitesimal
lower triangular action on the quotient does not depend
on the representative of the coset, by \eqref{ff:Lact}.
For $E$ itself, the differential of the factorization at
$u$ gives the tangent
$u(u^{-1}Eu)_-u^{-1}$ at the identity coset modulo the
Lie algebra of $H$, where the subscript denotes the strictly
lower part. The complementary upper triangular part of
$u^{-1}Eu$ is $E$ plus a diagonal matrix. Conjugating that
diagonal by $u$ adds only entries in the Lie algebra of
$H$. The remaining contribution on $J$ is thus
$-u E u^{-1}$, which gives \eqref{ff:response}. At $u=I$
this contribution vanishes.

Call $i$ active if the set $V_i$ of nonzero polynomial
components in \eqref{ff:response} is nonempty. For each fixed
$i$ those components and the constant are linearly independent.
Indeed the nonzero products have distinct nontrivial
characters under conjugation by $\diag(t_1,\ldots,t_d)$,
namely $t_a t_{i+1}/(t_i t_b)$. They are nonzero exactly
when each factor is a permissible entry of $H$ or a diagonal
one. Inversion is an automorphism of the underlying variety,
and the free variables give a polynomial ring without zero
divisors.

\begin{lem}\label{ff:active}
If $J$ is not an ordinary partial flag, some $i$ is active.
For every active $i$, $V_i$ contains a root $\alpha$ for
which $J\setminus\{\alpha\}$ is admissible.
\end{lem}
\begin{proof}
Write $\Psi=\Phi\setminus J$. If no $i$ is active, then
for every $(a,b)\in\Psi$ with $a-b>1$ both $(a-1,b)$ and
$(a,b+1)$ belong to $\Psi$, by taking $i=a-1$ and $i=b$
in \eqref{ff:response}. Thus every subinterval of a permitted
interval is permitted. Transitivity then gives exactly the
pairs within consecutive blocks.

For active $i$ take an element $(a,b)\in V_i$ of largest
$a-b$. If $(p,a)\in\Psi$ with $p>a$, transitivity makes
$u_{pi}$ a permitted entry. Hence $(p,b)$ is in $\Psi$,
since otherwise it would be in $V_i$ with larger difference.
Likewise $(b,q)\in\Psi$ implies $(a,q)\in\Psi$. Thus
adjoining $(a,b)$ to $\Psi$ preserves transitivity.
\end{proof}

We will use the same argument with largest $w_{ab}$ in
place of largest $a-b$. An extension of $(a,b)$ by
permitted entries of $H$ on either side, if still in $J$,
is still in $V_i$. Any proper extension increases the weight.

\subsection{Choosing a direction to remove}\label{ff:chosen}
Assume $J$ is not an ordinary partial flag. Put
\[
 a_j=\lambda_j-\lambda_{j+1},\qquad
 B_j=\max_{\beta\in V_j}w_\beta
       \quad(\max\varnothing=0).
\]
Choose $i$ minimizing $a_i/B_i$ over active indices.
Fix $\alpha\in V_i$ with $w_\alpha=B_i=:B$ and put
$J'=J\setminus\{\alpha\}$. Thus $J'$ is admissible.
In particular no proper extension of $\alpha$ on either
side by entries of $H$ is in $J$.
The main step of the proof of Proposition~\ref{ff:minimum} is
the next proposition.

\begin{prop}\label{ff:remove}
For this choice of $i,\alpha$, if $J$ is closed for the
observation, then $s_J-s_{J'}=B$.
\end{prop}

We outline the difficulty. A deficit is a loss of information
about letters, measured per unit of word time. Measuring
all coordinates at the same spatial scale need not display
this deficit in the selected direction. Conditioning on a
coarse observation of one coordinate can already reveal
finer information about another. We use different depths
for the entries, all sufficient to run the inverse action
for the same number of steps. Some depths have to be
increased to allow for changes of representative in $\N/H$.

Over a short time interval we compare two observations
obtained by changing the inverse flag. To isolate a single
simple root even in the presence of ties we use fluctuations
of the Cartan projection of an independent word. Our time
intervals have length of order the square root of the
total word length. We will average over many such intervals,
keeping the marginal law of the inverse flag exactly the
same throughout the comparison.

\section{Grids adapted to a word length}\label{ff:prices}
From here through the proof of Proposition~\ref{ff:remove},
$N$ denotes a large integer. Put $M=\lf{L\sqrt N}$ with
$L$ a large fixed constant. Consider the times
\[
 R=N,N+M,\ldots,\quad R+M\le 2N,\qquad T=R+M .
\]
An average over $R$ will always use the uniform measure on
this progression. We let $N$ tend to infinity for each
fixed $L$. Use $o_N(1)$ for an error tending to zero in
this limit and $o_L(1)$ for an error with
$\lim_{L\to\infty}\limsup_{N\to\infty}$ of its modulus zero.
All estimates meant to hold separately at the different
times will be uniform in those times.

\subsection{Depths on directed edges}
View entry $(a,b)$ as an edge from column $b$ to row $a$.
Write $(a,b)\in H$ when this position is allowed in $H$,
including the diagonal. Call the positions of $J$ visible.
For \emph{every} ordered pair of indices put
\begin{equation}\label{ff:directprice}
 q_{ab}=\max\big(\{0\}\cup
     \{w_{ps}:(p,s)\in J,\ (p,a),(b,s)\in H\}\big).
\end{equation}
Then $q_\beta\ge w_\beta$ on $J$, $q=0$ on $H$ and
extension by $H$ cannot increase $q$. This also gives
$q_{j,j+1}=B_j$ by \eqref{ff:response}. The use of upward
edges here will allow us to estimate all the Taylor
monomials in Section~\ref{ff:move} by the same rule.

For any $a,b,c$,
\begin{equation}\label{ff:qtriangle}
                             q_{ab}\le q_{ac}+q_{cb}.
\end{equation}
When $q_{ab}>0$ take a maximizing $(p,s)$ and split at
$c$. If $(p,c)\in H$ then $q_{cb}$ already bounds
$w_{ps}$, and similarly for $(c,s)\in H$. Otherwise
$q_{ac}$ bounds $\lambda_c-\lambda_p$ and $q_{cb}$
bounds $\lambda_s-\lambda_c$. This holds also when one
of the two differences is nonpositive.

Call $(a,b)$ marked when
\[
                  (a,i),(i+1,b)\in H,\qquad q_{ab}=B .
\]
Thus the chosen upward step $(i,i+1)$ is marked. On
$J$ the marked set is $S=\{\beta\in V_i:q_\beta=B\}$,
which contains $\alpha$. Put $Q=\max_{a,b}q_{ab}$.
Choose constants
\[
 C_0>10(1+Q),\qquad \Gamma=C_0/B,\qquad C>2C_0+\Gamma Q .
\]
For $\rho_R=R-\Gamma M$ assign the depths
\begin{equation}\label{ff:price}
 h_{ab}(R)=\rho_R q_{ab}+
 \begin{cases}
       0 & (a,b)\in H,\\
       C_0 M & (a,b)\text{ marked},\\
       C M & \text{otherwise}.
 \end{cases}
\end{equation}
In particular $h_\beta(R)\ge w_\beta R$ on $J$,
$h_\beta(R)=BR$ on $S$, and
$h_\beta(T)-h_\beta(R)=q_\beta M$. Use real depths,
absorbing roundings in bounded factors.
For large $N$ we have $\rho_R B\ge CM$ and
$\rho_R(B-q_{ab})\ge CM$ whenever $q_{ab}<B$, by
finiteness and $M=o(N)$.

\begin{lem}\label{ff:paths}
Depths are subadditive along directed paths. A path with
at least two steps outside $H$ has total depth at least
\begin{equation}\label{ff:slack}
                h_{ab}(R)+C_0 M\ge h_{ab}(T)+\tfrac12 C_0 M
\end{equation}
for endpoints $b,a$. A single marked step extended by
$H$ at either end either stays marked or has the same
margin over the depth of the endpoints.
\end{lem}
\begin{proof}
An $H$ extension does not increase depth. For an unmarked
nonfree step this follows from monotonicity of $q$. For
a marked step the extension is still an extension of
$(i,i+1)$. If its price is $B$ it stays marked, and
otherwise the estimate on $\rho_R(B-q_{ab})$ gives the
stated margin. Free steps, those in $H$, compose by
transitivity.

Two consecutive nonfree steps give the margin immediately
by \eqref{ff:qtriangle} if either is unmarked. If both are
marked the endpoints are an $H$ extension of $(i,i+1)$
and therefore have price at most $B$. Their depth is at
most $\rho_R B+CM$, whereas the two steps cost
$2(\rho_R B+C_0 M)$. This proves the claim for two
steps. For a longer path with two nonfree steps take
the first one and the remainder, ignoring any initial
free steps. If the remainder has nonfree endpoints apply
the two-step bound and subadditivity. If its endpoints
are free, the first depth already bounds the endpoint
depth and the remainder costs at least $C_0M$ since
it includes a nonfree step.
\end{proof}

\subsection{Centres and multiplicities}
Use $\pi_J(x)=x_J$ for the section in \eqref{ff:factor}.
In matrix expressions section representatives include the
unit diagonal. In vector expressions we keep only their
$J$ entries. We truncate when an entry of $x_J$ exceeds
$N^{K}$ in modulus, with one common overflow symbol at all
times. Here and below a polynomial bound means $N^{O(1)}$.
Take $K$ large enough that overflow has probability
$O(N^{-10})$, by Section~\ref{ff:conf}. The constant in that
probability may depend on a fixed density bound relative
to the stationary law. We may likewise impose polynomial
bounds on $x,x^{-1}$ and on their first $2N$ shifts,
at total cost $O(N^{-10})$.

Define the discrete record $G_R^*$ of $B_J$ by a centre
$c$ in the section. Its entry at $\beta$ is a multiple of
$2^{-h_\beta(R)}$, chosen so that in
\begin{equation}\label{ff:local}
                  x=c b u,\quad b=\pi_J(c^{-1}x),\quad u\in H
\end{equation}
we have $0\le b_\beta<2^{-h_\beta(R)}$ for all $\beta\in J$.
This convention gives a unique measurable choice. Apply
the factorization to $x_J$ in place of $x$, in increasing
order of $a-b$ for entries $(a,b)$. At a visible position
the remaining entry is the sum of the centre entry and
the local entry. At any other position it determines
the $H$ entry. All centres and resulting factors for
$x_J$ are polynomially bounded by triangular recursion.
Define $G_T^*$ likewise. We use the local rectangular record
\[
 X=\left(\left\lfloor 2^{h_\beta(T)}b_\beta\right\rfloor
                                  \right)_{\beta\in J},
              \qquad P_0=X|_{J'}.
\]
These also use the overflow symbol. We distinguish these
grids from the word product $G_n$ in the introduction.

\begin{lem}\label{ff:grids}
Given $G_T^*$ there are at most polynomially many choices
of $G_R^*$. Given $G_R^*$ the records $G_T^*,X$ determine
one another up to polynomial multiplicity. In particular
there are at most $2^{(\sum_J q_\beta)M+O(\log N)}$
fine records per coarse record, and given $P_0$ as well
at most $2^{BM+O(\log N)}$.
\end{lem}
\begin{proof}
Call a polynomially bounded lower unitriangular matrix
small at time $R$ if its visible entries are bounded by
polynomial multiples of $2^{-h_\beta(R)}$. Equivalently
its section has these bounds. Indeed the recursions, the
product and the inverse consist of lower triangular paths,
so the bounds are preserved under multiplication and
inversion a bounded number of times. The same assertions
hold at $T$. Right multiplication by a polynomially bounded
element of $H$ is permitted throughout.

Throughout this grid count we use the section $x_J$
as the representative in \eqref{ff:local}. Its corresponding
$H$ factor is polynomially bounded without any assumption
on the hidden entries of the original sample.
Given a centre or any polynomially bounded anchor $c_0$,
the centres $c$ for which $c_0^{-1}c$ is small have only
polynomially many possibilities. In increasing order of
index difference, each visible centre entry is specified
within polynomially many mesh steps by the preceding ones.
If every allowed error is multiplied by $D_0\ge1$ the
count increases at most by a factor $O(D_0^{|J|})$ in
this argument. A fine cell has all pairwise relative
matrices small at $T$, hence also at $R$, so the first
assertion follows.

Within a coarse cell consider two local section matrices
$b_1,b_2$. On $J$ the entries of $b_1^{-1}b_2$ differ
from those of $b_2-b_1$ by terms containing at least two
visible factors. These errors are smaller than the fine
mesh by \eqref{ff:slack} and its path consequence. Thus relative
smallness at $T$ is equivalent to the ordinary entry bounds
on $b_2-b_1$ at $T$, up to polynomial factors. Removing
the two $H$ factors does not affect relative smallness.
This proves both multiplicity statements by the centre
count and ordinary grid counting. The cardinality bounds
follow since $h_\beta(T)-h_\beta(R)=q_\beta M$.
\end{proof}

Returning to actual representatives, impose the polynomial
bounds on the full sample as stated above. With $G_R^*,P_0$ fixed we have the same fine relative
bounds for entries in $J'$. Indeed the only omitted entry
$\alpha$ cannot reach another visible position by $H$
edges alone. The terms with two visible factors are still
controlled by \eqref{ff:slack}. These arguments apply with
$2^{\epsilon M}$ times polynomial losses on the coarse
bounds for any sufficiently small $\epsilon>0$.
In fact each product has bounded length, and the strict
margin absorbs the extra factors. Multiplication on the
left by an invertible lower triangular change of frame
as in \eqref{ff:Lact}, with polynomial norm and inverse,
preserves relative smallness in both directions by diagonal
conjugation.

\section{Conditional information in a short interval}\label{ff:window}
Let $\rho$ denote the stationary law of $\xi$. In this
section the initial inverse flag may have any law $\rho_N$
with density at most $K_L$ relative to $\rho$, independent
of the forward sequence. The bound is fixed for each $L$,
however large, and the law is the same at all times $R$
in the average. All entropies in this section are under
this law. The numbers $s_E$ always refer to the original
stationary law. Write $W_r$ for the first $r$ letters and
$Z_R$ for letters $R+1$ through $T$.

\begin{prop}\label{ff:windowbound}
For the records in Section~\ref{ff:prices},
\[
 \frac1M\,\E_R H(X\mid \xi,G_R^*,P_0)
                   \le s_J-s_{J'}+o_L(1).
\]
For any fixed $D_0>0$ we also have, separately at each $R$,
\begin{equation}\label{ff:short}
             I(X;[F]_{D_0 M}\mid\xi,G_R^*)=o_N(M).
\end{equation}
\end{prop}

\subsection{Recovering observations when a prefix is known}
Let $\Lambda_r$ be the diagonal in \eqref{ff:Lact} for $W_r$
at the initial inverse flag. For $r\le2N$ we have
\begin{equation}\label{ff:fluctuation}
 \E\max_j\big|\log|(\Lambda_r)_{jj}|-r\lambda_j\big|
                       \le C\sqrt N
\end{equation}
with $C$ independent of $L$. In fact the sum of the first
$j$ log diagonal moduli is the log stretch in the $j$th
exterior power of the transpose product on the exterior
line of the initial $j$ rows. That line is independent of
the word even under the tilt. Apply Lemma~\ref{ff:centre}
and take successive differences.

For $E=J$ take $\mathcal R=G_T^*$, and for $E=J'$ take
$\mathcal R=(G_R^*,P_0)$. We claim
\begin{align}
 I(Z_R;B_E\mid \xi,W_R)&=M s_E+o_N(M),\label{ff:wordshort}\\
 I(Z_R;\mathcal R\mid \xi,W_R)&\ge M s_E-o_L(M).
                                                \label{ff:wordread}
\end{align}
For \eqref{ff:wordshort}, given $\xi,W_r$ the observation
can be transferred invertibly to the current reference
$\xi_r$. The one-step information is the expectation
of a function of $\xi_r$, obtained using the fresh
continuation. This function lies between zero and $\Fur$,
by data processing from the fresh full flag for each
fixed reference where defined. Its stationary mean is
$s_E$. Its average at times $R,\ldots,T-1$ converges to
that mean in $L^1$ under the stationary law by ergodicity
and stationarity, uniformly in the starting time. It
therefore does so under the given laws for each fixed
$L$. The chain rule proves \eqref{ff:wordshort}. The same
argument applies if for each individual step we keep
just a fixed finite partition of its letter and a fixed
finite partition of the current observation.

Fix $0<\zeta<1$ and use $R\le r\le T-\zeta M$. Given
$\xi,W_r,\mathcal R$, any two compatible samples within
the polynomial bounds of Section~\ref{ff:prices} have initial
relative matrix entries at $\beta\in E$ bounded by
$N^{O(1)}2^{-h_\beta(T)}$. In the shifted relative matrix
this bound is multiplied by
$|(\Lambda_r)_{bb}/(\Lambda_r)_{aa}|$ for $\beta=(a,b)$.
By \eqref{ff:fluctuation}, except with probability at most
$C'/(\zeta L)+o_N(1)$ the resulting entries are
$O(2^{-c\zeta M})$ for some $c>0$. Indeed
$h_\beta(T)\ge w_\beta T$ and all $w_\beta>0$. Here and
below such a probability bound is needed at each time,
without taking a union over the interval. Factoring out
$H_E$ and multiplying by a polynomially bounded shifted
representative now shows that the two shifted $B_E$
coordinates differ by $o_N(1)$. In the factorization every
path to a visible entry must use at least one such entry.

Fix a finite partition of the letter and a finite
continuity partition of the observation coordinates
under the stationary law, for example a large box
subdivided by suitable coordinate cuts with one outside
cell. Denote the resulting variables at time $r$ by
$D_r,U_r$ respectively, with $U_r$ recording the shifted
$B_E$. The cell $U_r$ is predictable from
$\xi,W_r,\mathcal R$ with error at most
$C'/(\zeta L)+o_N(1)$. One can sample a second compatible
copy conditionally and apply the preceding comparison,
discarding points close to the boundary. For fixed
partitions and $L$ the boundary cost is $o_N(1)$ by
domination. If the error is $p$ and the observation
partition has $m_0$ cells, the chain rule gives
\begin{align*}
 I(\omega_{r+1};\mathcal R\mid \xi,W_r)
  &\ge I(D_r;\mathcal R\mid\xi,W_r)\\
  &\ge I(D_r;U_r\mid\xi,W_r)-h_2(p)-p\log m_0 ,
\end{align*}
where $h_2$ is binary entropy. Indeed reveal the error
bit and pay the cell count on failure. A randomized
predictor may use a fresh independent seed.

By increasing finite partitions on both sides, the
stationary mean of the last information term can be
made arbitrarily close to $s_E$, by monotone convergence
of relative entropy on generating fields. Fix the
partitions before choosing $L$ and $N$. Sum the preceding
bound by the chain rule, ignoring the nonnegative terms
from the final $\zeta M+O(1)$ steps. Apply the mean
convergence above, take $N$ large for fixed $L$, then
$L$ large, and make the partition loss and $\zeta$
arbitrarily small. This proves \eqref{ff:wordread}. In
particular no multiple of $K_L$ occurs in the term
$C'/(\zeta L)$, and the entropy of an entire letter has
not been used.

The same proof with $G_R^*$ and $r\le(1-\zeta)R$ gives
\begin{equation}\label{ff:unread}
             D_R:=I(W_R;B_J\mid \xi,G_R^*)=o_N(N).
\end{equation}
Indeed now the probability bound is $o_N(1)$ for each
fixed $\zeta,L$, and we let $\zeta$ tend to zero. For any
fixed $D_1$ this reasoning over the first $k=\lf{D_1M}$
letters gives the stronger short-prefix estimate
$I(W_k;B_J\mid\xi,G_R^*)=o_N(M)$. Here the remaining
depth is of order $N$ throughout. The leading singular
flag of $W_k$ predicts $F$ at error $o(2^{-D_0M})$ in
probability for $D_1$ sufficiently large, by the positive
gaps and the projection volume bound on the independent
tail. Hence $H([F]_{D_0M}\mid W_k)=o_N(M)$ by bounded
grid multiplicity on success and compact grid size on
failure. Since $X$ is determined by $B_J$, this proves
\eqref{ff:short}.

\subsection{Telescoping the unread past}
By the chain rule, since both grids are functions of $B_J$,
\begin{align*}
 I(W_R;G_T^*\mid\xi,G_R^*)
 &= D_R-I(W_R;B_J\mid \xi,G_R^*,G_T^*)\\
 &\le D_R-D_T+ I(Z_R;B_J\mid\xi,W_R,G_T^*)+O(\log N).
\end{align*}
The last error is $H(G_R^*\mid G_T^*)$ from
Lemma~\ref{ff:grids}. The remaining information term involving
$Z_R$ is $o_L(M)$ by \eqref{ff:wordshort} and \eqref{ff:wordread}
for $J$. Average over the progression, using
$D_N=o_N(N)$ from \eqref{ff:unread} and nonnegativity at
the final endpoint. Since the number of times is
$\asymp N/M$, Lemma~\ref{ff:grids} gives
\begin{equation}\label{ff:pastcost}
             \E_R I(W_R;X\mid\xi,G_R^*)=o_L(M).
\end{equation}
Keeping the same law of $\xi$ is essential for this
cancellation.

\subsection{The remaining coordinate}
Given the entire word $W_T$ we claim
\begin{equation}\label{ff:tailcost}
                H(X\mid \xi,G_R^*,P_0,W_T)=o_L(M).
\end{equation}
Compare two compatible samples satisfying the polynomial
bounds, using subscripts $1,2$ in \eqref{ff:local}. At
$\alpha$ the relative matrix $x_1^{-1}x_2$ has entry of
modulus at most $N^{O(1)}2^{-BT+\zeta M}$ outside a set
of word and reference pairs of probability
$O(1/(\zeta L))+o_N(1)$. This follows by applying the
forward action to the relative matrix at the tail, with
\eqref{ff:fluctuation} at $r=T$. On the other hand
\[
                  x_1^{-1}x_2=u_1^{-1}b_1^{-1}b_2u_2 .
\]
The term with no visible factors in this product is zero
at $\alpha$. The direct term is
$(b_2)_\alpha-(b_1)_\alpha$. Every other term with just
one visible factor uses a fine difference at a position
$\beta\ne\alpha$ extending by $H$ to $\alpha$. Thus
$q_\beta\ge B$ and $P_0$ bounds this difference by
$2^{-BT}$. All terms with two or more visible factors
are smaller by the path bound following \eqref{ff:slack}.
Consequently the remaining fine index has at most
$2^{\zeta M+O(\log N)}$ possibilities on success. Reveal
the good event and pay $BM+O(\log N)$ on failure by
Lemma~\ref{ff:grids}. This proves \eqref{ff:tailcost} by taking
$\zeta$ arbitrarily small.

Finally split $H(X\mid\xi,G_R^*,P_0)$ into information
about $W_R$, information about $Z_R$ given $W_R$, and
the remainder \eqref{ff:tailcost}. The first term is bounded
by that in \eqref{ff:pastcost} since $P_0$ is a function of
$X$. For the second term use
\begin{align*}
 I(Z_R;X\mid \xi,W_R,G_R^*,P_0)
 &\le I(Z_R;B_J\mid \xi,W_R)\\
 &\qquad{}-I(Z_R;G_R^*,P_0\mid \xi,W_R)\\
 &\le M(s_J-s_{J'})+o_L(M)
\end{align*}
by \eqref{ff:wordshort} for $J$ and \eqref{ff:wordread} for
$J'$. This last argument uses only that $G_R^*,P_0$
are functions of $B_J$. They may well contain additional
information beyond the $J'$ observation. This finishes
the proof of Proposition~\ref{ff:windowbound}.

\division{threshold}{Where the information is spent}{Where the information is spent}
We test for a gain in one coordinate. If an ordinary
partial flag had less information than its price and less
than the complete flag, varying the resolution of one
block would force the gain that our estimates exclude.
This is the step that fixes the order in which the
coordinates are filled.

\section{Separating a simple root}\label{ff:probe}
Use a word independent of the sequence defining $F$.
We want to change $\xi$ to a second flag $\xi'$ having
the same law, with a prescribed relative position. Fix
$0<\epsilon<1$ small and $C_*>10C$.
The constants will be fixed before $L$. Their purpose is
to separate roots even when several $a_j/B_j$ coincide.

\subsection{A common conditioning event}
Let $A$ be a product of $n_R$ independent normalized positive
return blocks, where $n_R$ is the nearest integer to
$BR/(a_i \ell)$ and $\ell$ is the mean return length.
Use the convention that the first $n_N$ blocks form the
rightmost product $A_0$ and additional blocks are multiplied
on the left. Write
\[
             g_j(A)=\log(\sigma_j(A)/\sigma_{j+1}(A)).
\]
Take independent stationary inverse flags $\eta_0,\eta$
also independent of $A,F$ and set
\[
             \xi=A^{-1}\eta_0,\qquad \xi'=A^{-1}\eta .
\]

\begin{lem}\label{ff:tilt}
There is an event depending only on $A_0$ of probability
bounded away from zero for fixed $\epsilon,C_*,L$ as
$N\to\infty$, such that under conditioning on this event
the following assertions hold.
\begin{enumerate}
\item Both flags have the same marginal $\rho_N$ at every
$R$, with density bounded by a constant $K_L$ relative
to $\rho$.
\item At each $R$, except for probability $o_L(1)$,
\begin{equation}\label{ff:gaps}
        0\le g_i(A)-BR\le\epsilon M,\qquad
        g_j(A)\ge B_j R+C_* M\quad(j\ne i).
\end{equation}
Moreover all $g_j(A)\ge c N$ for some fixed $c>0$ off
probability $o_N(1)$.
\end{enumerate}
\end{lem}
\begin{proof}
By the central limit theorem for the Cartan projection
\cite[Theorem~4.16]{BQ}, the vector of the simple gaps of
$A_0$ centred at $n_N\ell(a_j)_j$ and divided by $\sqrt{n_N}$
has a nondegenerate Gaussian limit. Indeed the normalized
return walk is Zariski dense on the connected semisimple
group $\SL_d(\R)$ with finite second moment, and these
simple differences give coordinates on the trace-zero
Cartan space. A change to base two just rescales it.
Require the centred $i$th gap to lie in
$(\epsilon M/3,2\epsilon M/3)$ and all other centred gaps
in $(2C_*M,3C_*M)$. This has the required positive limiting
probability since $M/\sqrt{n_N}$ has a positive finite
limit for fixed $L$. With $A=U A_0$ the factor $U$ remains
independent. Each of $U^{-1}\eta_0,U^{-1}\eta$ has
stationary marginal and is independent of $A_0$. This
gives the common law and domination by the reciprocal
event probability.

For each exterior degree, the log norm of $U A_0$ in that
power minus that of $A_0$ lies between the log of the
stretch by $U$ on the top left exterior direction of $A_0$
and the log operator norm for $U$. Both extremes differ
from their common drift over the additional blocks by
$O(\sqrt N)$ in mean absolute deviation, uniformly in
$A_0$. This follows for the prescribed unit exterior
line and for the operator norm from Lemma~\ref{ff:centre}. The independence from the conditioning
event is important for this bound.

Taking differences gives the same mean deviation estimate
for the gap increments around $(n_R-n_N)\ell a_j$.
By choice of $i$, $n_R\ell a_j\ge B_j R-O(1)$ with equality
up to $O(1)$ for $j=i$. Markov's inequality gives
\eqref{ff:gaps} with the stated loss. Positivity of each
$a_j$ gives the last assertion.
\end{proof}

\subsection{Fourier decay for the changed frame}
In what follows work under the law of Lemma~\ref{ff:tilt}.
Write $R_0=(A,\eta_0)$. Use the frames of $\xi$ and
$\eta_0$ at input and output, so $A$ has matrix $K\Sigma$
as in \eqref{ff:R}. We can assume $\|K\|+\|K^{-1}\|$ bounded
by a large constant at arbitrarily small fixed probability
cost, uniformly for each $A$, since $\eta_0$ remains
stationary and independent. Express the rows of $\eta$
in the output frame as a matrix $E$ and factor
\begin{equation}\label{ff:frames}
    E K=L_0 Z,\qquad E K\Sigma=L_0\Sigma\widehat Z,\qquad
                       \widehat Z=\Sigma^{-1}Z\Sigma ,
\end{equation}
with $L_0$ lower triangular and $Z$ upper unitriangular.
All assertions about $Z$ are independent of the signs of
the rows of $E$. Choose a smooth $0\le\chi_{R_0}\le1$
on $\eta$ with integral against $\rho$ arbitrarily close
to one, supported where all leading minors of $EK$ are
bounded away from zero. Use fixed smooth cutoffs on their
squares. The integral bound is uniform by the projection
estimate on the row planes and the lower bounds on the
volumes of the initial columns of $K$. All necessary
derivatives are bounded on a slightly larger chart.

On this support the rows of $\widehat Z$ are adapted to
$\xi'$, that is, their initial spans are the prescribed
ones. The entries above the diagonal satisfy
\begin{equation}\label{ff:upbound}
            |\widehat Z_{rs}|\le C 2^{-\sum_{j=r}^{s-1} g_j(A)}
                                                 \quad(r<s).
\end{equation}
Passing from these rows to the orthonormal ones for $\xi'$
is a lower triangular change of bounded norm and inverse,
since $\widehat Z$ is close to the identity under the gap
bounds. Its effect on configurations is given by
\eqref{ff:Lact}.

\begin{lem}\label{ff:fourier}
There is $\theta>0$, independent of the fixed cutoff
parameters, such that
\[
 \left|\int e^{2\pi\mathrm i t Z_{i,i+1}}
                  \chi_{R_0}(\eta)\,d\rho(\eta)\right|
                             \le C(1+|t|)^{-\theta}.
\]
Here $C$ can depend on those parameters but is uniform
in the retained reference data.
\end{lem}
\begin{proof}
Use Li's Fourier theorem \cite[Theorem~1.7 and
Definition~4.1]{Li} for the transpose of the normalized
positive returns. This law on the split group $\SL_d$
is Zariski dense with finite exponential moment. The
corresponding row flag is stationary. In the changed
coordinates the phase $Z_{i,i+1}$ depends only on the
$i$th row space. It is the entry at column $i+1$ of the
unique row in that space projecting to the last standard
vector in the first $i$ columns. It is thus Lipschitz in
the exterior plane distance on the larger chart.
The simple tangent varying that plane with its neighbours
fixed is addition of a multiple of row $i+1$ to row $i$
of $Z$. The derivative with respect to that multiple is one.
The change of frame takes the simple tangent line
isomorphically to the same type of line with uniform
bounds by compactness. Thus the modulus of the simple
derivative is bounded above and away from zero and the
derivative is locally Lipschitz in a smooth sign convention.
All other simple derivatives vanish. These are the weighted
Lipschitz and derivative requirements of that definition.
Extend the phase smoothly without changing it on a
neighbourhood of the cutoff support. The amplitude has
uniform Lipschitz norm. Li's theorem applies with frequency
$2\pi |t|$, taking either sign of the phase. Its power
exponent is independent of the fixed bounds, which only
affect the starting frequency.
\end{proof}

\section{Displacement in the local grids}\label{ff:move}
Use \eqref{ff:local} for the old frame. The following
calculation is deterministic on the polynomial ranges,
the gap and frame bounds and the fresh cutoff. All terms
will be controlled uniformly on them. Recenter the new
observation by factoring
\begin{equation}\label{ff:recenter}
           \widehat Z c=c' D U,\qquad
           y=\pi_J(\low(U b u)),
\end{equation}
where $c'\in\N$, $D$ is diagonal and $U$ upper unitriangular.
The new observation in the orthonormal frame of $\xi'$
is obtained from $y$ by a known lower triangular change
\eqref{ff:Lact}. It depends only on the old centre, $R_0$
and $\eta$, and has polynomial norm and inverse. Indeed
the output before orthonormalization is the action of
$c'D$ on $yH$.

The entries of $c'$ and its inverse are polynomially
bounded, and $D-I=O(2^{-c_1N})$ for some $c_1>0$.
Furthermore
\begin{equation}\label{ff:ures}
        U_{rs}=\widehat Z_{rs}
          + O\left(2^{-c_1N-\sum_{j=r}^{s-1}g_j(A)}\right)
                                                \quad (r<s).
\end{equation}
In fact all pivots are exponentially close to one by
\eqref{ff:upbound}, the polynomial bound on $c$ and the
leading minor formulas. At $(r,s)$ the initial product
differs from $\widehat Z_{rs}$ by terms with a column
index larger than $s$ in $\widehat Z$. Elimination
subtracts terms from earlier rows, which also incur at
least one additional gap by induction in $r$.
Decreasing $c_1$ absorbs all polynomial factors.

\begin{lem}\label{ff:displace}
For all sufficiently small fixed $\epsilon$ and large
$N$, the recentered observation satisfies, for $\beta\in J$,
\begin{equation}\label{ff:expansion}
 2^{h_\beta(R)}y_\beta
   = 2^{h_\beta(R)}b_\beta+
      \ind_{\beta\in S}2^{BR-g_i(A)}Z_{i,i+1}D_i(u)_\beta
        +O(2^{-(q_\beta+1)M}).
\end{equation}
\end{lem}
\begin{proof}
Expand the expression for $y$ in the strict upper entries
of $U$ about $U=I$. All Taylor coefficients are polynomials
in $b,u$, since the leading minors there are one and the
section is polynomial. The remainder beyond a fixed
sufficiently high degree is $O(2^{-(2Q+1)N})$. Indeed
the upper entries are $O(2^{-c_1N})$ after decreasing
$c_1$, and derivatives up to any fixed order on the segment
have polynomial bounds by the same minor formulas.
The necessary degree bound can be fixed independently
of $L,\epsilon$ by using a fixed positive lower bound
for $g_j(A)/N$ from Lemma~\ref{ff:tilt}.

The term of degree zero is exactly $b$. For the other
monomials we give a path argument. A lower entry of $u$
is an edge in $H$ of cost zero and an entry $b_\gamma$
is an edge in $J$ of cost $h_\gamma(R)$. An upper entry
$U_{rs}$ gives consecutive upward edges $j+1\to j$ of
cost $g_j(A)$ from $s$ down to $r$ in index. A monomial
is bounded by a polynomial times two to the negative
total cost. For $y_{ab}$ the edges can be arranged as a
path from $b$ to $a$ and some cycles. To see this,
conjugate all three matrices by the same positive diagonal
matrix. Both lower factorization and $\pi_J$ respect
conjugation. Each monomial therefore has character $t_a/t_b$.
Its directed edges have precisely the corresponding
imbalance. Follow a path from $b$ to $a$ and decompose
the remaining balanced graph into cycles. Each nonempty
cycle costs at least a fixed positive multiple of $N$.

Each edge costs at least its depth in \eqref{ff:price}.
For an upward edge $j+1\to j$ this follows from
$q_{j,j+1}=B_j$ and \eqref{ff:gaps}, with at least $C_0M$
extra when $j\ne i$. In particular the chosen gap is
restricted on one side of $BR$. By Lemma~\ref{ff:paths}
the path itself pays at least $h_{ab}(R)$, and if it has
two nonfree steps it also pays an extra $C_0M$. A cycle,
if present, gives at least that much extra as well.

Since the monomial contains an upward step, the only
remaining case is precisely one step $i+1\to i$, free
extensions and no cycles. This marked step gives the
same margin unless the result is itself marked.
Thus only positions in $S$ can contribute at leading
order. The terms linear in $U_{i,i+1}$ with no $b$ entries are
exactly $U_{i,i+1}D_i(u)$ by \eqref{ff:response} at the
identity section. For an output position in $S$ this
accounts for the whole coefficient of that type. Finally
\eqref{ff:ures} permits replacing the entry by
$2^{-g_i(A)}Z_{i,i+1}$. All discarded contributions are
within the error in \eqref{ff:expansion}, using the strict
margins to absorb polynomial factors.
\end{proof}

\section{Gain in the selected coordinate}\label{ff:gain}
We now prove Proposition~\ref{ff:remove}. All probabilities
are under Lemma~\ref{ff:tilt}. The side information is
\[
                 \cS=(R,R_0,G_R^*),
\]
including the time chosen uniformly on the progression.
A prime on a grid denotes use of the new inverse frame
$\xi'$ with the \emph{same} forward flag. Define the
normalized conditional surprises
\begin{align*}
 A_1^*&=-M^{-1}\log p(X\mid\cS),\qquad
 A_0^*=-M^{-1}\log p(P_0\mid\cS),\\
 A_2^*&=-M^{-1}\log p((G_T^*)'\mid R,\xi',(G_R^*)').
\end{align*}
In particular $A_2^*$ is computed without the old grids.
By Lemma~\ref{ff:grids}, the common marginal law and
Proposition~\ref{ff:windowbound},
\begin{align}
 \E A_2^*&=\E A_1^*+o_N(1),\label{ff:equalmean}\\
 \E(A_1^*-A_0^*)&\le s_J-s_{J'}+o_L(1).
                                                     \label{ff:gapmean}
\end{align}
Indeed $R_0$ beyond $\xi$ gives no information about the
independent forward sequence. The first error is at most
$O(\log N/M)$ from grid multiplicities. We have
$A_1^*\ge A_0^*$ and $A_1^*-A_0^*\le B+o_N(1)$ outside
probability $o_N(1)$ by the tail of surprise given $P_0$.
Each surprise is bounded by $1+\sum_J q_\beta$ outside
a set of probability and first moment $o_N(1)$ by the
same argument.

Set
\[
   V_\beta=2^{h_\beta(R)} b_\beta,\qquad
   Y=(D_i(u)_\beta)_{\beta\in S},\qquad
   \Delta_\beta=2^{-q_\beta M}.
\]
Write $\iota$ for the coordinate inclusion from $S$ into
$J$ and $\Delta$ for the rectangular mesh with these
widths. The record $X$ is the $\Delta$ grid of $V$.
Write $a=2^{BR-g_i(A)}$, so $2^{-\epsilon M}\le a\le
2^{\epsilon M}$ on \eqref{ff:gaps}. The sum tested below is
\begin{equation}\label{ff:testsum}
                   V+a Z_{i,i+1}\iota Y .
\end{equation}

\subsection{Three estimates for the records}
We state precisely the probability losses. The matrix
bounds on $R_0$ and the cutoff on $\eta$ can be chosen
with arbitrarily small fixed loss. We realize the latter
by requiring an independent uniform variable in $[0,1]$
to be at most $\chi_{R_0}(\eta)$. We also require the gaps
of Lemma~\ref{ff:tilt}, losing $o_L(1)$. The remaining
restrictions below have loss $o_N(1)$ for each fixed $L$.

\paragraph{Lists for the new surprise.}
For every $v\ge0$, given $\cS,\eta$, on the indicated
restrictions the event $A_2^*\le v$ places \eqref{ff:testsum}
in a list of at most
\begin{equation}\label{ff:listlen}
                     2^{(v+C_2\epsilon)M+O(\log N)}
\end{equation}
mesh rectangles, where $C_2$ is independent of the fixed
cutoff parameters. We may omit overflows in both frames.
Indeed \eqref{ff:expansion} places $y$ in the box around the
identity with visible bounds
$N^{O(1)}2^{\epsilon M-h_\beta(R)}$. The known change
of frame after \eqref{ff:recenter} and the centre count
in Lemma~\ref{ff:grids} allow at most
$2^{C_2\epsilon M+O(\log N)}$ possible new coarse grids.
For each, the conditional mass threshold allows at most
$2^{vM}$ new fine grids. Two points giving one new fine
grid have recentered relative matrix small at $T$.
Their ordinary $y$ entries thus differ within polynomial
multiples of the fine widths, by the proof of
Lemma~\ref{ff:grids} with the enlarged coarse bounds.
Now \eqref{ff:expansion} proves \eqref{ff:listlen}. Equivalently
one can enumerate the new centres of the indicated masses
and map them back by the known lower triangular change,
allowing polynomially many neighbours. All lists can be
taken measurably.

\paragraph{A common tube bound.}
For any fixed $\tau>0$, after a deletion of probability
$o_N(1)$ the unnormalized conditional law $\gamma_Y$
of $Y$ given $\cS$ on the remaining samples satisfies
\begin{equation}\label{ff:Ytube}
       \sup_{\|e\|=1,z\in\R}
       \gamma_Y\{y:|\ip e y-z|\le 2^{-\tau M/3}\}
                                     \le 2^{-\kappa_\tau M}
\end{equation}
for some $\kappa_\tau>0$ independent of
$\epsilon,L$ and the cutoff bounds. We have written
$\ip e y$ for the Euclidean inner product. To see this,
first condition further on $B_J$. The $u$ of \eqref{ff:local}
is a left translate in $H$ of the variable in
Lemma~\ref{ff:tube}, by $b^{-1}c^{-1}x_J$ known with that
conditioning. We may impose polynomial bounds on this
translation and its inverse. Before translation the
nonconstant coefficient norm of $\ip{e}{D_i(\cdot)|_S}$
is bounded below uniformly by linear independence with
the constant. Translation is affine on the free entries
with polynomially bounded inverse. On polynomials of
bounded degree modulo constants its inverse also has
polynomial norm. Thus the new nonconstant coefficient
norm is at least $N^{-O(1)}$. Use Lemma~\ref{ff:tube} at
$n=M$ with exponent $\tau/4$, then average over $B_J$.
The conditional law given $\xi,B_J$ is unchanged by the
tilt and by $R_0$. Domination for fixed $L$ preserves
the vanishing deletion probability.

\paragraph{Information before deletion.}
Record $Y$ at mesh $2^{-(Q+3)M}$ with a polynomial
cutoff and include one retention bit for \eqref{ff:Ytube}
and the old chart bounds. This bit uses only the original
sample and reference data. In particular it does not use
$\eta$, the fresh cutoff or any new chart bound. Overflows
in the new frame are excluded only from the event tested
in the original experiment. Denote the discrete record by
$Y^*$. Using the laws before any deletions we have
\begin{equation}\label{ff:decouple}
                      I(X;Y^*\mid\cS)=o_N(M).
\end{equation}
Indeed given $\cS$ and $[F]_{(Q+4)M}$, the retained
values of $Y$ lie in a bounded number of these cells.
The required Lipschitz bounds are polynomial by the
projection volume estimates and \eqref{ff:local}, with
the centre fixed. The bits for cutoff and retention cost
only a constant. The record on a failed chart bound can
be set to a dummy symbol. Apply \eqref{ff:short} with
$D_0=Q+4$, using again that $R_0$ beyond $\xi$ gives
no additional information. This proves \eqref{ff:decouple}.
The tube deletion may be applied to the $Y$ side alone,
without any normalization.

\subsection{Fourier estimate}
Fix $0<\tau<B$ and require $\epsilon<\tau/6$. Given the
retained side data, let $\gamma_V$ be the conditional
law of $V$ restricted to $A_1^*\ge r$, $A_0^*\ge s$ and
no overflow, without renormalization. Thus each mesh
rectangle has mass at most $2^{-rM}$ and each rectangle
of the marginal dropping $\alpha$ has mass at most
$2^{-sM}$. For the independent comparison let
\[
     \omega_\eta=\gamma_V*(a Z_{i,i+1}\iota)_*\gamma_Y .
\]
There exists $c_\tau>0$ independent of $\epsilon,L$ and
the fixed cutoff parameters such that for sufficiently
large $N$,
\begin{equation}\label{ff:energy}
 \int\sum_D\omega_\eta(D)^2\,\chi_{R_0}(\eta)\,d\rho(\eta)
       \le C\big(2^{-(r+c_\tau)M}+2^{-(s+B-\tau)M}\big).
\end{equation}
The sum is over the $\Delta$ rectangles.

For the proof use radian Fourier transforms. Let
$t_\beta=\Delta_\beta^{-1}(U_\beta-U'_\beta)$ with all
$U_\beta,U'_\beta$ independent uniform variables on $[0,1]$.
The transform of their unscaled difference is
\[
     k(z)=\left|\int_0^1 e^{\mathrm i z x}\,dx\right|^2,
       \qquad 0\le k(z)\le\min(1,4/z^2),\qquad
                          k(z)\ge1/2\quad(|z|\le1).
\]
Expand the Fourier square on two copies of the convolution.
The product of these kernels on the coordinate differences
in mesh units is nonnegative and at least $2^{-|J|}$
on a common rectangle. Thus the left side of \eqref{ff:energy}
is at most
\begin{equation}\label{ff:energyprod}
 2^{|J|}\E_t\left[
   |\widehat{\gamma_V}(t)|^2
        \int|\widehat{\gamma_Y}(a Z_{i,i+1}t|_S)|^2
                           \chi_{R_0}\,d\rho\right].
\end{equation}
Here $t|_S$ is the subvector on $S$. The full average of
$|\widehat{\gamma_V}(t)|^2$ is at most $C_d 2^{-rM}$.
Averaging over just the coordinates other than $\alpha$
gives at most $C_d 2^{-sM}$ uniformly in $t_\alpha$.
Indeed in either expansion fix one point and sum over the
mesh rectangles of the relevant marginal. At relative
cell index $l$ in each averaged coordinate the kernel is
at most $C/(1+l^2)$. These bounds multiply and are summable,
and the unaveraged phase has modulus one. This includes an
empty marginal with its one cell.

The range $|t_\alpha|\le2^{\tau M}$ has probability at
most $2^{1-(B-\tau)M}$ by the bounded density of the
unscaled difference. The second marginal estimate handles
this range. Otherwise $\|t|_S\|\ge2^{\tau M}$ since
$\alpha\in S$. Expand the inner square in \eqref{ff:energyprod}
and fix the second $Y$ sample. By \eqref{ff:Ytube}, except
on mass at most $2^{-\kappa_\tau M}$,
\[
           |a\ip{t|_S}{Y_1-Y_2}|\ge 2^{\tau M/2}.
\]
Apply Lemma~\ref{ff:fourier} to the fresh flag, dividing
the frequency by $2\pi$. The inner integral is at most
$2^{-\kappa_\tau M}+C 2^{-\theta\tau M/2}$. The full
average estimate now proves \eqref{ff:energy}, for example
with $c_\tau=\min(\kappa_\tau,\theta\tau/2)/2$.

\subsection{Transfer to the original records}
Given $\cS$, replace the two records $X,Y^*$ by independent
samples of their conditional marginals. Keep the fresh
flag and the independent uniform variable for the cutoff.
The relative entropy in bits of the original law with
respect to this comparison is $o_N(M)$ by \eqref{ff:decouple}.
If
\begin{equation}\label{ff:thresholdlist}
           v+C_2\epsilon<\min(r+c_\tau,s+B-\tau)
\end{equation}
with a fixed positive gap, the event $A_1^*\ge r$,
$A_0^*\ge s$, $A_2^*\le v$ on the indicated restrictions
has original probability $o_N(1)$.

Here are details to address restrictions and conditioning.
Use the event on the two discrete records that the first
satisfies its mass restrictions, the second has its
retention bit set, and the sum of fixed representatives
lies in the list \eqref{ff:listlen} enlarged by a bounded
number of neighbouring cells per coordinate. Require
also the side restrictions and the fresh cutoff. On the
original restricted event this test succeeds, since the
old record already has the target widths and the finer
$Y$ record has sufficient precision even after multiplication
by $aZ_{i,i+1}$. Under the comparison law, a successful
test puts the sum of any actual continuations of the records
in a further bounded enlargement. Integrate using the two
unnormalized restricted marginals. Cauchy--Schwarz on the
list and then on the side and fresh data, with
\eqref{ff:energy}, bounds the square of the comparison
probability by
\[
 C\,2^{(v+C_2\epsilon)M+O(\log N)}
       \big(2^{-(r+c_\tau)M}+2^{-(s+B-\tau)M}\big).
\]
This is exponentially small by \eqref{ff:thresholdlist}.
For an event with original probability $p$ and comparison
probability $q$, relative entropy is at least
$p\log(1/q)-1$ by the binary inequality. The asserted
transfer follows, without conditioning either law on
survival.

In particular, for any fixed $\delta>0$, if
$C_2\epsilon<\delta/4$ we obtain on the restrictions,
outside probability $o_N(1)$,
\begin{equation}\label{ff:gainineq}
         A_2^*\ge\min(A_1^*+c_\tau,A_0^*+B-\tau)-\delta.
\end{equation}
Indeed restrict first to the bounded ranges of surprise
above, divide them into intervals of length less than
$\delta/8$ and use the two lower and one upper endpoints.
A violation gives \eqref{ff:thresholdlist} with a fixed
margin, and there are only finitely many triples.

\subsection{Two choices of the frequency cutoff}
Suppose $\Delta_0=B-(s_J-s_{J'})>0$. By \eqref{ff:gapmean}
and nonnegativity, the event
\[
                  A_1^*-A_0^*\le B-\Delta_0/2
\]
has probability at least $p_*=\Delta_0/(4B)>0$ for large
$L$ and then large $N$. Take $\tau=\Delta_0/4$ in
\eqref{ff:gainineq} and put $c_*=\min(c_\tau,\Delta_0/4)$.
On this event we gain at least $c_*-\delta$. For a general
sample the same cutoff might lose more than this gain
pays for. Apply \eqref{ff:gainineq} a second time with
$0<\tau'<p_* c_*/16$, now using only
$A_1^*-A_0^*\le B+o_N(1)$. The loss everywhere on the
remaining good samples is at most $\tau'+\delta+o_N(1)$.
We can intersect the two tube retentions since their
deletions have probability $o_N(1)$.

Choose $\delta<p_*c_*/16$, then $\epsilon$ small enough
for both comparisons. The exponent $c_*$ was fixed before
these choices and before the frame cutoffs. Make the fixed
probability losses from the frame and the fresh cutoff,
then the $o_L(1)$ and $o_N(1)$ losses, so small that at
least $p_*/2$ of the gain event survives and the integral
of $A_1^*$ on the discarded part is at most $p_*c_*/8$.
This is possible by the surprise tail bound. Since
$A_2^*\ge0$, we have obtained a strictly positive lower
bound on $\E(A_2^*-A_1^*)$, contradicting \eqref{ff:equalmean}.
Together with \eqref{ff:cost} this proves
Proposition~\ref{ff:remove}.

\begin{proof}[Proof of Proposition~\ref{ff:minimum}]
For admissible $D$ choose the closure $J$ in
Proposition~\ref{ff:close}. If $J$ is not an ordinary partial
flag, remove $\alpha$ as in Proposition~\ref{ff:remove}.
The remaining $J'$ is still closed for the observation.
Indeed any configuration known from $\xi,B_{J'}$ is
known from $\xi,B_J$, so its positions lie inside $J$.
The closure of $J'$ cannot contain $\alpha$ since that
would give $s_J=s_{J'}$ and $B>0$ was removed.

Iterate to an ordinary partial flag $P$, necessarily
closed, obtaining
\[
          s_D=s_J=s_P+p(J\setminus P).
\]
On the other hand, for every ordinary partial flag $P_0$
we have
\[
         s_D\le s_{D\cup P_0}\le s_{P_0}+p(D\setminus P_0)
\]
by \eqref{ff:cost}. Taking $P_0=P$ gives $J=D\cup P$,
and proves \eqref{ff:minformula}. Finally conditioning the
full flag on an ordinary partial flag does not depend on
the independent $\xi$. For almost every such partial flag
choose a transverse inverse frame for which the conclusion
of Proposition~\ref{ff:close} holds. The corresponding coset
parametrizes a Zariski open dense chart in the fibre of
flags refining that partial flag, by the triangular basis
construction. Density in the coset gives density in the
fibre.
\end{proof}

\section{A minimal partial flag with a deficit}\label{ff:minimal}
We return to the original stationary law. The reduction
in Proposition~\ref{ff:minimum} is the only result we need
from Sections~\ref{ff:closure}--\ref{ff:gain}, apart from the
grid arguments of Sections~\ref{ff:prices} and~\ref{ff:window}.
In particular the comparisons below involve no change of
the inverse flag.

\subsection{Subconfigurations}
An observation $B_D$ will be said to have a deficit if
\[
                         s_D<\min\{\Fur,p(D)\}.
\]
For admissible $A\subseteq D$ we will use the implication
\begin{equation}\label{ff:known}
          s_A=s_D\quad\Longrightarrow\quad
          B_D\text{ is determined by }\xi,B_A .
\end{equation}
Use Theorem~\ref{rec:one} with $Y=(\xi,B_A)$ and
$Z=B_D$. Formula \eqref{ff:Lact} applies to both records.
The whole coding with $\xi$ determines $B_D$. Since $B_A$
is read from $B_D$ over this reference, the chain rule
and finiteness give $\delta=(\ln 2)(s_D-s_A)$. This proves
\eqref{ff:known} and its converse.

If there is any deficit, take a minimizing ordinary partial
flag $P$ in Proposition~\ref{ff:minimum}. It has
$s_P<p(D\cap P)\le p(P)$ and $s_P<\Fur$, and can be chosen
closed for the observation. Indeed the Zariski density on
the fibre is equivalent to density in the triangular chart
for almost every independent $\xi$, since the chart is
Zariski open and has full conditional measure.

Take a minimal such $P$ under inclusion, among closed
ordinary partial flags with a deficit. Write $s=s_P$.
This flag is neither empty nor complete, and $s>0$.
Otherwise \eqref{ff:known} applied to the empty observation
would make the ordinary partial flag a function of the
independent $\xi$, hence constant, contrary to exterior
hyperplane non-concentration. We claim
\begin{equation}\label{ff:minimalformula}
              s_A=\min(s,p(A))
         \qquad\text{for every admissible }A\subseteq P .
\end{equation}
If $s_A<p(A)$ choose a closed ordinary minimizing flag $Q$
for $A$. Then $s_Q\le s_A\le s<\Fur$ and
$s_Q<p(A\cap Q)\le p(Q)$. We have
\[
        s_A\le s_{A\cup Q}\le s_Q+p(A\setminus Q)=s_A .
\]
By \eqref{ff:known}, $B_Q$ is determined by $\xi,B_A$, hence
by $\xi,B_P$. The conditional Zariski density in $xH_P$
gives $Q\subseteq P$, so minimality implies $Q=P$.
In this case $s_A=s$. If $s_A=p(A)$ the formula is
immediate by monotonicity.

\subsection{Varying the relative resolutions}
Number the consecutive blocks of $P$ in order. We call
$I\times J$ with $I$ later than $J$ a rectangle, with $I$
the row block and $J$ the column block. Assign a positive
number $d_{IJ}$ to each rectangle. It is constant within
the rectangle, and zero within diagonal blocks. Require
only the strict inequalities
\begin{equation}\label{ff:directed}
                        d_{IK}<d_{IJ}+d_{JK}
                              \quad(I>J>K).
\end{equation}
Here $>$ means later in the ordering. There are no reverse
inequalities. We also write $d_\beta$ for the number at
position $\beta$.

Use the budget $s$ in order of increasing $w_\beta/d_\beta$
on $P$. Multiply all $d_{IJ}$ by a common positive factor
so the threshold ratio is one, and denote the resulting
numbers by $\theta_{IJ}$ or $\theta_\beta$. More precisely
take the smallest ratio at which the cumulative cost is
at least $s$, and multiply by that ratio. Thus
\begin{align}
     L&=\{\beta\in P:w_\beta<\theta_\beta\},&
     E&=\{\beta\in P:w_\beta\le\theta_\beta\},\notag\\
               p(L)&\le s\le p(E),&
     V&=\sum_{\beta\in L}\theta_\beta+s-p(L).\label{ff:chosenweights}
\end{align}
Both $L$ and $E$ are admissible. In fact the weights add
along lower triangular paths, while the resolutions are
subadditive, and a within-block edge has positive weight
and zero resolution. By \eqref{ff:minimalformula},
\begin{equation}\label{ff:LE}
                s_L=p(L),\qquad s_E=s.
\end{equation}
For a subset $A\subseteq P$ write
$b(A)=\sum_{\beta\in A}\theta_\beta$. The main point is
that the following bounds must hold for \emph{every} such
choice of relative resolutions. Use $R$ for a rectangle.

\begin{prop}\label{ff:blocks}
Under the minimality assumption, if $L$ meets a rectangle
$R$, then $R\subseteq E$. Moreover
\begin{equation}\label{ff:twoineq}
        \sum_{R:R\cap L\ne\varnothing}b(R)
                        \ \le\ V\ \le\
                          \sum_{R:R\subseteq E}b(R).
\end{equation}
\end{prop}

A position in $L$ gives a full direction at a slightly
longer prefix. A position outside $E$ gives a thin
constraint already at the shorter prefix. The same
position need not play these roles in different frames.
The proof uses conditional samples to compare the two
families of directions.

\section{Entropy at block resolutions}\label{ff:blockentropy}
For $B_P$ use the section $T=x_P$, a block lower matrix
with identity diagonal blocks. Such matrices form a group.
Let $C_m$ be the grid from Section~\ref{ff:prices} with
depths $m\theta_\beta$ on $P$. Thus $T=c b$ for its
centre $c$ with the entries of $b$ between zero and the
corresponding widths. Use a common polynomial cutoff for
the times under comparison. All entropies of these grids
will condition on the output inverse flag $\xi$.

\subsection{Pulling back a grid}
For a word of length $k$, let $A$ be its lower triangular
matrix in the input and output frames as in \eqref{ff:Lact}.
Write $A_0$ for its block diagonal part, $\Lambda$ for its
diagonal and $K_k=A_0\Lambda^{-1}$. In these equations
$A$ represents a product. With $T_1,T_2$ two sections at
the input, their images are $A T_j A_0^{-1}$ and
\begin{equation}\label{ff:relativeout}
   (A T_1 A_0^{-1})^{-1}(A T_2 A_0^{-1})
               = K_k\Lambda (T_1^{-1}T_2)\Lambda^{-1}K_k^{-1}.
\end{equation}
In particular $K_k$ operates separately on each rectangle
of entries. Write $u$ for the block diagonal part of the
full matrix $x$, so that $x=T u$. If $u'$ is the corresponding
tail variable, then
\begin{equation}\label{ff:orientation}
      u=K_k(\Lambda u'\Lambda^{-1}),\qquad
                       K_k=u+O(2^{-c_0 k})
\end{equation}
with probability tending to one, for some fixed $c_0>0$.
Indeed the diagonal log moduli are $k\lambda_j+o(k)$ in
probability by \eqref{ff:R} and triangularity, and $u,u'$
and their inverses are of subexponential size.
The conditional law of $u$ given $\xi,B_P$ has Zariski
dense support in $H_P$ by the choice of $P$.

Take $m,k\asymp n$ and form the input depths
\[
     r_\beta=(m\theta_\beta-k w_\beta)_+,\qquad
                       A_r=\{\beta:r_\beta>0\}.
\]
Assume for convenience that the sign pattern is fixed for
large $n$. These depths satisfy the weak triangle inequality
by \eqref{ff:directed} and additivity of $w$. Their zero
positions are transitive.

\begin{lem}\label{ff:pull}
If $s_{A_r}=p(A_r)$, then
\begin{equation}\label{ff:pulled}
              H(C_m\mid W_k,\xi)=\sum_{\beta\in P} r_\beta+o(n).
\end{equation}
\end{lem}
\begin{proof}
Use common subexponential bounds off probability $o(1)$
for the coordinates at both ends, $K_k^{\pm1}$, and
the multiplicative errors in the diagonal asymptotics.
Two compatible sections giving one output cell have
relative matrix at the input satisfying
\begin{equation}\label{ff:inputbox}
        |(T_1^{-1}T_2)_\beta|\le 2^{-r_\beta+o(n)}
                                                \quad(\beta\in P)
\end{equation}
by \eqref{ff:relativeout}, since each rectangle has just
one output depth. Conversely \eqref{ff:inputbox} gives the
output relative bounds at depths $m\theta_\beta$ up to
subexponential factors.

For clarity, relative bounds at any nonnegative subadditive
depths $r$ can be counted by working in the section of
their positive support. Every path to an entry has sum
of depths at least its depth. Thus products, inverses and
section factorization preserve the bounds, allowing
$2^{o(n)}$ losses. Multiplying by elements on the zero
positions of subexponential norm in either direction is
allowed. In particular we can replace each $T_j$ in
\eqref{ff:inputbox} by its $A_r$ section, which also equals
the $A_r$ section of the full tail flag. The centre recursion
of Lemma~\ref{ff:grids} at the positive depths has at most
$2^{\sum r_\beta+o(n)}$ indices on these ranges. Each
input index gives at most $2^{o(n)}$ output indices, by
the converse above and the same centre count. This yields
the upper bound.

For the lower bound the tail section on $A_r$, conditionally
on its inverse flag, has exact dimension $|A_r|$ by
Lemma~\ref{ff:upperall}. In the empty case the assertion is
immediate. Otherwise let $j=\lceil\max r_\beta\rceil$.
For $j$ of order $n$, remove the points with conditional
ordinary depth-$j$ cell mass greater than
$2^{-|A_r|j+o(n)}$, with the error chosen by
\eqref{ff:exactgrid}. This costs probability $o(1)$ under
the joint law. Indeed given the word and $\xi$ the
remaining sequence is fresh, and its updated inverse
flag has stationary marginal before any restrictions.
If $j=o(n)$ the required lower bound is trivial.
One may argue along subsequences for these alternatives.

For a fixed input anchor the relative box
\eqref{ff:inputbox} in the $A_r$ section meets at most
$2^{|A_r|j-\sum r_\beta+o(n)}$ ordinary depth-$j$ cells.
Writing $X_j$ for the two $A_r$ sections, use
$Z_0=\pi_{A_r}(X_1^{-1}X_2)$, with inverse
$Z_0\mapsto\pi_{A_r}(X_1 Z_0)$ for fixed $X_1$. In these
translated coordinates the bound is the product of the
elementary interval counts over just the positive depths. Translation back and
projection to the section have Lipschitz bound $2^{o(n)}$
on the retained ranges. Thus for each word and reference
the unnormalized retained mass in any output cell is at
most $2^{-\sum r_\beta+o(n)}$. Revealing the deletion bit
and integrating gives the lower bound in \eqref{ff:pulled}.
\end{proof}

\subsection{Two prefix lengths}
Use $k=m=n$ in Lemma~\ref{ff:pull}, so $A_r=L$. We claim
\begin{equation}\label{ff:blockinfo}
 I(W_n;B_P\mid \xi,C_n)=o(n),\qquad
                        H(C_n\mid\xi)=n V+o(n).
\end{equation}
Indeed given $C_n$ the true representatives $x=T u$ have
pairwise relative entries bounded by
$2^{-n\theta_\beta+o(n)}$ on $P$ on the good sets.
The two factors on the diagonal blocks are harmless
because depths are constant within rectangles. For
$\beta\in E$ these bounds are at least as precise as
depth $nw_\beta$. Given the true letters through time
$j\le (1-\zeta)n$, pull back by \eqref{ff:Lact}. This
makes the relative entries on $E$ exponentially small
in probability for fixed $\zeta>0$, by \eqref{ff:fluctuation}.
The argument for \eqref{ff:wordread} with fixed partitions
of the letter and $B_E$, the chain rule up to that time and then
$\zeta\downarrow0$ gives
$I(W_n;C_n\mid\xi)\ge ns_E-o(n)$. This is the full
$n s$ up to $o(n)$ by \eqref{ff:LE}. As $C_n$ is a function
of $B_P$, \eqref{ff:wordinfo} and \eqref{ff:pulled} give
\eqref{ff:blockinfo}.

Choose $c>0$ small and then $\tau>0$ sufficiently small,
both fixed. Put
\[
             k=\lf{(1+c)n},\qquad M=\lf{\tau n}.
\]
For this $k$ require $A_r=L$ at both $m=n$ and $m=n+M$,
with strict linear margins in all signs. This is possible
by the definition of $L$. Require also
\[
   (1+\tau)\theta_{IK}<\theta_{IJ}+\theta_{JK}\quad(I>J>K),
                 \qquad 3\tau\max_\beta\theta_\beta<c_0 .
\]
A fine index $C_{n+M}$ specifies $C_n$ up to $2^{o(n)}$
possibilities. Given $C_n$, put $v_\beta=2^{n\theta_\beta}b_\beta$
in $T=c_{\rm grid} b$, with $c_{\rm grid}$ the coarse
centre. The fine index is equivalent, up to $o(n)$ bits
in both directions, to the ordinary grid of $v$ with
widths $2^{-\theta_\beta M}$. Indeed relative entries
within this cell differ from ordinary differences by
terms with at least two cross-block factors. They are
smaller than the fine widths by an exponential factor,
by the strict inequalities just imposed, as in
Lemma~\ref{ff:grids}. Successive multiplication of block
lower matrices involves only the indicated directed
triangles.

Consequently \eqref{ff:blockinfo} at the two depths with the
same fixed resolutions, and \eqref{ff:pulled} at the longer
prefix, give
\begin{align}
 H(C_{n+M}\mid\xi,C_n)&=M V+o(n),\label{ff:blockbase}\\
 H(C_{n+M}\mid\xi,C_n,W_k)&=M b(L)+o(n).\label{ff:blockslow}
\end{align}
Changes to a common polynomial cutoff throughout have
cost $o(n)$, by revealing overflow and using the $O(n)$
bound on log grid size.

\section{Conditional samples and the directions they fill}\label{ff:samples}
Sample $m$ full coding sequences independently given
$\xi,B_P$, keeping that common observation. Here $m$ is
a fixed positive integer. Use $W_j^+$ for the prefix of
length $n$ of sample $j$ and $W_j^-$ for its extension
to length $k$ as above. Put
\[
          \mathcal S=(\xi,C_n,W_1^+,\ldots,W_m^+).
\]
Write $Z$ for the local fine grid of $v$ from the end of
Section~\ref{ff:blockentropy}. Then
\begin{equation}\label{ff:both}
       H(Z\mid\mathcal S)=MV+o(n),\qquad
       H(Z\mid\mathcal S,W_j^-)=M b(L)+o(n)
                                  \quad(1\le j\le m).
\end{equation}
In fact each short prefix costs $o(n)$ information about
$B_P$ given $\xi,C_n$ by \eqref{ff:blockinfo}. Adding prefixes
of the other samples to the conditioning cannot increase
this cost, since they are conditionally independent given
$\xi,B_P$. Explicitly, if $U$ is one such short prefix
and $V_0$ comprises prefixes of other samples, then
\[
 I(U;B_P\mid \xi,C_n,V_0)
       \le I(U;B_P,V_0\mid \xi,C_n)=I(U;B_P\mid \xi,C_n).
\]
For the second assertion start with $W_j^-$, which already
contains $W_j^+$. Thus \eqref{ff:blockbase} and
\eqref{ff:blockslow} give \eqref{ff:both}. We have used here
that $Z$ is a function of the common observation given
$\xi$.

\subsection{Tubes determined by the prefixes}
For a rectangle $R=I\times J$ and $A\subseteq P$ put
\[
     U_R(A,K)=K_I\operatorname{span}\{E_{ab}:(a,b)\in A\cap R\}
                                                K_J^{-1}
\]
in its rectangular matrix space, with $K_I,K_J$ the
corresponding diagonal blocks. Use $K_j$ for the matrix
$K_n$ in \eqref{ff:orientation} computed from the $j$th
short prefix. These matrices are known given $\mathcal S$.

Except on sets of total probability $o(1)$ the following
restrictions hold for the possible local coordinates at
fixed side data.
\begin{enumerate}
\item Given $\mathcal S$, in each $R$ they lie within
$O(2^{-\theta_R M})$ of an affine space parallel to
$U_R(E,K_j)$ for each $j$.
\item Given also $W_j^-$ they lie within the same width of
an affine space parallel to $U_R(L,K_j)$.
\end{enumerate}
For the first assertion compare two compatible points at
time $n$ using \eqref{ff:relativeout}. Terms at positions
outside $E$ have widths $2^{-nw_\beta+o(n)}$ before
multiplication by the two $K_n$ blocks. Decrease $\tau$
if necessary so $w_\beta>(1+\tau)\theta_\beta$ there.
The normalized differences thus lie in the stated tubes,
since in the coarse cell normalized relative entries equal
ordinary differences up to errors smaller than a fine
width. The second assertion follows at length $k$ with
the strict margins defining $L$. In that calculation the
matrix $K_k$ can be replaced by $K_j$. Indeed for this
same sample both are within $O(2^{-c_0 n})$ of the
same $u_j$ on the good event. The local differences are
bounded, so after inverting the two block factors their
coefficients are at most $2^{o(n)}$. Consequently the
change in direction costs less than a fine width.
For either assertion one may take any compatible good
point as origin. Statements about all compatible points
use the polynomial or subexponential bounds in each
experiment, on a common set of probability $1-o(1)$.

An affine tube of the indicated width about an $e$-plane
in the bounded local rectangle meets at most
$O(2^{e\theta_R M})$ grid cells there, by Euclidean
covering. The bound holds for any orientation, and in
any basis whose norm and inverse norm are bounded by a
fixed constant. In particular the second restriction
has log count at most $M b(L)+O(1)$ over all rectangles.
By \eqref{ff:both} this bound is attained up to $o(n)$
in entropy. This last fact will also apply after selecting
the sample according to the short prefixes.

\subsection{Moving the block bases}
For each $R$, $L\cap R$ and $E\cap R$ are down-sets in
order of weight. If $L\cap R$ is nonempty it contains
the entry of smallest weight, at the first row and last
column. The span of the orbit of this matrix unit by lower
unitriangular changes on the left and the right is the
entire rectangle. Indeed elementary additions to a later
row and to an earlier column yield every matrix unit
by subtraction. Conversely if $E\cap R$ is proper it
omits the entry of largest weight, at the last row and
first column. The intersection of the translates of
its coordinate space under the same changes is zero.
To see this, any nonzero invariant subspace contains the
last-row first-column unit. Subtract a row shear to
isolate a nonzero row in the last row, unless only that
row is nonzero already. Then do the same with a column
shear to the first column.

The conditional law of $u_j$ is Zariski dense in $H_P$.
The span and intersection statements therefore hold also
using just its support. This follows by testing the
vanishing of linear functionals on the translates, and
membership after inverse translation, both polynomial
conditions. Almost surely for a countably infinite sequence
of conditionally independent copies the sample is dense in
the support, by a countable basis of open sets. Finite
dimensionality now suffices to obtain the full spans and
zero intersections with finitely many samples, with
probability as close to one as desired by increasing $m$.

More precisely fix $\eta>0$. We can choose $m$ and then
a fixed $D>1$ such that with probability at least $1-\eta$
for all sufficiently large $n$ the following event
$\mathcal G$ depending on $\mathcal S$ holds simultaneously.
\begin{enumerate}
\item For every rectangle meeting $L$ one can select a
basis from the vectors $K_{j,I} E_{ab}K_{j,J}^{-1}$ for
$j\le m$, $(a,b)\in L\cap R$, with basis matrix and
inverse of norm at most $D$.
\item For every rectangle not contained in $E$ the map
sending a vector to the tuple of its orthogonal projections
to $U_R(E,K_j)^\perp$, $j\le m$, has least stretch at
least $1/D$.
\end{enumerate}
First obtain these assertions for the true $u_j$ with
strict bounds and smaller loss, then use
\eqref{ff:orientation} and continuity. All finite selections
can use the first suitable indices in a fixed ordering.
The good \emph{direction} event $\mathcal G$ is separate
from the chart and tail bounds, whose failure probability
is $o(1)$ for fixed $m,D$.

\subsection{Entropy in the selected directions}
\begin{proof}[Proof of Proposition~\ref{ff:blocks}]
On $\mathcal G$ the first tube restriction forces all
coordinates in any rectangle not contained in $E$ to a
set of diameter $O_D(2^{-\theta_R M})$. Indeed apply the
least stretch bound to differences of possible points.
Hence given $\mathcal S$ these rectangles cost only
$O_D(1)$ bits on the retained part. The remaining rectangles
use at most $M\sum_{R\subseteq E} b(R)+O(1)$ bits.
Pay the ordinary grid cost on the failed direction event,
and reveal the other failed restrictions at total cost
$o(n)$ using the uniform grid size. By \eqref{ff:both}, first
letting $n\to\infty$ and then $\eta\downarrow0$ proves the
upper bound. If some rectangle meeting $L$ were not
contained in $E$, the same restriction together with
$W_1^-$ would reduce the log count $M b(L)$ by at least
$M\theta_R$ on $\mathcal G$, contradicting the second
equality in \eqref{ff:both}.

For the lower bound, on $\mathcal G$ take the selected
basis in each rectangle meeting $L$ and the standard basis
elsewhere. Off $\mathcal G$ use the standard bases. Let
$\widetilde Z$ be the grid of the coordinates of the same
$v$ in these bases, keeping the same mesh in each rectangle.
The bases are determined by $\mathcal S$. Both grids
determine one another to within $O_D(1)$ possibilities,
so \eqref{ff:both} holds also for $\widetilde Z$.

We spell out the effect of selecting a sample on the
basis of $\mathcal S$. For an event $A$ determined by
$\mathcal S$, write
\[
 H_A(X\mid\mathcal T)=
            \int_A -\log p(X\mid\mathcal T)\,d\pr
\]
when $\mathcal T$ includes $\mathcal S$. These integrals
add over disjoint events and have the usual chain rule.
For every fixed $j$ the second tube count gives
\begin{equation}\label{ff:onpiece}
 H_A(\widetilde Z\mid\mathcal S,W_j^-)
                         =\pr(A) M b(L)+o(n).
\end{equation}
Indeed the upper bound, including the $o(n)$ cost of
failures, works on both $A$ and its complement. Subtract
the complement bound from the second equality in
\eqref{ff:both} to get the lower bound on $A$. No division
by the probability of the selection is used.

Take a basis index $q$ in a rectangle meeting $L$. On
$\mathcal G$ partition by the sample $j$ supplying that
vector, with events $A_j$. On $A_j$ project away coordinate
$q$ in this basis. The space $U_R(L,K_j)$ loses exactly
one dimension, as it contains the chosen basis vector.
Its affine tube after projection has the corresponding
covering bound, with constants depending on $D$.
The log count for all remaining coordinates on the good
samples is at most $M(b(L)-\theta_R)+O_D(1)$. Subtracting
the resulting upper bound from \eqref{ff:onpiece} gives
\[
 H_{A_j}(\widetilde Z_q\mid\widetilde Z_{\ne q},
                       \mathcal S,W_j^-)
                \ge \pr(A_j) M\theta_R-o(n).
\]
Dropping $W_j^-$ can only increase this entropy, since
the event is known from $\mathcal S$. Sum over $j$, then
over the basis indices in all such rectangles. By the
chain rule with conditioning on all other coordinates
in each term,
\[
  H(\widetilde Z\mid\mathcal S)\ge
      \pr(\mathcal G) M\sum_{R:R\cap L\ne\varnothing}b(R)-o(n).
\]
There were only finitely many terms for fixed $\eta$.
Using \eqref{ff:both} and letting $\eta$ tend to zero proves
the lower bound.
\end{proof}

\section{Changing just one resolution}\label{ff:vary}
\begin{proof}[Proof of Theorem~\ref{ff:every}]
We finish the contradiction to the minimal partial flag
in Section~\ref{ff:minimal}. Choose a rectangle $R$ between
adjacent blocks, at least one of which has size greater
than one. Such a rectangle exists since $P$ is nonempty
and not complete. Its extreme weights $w_-<w_+$ differ.
Take $d_R=x>0$ and all other resolutions one. These
choices satisfy \eqref{ff:directed} for \emph{every} $x>0$.
The chosen rectangle cannot appear on the left of a
strict triangle, and on the right the other summand
is one.

Here is an explicit choice that forces a contradiction.
Write $O=P\setminus R$ and choose $b_0>0$ so that
\begin{equation}\label{ff:cutcost}
 p(\{\beta\in O:w_\beta<b_0\})<s
       <p(R)+p(\{\beta\in O:w_\beta\le b_0\}).
\end{equation}
For example take the smallest weight in $P$ for which
the right inequality holds. It exists since $s<p(P)$.
If there is a smaller weight in $O$, use the largest
such one and minimality, then subtract $p(R)>0$.
Otherwise the left inequality is $0<s$.

Take
\[
         \frac{w_-}{b_0}<x<\frac{w_+}{b_0},\qquad
     x\notin\{w_\alpha/w_\beta:\alpha\in R,\ \beta\in O\}.
\]
Only finitely many values are excluded. Write $t$ for
the common factor normalizing the resolutions. Thus
$\theta_\beta=tx$ in $R$ and $\theta_\beta=t$ in $O$.
If $E\setminus L$ meets $R$ it is contained in $R$,
by the excluded ties.

Suppose first that $L$ does not meet $R$. Then
$tx\le w_-$, so $t<b_0$ and $R$ is not contained in $E$.
The positions of $E$ outside $R$ have total cost strictly
less than $s$ by \eqref{ff:cutcost}. Since $p(E)\ge s$,
there must be a critical position in $R$, and hence none
outside it. All rectangles contained in $E$ therefore
lie in $L$. The upper bound in \eqref{ff:twoineq} gives
$V\le b(L)$, contrary to $p(L)<s$ and \eqref{ff:chosenweights}.

If $L$ meets $R$, Proposition~\ref{ff:blocks} gives
$R\subseteq E$. Then $tx\ge w_+$, so $t>b_0$.
By \eqref{ff:cutcost}, $p(R\cup L)>s$. Thus some position
of $R$ is critical because $p(L)\le s$, and $E=R\cup L$.
The lower bound in \eqref{ff:twoineq} now gives
\[
     s-p(L)= V-b(L)\ge b(E\setminus L)
                             =p(E)-p(L)>s-p(L).
\]
This final contradiction rules out every deficit.

We have proved \eqref{ff:threshold}, since the reverse bounds
were \eqref{ff:cost} and monotonicity. The determination
assertion follows from \eqref{ff:known} with the larger
configuration equal to $\Phi$. For an ordinary partial
flag the conditional law of $F$ given that flag and
$\xi$ is the same as given the partial flag alone, by
independence.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{ff:fibre} and Theorem~\ref{ff:full}]
Use the chain from $A$ to $D$ adding the extra positions
in increasing weight order. By \eqref{ff:threshold}
the single-step increments fill the available budget
$(\Fur-p(A))_+$ in that order, up to the total cost of
the added positions. Thus both bounds in
Lemma~\ref{ff:upperall} are equal to \eqref{ff:nesteddim},
which proves exact dimensionality.
The ordinary partial flag assertion follows by the chart
identification of Section~\ref{ff:conf} and independence
of $\xi$. Take $A$ empty and $D=\Phi$ for \eqref{ff:main}.
\end{proof}

\division{point}{Recovering a flag from an affine point}{Recovering a flag from an affine point}
The affine action has an invariant hyperplane at
infinity. Its linear part still supplies the changes of
reference needed to detect a subspace. We first recover
one such subspace and then propagate recovery to the
complete flag.

\section{Adjoining an affine coordinate}\label{ff:aug}
We now prove Theorem~\ref{ff:affine}. Only the reference
flag for the linear part will be varied. Use matrix
indices $0,1,\ldots,d$ and represent a step, its
stationary increasing flag and its triangular coordinates
respectively by
\[
        \begin{pmatrix}1&0\\ b&A\end{pmatrix},\qquad
        (X,F),\qquad
       \widetilde x=\begin{pmatrix}1&0\\ X^\xi&x\end{pmatrix}.
\]
Here $X^\xi$ denotes all the coordinates of $X$ in the
frame of $\xi$ and $x$ is the former linear flag matrix.
The occupied spaces of the increasing flag are spanned by
$(1,X)$ and the corresponding subspaces of $F$ at infinity.
The decreasing flag starts with the hyperplane at infinity,
and inside that hyperplane is just $\xi$. Thus the first
row covector is fixed. Use exponents $0,-c_1,\ldots,-c_d$
and the resulting weights
\begin{equation}\label{ff:aw}
                w_{a0}=c_a,\qquad w_{ab}=c_a-c_b\quad(a>b>0).
\end{equation}
Use tildes only when distinguishing linear and augmented
matrices is necessary.

\subsection{Geometric and information inputs}
We give details to check the applicability of the previous
arguments, since the augmented semigroup itself is
reducible. With $G_n=A_1\cdots A_n$ in the original
scale there is a fixed $k$ with $\E\log\|G_k\|<0$ by
subadditivity and the negative top exponent. By
\eqref{ff:amoment}, $\E\|G_k\|^p<1$ for some $0<p<1$,
decreasing $p$ if necessary for the translations.
Independence of successive blocks now gives exponential
decay of $\E\|G_n\|^p$. The series for $X$ converges
almost surely with $\E\|X\|^p<\infty$, by summing
$\E\|G_n b_{n+1}\|^p$. Hence the chart variables have
the polynomial tails required in Section~\ref{ff:conf}.

Conjugation at the two ends by the translations of the
corresponding stationary points turns the augmented
product into $\diag(1,G_n)$. These changes and their
inverses have subexponential size almost surely by the
power tails. This identifies the stated flags as the
two dynamical flags and gives the exponents in
\eqref{ff:aw}. In particular the linear splitting together
with the moving line through $(1,X)$ is an equivariant
splitting with the required forward and backward rates.
In adapted frames the matrix of a word is
\[
         \widetilde L=
           \begin{pmatrix}1&0\\ b_{\rm word}^\xi&L\end{pmatrix},
             \qquad \widetilde\Lambda=\diag(1,\Lambda).
\]
The diagonal bounds use only the old linear estimates.
For actual linear products before determinant normalization
one adds the scalar log determinant divided by $d$.
The extra term is a sum of independent variables with
finite variance and gives the same $O(\sqrt n)$ centred
estimate, including under any independent choice of the
initial frame.

The factorization and action \eqref{ff:factor}, \eqref{ff:Lact}
hold verbatim in the augmented indices. The configuration
$B_D$ now refers to $\widetilde x H_D$ in those indices
and $s_D=I(f_1;B_D\mid\xi)$. Theorem~\ref{dy:flagthm} applies to the augmented matrices.
Their norms and inverse norms have logarithmic moments
by \eqref{ff:amoment}, and we just verified the dynamical
splitting. The inverse flag on the hyperplane at infinity
plays exactly the role of $\xi$ in that theorem.
Consequently \eqref{ff:stepcost}, \eqref{ff:cost} and
Lemma~\ref{ff:upperall} still hold. For \eqref{ff:wordinfo}
use the affine product acting on the intrinsic target
$(X,F)$ in Proposition~\ref{rec:retain}. The triangular
action gives \eqref{ff:known} as before. No hyperplane
estimate in an augmented exterior power is needed.

\subsection{Rigidity with a fixed first entry}
For the diagonal character argument the fixed entry at
index zero requires one extra observation.

\begin{lem}\label{ff:afftight}
Lemma~\ref{ff:tight} holds with the augmented diagonal,
using the actual linear matrices in the positive return
blocks and the entry $1$ at index zero.
\end{lem}
\begin{proof}
First, the semigroup of actual positive linear words is
Zariski dense in $\mathrm{GL}_d$. Its Zariski closure
is a group \cite[Remark~4.12]{BQ}. It contains the
commutators of the normalized positive words, since the
scalars cancel. By density it contains all commutators
of $\SL_d$. These generate $\SL_d$ since every elementary
shear is a commutator of a shear and a suitable diagonal.
The set of determinants is infinite, as the log determinant
has strictly negative drift. The closed group therefore
contains $\diag(t,1,\ldots,1)$ for every nonzero $t$
by the one-variable polynomial identity, proving the claim.

Let $m_0,\ldots,m_d$ sum to zero, and suppose the sums
in the lemma are tight. The index zero contributes
nothing. Express the other terms by successive differences
of the log stretches on the exterior lines of the first
$i$ rows. As in Lemma~\ref{ff:centre} add a bounded continuous
coboundary to obtain increments of constant conditional
mean. Continuity of the centering functions follows by
uniform truncation using the power bound on the dual
exterior laws. For the determinant the mean is already
constant. The corrected increments have uniformly bounded
conditional fourth moments by \eqref{ff:amoment} and the
exponential return estimate.

The constant mean is zero, since the martingale part
divided by $n$ tends to zero in $L^2$ and the sums are
tight. Write $M_n$ for the corrected partial sums.
Then $\E M_n^2=n\E M_1^2$ by stationarity and
orthogonality, and $\E M_n^4=O(n^2)$. Indeed expansion
of $(M_n+\Delta M_n)^4$ bounds the increase in the fourth
moment by $C(1+\E M_n^2)$ since the first-order term
vanishes. Splitting the second moment at a large fixed
radius and applying Cauchy--Schwarz to the remainder
gives $\E M_n^2/n\to0$ by tightness. Hence the corrected
increment vanishes almost surely. It vanishes on the
product of the supports of the inverse flag and the
return law by continuity and independence.

The support of the inverse flag is forward invariant for
the row updates of every matrix in the return support,
by stationarity and continuity. At a regular word $G$,
meaning one with eigenvalues $\gamma_i$ of strictly
decreasing moduli, the attracting row flag is in this
support. Indeed the iterates of a transverse flag
converge to it and such a flag exists in the support
by nonconcentration. Telescoping at this fixed flag gives
\begin{equation}\label{ff:regular}
                   \prod_{i=1}^d|\gamma_i|^{m_i}=1 .
\end{equation}

We recall why these regular words are Zariski dense.
Use products with consecutive singular ratios diverging
in all degrees, passing to a subsequence with converging
singular frames. Multiply on the right by a fixed word
for which each limiting leading exterior pairing is
nonzero. These are finitely many nontrivial minor
conditions. In each proper exterior power, after division
by the original top singular value in that power, we now
have convergence to a rank-one matrix of nonzero trace.
Thus some product $G_0$ is proximal in every such power,
hence regular. For any word $H$ with all leading minors
nonzero in an eigenbasis of $G_0$, the words $G_0^nH$
are regular for all sufficiently large $n$ by the same
argument, allowing for signs. Any polynomial vanishing
on regular words vanishes on $H$, since its values on
this sequence are finite sums of nonzero exponentials
in $n$, and must then vanish also at $n=0$. These $H$
are Zariski dense.

If $(m_1,\ldots,m_d)$ is nonzero, square \eqref{ff:regular},
clear denominators and multiply the differences of the
two sides over all permutations of the eigenvalues.
The resulting symmetric polynomial defines a polynomial
in the matrix entries which is nonzero at a generic
positive diagonal matrix. This contradicts density.
Finally $m_0=0$ by the sum condition.
\end{proof}

\subsection{Deleting an active coordinate}
In the augmented group define activity by \eqref{ff:response}
using \emph{only} $1\le i<d$, with the output positions
allowed to include column zero.

\begin{prop}\label{ff:affineclosed}
For every admissible $D$ in the augmented indices there
are closed configurations $J\supseteq D$ and $P\subseteq J$
such that $B_J$ is determined by $\xi,B_D$, no linear
index is active for $P$, and
\begin{equation}\label{ff:affmin}
        J=D\cup P,\qquad s_D=s_J=s_P+p(D\setminus P).
\end{equation}
The linear part of $P$ is an ordinary partial flag and
its visible positions in column zero form a suffix of
$1,\ldots,d$, possibly empty.
\end{prop}
\begin{proof}
The closure argument in Proposition~\ref{ff:close} applies
using Lemma~\ref{ff:afftight}. Lemma~\ref{ff:tube} uses the
same affine substitution \eqref{ff:affH} on the free
coordinates. Log norms of augmented products and their
inverses have the required linear upper bounds by
\eqref{ff:amoment}. The inverse flag process with future
letters is still a factor of a two-sided Bernoulli shift.

We check the proof of Proposition~\ref{ff:remove} for any
closed configuration with at least one active linear
index. The differential \eqref{ff:response} applies also
when $b=0$, as it is the same matrix calculation. The
nonzero components have distinct nontrivial characters
under the abstract diagonal conjugations, with the same
polynomial independence. Choose $i$ minimizing
$(c_{i+1}-c_i)/B_i$ amongst the active \emph{linear}
indices. The maximum-weight component $\alpha$ is
removable, since any proper visible extension by hidden
entries would still be a component with larger weight,
including extensions into column zero.

Use all augmented positions for the directed prices,
the path inequalities and the lower triangular grids.
Those arguments use only additivity of the strictly
positive lower weights and transitivity of $H$.
For Proposition~\ref{ff:windowbound} use the diagonal
estimate above. The full information bound there is
$I(f_1;X,F)<\infty$ by \eqref{ff:cost}. For \eqref{ff:short}
use grids of the full augmented flag on its compact
ambient flag manifold. The linear flag is exponentially
well approximated in probability by the singular flag
of the prefix. The point is approximated with the same
type of bound by its partial sum, since the remaining
term is $G_k X'$ with $X'$ stationary and $c_1>0$.
Here and in \eqref{ff:decouple} conversion between charts
has polynomial bounds on the retained sets. In particular
the line through $(1,X)$ recovers $X$ by division by
its first coordinate, while the other flag spaces
recover the directions at infinity by intersection.
The latter projection onto the first coordinate has
norm at least $(1+\|X\|^2)^{-1/2}$ on each such space,
which bounds the inverse losses.

For Lemmas~\ref{ff:tilt} and~\ref{ff:fourier} use the
\emph{linear} normalized return law, varying the last
$d$ rows only. This produces the frame change
$\diag(1,\widehat Z)$ before orthonormalization.
In \eqref{ff:recenter}, after left multiplication by this
matrix the first row is still $(1,0,\ldots,0)$. Thus
$U$ has no strictly upper entries in row zero. In
Lemma~\ref{ff:displace} every upward path therefore uses
only linear gaps covered by \eqref{ff:gaps}. The lower
edges can include column zero and have precisely the
assigned depths. All other estimates of Sections~\ref{ff:move}
and~\ref{ff:gain} concern polynomial bounds, the unchanged
conditional law under the tilt, and the product of
the selected scalar Fourier coefficient with the
response vector. In particular \eqref{ff:Ytube} still
uses the support in the whole hidden group. This
proves $s_J-s_{J'}=w_\alpha$ at each deletion.

Now iterate the deletion as in the proof of
Proposition~\ref{ff:minimum}, stopping when all the
linear indices are inactive. Closedness is preserved
by the same positive cost argument. The bounds in
\eqref{ff:cost} give \eqref{ff:affmin}. Restricting the
inactivity test to indices $1,\ldots,d$ gives an
ordinary partial flag by Lemma~\ref{ff:active}. Finally,
if $(i,0)$ is visible and $(i+1,0)$ hidden, the
$(i,0)$ component of \eqref{ff:response} is nonzero.
This proves the suffix assertion.
\end{proof}

\section{Projection and a first recovered subspace}\label{ff:first}
Write $A_r^0=\{(i,0):1\le i\le r\}$, an admissible
configuration with observation $X_{\le r}$, and put
$s_r^0=s_{A_r^0}$. We have $s=s_d^0>0$. Otherwise
\eqref{ff:known} would make $X$ a function of the independent
reference, hence a constant. Stationarity and continuity
would give a common fixed point.

\begin{lem}\label{ff:prefix}
We have $s_r^0=\min(s,S_r)$. If $s_r^0<s$ then
$A_r^0$ is closed for the observation.
\end{lem}
\begin{proof}
Apply Proposition~\ref{ff:affineclosed} to $A_r^0$.
If $P$ contains any of its positions, the suffix
property implies that $J$ contains the entire column,
so $s_r^0=s$. Otherwise
\[
                         s_r^0=s_P+S_r\le S_r,
\]
forcing $s_P=0$. The linear part of $P$ must be empty.
A nonempty ordinary linear partial flag cannot be a
function of $\xi$ by independence and nonconcentration.
With all linear positions hidden, transitivity of the
hidden positions makes the visible suffix either empty
or the entire column. The latter would give $s_P=s>0$.
Thus $P$ is empty and $J=A_r^0$. This proves the lemma
since always $s_r^0\le\min(s,S_r)$.
\end{proof}

The bounds in Lemma~\ref{ff:upperall} now coincide along
any segment of the column chain. This gives all the
dimension assertions of Theorem~\ref{ff:affine}. In particular
$D=\mathcal L_{\rm aff}(s)$ by independence of $X$ and
$\xi$. For $r\ge D$ use \eqref{ff:known}. For $r<D$ the
asserted Zariski density follows from closedness, since
the coset consists exactly of the prescribed first
$r$ coordinates, the free remaining coordinates and
the full triangular linear flag chart.

\subsection{One rectangle}
For the rest of the proof take $0<D<d$ and put
\[
         j=\lceil D\rceil,\qquad q=j-1,\qquad t=c_j,\qquad
                     tD=qt+s-S_q .
\]
Thus $S_q<s\le S_j$. Apply the grid construction of
Section~\ref{ff:blockentropy} to the ordinary augmented
partial flag $A_d^0$ with blocks $\{0\}$ and
$\{1,\ldots,d\}$. There is just one rectangle. Its
common resolution is $t$, the strict and weak sublevels
are $L=A_q^0$ and $E=A_j^0$, and $V=tD$ in
\eqref{ff:chosenweights}. Denote the depth $tn$ point grid
in the inverse frame by $C_n$, with the polynomial
cutoff of that section. It is precisely the grid there
since the product on the column is addition.

\begin{lem}\label{ff:column}
For the first $n$ affine letters $W_n$,
\begin{equation}\label{ff:columnread}
                       I(W_n;X\mid \xi,C_n)=o(n).
\end{equation}
Moreover at least one nontrivial linear subspace $L_k$
of the flag is determined by $X$ almost surely.
\end{lem}
\begin{proof}
We specify which inputs the two-length argument uses.
Equation \eqref{ff:relativeout} on the column is multiplication
by the linear block $L_n$ of the word in adapted frames.
For the orientation matrix in \eqref{ff:orientation} the
nontrivial diagonal block is $L_n\Lambda^{-1}$, exponentially
close to $x$ with probability tending to one by the
strict gaps in the linear spectrum. In Lemma~\ref{ff:pull}
the positive-depth support at equal lengths is $A_q^0$.
For the slightly longer prefix it is again $A_q^0$
at both scales, by taking the relative length increment
$c>0$ small and then $\tau>0$ small enough. This also
holds at integral $D$ because the weight $t$ is in
$E\setminus L$. Lemma~\ref{ff:prefix} gives full cost on
$L$, and $s_E=s$ supplies \eqref{ff:blockinfo} through
\eqref{ff:wordread}. These arguments establish
\eqref{ff:columnread}, \eqref{ff:blockbase} and \eqref{ff:blockslow}
without any assumption on the remaining flag given $X$.

Suppose $A_d^0$ were closed. The linear factor $x$ given
$\xi,X$ would have Zariski dense support in the entire
lower unitriangular group. Hence the proof of
Proposition~\ref{ff:blocks} in Section~\ref{ff:samples} applies
to this rectangle, since its remaining input is exactly
this density. More explicitly, in a cell at depth $tn$
the fine record for the shorter prefixes is constrained
to tubes parallel to rotated copies of the first $j$
axes. With the longer prefix its entropy fills the first
$q$ axes in the corresponding tube. If $j<d$ the
intersection estimate gives $V\le0$ by \eqref{ff:twoineq},
contrary to $tD>0$. If $j=d$ then $q=d-1>0$ and the span
estimate gives $V\ge dt$, contrary to $D<d$.

Thus the closure $J$ of $A_d^0$ strictly enlarges it.
No linear index can be active in $J$. Indeed with column
zero fully visible no response in that column is possible,
so an active index would provide a positive-cost deletion
at a linear position. The smaller configuration would
still contain $A_d^0$, contrary to $s_J=s$. The linear
part of $J$ must therefore be a nonempty ordinary partial
flag. Its subspaces are determined by $\xi,X$, hence by
$X$ alone by independence of $\xi$ from $(X,F)$.
\end{proof}

\section{Propagation to the entire flag}\label{ff:propagate}
Suppose the linear part of $J$ is not complete. Choose
a cut $k$ between adjacent linear blocks, at least one
of which has size greater than one. This requires $d\ge3$.
The space $L_k$ is known given $X$. We show that the
possible changes in the neighbouring directions are
incompatible with Lemma~\ref{ff:prefix}.

\subsection{The direction attached to a cut}
In the linear inverse frame write $L_k$ as the graph
of a $(d-k)$-by-$k$ matrix $Z$. Decompose the linear
flag at this single cut:
\[
      x=\begin{pmatrix}1&0\\ Z&1\end{pmatrix}
                   \begin{pmatrix}u_-&0\\0&u_+\end{pmatrix}.
\]
For a length $n$ prefix let $L_{--},L_{+-},L_{++}$
be the three lower blocks of its linear matrix $L_n$.
Write $K_\pm=L_{\pm\pm}\Lambda_\pm^{-1}$ for the
respective blocks of the orientation matrix, and use
$Z'$ at the tail. Then
\begin{align}
 Z&=L_{+-} L_{--}^{-1}
               +K_+\Lambda_+ Z'\Lambda_-^{-1}K_-^{-1},
                                                        \label{ff:cutmap}\\
 K_\pm&=u_\pm+O(2^{-c_0 n})                              \label{ff:cutaxes}
\end{align}
with the second estimate on events tending to full
probability, by \eqref{ff:orientation}. The first equation
is exact. Let $E_{1k}$ denote the first-row last-column unit
of this rectangle. Among all cross differences the
unique smallest is $a=c_{k+1}-c_k$ at this position.
All the others exceed it by at least some $b>0$.

For typical words, references and tail coordinates,
\eqref{ff:cutmap} puts $Z$ in a tube of width
$2^{-(a+b)n+o(n)}$ about a line known from the
prefix and $\xi$. Its direction is
\begin{equation}\label{ff:cutdir}
                        K_+E_{1k}K_-^{-1}.
\end{equation}
Its line parameter, up to the known translation, is
$(\Lambda_{k+1,k+1}/\Lambda_{kk})Z'_{1k}$, with
absolute slope $2^{-an+o(n)}$. All these estimates
use common deterministic subexponential bounds off
probability $o(1)$, by the diagonal and chart estimates.
The entry $(1,k)$ of \eqref{ff:cutdir} is always one.

Given $\xi,X$, the actual orientation $u_+E_{1k}u_-^{-1}$
is nonconstant even projectively. Indeed the support
of $x$ is Zariski dense in the corresponding coset of
the block diagonal hidden group, since $J$ is closed
and its observation adds nothing given $\xi,X$.
One can vary the last row of $u_-^{-1}$ by a shear
inside the block ending at $k$ if it is nontrivial.
Likewise one can vary the first column of $u_+$ inside
the block starting at $k+1$ if it is nontrivial.
These variations are by right multiplication on $x$
inside its coset. Constancy would be a polynomial identity
on that coset. Consequently two conditionally independent
samples given $\xi,X$ give directions \eqref{ff:cutdir}
separated by a fixed positive angle with probability
bounded away from zero for large $n$, by \eqref{ff:cutaxes}.

\subsection{Two conditional prefixes}
Let $\pr_n$ denote the law of $\xi$, a first full sample
and a second prefix of length $n$ drawn independently
of that sample conditionally on $\xi,X$. Let $\mathbb Q_n$
denote the same experiment except that the second
prefix is drawn given just $\xi,C_n$. By
\eqref{ff:columnread} the relative entropy satisfies
\begin{equation}\label{ff:cuttwo}
            D_{\rm KL}(\pr_n\Vert\mathbb Q_n)
                         =I(W_n;X\mid\xi,C_n)=o(n).
\end{equation}
The two full samples in the first experiment have the
same $Z$, since $L_k$ is determined. Thus with probability
bounded below in that experiment, the first point $Z$
belongs to both of the above tubes and their directions
are separated. We also impose all the typical bounds
on the first sample, and the typical word bounds on
the second prefix. For the second tube we require
membership by the first $Z$, so no second tail is needed
to test the event.

Fix $\xi$ and the two prefixes. The indicated intersection
has diameter at most $O(2^{-(a+b)n+o(n)})$ since the
angle is bounded below. This follows by projecting a
difference vector onto the two orthogonal complements.
Since \eqref{ff:cutdir} has entry one in position $(1,k)$,
the possible first tail coordinates $Z'_{1k}$ are now
confined to an interval of length at most $2^{-bn/2}$
for all sufficiently large $n$. One may use the point
on the first line closest to the second line to specify
the interval measurably.

For the first prefix alone, fix also the first $q$
coordinates of the tail point in its updated inverse
frame. Two permitted tails give initial point differences
at most $2^{-tn+o(n)}$. Indeed on the remaining coordinate
space the norm of the product is at most
$2^{-c_j n+o(n)}$, by \eqref{ff:R} for the linear word
and the singular value bounds. The tails themselves
have subexponential size. Thus $C_n$ has only $2^{o(n)}$
possible values on the typical set, including any
overflow.

The tail entry $Z'_{1k}$ is precisely the simple entry
$x'_{k+1,k}$ of the linear triangular coordinates.
In the fibre of $A_q^0$ this is a free coordinate,
unchanged on left multiplication by the inverse of the
column section. Since $S_q<s$, Lemma~\ref{ff:prefix}
and Lemma~\ref{ff:tube} give, after a common deletion of
probability $o(1)$, conditional mass at most
$2^{-\kappa n}$ in every such interval for some
$\kappa>0$. The conditioning is on the updated inverse
flag and the first $q$ tail coordinates. Indeed given
the first prefix and the initial reference the first
tail is fresh, and its updated reference has stationary
marginal. Hence these unnormalized bounds apply with
exactly the stated conditioning and the deletion can
be imposed in both experiments.

Under $\mathbb Q_n$, for each possible grid value
integrate the interval bound against the second prefix
kernel for that grid value, then sum over the
$2^{o(n)}$ possibilities. In this calculation one
bounds the event of the interval \emph{and} the indicated
grid value by the interval event. There is no further
conditioning on the grid in the first tail law.
The probability under $\mathbb Q_n$ is at most
$2^{-\kappa n+o(n)}$, whereas under $\pr_n$ it remains
bounded below. Applying the binary relative entropy
inequality to the event contradicts \eqref{ff:cuttwo}.

We have proved that $J$ is complete. Thus $F$ is determined
by $X$ almost surely whenever $D<d$. This gives
$I(f_1;X,F)=s$ in that case. If $D=d$, then $s=S_d$
and the joint information is at least $s$, proving
\eqref{ff:affmain} in all cases and completing
Theorem~\ref{ff:affine}.

\division{tail}{Exact products and the position tail}{Exact products and the position tail}
Until now the entropy parameters referred to the
outputs of the walk. We next compare them with the exact
products themselves. The central difficulty is to distinguish
nearby products with no lower bound on their separation.
The continuation used to distinguish them is part of the
observed sample.

\section{A coarse description of the exact product}\label{ff:coarse}
We now prove Theorem~\ref{ff:exact}. Adopt the notation of
Section~\ref{ff:position} and set
\[
 \mu=\law(Y),\qquad s_Y=I(g_1;Y),\qquad
 B_Y=\begin{cases}p(\Phi)& (Y=F),\\ S_d&(Y=X).\end{cases}
\]
The symbol $Y=F$ refers to the linear problem and $Y=X$
to the affine problem. Write $g^n=(g_1,\ldots,g_n)$.
The product acts invertibly and $Y=W_nY'$ for an independent
tail copy $Y'$ of law $\mu$. Hence
\begin{equation}\label{ff:exactinfo}
      I(g^n;Y)=I(W_n;Y)=n s_Y,\qquad
           s_Y\le\min(h_{\rm t},B_Y).
\end{equation}
The inequality follows from Theorems~\ref{ff:full},
\ref{ff:every}, \ref{ff:affine} and tail measurability of $Y$.
Indeed the singular flag or the image of zero converges
to $Y$ almost surely. Until Section~\ref{ff:tailend} suppose
\begin{equation}\label{ff:strictgap}
                              s_Y<B_Y .
\end{equation}
In the affine case it follows that $F$ is determined by $Y$.
This is where the complete flag recovery of
Section~\ref{ff:propagate} is needed.

Write $w$ for the matrix of $W_n$, using homogeneous
matrices in the affine case. For projective classes take
a Borel lift with determinant of modulus one, choosing a
sign by the first nonzero entry. The signs of different
products need not be consistent under multiplication.
Use $|\cdot|$ for a fixed coefficient norm. Write $Y'$ also
for the tail variable in formulas involving $w$.

\begin{lem}\label{ff:coarselemma}
For any integers $j_0\to\infty$ with $j_0=o(n)$ there is
a countable report $C_0=C_0(w)$ with representative $w_*$
such that
\begin{align}
   |w_*^{-1}w-\id|&\le 2^{-j_0},\label{ff:relative}\\
   H(C_0\mid Y)&=o(n),\qquad I(C_0;Y)=ns_Y+o(n).
                                                       \label{ff:coarseinfo}
\end{align}
In particular $H(C_0)=ns_Y+o(n)$.
\end{lem}
\begin{proof}
Take a maximal separated family of centres of mesh
$\epsilon=2^{-j_0}$ in the symmetric quantity
\[
                \max(|u^{-1}v-\id|,|v^{-1}u-\id|).
\]
It is countable by local compactness and second countability.
Report the first covering centre. Given any invertible
reference $z$, if $z^{-1}w$ and its inverse have size
at most $B\ge2$, at most $(C B^C/\epsilon)^C$ reports are
possible. Indeed the matrices $z^{-1}w_*$ and inverses
have size $O(B)$ and the former are Euclidean separated
by at least $c\epsilon/B$. This proves \eqref{ff:relative}
and the required packing estimate.

Use $U\Sigma V^{\mathsf T}$ for the singular decomposition
of the linear part of $w$, or of $w$ itself for flags,
and let $R$ be a measurable orthonormal frame of the output
flag $F$. In both cases $R$ is known given $Y$. Let $\beta$
be the minimum of the leading projection volumes of the
independent tail flag in the $V$-frame. It has
$\E|\log\beta|=O(1)$ uniformly in $n$ by the exterior
power estimates in Section~\ref{ff:conf}. For $i>j$,
\[
             |(U^{\mathsf T}R)_{ij}|
                    \le \beta^{-1}\sigma_i/\sigma_j .
\]
Indeed a unit vector in the $j$th output space is the image
of a vector of length at most $(\beta\sigma_j)^{-1}$ in the
$j$th input space, since the least stretch of the projection
is at least its absolute determinant. Thus
$\Sigma^{-1}U^{\mathsf T}R\Sigma$ and its inverse are
bounded by $C\beta^{-C}$, using its determinant.

Communicate the integer parts of all $\log\sigma_i$ at
cost $O(\log(n+1))$. They have first absolute moment $O(n)$,
and one can compare a nonnegative integer of mean $m$
with a geometric law of that mean to bound its entropy by
$\log(1+m)+O(1)$. Use the corresponding rounded diagonal
$\widehat\Sigma$ and let $z$ have linear part $R\widehat\Sigma$.
For affine maps also take translation $X$. Now $z^{-1}w$
and its inverse are bounded by $C\beta^{-C}$ in the flag
case and $C\beta^{-C}(1+\|Y'\|)$ in the affine case, since
$wY'=X$. The positive part of the logarithm of these
bounds has bounded expectation by Section~\ref{ff:aug}.
Communicate its ceiling as well. The packing estimate now
gives $H(C_0\mid Y)\le O(1+j_0+\log(n+1))$.
Thus $H(C_0)$ is finite and at most $ns_Y+o(n)$.

To bound $H(C_0)$ below, give the letters preceding step
$i$ as side information. Act by $w_*$ on zero or on an
independent uniform orthogonal flag and undo these preceding
letters. This predicts the observation starting at $i$.
The distance error tends to zero in probability as the
remaining length $n-i+1$ tends to infinity, uniformly in $n$.
For points the input before applying the remaining product
is $w^{-1}w_*(0)$, bounded, and the true input $Y'$ is tight.
Use contraction in probability of the remaining linear part.
For flags, conditionally on the word the perturbed initial
uniform flag has uniformly bounded density relative to the
uniform law, since $w^{-1}w_*$ lies in a compact set.
This input and the independent stationary flag approach the
same left singular flag after the remaining product by the
singular gaps and transversality, as in the preceding
projection estimate.

For any fixed finite continuity partition $\mathcal A$ of
$\mu$, the error in predicting its cell therefore tends
to zero. The auxiliary randomization is independent.
Consequently
\[
 H(C_0)=\sum_{i=1}^n I(g_i;C_0\mid g^{i-1})
              \ge n I(g_1;\mathcal A(Y))-o_{\mathcal A}(n).
\]
Indeed each summand dominates the information between
$g_i$ and the predicted label, and replacing that label
by the true one costs at most the binary entropy of the
error plus its probability times $\log|\mathcal A|$.
Take the supremum using increasing finite continuity
partitions generating the Borel field. This proves
\eqref{ff:coarseinfo}.
\end{proof}

\section{Tests at arbitrarily small distances}\label{ff:tree}
We recall the information argument of \cite[\S\S4--7]{PR}
and give it in a form suited to both groups and general
step laws. Within each coarse cell put $z(w)=w_*^{-1}w$.
The diameter is $O(2^{-j_0})$. In maximum norm,
\begin{equation}\label{ff:chart}
        |z(w)-z(v)|_\infty\asymp |v^{-1}w-\id|,
\end{equation}
since multiplication by $z(v)$ and its inverse has uniformly
bounded norm. We shall use a single observation
$\cO=(Y,g_{n+1},\ldots,g_{n+M})$. Its law given the word
depends only on $w$. For every large $l$, $j\ge C_1l$
and proposed product $v$, the test will need at most
$C_2 l$ future letters. Its acceptance probabilities
under the true product $w$ will satisfy
\begin{equation}\label{ff:test}
 \begin{cases}
    \ge b_0 & |v^{-1}w-\id|\le B 2^{-j-l},\\
    \le 2^{-\gamma l} &
       B^{-1}2^{-j-\tau l}\le |v^{-1}w-\id|\le B2^{-j}.
 \end{cases}
\end{equation}
Here $B$ is any sufficiently large fixed constant,
$0<\tau<1$, $\gamma,b_0>0$, and we use normalized
lifts for the projective products. We use the test also
for a word of length one, without a coarse cell.

\begin{lem}\label{ff:treelemma}
Assume \eqref{ff:test} holds. Under \eqref{ff:strictgap} the
step law is purely atomic. Moreover for each nonempty finite
set $E$ of atoms let $T_i$ give $g_i$ outside $E$ and
a blank symbol on $E$. Then
\begin{equation}\label{ff:masked}
                     H(W_n\mid T^n)\le n s_Y+o_E(n).
\end{equation}
\end{lem}
\begin{proof}
We begin by showing that the step law must be purely atomic.
Fix one large $l$ so that $2^{-\gamma l}<b_0/2$ and
take $M=\cf{C_2 l}$. At $n=1$ we have
$I(g_1;\cO)=I(g_1;Y\mid g_2,\ldots,g_{M+1})\le (M+1)s_Y$.
Thus for almost every step the observation law given
that step has a density in the separable space
$L^1(\law(\cO))$. If the step law is not purely atomic,
there are distinct lifts converging to a lift with
simultaneous $L^1$ convergence of these densities.
Indeed use a joint measurable density with the product
of the marginals as reference, and push the non-atomic
part forward by the pair consisting of the lift and the
density. The image is non-atomic and almost every point
belongs to its support in a separable metric space.
Use only steps where the conditional law is the one
obtained from an independent continuation. Apply
\eqref{ff:test} at the limiting lift $v$ and take $j$ with
$2^{-j-1}<|v^{-1}w-\id|\le 2^{-j}$ for each converging
alternative $w$. This gives a fixed total variation gap
for all sufficiently close alternatives, a contradiction.

\paragraph{Information remaining after a report.}
Take $k_1\to\infty$, $k_1=o(n)$, to be specified.
Let $A$ be a large integer fixed below,
$M=\cf{C_2 A k_1}$ and $j_0=\cf{C_1 A k_1}+1$. Use
Lemma~\ref{ff:coarselemma} at $j_0$ and put
\[
    C=(C_0,T^n,(\#\{i\le n:g_i=g\})_{g\in E}).
\]
The observation is conditionally independent of this
countable report given $w$, and $C_0$ is a function of
$w$. By \eqref{ff:exactinfo} and \eqref{ff:coarseinfo},
\begin{align*}
 I(w;\cO\mid C)&\le I(w;\cO\mid C_0)
       \le (n+M)s_Y-I(C_0;Y)=o(n).
\end{align*}
Indeed the future letters are independent of $w$ and the
information given these letters is at most the information
of all $n+M$ letters in $Y$. Given $C$ there are at most
$|E|^n$ possible products. We prove $H(w\mid C)=o(n)$
without any entropy assumption on $C$. This implies
\eqref{ff:masked} by communicating $C_0$ and the counts.

At step $j$ give the cell of $z(w)$ in the grid of mesh
$2^{-j-1}$ with a fresh independent uniform shift modulo
that mesh in each coordinate. Keep all previous answers,
starting at $j_0$ and continuing until all products are
distinguished. We
may continue formally for all $j$. Given the report there are finitely many
products and each path has only finitely many branchings. Denote
by $\cQ_j$ the information before step $j$, including the report
and all shifts. Write $p_j$ for one minus the largest conditional
child probability in the actual parent, $q_j$ for the actual
child probability and $J_j=-\log q_j$. Put
$\mathcal P=\sum_j\E p_j$. Children have bounded arity.

\paragraph{Pairs that split across a boundary.}
The conditional probability that two independent parent samples
split lies in $[p_j,2p_j]$. Let $N_j(u)$ be the mean probability
that they split at distance at most $2^{-j-u}$. For $u\ge1$,
\begin{equation}\label{ff:shortpair}
                 \sum_j N_j(u)\le C(u+1)2^{-u}\mathcal P.
\end{equation}
Indeed, for distances in $(2^{-j-v-1},2^{-j-v}]$ the new
shift splits with probability $O(2^{-v})$. Before revealing
the shift, the probability of belonging to this shell is at
most $2\sum_{i=j}^{j+v+C}\E p_i$ after averaging. Such a pair
must have separated by the indicated final level, so one of
the samples must have failed to follow the largest child at
some stage, with ties fixed. Each sample separately has the
correct marginal distribution at every later level. The
fresh shift is independent of membership in the shell.
Summation yields \eqref{ff:shortpair}.

Take a large constant $l_*$ and $u=\lf{\tau l_*}-2$. Pairs
farther apart than $2^{-j-u}$ have depth-$(j+l_*)$
descendants with observation laws separated by at least $b_0/2$
in total variation. Use a representative in the first descendant
and \eqref{ff:test}, allowing both descendant diameters. Use the triangle
inequality via the parent observation law and Pinsker's
inequality. The expected squared distance between the
two descendant laws is bounded by a constant times the
conditional information from the next $l_*$ levels of
answers. The chain rule counts each level at most $l_*$
times upon summing, so
\[
 \mathcal P\le \sum_j N_j(u)
             +C_{b_0}l_* I(w;\cO\mid C).
\]
Here all shifts are independent of the word and observation,
so including them costs no information. Choose $l_*$ large
enough to absorb the first term by \eqref{ff:shortpair}.
Thus $\mathcal P\lesssim I(w;\cO\mid C)$.

\paragraph{Surprise on small branches.}
We show that
\begin{equation}\label{ff:rare}
      \sum_j \E[J_j\ind_{\{J_j\le k_1\}}]
                    \lesssim I(w;\cO\mid C).
\end{equation}
The largest child and all nonlargest children of surprise below a
large constant $k_0$ cost $O_{k_0}(\mathcal P)$ in total expected
surprise. For the rest let $v$ be a child of parent $P$ of
probability $q$ relative to $P$, put $k=\cf{-\log q}$ and
$l=A k$. Choose
$0<\kappa_{\rm b}<\min(\gamma/3,\tau/10)$ and $A>4/\kappa_{\rm b}$.
Mark as heavy those descendants at level $j+l$ with conditional
probability at least $2^{-\kappa_{\rm b} l}$ in $P$. We use two conditions.
\begin{enumerate}[label=(\roman*)]
\item given $v$, at least half the mass goes to heavy descendants,
\item for one sample in $v$ and one independent sample in $P$,
the probability that the second is outside $v$ but within
$2^{-j-\tau l/2}$ of the first is at most $2^{-2\kappa_{\rm b} l}$.
\end{enumerate}
The expected surprise of failures of (ii), summed over all
levels, is bounded using \eqref{ff:shortpair} by
\[
   \sum_{k\ge k_0} k2^{2\kappa_{\rm b} l}\sum_j N_j(\tau l/2)
           = O(\mathcal P).
\]
Sampling the first product in $P$ supplies exactly the
weight $q$ of the child here.

For (i), work with all shifts fixed. The conditional expectation
of $2^{J_i/2}$ is the sum of the square roots of the child
probabilities, at most $1+C\sqrt{p_i}$. Divide by this upper
bound and multiply along a run of steps to obtain conditional
expectation at most one. In particular on the $l-1$ steps
immediately following $v$,
\[
  \pr\big\{\textstyle\sum J_i>\kappa_{\rm b} l/2,\
                \sum p_i<c l\mid v\big\}\le 2^{-c'l}
\]
for $c$ small, by Cauchy--Schwarz on the square roots.
By the uniform one-step moment bound, except with probability
$O(2^{-l})$, all runs of length $m\ge l-1$ starting just after
$v$ also satisfy $\sum J_i\le C' m$, for a large constant $C'$.
If (i) fails, with conditional probability at least $1/4$ the
interval $[j,j+l)$ has $\sum p_i\ge cl$ and the longer run
bounds hold. This uses $\kappa_{\rm b} l-k\ge\kappa_{\rm b} l/2$ and large $k_0$.

On each path mark these occurrences for failures of (i).
To bound the length of the union of marked intervals, greedily
take disjoint intervals in order of decreasing length and triple
the chosen intervals. This bounds the length by $(3/c)\sum_i p_i$. On
a connected component the first marked child has surprise
at most $k$, and its longer run bound controls the rest of
the component by $C'$ times its length. Hence the total
surprise at marked starts is $O(\sum_i p_i)$ on the path.
Averaging and using the conditional probability $1/4$ bounds
all failures of (i) by $O(\mathcal P)$.

For a remaining child use the union of the tests at one
representative of each heavy descendant inside it. The event
has probability at least $b_0/2$ given $v$. Given the parent
its probability is at most
\[
                q+2^{(\kappa_{\rm b}-\gamma)l}+2^{-\kappa_{\rm b} l}.
\]
Indeed, allow all of $v$ and charge at most $2^{-\gamma l}$
per test to separated alternatives. If an outside point is
too close to a representative, the entire corresponding heavy
descendant is within the relaxed radius in (ii), and this
descendant has probability at least $2^{-\kappa_{\rm b} l}$ even
conditional on $v$. This gives the last term. Binary data
processing therefore bounds the relative entropy of the
observation law at $v$ with respect to that at $P$ below by
$c'' k$. Summing these divergences with the child weights
costs at most $I(w;\cO\mid C)$ by the chain rule, proving
\eqref{ff:rare}.

\paragraph{Unbounded surprise.}
Choose a deterministic $r_n=o(n)$ such that, with probability
tending to one, at most $r_n$ different letters occur.
Indeed for a finite set $E'$ of atoms the expected number
is bounded by $|E'|+n\pr(g_1\notin E')$. This exceptional
event is visible from $C$ and on it the entropy still
costs at most $n\log |E|$ given the report.

In a fixed nonexceptional report, any nonzero distance in
the maximum norm in \eqref{ff:chart} is an integer polynomial
value in the entries of the at most $r_n$ different letters
and of the inverse reference. Use homogeneous entries for
affine maps, fixed normalized lifts for letters in the
projective case and an overall sign for each matrix product.
Select an entry attaining the maximum and its sign. These
polynomials have degree at most $n+1$, coefficients of size
$2^{O(n)}$ and at most
\[
         D_n=\binom{n+1+m_n}{m_n}=2^{o(n)}
            \qquad (m_n=O_d(r_n+1))
\]
available monomials, by the standard binomial bound.
Select one distance from each occupied shell
$(2^{-v-1},2^{-v}]$ of a fixed parity of $v$. In decreasing
order these decrease by factors strictly greater than two,
so all subset sums are distinct. With $r$ selected distances
the coefficient lists of the sums therefore give
\[
                    2^r\le (1+r2^{O(n)})^{D_n}.
\]
Since $r\le |E|^{2n}$ there are only $2^{o(n)}$ occupied
shells, uniformly in the report and in $j_0$.

A fixed pair in shell $v$ splits before step $v-n^2$
with probability $O(2^{-n^2})$ by summing over fresh shifts,
and must split by $v+O(1)$. Thus except on a set of shifts
of probability $2^{-n^2+O_E(n)}$, all splitting levels
belong to a set of size at most $b_n=2^{o(n)}$ uniformly.
The exceptional shifts cost at most $n\log |E|$ apiece.
At any one level, children of probability below $2^{-k_1}$
contribute at most $C k_1 2^{-k_1}$ in expected surprise
by bounded arity. Choose $k_1$ with $b_n k_1 2^{-k_1}=o(1)$.
This is possible with $k_1=o(n)$ since $b_n$ was bounded
independently of $j_0$. Together with \eqref{ff:rare} this
gives $H(w\mid C)=o(n)$, as required.
\end{proof}

\section{Lists along a direction}\label{ff:lists}

Let $q$ be the dimension of the observation space, $d$ in the
affine case and $d(d-1)/2$ in the flag case. 
Use dyadic cubes of side $2^{-h}$ for $[Y]_h$ and write
$H_h(Y)=H([Y]_h)$. On the compact smooth flag manifold
$\cF$ we use the ambient grid in the tuple of orthogonal
projection matrices. A finite collection of coordinate patches
with smaller interiors covering the manifold permits the use of
Euclidean coordinates on each sufficiently small ball, with
bounded derivatives and bounded inverse derivatives. All grids
at comparable mesh in such coordinates have bounded mutual
multiplicity, also on subsets of cells. Consequently the entropy
changes by $O(1)$ under these comparisons. The number of cells
of mesh $t$ meeting any ball of radius $u\ge t$ is
$O((u/t)^q)$ in dimension $q$.

In the affine case these entropies are finite by the
power moment of $X$ and the integer entropy bound in
Lemma~\ref{ff:coarselemma}. All constants below may depend
on the gap in \eqref{ff:strictgap}.
\begin{lem}\label{ff:increment}
There is a $\zeta>0$ such that for all large integers $L$ and
all $h\ge C L$,
\[
              H_{h+L}(Y)-H_h(Y)\le(q-\zeta)L .
\]
\end{lem}
\begin{proof}
List the positive costs $b_i$ as $c_i$ in the affine case and
$\lambda_i-\lambda_j$ for $i<j$ in the flag case. Take a prefix
length $n=\lf{L/\max b_i}$. We claim that
\begin{equation}\label{ff:incrementcost}
 H_{h+L}(Y)\le ns_Y+H_h(Y)
                   +\sum_i(L-n b_i)_++o(L).
\end{equation}
Condition on the prefix product at information cost at most
$ns_Y$ by \eqref{ff:exactinfo}, and communicate the $h$-cell of the
independent tail. For affine products the image of this cell
is covered by $O(\prod_i\max(1,2^L\sigma_i))$ fine cells by
the singular axes. Take expectations and use convergence in $L^1$ of
the normalized log singular values. Indeed their absolute
values are bounded by averages of integrable log norms.

For flags, use the right singular basis for the input flag.
Away from vanishing leading projection volumes a flag is the
span flag of the columns of a unique lower unitriangular
matrix $T$. In the left basis its image has matrix
$\Sigma T\Sigma^{-1}$. Thus the coordinate $T_{ji}$, $j>i$,
is multiplied by $\sigma_j/\sigma_i$. On input flags with
all leading projection volumes at least $\alpha$, the chart
and inverse chart on their ranges have Lipschitz bounds
$C\alpha^{-C}$. For the forward chart solve for the unique
vector of the $i$th space whose first $i$ coordinates form
the last coordinate vector. This uses a projected inverse
with least stretch at least $\alpha$. For the reverse chart
use the polynomial inverse of a unitriangular matrix and
orthogonal projection onto the column spans. These estimates
also hold at the output for the inverse chart since entries
have only decreased in modulus.

Take $\alpha=2^{-o(n)}$ tending to zero slowly enough that
the exceptional probability tends to zero. Cover the good
part of each coarse tail cell in the triangular coordinates,
then compare to the output grid. The log count is at most
\[
                   \sum_{i<j}(L+\log(\sigma_j/\sigma_i))_+
                       +o(n)+O(1).
\]
Off this set the global Lipschitz bound
$C\sigma_1/\sigma_d$ gives log count
$O(L+\log(\sigma_1/\sigma_d))$ independent of $h$, by
comparing distances of unit vectors to subspaces before
and after the map. Uniform integrability of the normalized
log singular values makes the exceptional contribution
$o(n)$, including a bit for membership. This proves \eqref{ff:incrementcost}.
In both cases the gap from $q L$ is
$n(\sum_i b_i-s_Y)+o(L)$, proving the lemma.
\end{proof}

\subsection{A conditional list in a cube}
Let $R=2^{-h}$, and use a coordinate chart about each coarse
cell meeting the support. In these coordinates divide by $R$
after recentering at a point $z$ of the cell. The rescaled cell
has bounded size. Use a nested fine grid of ambient mesh
$R2^{-L}$. In local coordinates write $\rho=2^{-L}$.
Fix any basis $v_1,\ldots,v_q$ of unit vectors with inverse
matrix norm at most a fixed $C_0$. Given the coarse cell,
let $H_i$ be the entropy of the longitudinal $\rho$-index in
direction $v_i$ conditional on the transverse $\rho$-indices
in an orthonormal frame for $v_i^\perp$. Then
\begin{equation}\label{ff:directions}
                \sum_i H_i\le H(\text{fine cell}\mid
                         \text{this coarse cell})+O_{C_0}(1).
\end{equation}
In the common oblique coordinates associated to the basis, the
transverse partition for $v_i$ is comparable with the grid on
the indices other than $i$. The full grids are comparable as
well. The claim follows by subtracting the transverse entropy
and applying the chain rule, since conditioning on all other
indices costs no more entropy than conditioning on preceding
indices alone.

To specify the directions, use a finite-dimensional Euclidean
space $V$ with a probability $\nu_0$ on $\Pj(V)$ whose support
spans $V$. For each cell reference $z$ let
$B_z:V\to\R^q$ be the coordinate derivative of the relevant
infinitesimal action at $z$, defined in the following two ways.
\begin{itemize}
\item for the affine observation, $V=\R^d$ acts by translations,
\item for flags, $V=\mat(\R)$ acts by $z\mapsto\exp(tU)z$,
      differentiated at $t=0$.
\end{itemize}
The derivatives are onto, in the second case by transitivity.
For $\xi\in\Pj(V)$ write $\widehat\xi$ for either unit lift.
There are $q$ open patches of positive $\nu_0$-mass such that
any choice of one point in each gives a well-conditioned basis
of directions $[B_z\widehat\xi]$ and all the image lengths
are bounded below. Indeed first pick a basis of images in the
support and then shrink neighbourhoods. By compactness for flags and translation invariance for points one can
use finitely many collections of patches, with uniform constants,
and smaller open patches having positive mass and closures
inside the original ones.

Take a maximal $2^{-2l}$-separated net of $\Pj(V)$, with
$L$ between $l/2$ and $l$. In every coarse cell and for each
net point $\xi$ with $|B_z\widehat\xi|\ge c_0$ (a fixed small
threshold), use its direction for the longitudinal and transverse
grids. In each transverse column list the longitudinal intervals
of conditional probability at least $2^{-(1-\kappa)L}$.
Empty columns and directions below the threshold have empty
lists. The lists specify subsets of the actual cell, and each
column has at most $2^{(1-\kappa)L}$ entries.

\begin{lem}\label{ff:true}
For some fixed $\kappa,b_0>0$ and all large $l$, a point with
the observation law belongs to a listed box with probability
at least $2b_0$ when the net point is the nearest to an
independent direction of law converging weakly to $\nu_0$.
The bound holds uniformly in $h\ge CL$.
\end{lem}
\begin{proof}
By Lemma~\ref{ff:increment} a positive fraction of the coarse
mass is on cells whose fine entropy is at most
$(q-\zeta/2)L$. In any such cell one of the original patches
has $H_i\le(1-2\kappa)L$ for \emph{every} net direction in
that patch, by \eqref{ff:directions} and small fixed $\kappa$.
Otherwise one could choose a violating net point in each
patch simultaneously. Markov's inequality on conditional
surprise shows that each such direction lists a fixed positive
fraction of the cell mass. The independent direction has
uniformly positive probability of falling in the associated
smaller patch, by weak convergence and finiteness. Its nearest
net point is in the original patch. This proves the assertion.
\end{proof}

\section{Radial motion with a scalar factor}\label{ff:renew}
We give a high frequency estimate that treats the true
scale of an affine product, including its determinant.
This avoids counting determinant values or conditioning a
random walk on their product. The argument is a version
of Li's spectral gap proof \cite[\S4, especially
Propositions~4.22 and~4.23]{Li}. We give the details
because a scalar factor correlated with the projective
motion is essential here.

\subsection{Matrix estimates}\label{ff:ld}
Let $S_N$ denote the action of a product of $N$ independent
matrices of a common Zariski dense law on $\SL_d(\R)$
with an exponential moment. Use the standard representation
on $V=\R^d$ or the adjoint representation on
$V=\mat(\R)$ with the Euclidean matrix norm. Both are
irreducible and proximal. The latter assertions follow from
simplicity of the Lie algebra and the action of a diagonal
element with strictly decreasing positive entries.
The norms are invariant under orthogonal factors and the
diagonal actions are diagonal in orthonormal weight bases.
The stationary law $\nu_0$ on $\Pj(V)$ is the line of
the stationary flag in the standard case. In the adjoint
case it is the law of the line of $e_1 e_d^{\mathsf T}$
for an orthonormal frame of that flag. This rank-one
trace-zero line transports equivariantly, and its law is
stationary and hence unique. In both cases the support
spans $V$.

Use also the exterior powers of the standard representation
and the inverse and transpose walks. We recall the following
consequences of \cite[Propositions~2.53, 2.54 and~2.56]{Li}.
Off sets of exponentially small probability, standard log
singular values lie within $\epsilon N$ of their Lyapunov
predictions for any fixed $\epsilon>0$. In the adjoint
action the singular values off the diagonal subspace are
all pairwise ratios, with a simple maximum, and on the
diagonal part the stretch is one, in singular frames.
In each representation used above the first two singular
values therefore have exponentially small ratio of second
to first outside such exceptions. The projection of a
fixed unit vector onto the leading right axis has length
at least $2^{-\epsilon N}$ with the same type of probability
bound, uniformly in the vector. Thus its image has norm at
least $2^{-\epsilon N}\|S_N\|$, and for small $\epsilon$
its image line is exponentially close to the leading left
axis. Applying this to an independent stationary vector
couples that axis to $\nu_0$ with exponentially small
distance except for exponentially small probability.
Analogous couplings for leading planes use exterior powers.
All these estimates hold for the positive returns of
Section~\ref{ff:conf}. One can add back the log determinant
scale in the affine case by the exponential deviation
bound for sums of independent variables with an exponential
moment.

\subsection{Uniformity in the marks}
Let a one-step matrix $S$ in either representation carry
a real mark $b$ with arbitrary dependence on the matrix,
the marked steps being i.i.d. Put
\[
  \sigma(S,x)=\log(\|Sv\|/\|v\|),\quad x=[v],\qquad
  P_t f(x)=\E e^{\mathrm i t(\sigma(S,x)+b)} f(Sx).
\]
We use the projective sine distance. The following bound
is uniform over all conditional laws of the mark.

\begin{lem}\label{ff:twist}
There are $\alpha,c>0$ and $C>1$ such that if $|t|\ge C$,
$N\ge C\log |t|$, then
\[
        \|P_t^N f\|_\infty
                 \le C e^{-cN}\big(\|f\|_\infty+
                                  |t|^{-\alpha}[f]_\alpha\big)
\]
with $[f]_\alpha$ the H\"older seminorm.
\end{lem}
\begin{proof}
First, for small $\alpha>0$ we have
\begin{equation}\label{ff:projcont}
     \E\dist(S_n x,S_n y)^\alpha
                        \le C e^{-cn}\dist(x,y)^\alpha .
\end{equation}
Indeed for unit lifts $v,w$ the distance ratio is at most
$\|\bigwedge^2 S_n\|/(\|S_nv\|\|S_nw\|)$. By the preceding
estimates this is exponentially small except with exponentially
small probability. On the exception use the squared condition
number, Cauchy--Schwarz and the exponential moment, taking
$\alpha$ small. Since $\sigma(S,\cdot)$ has Lipschitz norm
in differences at most $C\|S\|\|S^{-1}\|$, telescoping the
phases along the walk gives
\begin{align}
  [P_t^n f]_\alpha
        &\le C|t|^\alpha\|f\|_\infty+C e^{-cn}[f]_\alpha,
                                                    \label{ff:DF}\\
  \big\|P_0^n f-\textstyle\int f\,d\nu_0\big\|_\infty
        &\le C e^{-cn}[f]_\alpha.                  \label{ff:mix0}
\end{align}
For the first bound, couple the steps at both starting
points. The marks disappear from each phase difference.
Use $|e^{\mathrm i u}-e^{\mathrm i v}|\le2|u-v|^\alpha$
and sum \eqref{ff:projcont} at times $0,\ldots,n-1$, using
independence of the next step. For the second, couple the
other initial point in stationarity.

Write $T=|t|$ and suppose $\|f\|_\infty+T^{-\alpha}[f]_\alpha
\le1$. For $n=\cf{C_0\log T}$ with $C_0$ large we claim
\begin{equation}\label{ff:pairmix}
                         \int |P_t^n f|^2\,d\nu_0\le C T^{-c}.
\end{equation}
Expand with two independent marked products $S_n,S_n'$.
For each pair the marks contribute a constant phase.
It suffices to bound, on average, the absolute value of
\[
 \int e^{\mathrm i t(\sigma(S_n,x)-\sigma(S_n',x))}
                 f(S_nx)\overline{f(S_n'x)}\,d\nu_0(x).
\]
We verify the Fourier conditions explicitly for these
two representations.

Put $\delta=T^{-\rho}$ with $\rho>0$ small. For the
underlying standard products let $a,a'$ be their top
right singular unit vectors and $b_*,b_*'$ the bottom
ones. We may assume
\[
       |a\wedge a'|,\ |b_*\wedge b_*'|\ge\delta
\]
and the stated exponential singular gaps, with exception
of probability $O(T^{-c})$. Indeed the top right axis
is coupled to a stationary line of the transpose walk,
and the bottom to one of the inverse walk. For either,
the mass within $2\delta$ of any fixed line is $O(\delta^c)$
by the hyperplane bound and $d\ge2$. Apply independence
of the two products.

Use an orthonormal frame $e_1,\ldots,e_d$ of the flag
giving $x$. Restrict the integral by smooth cutoffs
vanishing below $\delta^2$ and equal to one above
$2\delta^2$ on each of the quantities
\[
 |\ip a{e_1}|,\quad|\ip {a'}{e_1}|,\quad
       |\ip{a\wedge a'}{e_1\wedge e_2}|
\]
and, in the adjoint case, also on the three obtained
by replacing $(a,a',e_1,e_2)$ by
$(b_*,b_*',e_d,e_{d-1})$. Use even cutoffs to avoid sign
choices. The cost is $O(\delta^c)$ by the exterior
hyperplane bound, also for the dual flag, normalizing the
wedges first. In dimension two the wedge bound is automatic.
On this support the two factors involving $f$ may be replaced
by their values at the two leading left axes, with error
$O(T^{-c})$. Up to a constant the phase difference of
log norms may be replaced by
\begin{equation}\label{ff:logphase}
 \log\frac{|\ip a{e_1}|}{|\ip {a'}{e_1}|}
  +\ind_{\rm ad}\log\frac{|\ip{b_*}{e_d}|}{|\ip{b_*'}{e_d}|}
\end{equation}
with error $O(T^{-2})$, where $\ind_{\rm ad}$ denotes the
adjoint case. Indeed the projection on the leading right
axis is the indicated factor or product of two factors,
at least $\delta^4$. All other singular contributions
relative to the first are $O(e^{-cn}\delta^{-4})$. Take
$C_0$ sufficiently large for the phase and the H\"older
error in $f$.

For the standard term the simple derivative rotating
$e_1$ towards $e_2$ has absolute value
\[
 \frac{|\ip{a\wedge a'}{e_1\wedge e_2}|}
 {(\ln 2)|\ip a{e_1}\ip {a'}{e_1}|}.
\]
For $d>2$ the adjoint term adds just the analogous derivative
in the last simple root. For $d=2$ the two terms coincide,
so their derivatives add. Every active derivative has size
between $c\delta^2$ and $C\delta^{-C}$ on the cutoff
support. In local sign conventions they have Lipschitz
constants $O(\delta^{-C})$ in a $\delta^{C}$ neighbourhood
for a sufficiently large $C$. The phase itself is Lipschitz
there with polynomial cost in the distances on just the
active planes, since it depends only on the associated
lines or normal lines. All other simple derivatives vanish.
One can extend the phase smoothly by truncating each log
away from that neighbourhood. These bounds and the
polynomial Lipschitz bounds for the cutoff give precisely
the four conditions of \cite[Definition~4.1]{Li} with
constant $T^{\epsilon_0}$ for $\rho$ small enough, using
the lower bounds also to divide by the supremum of each
active derivative. Apply \cite[Theorem~1.7]{Li} at frequency
$T$, incorporating the sign in the phase and taking the
product of cutoffs as amplitude. This gives a power saving
uniform in the retained pair. Including all exceptions
proves \eqref{ff:pairmix}.

For $m=\cf{C_3\log T}$ with $C_3$ large, the supremum
of $|P_t^{n+m}f|$ is bounded by that of $P_0^m|P_t^n f|$.
Apply \eqref{ff:mix0}, \eqref{ff:DF} and \eqref{ff:pairmix} to
bound this by $C T^{-c}$ after decreasing $c$.
Apply \eqref{ff:DF} once more for another $m$ steps.
The operator over $n+2m$ steps therefore has norm
$O(T^{-c})$ for $\|\cdot\|_\infty+T^{-\alpha}[\cdot]_\alpha$.
Iteration, using the supremum bound for the remainder,
proves the lemma.
\end{proof}

\begin{cor}\label{ff:shorttime}
Suppose $f$ on $\Pj(V)\times\R$ is supported in the
second coordinate in $[-1,2]$, with
$\|f\|_{C^4}\le e^{C' l}$ and
$\sup_\xi\int |f(\xi,u)|\,du\le 2^{-\gamma' l}$.
Write $b^{(N)}$ for the sum of the marks. For every
sufficiently large fixed integer $K$, at $N=Kl$ one has
uniformly in $z\in\R$ and $x\in\Pj(V)$
\begin{equation}\label{ff:renewcost}
   |\E f(S_N x,\sigma(S_N,x)+b^{(N)}-z)|\le C 2^{-c' l}
\end{equation}
with $c'>0$.
\end{cor}
\begin{proof}
In Fourier inversion in the real coordinate, the contribution
of $|t|\le 2^{\gamma'l/2}$ is $O(2^{-\gamma'l/2})$ by
the uniform integral bound. The contribution beyond
$e^{C_4l}$ is $O(e^{-l})$ by three integrations by parts,
taking $C_4$ sufficiently large. In between, apply
Lemma~\ref{ff:twist} to the Fourier transform, with H\"older
norm at most $C e^{C'l}$. The integral is bounded by
$C e^{(C'+C_4)l-c K l}$ for sufficiently large $K$.
\end{proof}

\subsection{A uniform hit bound}\label{ff:hit}
Fix $l$ large and $0<\tau<1/20$ small, and put
$L=\lf{(1-2\tau)l}$. We take $h\ge 5l$ and $R=2^{-h}$.
The lists of Section~\ref{ff:lists} use the stationary
law $\nu_0$ from Section~\ref{ff:ld}, $V$ and $B_z$. Suppose the true tail point is $y$.
Consider a displacement with direction $\xi$, radius parameter
$u\in[0,1]$, and size $R r(u)$, where
\begin{equation}\label{ff:range}
 r(u)=r_*2^u,\qquad
           2^{-5\tau l}/C\le r(u)\le C2^{2\tau l}
                   \quad(-1\le u\le2).
\end{equation}
The motion is translation by $\pm Rr(u)\widehat\xi$ in the
affine case and the action of
$\exp(\pm Rr(u)\widehat\xi)$ in the flag case.
Say there is a hit when the resulting point is within
$C R2^{-L}$ of a listed box for a net point $\xi_0$ at
distance at most $C2^{-2l}$ from $\xi$.

\begin{lem}\label{ff:hits}
For any fixed $y,r_*$ as above there is a smooth nonnegative
majorant $f_y(\xi,u)$ for the hit, supported in
$\Pj(V)\times[-1,2]$, with
\begin{equation}\label{ff:major}
   \|f_y\|_{C^4}\le e^{C'l},\qquad
   \sup_{\xi}\int f_y(\xi,u)\,du\le 2^{-\gamma' l}.
\end{equation}
Here $\gamma'>0$ for $\tau$ small enough in terms of $\kappa,q$.
The constants are independent of $h$ and $r_*$.
\end{lem}
\begin{proof}
Only cells meeting a ball of radius $O(R2^{2\tau l})$ about $y$
can contribute. There are $O(2^{2q\tau l})$ such cells. In any
of their charts, with coordinates rescaled by $R$, the displaced
point for directions near $\xi_0$ equals
\[
            y_{\rm loc}\ \pm r(u) B_z\widehat{\xi_0}
                        +O(2^{-L}).
\]
Indeed the original chart Taylor error divided by $R$ is
$O(R2^{4\tau l})$, including the change of derivative from $y$
to $z$. Replacing the direction costs $O(2^{2\tau l-2l})$.
Use both signs. For any one cell and eligible net point only
$O(1)$ transverse columns can occur. In each such column thicken
each listed longitudinal interval by a constant times $2^{-L}$.
Its preimage in $u$ has length at most $C2^{-L+5\tau l}$,
since the longitudinal speed is at least a constant times
$2^{-5\tau l}$.

Use smooth cutoffs on a further fixed enlargement of these
intervals, evaluated at the longitudinal coordinate above.
Multiply by a smooth bump about the net point of radius
$O(2^{-2l})$ equal to one on the required neighbourhood,
and by a cutoff equal to one on $[0,1]$ supported in $[-1,2]$.
Sum over cells, net points, columns, signs and intervals.
All derivatives through order four are bounded by $e^{O(l)}$,
as is the number of summands. For each $\xi$ the angular
bumps have bounded multiplicity. Hence the integral for fixed $\xi$ is
\[
              O(2^{2q\tau l}\,2^{(1-\kappa)L}\,2^{-L+5\tau l}).
\]
This proves the lemma by choosing $\tau$ sufficiently small.
\end{proof}

\section{Polynomial estimates for the point and flag}\label{ff:fields}
We will need an estimate involving both the affine point
and a direction. We give a form also useful for nonlinear
observations. Write $p_k$ for a unit simple exterior vector
of the leading $k$-space $L_k$ in $F$. Use either sign,
since only absolute values will matter. Fix nonnegative
integers $m,m_1,\ldots,m_{d-1}$. Let $Z=Z(X,F)$ be the
tensor of all monomials in $X$ through degree $m$ with
\[
                         \bigotimes_{k=1}^{d-1}p_k^{\otimes m_k}.
\]
In the flag problem take $m=0$, omitting the point.
Work on the linear span $\mathcal E$ of such tensors
over all points and flags, with the induced Euclidean norm.
This convention accounts for polynomial identities on flags.

\begin{lem}\label{ff:poly}
For some $C,\alpha>0$, uniformly in functionals of norm one
on $\mathcal E$,
\begin{equation}\label{ff:power}
                 \pr\{|v Z|\le t\}\le C t^\alpha,\qquad 0<t<1.
\end{equation}
In particular for affine fields $U$ of coefficient norm one,
with $\widehat N$ a unit normal to $L_{d-1}$,
\begin{equation}\label{ff:normal}
             \pr\{|\ip{\widehat N}{U(X)}|\le t\}\le C t^\alpha .
\end{equation}
\end{lem}
\begin{proof}
The support spans $\mathcal E$ up to the harmless signs.
For flags, the support is forward invariant and Zariski
dense by the action of the normalized positive products.
For the affine problem use Theorem~\ref{ff:affine} at $r=0$,
since $D>0$. On the triangular flag chart multiplication
by the lengths of the exterior representatives clears all
normalizations in a linear relation, making it polynomial.
Vanishing throughout this chart implies vanishing everywhere
by density. By compactness, there are $\delta,p_0>0$ with
$\pr(|v Z|>4\delta)>2p_0$ for every such $v$.

Use the opposite readings of blocks in \cite[\S4]{Plane}.
A word $w$ acts by a linear isomorphism $M_w$ of $\mathcal E$
before normalizing the exterior factors. Use the matrix for
affine substitution in the monomial column and the exterior
powers of the linear part. The norms and inverse norms of
$M_w$ are bounded by fixed polynomials in the norms of the
homogeneous matrix and its inverse. We take independent
blocks of a large fixed number of positive returns. Let
$Z_w$ be the tensor formed using the leading left singular
flag of the block and, when present, the translation $b_w$
as its point.

\paragraph{Controlling unbounded input points.}
In the affine case, read successive independent blocks
in reverse order starting from a stationary point.
For any prescribed $\eta>0$ there is $B<\infty$, uniform
in all sufficiently large block lengths in returns,
such that along $h$ blocks fewer than $\eta h$ inputs
have norm above $B$ except with probability $O(e^{-ch})$.
Indeed the returned law has negative top exponent and
an exponential log moment, so as in Section~\ref{ff:aug},
for some small $p>0$ the products satisfy
$\E\|A_w\|^p\le a<1$ for all large lengths, with
$\sup_w\E\|b_w\|^p<\infty$ where the supremum is over
lengths. We take $p\le1$ small enough that $\E\|X\|^p<\infty$.
For $V(x)=1+\epsilon\|x\|^p$ we therefore have
\[
 \E V(w x)\le1+C\epsilon+a\epsilon\|x\|^p
                 \le (1+C\epsilon)V(x).
\]
Outside a sufficiently large ball the last factor
$1+C\epsilon$ can be replaced by $a'=(1+a)/2$. If $N_h$
counts inputs outside, iteration gives
\[
   \E\!\left[V(X_h)(a')^{-N_h}\right]
                   \le (1+C\epsilon)^h \E V(X)
\]
for the final point $X_h$. Choose $\epsilon$ small before
$B$ so $(a')^\eta(1+C\epsilon)<1$, proving the assertion.

\paragraph{Two readings.}
Take $\eta=p_0/8$ and fix the resulting bound on inputs.
For each bounded input point and each fixed flag the
actual output tensor differs up to sign from $Z_w$ by
at most $\delta$ except with probability below $p_0/8$
for all large block lengths. This holds uniformly over
these inputs by Section~\ref{ff:ld} and contraction of the
linear part. To pass to tensors one may first restrict
to a large ball for $b_w$ by its uniform power moment,
then use uniform continuity there. For an independent
stationary input the approximation holds in probability
as the block length grows, by tightness. Thus for a
sufficiently large fixed block length
$\pr(|v Z_w|>3\delta)\ge p_0$ uniformly.

Take $h$ such blocks. Read in forward word order after
a prefix $P$ with the functional $v_P=v M_P/\|v M_P\|$
for the next block. Except with exponentially small
probability at least $p_0 h/2$ tests $|v_P Z_w|>3\delta$
succeed by the bounded-increment martingale inequality.
Read in reverse from the independent tail point and flag.
The number of approximation failures at bounded inputs
is less than $p_0 h/4$ off another exponentially small
exception by the same inequality, since each input is
then already known. Together with the bound on unbounded
inputs, some block succeeds in both readings. For flags
alone there is no truncation. For the true tensor $Z'$
starting at this block, $|v_P Z'|>2\delta$. The norms
of $M_P^{-1}$ and all exterior normalizing factors at $P$
are bounded by $e^{Ch}$ except with exponentially small
probability, by the exponential moments. The identity
\[
       Z=\pm M_P Z'
           \Big/\prod_{k=1}^{d-1}
                   \|(\textstyle\bigwedge^k A_P)p_k'\|^{m_k}
\]
therefore gives $|v Z|\ge 2\delta e^{-C'h}$. Varying $h$
proves \eqref{ff:power}. For \eqref{ff:normal} use $m=m_{d-1}=1$,
the other powers zero and Hodge duality. These fields act
injectively as functionals, so the norms are comparable.
\end{proof}

\section{Exact products from one future}\label{ff:finish}
We construct the tests \eqref{ff:test}. The observation consists
of the point or flag $wY_0$ observed at the start of the word and a
short piece of the independent future coding $Y_0$.
Write $\Delta=2^{-j}$ and take the constants in the following
order. First fix the list constants and a sufficiently small
$\tau$ for Lemma~\ref{ff:hits}. In the affine case take a large
constant $A_0$ as below. Then take $K$ sufficiently large
in \eqref{ff:renewcost}, and finally require $j\ge C_1 l$ for
a sufficiently large $C_1$. All constants are independent of
the depth $j$. The constants used within Lemma~\ref{ff:treelemma},
including $\kappa_{\rm b}$, $A$ and the sequence $k_1$,
are chosen only after the resulting test exponent $\gamma$.
The two parameters $\kappa_{\rm b}$ and $\kappa$ have
different roles.

\subsection{The common test}
In the projective problem we can read positive returns
directly from classes when $d$ is even. For odd $d$ use
the determinant-one lift for each future letter and take
every step as a return. These lifts of the support generate
a Zariski dense semigroup since all original positive
normalized words are among their products. For even $d$
all choices of signs give the same adjoint action,
so the estimates may be proved with the original lifts.
In the flag case take $G=V_0$ consisting of $K l$ positive
returns. In the affine case first take an independent word
$H$ of $A_0l$ positive returns, then $V_0$ of $K l$ further
returns, and put $G=HV_0$. Here $K,A_0$ are integers. In
both cases reject if $G$ uses more than $C_2l$ original letters,
at an exponentially small cost for $C_2$ large enough.
At the uncapped stopping time write $Y_0=G y$, where $y$
has the original observation law independently of $G$.

Let $S_N$ with $N=Kl$ be the determinant-normalized inverse of
the linear part of $V_0$ in the standard representation for
the affine case and in the adjoint representation for the flag
case. Thus in the affine case
$S_N=|\det A_{V_0}|^{1/d} A_{V_0}^{-1}$, and in the flag case
$S_N U=A_{V_0}^{-1} U A_{V_0}$. Use the net point nearest the
top left singular axis of $S_N$ for the list. This choice is
known to the test. Put
\[
  B_G=\begin{cases}
          \|A_G^{-1}\| &\text{in the affine case},\\
          \|S_N\| &\text{in the flag case}.
       \end{cases}
\]
Choose a deterministic integer $m_0$ equal to the rounded
Lyapunov prediction for $\log B_G$ at the prescribed number
of returns. In particular
\begin{equation}\label{ff:BG}
                 |\log B_G-m_0|\le \tau l/2
\end{equation}
with exponential error, allowing the rate to depend on $K,A_0$.
Take $h=j-m_0\ge5l$ and $R=2^{-h}=\Delta 2^{m_0}$.
We may increase $C_1$ to meet the scale condition of
Lemma~\ref{ff:increment}. For a proposed product $v$ test whether
\begin{equation}\label{ff:tested}
                         G^{-1}v^{-1}wY_0
\end{equation}
lies within $C R2^{-L}$ of the list, $L=\lf{(1-2\tau)l}$.
Everything needed here is observable.

\subsection{Motion on flags}
For either distance range in \eqref{ff:test}, $v^{-1}w$ is
close to the identity and has determinant of modulus one,
hence determinant one. Write $v^{-1}w=\exp(\Delta U)$ with
$U$ traceless and $|U|\asymp\Delta^{-1}|v^{-1}w-\id|$. The tested
flag is exactly
\[
                            \exp(\Delta S_N U)y .
\]
On the near branch of \eqref{ff:test}, $|U|\le C2^{-l}$, so the
displacement is at most $C R2^{-L}$ on \eqref{ff:BG}. The list
hit probability is at least $b_0$ by Lemma~\ref{ff:true} and
Section~\ref{ff:ld}, after the exceptional probabilities.

On the far branch, $c 2^{-\tau l}\le|U|\le C$. Put $v_0=U$.
By Section~\ref{ff:ld}, except with exponential error,
\[
             \|S_N v_0\|\ge 2^{-\tau l}\|S_N\|\,\|v_0\|,
\]
and $[S_N v_0]$ is within $2^{-2l}$ of the observed axis, for
$K$ large. In particular the displacement parameter
$2^{-m_0}\|S_Nv_0\|$ is between $c2^{-3\tau l}$ and
$C2^{\tau l}$. The marked Fourier bound will handle this case.

\subsection{Motion in the affine space}
Write $v^{-1}w=\id+\Delta U$ with $U$ an affine field satisfying
the same near or far norm bounds. On the near branch take $\|Y_0\|\le2^{\tau l/2}$,
with exponential error by the power moment. Together with
\eqref{ff:BG} this gives a displacement at most $C R2^{-L}$
and the same lower bound on acceptance. On the far branch,
\eqref{ff:tested} becomes
\begin{equation}\label{ff:approx}
      y+\Delta A_{V_0}^{-1} v_0+O(R2^{-L}),\qquad
                           v_0=A_H^{-1}U(b_H).
\end{equation}
Indeed $Y_0-b_H=A_H V_0(y)$ has norm at most $2^{-2l}$
with exponential error for $A_0$ large enough, since
$V_0(y)$ has the stationary law and $A_H$ typically
contracts exponentially in $A_0l$. This input error costs
at most $C\Delta B_G 2^{-2l}$ after pullback.

With exponential error over $H$ alone we have
$\|b_H\|\le 2^{\tau l/2}$ by the uniform power moment and
\begin{equation}\label{ff:escapeH}
          \|v_0\|\ge 2^{-2\tau l}\|A_H^{-1}\|.
\end{equation}
Use the component of $U(b_H)$ on the last left singular axis
of $A_H$. Couple $b_H$ and that axis with the stationary point
and normal from the same word, using an independent continuation.
For $A_0$ sufficiently large the point error and
the angular error up to sign are $O(2^{-2l})$ with
exponential error by the tail moment and Section~\ref{ff:ld}
in degree $d-1$. Even after multiplication by
$O(1+\|b_H\|)$ this is negligible here. Apply
\eqref{ff:normal} to $U/|U|$ at threshold $C2^{-\tau l}$,
with the constant larger than the reciprocal far-branch
constant in the norm bound. The conclusion
\eqref{ff:escapeH} depends only on $H$, so $V_0$ can now be
sampled independently.

For fixed good $H$, Section~\ref{ff:ld} again gives
$\|S_N v_0\|\ge2^{-\tau l}\|S_N\|\,\|v_0\|$ and the required
$2^{-2l}$ angular proximity, except with exponential error.
By submultiplicativity and \eqref{ff:escapeH} we get
\[
 2^{-3\tau l}B_G\le\|A_{V_0}^{-1}v_0\|\le C 2^{\tau l/2} B_G .
\]
For the upper bound use $A_{V_0}^{-1}v_0=A_G^{-1}U(b_H)$.
Thus the displacement parameter relative to $R$ lies between
$2^{-4\tau l}$ and $C2^{\tau l}$ on \eqref{ff:BG}.

\subsection{Completing the test}
Fix the independent tail $y$ and, in the affine case,
a retained $H$. Put $x=[v_0]$. Use the mark zero for
flags and, in the affine problem, the mark
$-d^{-1}\log|\det A|$ for each returned forward block
with linear part $A$ whose normalized inverse acts in $S_N$.
Then with
\[
        a=\sigma(S_N,x)+b^{(N)},\qquad t=\lf{a},\quad u=a-t,
\]
the displacement parameter relative to $R$ is exactly
\[
                       r(u)=2^{-m_0}\|v_0\|\,2^{t+u}.
\]
Outside an exceptional event of exponentially small
probability $|t|\le C K l$ by the norm and inverse norm
bounds. For each integer $t$ compatible with the earlier
radial bounds for \emph{some} $0\le u<1$, \eqref{ff:range}
holds throughout $[-1,2]$ for large $l$. The observed
net direction is within $2\cdot2^{-2l}$ of $S_N x$.
Thus far-branch acceptance away from the exceptional sets
gives a hit in Lemma~\ref{ff:hits}, allowing for \eqref{ff:approx}.
For each such $t$ apply \eqref{ff:renewcost} with $z=t$
to the majorant from \eqref{ff:major}. Drop all restrictions
on the remaining blocks when taking this upper bound.
In particular no conditioning on the marks or the return
lengths is needed. The constants in the majorant were
independent of $K$. Summing over $O(Kl+1)$ integers and
averaging in $y$ and $H$ proves the second bound of
\eqref{ff:test}, completing its proof.

\clearpage
\section{Identification of the position tail}\label{ff:tailend}
Under \eqref{ff:strictgap}, Lemma~\ref{ff:treelemma} now applies.
Continue to use its finite set $E$ and masked steps $T_i$.
This is precisely the situation of Theorem~\ref{rec:walk},
with constant old marks. Future masks after time $n$ are
independent of the masked prefix, so conditioning on them
does not change $H(W_n\mid T^n)$. Let $E$ exhaust the atoms.
For any prescribed tolerance first choose $E$ with small
exceptional probability and then $n$ large in \eqref{ff:masked}.
Converting from nats to bits gives $h_{\rm t}\le s_Y$.

Together with \eqref{ff:exactinfo}
this proves \eqref{ff:tails}, including the case
$s_Y=B_Y$ where only \eqref{ff:exactinfo} is needed.
Atomicity under \eqref{ff:strictgap} gives the assertion
about non-atomic components.

Finally suppose $h_{\rm t}\le B_Y$, so $s_Y=h_{\rm t}$
even at the endpoint. The limit $Y$ is tail measurable and
its update is the action of an invertible element.
Proposition~\ref{rec:tailtest} gives
$\mathcal T=\sigma(Y)$ modulo null sets, completing
Theorem~\ref{ff:exact}.

\begin{ex}\label{ff:inftail}
Here all finite product entropies are infinite, yet
$h_{\rm t}<\infty$. In dimension $d\ge2$ take $A$ uniform
on $(I+E_{ij})/4$ for $i\ne j$. Independently choose
$k\ge2$ with probabilities proportional to $1/(k^2\log k)$
and take the translation $2^{-k}m e_1$ with $m$ uniform on
the odd integers in $(0,2^k)$. These maps are uniformly
contracting, have bounded parameters and have no common
fixed point. Their normalized linear parts generate a
Zariski dense semigroup because the powers of each elementary
shear are Zariski dense in its one-parameter group. The step
entropy is at least $\E(k-1)=\infty$, and conditioning
on all but the first letter gives $H(W_n)=\infty$.

Nevertheless $\pr(\max_{i\le n} k_i>n)=O(1/\log n)$.
On the complement all product entries are bounded and
belong to $2^{-3n}\Z$, hence take at most $2^{C_d n}$
joint values. With the masks of Lemma~\ref{ff:treelemma},
the exceptional event costs at most $n\log|E|$ given the
masks and the event. Therefore
$H(W_n\mid T^n)\le C_d n+o_E(n)$ for every finite $E$.
Theorem~\ref{rec:walk} now gives $h_{\rm t}\le C_d$. This argument does
not assume a strict deficit.
\end{ex}

\clearpage
\section{A singular plane law that remembers every letter}\label{ap:phase}

Here the plane can remember the entire word even when its law has
dimension two. We verify the information hypothesis of
\cite[Corollary~23.3]{CriticalGauges} for the matrices of that paper,
\[
 A=\operatorname{diag}(1,5/6,75/101),\qquad
 B=A+\frac{1}{1000001}(5,1,1)^{\mathsf T}(1,5,5).
\]
Take independent letters with probabilities $1-p,p$, where
$0<p\le1/2$. Write $H=H(p)$ for binary entropy in bits,
$F=(U,V)$ for the limiting line and plane, and $I_W=I(\omega_1;W)$.
Put
\[
 u=\lambda_1-\lambda_2,\quad v=\lambda_2-\lambda_3,\qquad
 C_V=P=u+2v,\quad C_U=J=2u+v,\quad C_F=T=2(u+v).
\]
By \cite[Proposition~23.1]{CriticalGauges}, $P<J<T$ and the three
equations $H(p)=P,J,T$ have unique respective roots
$p_P<p_J<p_T$. In the same order the roots lie in
\[
 (0.144440,0.144441),\qquad(0.185717,0.185718),\qquad
 (0.282462,0.282463).
\]
Each law is singular at its own threshold.

\begin{cor}\label{ap:word}
For each fixed $p$ and $W=V,U,F$,
\[
                 I_W=\min\{H,C_W\}.
\]
The law of $W$ has full dimension exactly at and above its
threshold. The observation $W$ determines the entire infinite word
almost surely exactly at and below that threshold. In particular at
$p_P$ the plane law is singular of dimension two and almost every
plane for this law identifies the whole word.

The plane determines the line almost surely precisely for $p\le p_P$,
and the line determines the plane almost surely precisely for
$p\le p_J$. At $p_J$ both marginal laws have dimension two, but
$\dim\law(U\mid V)=1-v/u>0$ almost surely.
\end{cor}
\begin{proof}
Both determinants are positive. As verified in the proof of
\cite[Proposition~23.1]{CriticalGauges}, the normalized semigroup
is Zariski dense in $\SL_3(\R)$. Indeed the primes $2,101$
give multiplicative independence of $5/6,75/101$, so the
normalized powers of $A$ are dense in the diagonal torus in
the Zariski topology. In the Lie algebra of the closure,
$BE_{11}B^{-1}-I_3/3$ has every off-diagonal entry nonzero by
the rank-one inverse formula. Conjugating by that torus separates
the six root spaces. The two-point law satisfies the moment condition.

Before normalization the reductions modulo five
are $e_1e_1^{\mathsf T}$ and $(1,1,1)^{\mathsf T}e_1^{\mathsf T}$.
Each nonempty product reduces to its first factor. The top left
entry shows that a scalar of proportionality is rational and
reduces to one. Thus the projective product identifies its first
letter, and cancellation recovers each successive letter. In
particular $H(W_n)=nH$ in \eqref{ff:walk}, so $h_{\rm t}=H$.

Projectivizing the first step also loses no information. Theorem~\ref{ff:exact}
gives $I_F=\min\{H,T\}$. The ordinary partial flags $V$ and $U$ use,
respectively, the costs $(v,u+v)$ and $(u,u+v)$. Their information
in Theorem~\ref{ff:every} needs no auxiliary flag. Thus
$I_V=\min\{I_F,P\}$ and $I_U=\min\{I_F,J\}$. This proves all three
equalities in \cite[(23.3)]{CriticalGauges}.

Now use \cite[Proposition~23.2 and Corollary~23.3]{CriticalGauges}.
In particular, conditioning successively and undoing the preceding
letters gives $H(\omega_1,\ldots,\omega_n\mid W)=n(H-I_W)$.
Vanishing for every $n$ is equivalent to almost sure recovery.
By Corollary~\ref{ff:fibre}, almost surely
\[
 \dim\law(U\mid V)=\frac{\min\{H,T\}-\min\{H,P\}}u,\qquad
 \dim\law(V\mid U)=\frac{\min\{H,T\}-\min\{H,J\}}v.
\]
At $p_J$ the first numerator is $J-P=u-v$ and the second is zero.
\end{proof}

\addtocontents{toc}{\protect\newpage}
\division{two}{The joint law of the point and flag}{The joint law of the point and flag}
A full-dimensional point law can still carry information
about the flag. To compute the information in the pair we
follow two scales of magnification along a single walk.
The shorter proof in Section~\ref{ff:twoclocks} covers finite
systems. The next chapter removes its counting hypothesis.

\section{Joint observation of the affine point and flag}\label{ff:joint}
Even when the affine point is full dimensional one can
ask how much additional information the flag carries.
Two different entropy bounds enter the answer. Use the
hypotheses of Theorem~\ref{ff:affine}, and write
\[
 a=h_{\rm t}\ \text{for the affine walk},\qquad
 b=I(f_1;F),\qquad j=I(f_1;X,F).
\]
The letter $j$ here denotes information, not a coordinate
index. By Theorem~\ref{ff:exact}, $b$ is the smaller of the
position-tail information of the projective linear walk
and $p(\Phi)$. Recall that $s=I(f_1;X)=\min(a,S_d)$.

\begin{thm}\label{ff:jointthm}
For every affine step law under the hypotheses of
Theorem~\ref{ff:affine} we have
\begin{equation}\label{ff:jointinfo}
                         j=\min(a,b+S_d).
\end{equation}
If the step law has a non-atomic component then
$j=b+S_d$. If $a=j$ the affine position tail is
generated by $(X,F)$ modulo null sets.
The two conditional laws are
almost surely exact dimensional with
\begin{equation}\label{ff:condpair}
      \dim\law(X\mid F)=\mathcal L_{\rm aff}(j-b),
      \qquad \dim\law(F\mid X)=\mathcal L_{\Phi}(j-s).
\end{equation}
The joint law is exact dimensional as well. Merge the lists
$c_1,\ldots,c_d$ and $(w_\alpha)_{\alpha\in\Phi}$ in
nondecreasing order. Use the total budget $j$ with the
additional constraint that at most $b$ can be spent on
the second list. Pay as much as possible for each successive
coordinate, moving past any that the additional constraint
prevents paying. The sum of the fractions paid is
$\dim\law(X,F)$.
\end{thm}

The capacity in \eqref{ff:jointinfo}
uses the \emph{actual} flag entropy. There need not be
enough linear randomness to pay for all the flag coordinates
even if the affine entropy rate is infinite. For example take
a finite Zariski dense linear walk giving a subfull flag
and add independent translations with a density.
For an explicit choice give most of the probability to
$\diag(2,1,\ldots,1,1/2)/4$ and split the rest equally
between $(I+E_{ij})/4$, $i\ne j$. The elementary shears
give the density assumption. After normalization the
first component of the image of the first basis vector
is at least two to the number of diagonal letters, by
nonnegativity. Thus the top normalized exponent is at
least the probability of that letter. The total flag cost
is at least this exponent since the normalized exponents
sum to zero. The entropy of the linear step can be made
arbitrarily small. Use bounded continuous translation
noise, independent of that step.

The upper bounds $j\le a$ and $j\le b+S_d$ follow from
measurability of both observations in the tail and the
cost of adding the whole column to the linear flag.
For $a\le S_d$ the identity follows at once since $s\le j$.
The chain rule gives $I(W_n;X,F)=nj$. Thus when $a=j$
Proposition~\ref{rec:tailtest} with $Y=(X,F)$
gives the asserted generation of the tail.

We first handle low projective entropy and establish the
dimension statements using the actual $j$. Section~\ref{ff:jointmotion}
deals with non-atomic components. For pure point laws
with $b=p(\Phi)$ we give two proofs. Section~\ref{ff:twoclocks}
under the counting bound \eqref{ff:varietybound} covers in
particular every finite system. Sections~\ref{ff:lastcase}--\ref{ff:rivals}
remove the counting bound.

\subsection{Using the exact flag as a label}
Assume $b<p(\Phi)$, or that the projective linear step has
finite Shannon entropy and product entropy rate at most
$p(\Phi)$. Suppose
\begin{equation}\label{ff:jointgap}
                              j-b<S_d .
\end{equation}
We use the affine tests of Sections~\ref{ff:tree}--\ref{ff:finish}
with point lists labelled by the \emph{exact} flag.
Lemma~\ref{ff:coarselemma} applies to the observation $(X,F)$
with information $j$, since we have both the point and
the output frame. For its lower bound predict the two
variables together using the same representative and the
independent uniform input flag. The two error probabilities
still tend to zero by the proof there.

Put $n=\lf{L/c_d}$. Given $F$ and $W_n$ we know the
exact flag at the input, and
$I(W_n;X\mid F)=n(j-b)$. Thus
\[
 H([X]_{h+L}\mid F)\le n(j-b)+H([X]_h\mid F)
                           +\sum_i (L-nc_i)_++o(L)
\]
by the forward covering of the point cell alone as in
Lemma~\ref{ff:increment}. Since $nc_i\le L$, for some
$\zeta>0$ by \eqref{ff:jointgap},
\[
 H([X]_{h+L}\mid[X]_h,F)\le(d-\zeta)L .
\]
Use Lemma~\ref{ff:true} with the additional label. In each
point cell make the lists separately for each label.
For the exact labels use a regular conditional distribution,
taking a fixed default elsewhere. All events are measurable
by the countable grids and the finite nets. The proof of
the lemma averages over the pair of label and coarse cell
using this inequality. The random direction is independent
of the entire joint tail sample, as required. The number
of entries per transverse column for each fixed label is
unchanged.

In Section~\ref{ff:finish} restrict the tests to products with
\emph{equal projective linear part}. After pulling back
through a proposed product and the common future, the
displaced flag equals the true tail flag, although the
scalar factors and translations of the products can
differ. Use this exact label in the upper and lower
estimates. All estimates for displacement of the point,
including \eqref{ff:escapeH}, are unchanged. We have proved
\eqref{ff:test} under this restriction.

\subsection{Paying for the extra report}
The projective linear step is purely atomic
by Theorem~\ref{ff:exact} or by the finite Shannon entropy
assumption. The atomicity proof of
Lemma~\ref{ff:treelemma} now works inside each of its
countably many classes. Thus the affine step is again
purely atomic.

For a fixed finite set $E$ of affine atoms let $T^n$ be
the affine masks. Add to the report $C$ of that lemma
the exact projective linear product $U_n$ of the first
$n$ steps. All comparisons now have equal projective part.
The observation $(X,F)$ together with the short future
is still independent of the report conditionally on $W_n$.
Hence the same proof gives
\[
                           H(W_n\mid C,U_n)=o_E(n).
\]
To control the additional cost, first note that
\[
                     H(U_n\mid T^n)\le nb+o_E(n).
\]
Indeed the projective masks blanking the projection of
$E$ are determined by $T^n$, and the projective version
of Lemma~\ref{ff:treelemma} applies under a strict flag
deficit. At the stated finite-entropy endpoint use simply
$H(U_n)=nb+o(n)$. Also $I(U_n;F)=nb$ and $F$ is independent of
$T^n$ given $U_n$. Therefore
\begin{align*}
 H(U_n\mid C_0,T^n)
 &\le H(U_n\mid T^n,F)+I(W_n;F\mid C_0,T^n)\\
 &\le I(T^n;F)+o_E(n)+I(W_n;X,F\mid C_0)\\
 &\le n I(T_1;F)+o_E(n).
\end{align*}
In the second line the masks supply no information about
the observation given the product. In the last line we used
Lemma~\ref{ff:coarselemma} for the pair. For the term involving
the masks, in each step of the chain rule replace the
preceding masks by the preceding full letters, which
are independent of the current mask. Undoing their action
then gives $I(T_1;F)$.

Including $C_0$ and the counts now yields
\[
               H(W_n\mid T^n)\le n(j+I(T_1;F))+o_E(n).
\]
The extra term per letter vanishes on exhausting the
atoms. Indeed $I(f_1;F)=b<\infty$ and any fixed finite
partition of the letter is asymptotically independent
of the mask, since it is blank with probability tending
to one. Approximation by such partitions gives the claim
by the chain rule. The proof of Section~\ref{ff:tailend}
therefore gives $a\le j$ and completes
\eqref{ff:jointinfo} in these cases.

\subsection{Linear configurations conditional on the point}
We compute more than the two conditional dimensions in the
theorem. Write $C_r=A_r^0$ for the first $r$ positions of
column zero and $C=C_d$. If $D\subseteq\Phi$ is any
admissible linear configuration, then
\begin{equation}\label{ff:mixed}
        s_{C_r\cup D}=\min\{j,S_r+\min(b,p(D))\}.
\end{equation}
The observation is the pair of $X_{\le r}$ and the linear
record for $D$ in the reference frame. In fact multiplication
on the right by the hidden group can change the lower
point coordinates arbitrarily but preserves the first $r$.
All linear hidden changes remain available independently.

First consider $r=d$. If $j=s$ all observations containing
$C$ have information $s$. Otherwise $j>s$ implies $s=S_d$
by Theorem~\ref{ff:affine}. In this case $C$ must be closed.
Indeed its closure can add only an ordinary linear partial
flag: an active linear index would remove a linear position
at positive cost leaving all of $C$, exactly as in the proof
of Lemma~\ref{ff:column}. If that partial flag is nonempty,
Section~\ref{ff:propagate} forces the entire flag to be known,
contradicting $j>s$. We check the endpoint needed here.
With $q=d-1$ and $t=c_d$ we still have $S_q<s$, so
$C_q$ is closed. Also \eqref{ff:columnread} holds at this
endpoint. The equal-length pullback uses $C_q$ at full
cost and the threshold set is the whole column, so
\eqref{ff:blockinfo} applies. These and the conditional
density on the closure are all the inputs to
Section~\ref{ff:propagate}.

Put $s_D^X=s_{C\cup D}-s$. For clarity we give the
reduction to the linear proof of Theorem~\ref{ff:every}:
\begin{enumerate}[label=(\roman*)]
\item Use $\xi,X$ as base and close by taking the augmented
closure of $C\cup D$. The conditional information is
$s_D^X$ and the word identity follows by subtraction.
Any active deletion is linear and leaves the whole column
in place. The proof of Proposition~\ref{ff:affineclosed}
therefore gives the linear minimization formula with
costs $s_D^X$, conditional Zariski density on the linear
coset for a closed minimizer, and the same implication
\eqref{ff:known} relative to $X$. Every nonempty ordinary
linear partial flag has positive $s_D^X$, since otherwise
it would already be in the closed column.
\item A minimal deficit for these costs satisfies
\eqref{ff:minimalformula} by the same inclusion argument.
Use only the linear rectangular grids. When the cost
relative to $X$ of a linear subconfiguration equals its
full weight, Lemma~\ref{ff:upperall} on the augmented chain
starting at $C$ gives full conditional dimension. Given
the word and the base, the tail law is conditioned on its
updated reference and on the tail point obtained by undoing
the word. These two variables have the original joint law
before restrictions. Thus the conditional cell deletion
and both covering estimates in Lemma~\ref{ff:pull} still apply.
\item In the information comparison \eqref{ff:blockinfo}
the base now includes $X$. Read fixed partitions of the
linear observation as before. The letter information
given the previous letters and the base is computed
with the updated reference and point. The error in the
partition prediction tends to zero in the original
averaged law. Equivalently, use a fixed finite partition
of the letter, reducing its conditional entropy given the
updated base by the information from the predicted label,
then exhaust both partitions. This gives \eqref{ff:blockinfo}
with $s^X$ and hence \eqref{ff:blockbase}--\eqref{ff:blockslow}.
The conditional samples in Section~\ref{ff:samples} share
$X$ as well. Their linear diagonal blocks still have
conditionally Zariski dense support, by (i). The relative
matrix identities, the two tube restrictions, conditional
independence and the entropy bounds on selection events
are unchanged with this additional base. Proposition~\ref{ff:blocks}
and the identical change of resolution give the same
contradiction.
\end{enumerate}
Consequently $s_D^X=\min(j-s,p(D))$. This proves
\eqref{ff:mixed} at $r=d$, since $s=\min(j,S_d)$ and
$j\le S_d+b$.

\subsection{Adding a column prefix}
Apply Proposition~\ref{ff:affineclosed} to $C_r\cup D$.
If the suffix of the minimizing $P$ meets $C_r$, the
closure contains $C\cup D$. Its information is therefore
$s_{C\cup D}$ by monotonicity. Otherwise every position
of $C_r$ is paid at full cost in \eqref{ff:affmin}. The
remaining terms total at least $s_D$ since
$s_P+p(D\setminus P)\ge s_{P\cup D}\ge s_D$. In both
cases the upper bounds $s_{C\cup D}$ and $S_r+s_D$
are immediate, and $s_D=\min(b,p(D))$ by Theorem~\ref{ff:every}.
This proves \eqref{ff:mixed}.

In a chain between two nested configurations of this
form, taking the extra positions by increasing weight
keeps the column a prefix at every step. Thus
\eqref{ff:mixed} and Lemma~\ref{ff:upperall} determine the
dimension in every such conditional law. For $X$ given
$F$ start with all linear positions, and for $F$ given
$X$ start with $C$. For the joint dimension start with
the empty set. The increments of \eqref{ff:mixed} are
exactly the two-budget rule, including at ties.
Coordinates at a fixed independent reference are smooth
charts on a full measure set, and that reference can be
dropped in the three intrinsic laws. This proves
\eqref{ff:condpair} and the joint dimension rule.

The prefix restriction in \eqref{ff:mixed} is significant
in the proof. Observing an affine plane $X+L_k$ together
with $F$ naturally uses a \emph{suffix} in column zero.
We return to this problem in Section~\ref{ff:suffix}.

\section{Two different scales for infinitesimal motions}\label{ff:jointmotion}
We now prove the assertion about a non-atomic
component of the affine step. We give a direct argument.
The point and the flag can move at completely different
scales. For instance two nearby affine letters may have
linear parts which are much closer still, even after
removing their scalar factors.

Write $Y=(X,F)$, $\mu=\law(Y)$, $q=d+|\Phi|$ and
$Q_{h,k}(Y)=([X]_h,[F]_k)$. For all nonnegative integers
$h,k$, with $n=\lf{L/c_d}$, the forward estimates in
Lemma~\ref{ff:increment} give
\begin{equation}\label{ff:jointinc}
 H(Q_{h+L,k+L}(Y)\mid Q_{h,k}(Y))\le
         qL-n(S_d+p(\Phi)-j)+o(L).
\end{equation}
Indeed the two covering costs add because the point
and flag maps act on separate coordinates. Condition
on the product at cost at most $nj$, then use the
two coarse input cells. All costs fit below $c_d$,
and the errors in that proof were uniform in the
starting depth. We use just this joint estimate.

\subsection{Choosing two motions}
Suppose for a contradiction that $j<b+S_d$. If the
projective linear step is purely atomic, the exact-label
tests above already force the affine step to be purely
atomic. Indeed the proof of the test used only
\eqref{ff:jointgap}, and the exclusion of a non-atomic part
inside a fixed projective class takes place before paying
for the projective report. We may thus take a nonzero
part of the step law projecting to a non-atomic measure
on the projective group.

For each $k\ge0$, the information of $f_1$ in
$(Y,f_2,\ldots,f_{k+1})$ is at most $(k+1)j$. As in the
atomicity argument for Lemma~\ref{ff:treelemma}, send each
step to itself and the countable tuple of conditional
densities of these observations in the respective separable
$L^1$ spaces. Almost every image point of the selected
part of the step law lies in its support, and each single
projective class has zero mass in this part. We can take
steps $g_m\to g$ with distinct projective parts and with
all these densities converging in $L^1$. For each $k$,
the total variation distance is the average, over the
common next $k$ letters of product $u$, of the distances
between $(g_m u)_*\mu$ and $(g u)_*\mu$. This follows
by disintegration, or by integrating the difference of
conditional densities in the fibres. Pass to a subsequence
so that for every $k$, for almost every such product $u$,
\begin{equation}\label{ff:conjTV}
       \|(u^{-1}g^{-1}g_m u)_*\mu-\mu\|_{\rm TV}\to0 .
\end{equation}
Use these good products in the supports of the product
laws, including the empty word.

Take logarithms near the identity in the affine and the
projective group separately. After further extraction,
write
\[
 g^{-1}g_m=\exp(\delta_m U_m),\qquad
 [A_g]^{-1}[A_{g_m}]=\exp(\epsilon_m V_m),
\]
where $\delta_m,\epsilon_m>0$ tend to zero, and the unit
generators converge to an affine field $U\ne0$ and a
traceless matrix $V\ne0$. We impose no lower bound on
$\epsilon_m/\delta_m$.

\begin{lem}\label{ff:bothspan}
Finitely many good $u$ suffice so that the pairs of fields
\[
    \big(\operatorname{Ad}(u^{-1})U,\
                    \operatorname{Ad}(A_u^{-1})V\big)
\]
span the joint tangent space at every point.
\end{lem}
\begin{proof}
Write the pairs as triples $(B,v,W)$, with first field
$x\mapsto Bx+v$. Let $M$ be the span of the pairs in
the lemma. By density in each support this is also
the span over all support words, hence invariant under
\[
 (B,v,W)\longmapsto
     (A^{-1}BA,A^{-1}(v+Bz),A^{-1}WA)
                  \qquad (u(x)=Ax+z).
\]
The projection to $(B,W)$ is invariant under all of
$\GL_d$ by Lemma~\ref{ff:afftight} and polynomiality after
clearing determinants. The projection onto the last
component is all of $\mat(\R)$ by simplicity.

We claim $M$ contains all pure translations. One nonzero
one suffices by irreducibility. If all $B$ are zero,
the displayed action factors through $\GL_d$. Taking
$A=2I$ and subtracting isolates a nonzero translation
since $U\ne0$. Otherwise the possible $B$ include an
invertible $B_0$. In fact a nonscalar matrix and its
conjugates give by subtraction a nonzero invariant
subspace in the traceless matrices, hence all of them,
which include an invertible matrix. A nonzero scalar
is already invertible.

If there is no pure translation then $M$ is the graph
of a linear map $v=\psi(B,W)$ over its projection. Choose
$(B_0,W_0)$ in that projection. Every support word must
have
\[
 z=z(A)=B_0^{-1}
   \left(A\psi(A^{-1}B_0 A,A^{-1}W_0 A)-\psi(B_0,W_0)\right).
\]
This is regular on $\GL_d$. The identity
$z(AC)=z(A)+A z(C)$ holds on pairs of words and hence
on all pairs by Zariski density. Comparing the two
orders of multiplication with $2I$ gives
$z(A)=(A-I)z(2I)$, a common fixed point $-z(2I)$,
a contradiction.

Pure translations supply the whole point tangent space,
and the last component acts transitively at the flag
level. A basis of $M$ selected from the generating pairs
therefore suffices everywhere.
\end{proof}

\subsection{Filling one interval of scales}
For the finitely many $u_i$ in Lemma~\ref{ff:bothspan} write
$R_{i,m}=u_i^{-1}g^{-1}g_m u_i$. Take independent
uniform integers $J_i$ between zero and $2^L-1$,
independent of $Y$, and put
\[
                         Y_m=\prod_i R_{i,m}^{J_i}Y .
\]
For fixed $L$ its law tends in total variation to $\mu$
by telescoping \eqref{ff:conjTV}. On a compact set of
$\mu$-mass at least $1-\eta$, divide the change of the
point coordinate by $\delta_m$ and that of the flag by
$\epsilon_m$, using the ambient projection matrices.
The resulting displacement is
\[
                    \sum_i J_i v_i(Y)+o_L(1)
\]
uniformly there, with $v_i$ the pairs of fields of
Lemma~\ref{ff:bothspan}. This follows by differentiating
the two actions separately for finitely many powers.
In the second action the only generators are the
projective ones, so the error there does not require
$\delta_m^2=o(\epsilon_m)$.

Select at each $Y$ in the compact set a basis among the
$v_i(Y)$ with minimum stretch at least a fixed $\rho>0$,
using compactness. Given $Y$ and the other powers,
the $2^{qL}$ outputs in the rescaled coordinates are
$\rho/2$-separated for large $m$ and lie in a ball of
radius $O_\eta(2^L)$. Take
\[
               h=\lf{-\log\delta_m}-L,\qquad
               k=\lf{-\log\epsilon_m}-L .
\]
Only boundedly many coarse cells occur conditionally,
and each fine cell is hit a bounded number of times,
with bounds independent of $L$. It follows that
\[
 H(Q_{h+L,k+L}(Y_m)\mid Q_{h,k}(Y_m))
                          \ge (1-\eta)(qL-O_\eta(1)).
\]
For fixed $L$ this conditional entropy changes by $o_m(1)$
when $Y_m$ is replaced by $Y$. Split off the common
part of the laws. The error is bounded by the binary
entropy of the split and the remaining mass times
$L$ times the ambient dimension, independently of $h,k$.
Choose $\eta$ sufficiently small, then $L$ sufficiently
large and finally $m$ large. This contradicts
\eqref{ff:jointinc}. We have proved $j=b+S_d$ for a
non-atomic component, as claimed in Theorem~\ref{ff:jointthm}.

\begin{rem}
The conditional and joint dimension formulas in
Theorem~\ref{ff:jointthm} apply also to purely atomic
walks with excess projective product entropy. Their
proof uses $j$ itself. A difficulty in identifying $j$
in this range is that subtracting the entropy increment
of the flag from that of the pair does not bound
$H([X]_{h+L}\mid[X]_h,[F]_{h+L})$ from above.
One must add back
$I([X]_h;[F]_{h+L}\mid[F]_h)$. The two-scale argument
above avoids this subtraction but uses actual accumulation
of first-step densities.
\end{rem}

\section{Separating the two magnifications}\label{ff:twoclocks}
Here we give the shorter proof for finite systems with
excess projective entropy. Its only counting hypothesis
concerns the projective letters. Both marginals can be
full dimensional. We will sometimes test the point
and sometimes the flag. A random prefix separates
their magnifications. We then stop near a chosen
scale for the coordinate to be tested. The final short
piece used for the radial estimate is independent of
these choices.

Suppose the affine step is purely atomic and $b=p(\Phi)$.
Denote the numbers of occurrences of the different
projective linear letters among the first $n$ by $N_z(n)$.
For this section assume
\begin{equation}\label{ff:varietybound}
               \sum_z \log(1+N_z(n))=o_{\pr}(\sqrt n).
\end{equation}
Here $o_{\pr}$ denotes convergence to zero after division
by the indicated quantity, in probability.
For instance this holds if the projective probabilities
satisfy $\sum_z\sqrt{p_z}<\infty$, by Jensen's inequality
and dominated convergence applied to
$\log(1+np_z)/\sqrt n\le C\sqrt{p_z}$.
There is no such restriction on the translations or
scalar factors within each class.
To prove \eqref{ff:jointinfo} it is enough to treat
\begin{equation}\label{ff:twojointgap}
                    j<S_d+p(\Phi)
\end{equation}
and prove $j=a$. Use the coarse report of
Lemma~\ref{ff:coarselemma} for $Y=(X,F)$, as justified in
Section~\ref{ff:joint}. The number of letters of the
product $w$ is $n$, in the original time scale.

\subsection{Fluctuations across the mean direction}
In the independent future start with positive return
blocks. Write
\[
 m_X(H)=\log\|A_H^{-1}\|,\quad
 m_F(H)=\log(\|A_H\|\|A_H^{-1}\|),\quad
                 Z(H)=m_F(H)-(\beta/\alpha)m_X(H),
\]
where the drifts $\alpha,\beta$ per return are
$c_d,c_d-c_1$ times the mean return length.
In particular $0<\beta<\alpha$.

\begin{lem}\label{ff:fluct}
There are $e,p>0$ and $C<\infty$ such that for $H$ of
$N$ independent returns and either prescribed sign, for
all sufficiently large $N$ the event
\[
    \pm Z(H)>e\sqrt N,\qquad
    |m_X(H)-\alpha N|+|m_F(H)-\beta N|\le C\sqrt N
\]
has probability at least $p$.
\end{lem}
\begin{proof}
Put $\theta=1-\beta/\alpha>0$. Then
$Z=\log\|A_H\|+\theta\log\|A_H^{-1}\|$.
By the proofs of Lemmas~\ref{ff:centre} and~\ref{ff:afftight}
this differs by a uniformly bounded $L^4$ error
from a sum of stationary martingale differences, with
uniformly bounded conditional fourth moments. Indeed use
the first and $(d-1)$st exterior powers on the same row
flag and subtract the corresponding multiple of the log
determinant. The comparison with operator norms
has uniformly bounded fourth moment by the hyperplane
power bound, and the centering corrections are bounded.
The total drift is zero.

We show that the martingale increment has positive
variance. If it vanishes, the periodic word argument of
Lemma~\ref{ff:afftight} gives for the eigenvalues of every
regular word, ordered by decreasing modulus,
\[
                    \log|\gamma_1|-\theta\log|\gamma_d|=0 .
\]
Here $\theta$ need not be rational. Fix a regular word $G$
and work in its real eigenbasis. For every word $H$ with
nonzero leading principal minors, $G^nH$ is eventually
regular as before. Its spectral radius divided by
$|\gamma_1(G)|^n$ tends to $|H_{11}|$, and the analogous
ratio for the inverse tends to $|(H^{-1})_{dd}|$.
Consequently
\begin{equation}\label{ff:twoentries}
                \log|H_{11}|+\theta\log|(H^{-1})_{dd}|=0.
\end{equation}
Use \eqref{ff:twoentries} also for $H G^{2n} K$, with both
$H,K$ satisfying those minor conditions. Their leading
minors multiply at leading order with those of $G^{2n}$
by Cauchy--Binet, so the conditions persist for large $n$.
Subtract the identities for the factors. The first
logarithm has remaining term
\[
 \frac{1}{\ln 2}\left(\frac{\gamma_2(G)}{\gamma_1(G)}\right)^{2n}
       \left(\frac{H_{12}K_{21}}{H_{11}K_{11}}+o(1)\right).
\]
For the inverse logarithm use $K^{-1}G^{-2n}H^{-1}$,
ratio $\gamma_d(G)/\gamma_{d-1}(G)$ and coefficient
\[
           \frac{(K^{-1})_{d,d-1}(H^{-1})_{d-1,d}}
                {(K^{-1})_{dd}(H^{-1})_{dd}} .
\]
Divide by the larger of the two ratio powers. The
resulting rational identity on the two words must hold
on the whole open set in $\GL_d^2$. Neither coefficient
is identically zero. For equal ratio moduli, take
$H=I+E_{12}$ and $K=I+E_{21}$. The first coefficient
is one, the second zero for $d>2$ and one for $d=2$.
This contradicts the identity since $\theta>0$.

Thus the martingale has second moment proportional to
$N$ and fourth moment $O(N^2)$ by the expansion in
Lemma~\ref{ff:afftight}. Interpolation gives mean absolute
value at least $c\sqrt N$. Since it is centered, both
positive and negative parts have this lower bound with
a smaller constant, also after the bounded $L^4$ error
for large $N$. The second moment bound and Cauchy--Schwarz
give the two probability lower bounds. The remaining
restriction follows by enlarging $C$, using
Lemma~\ref{ff:centre} with the determinant added back.
\end{proof}

\subsection{A choice of depth using the future}
Let $D$ be a large integer and write
$\alpha_X=\alpha,\alpha_F=\beta$.
We will work with a block of $D$ consecutive refinements
in one of the two coordinates. Throughout, $l$ is a large
integer, $l=o(D)$, and $K$ is a sufficiently large fixed
integer as in Corollary~\ref{ff:shorttime}.

\begin{lem}\label{ff:clocks}
There are fixed positive integers $K_0,C_0$ with the
following property. Put
\[
                 N=K_0^2D^2,\qquad M=N+C_0D .
\]
Let $i=X$ or $F$, and denote the other index by $i'$.
For any target $m$ with $|m-\alpha_i M|\le 2D$ one
can read a prefix $H$ of the future at a stopping time
between $N$ and $N+O(D)$ returns and accept on an event
of probability bounded below, known at that time, so that
\begin{align}
 |m_i(H)-(m-\alpha_i K l)|&\le \tau l/20, \label{ff:primaryclock}\\
          m_{i'}(H)&\le\alpha_{i'} M-5D .\label{ff:secondaryclock}
\end{align}
Here $\tau>0$ is fixed and $l$ is sufficiently large
depending on it.
\end{lem}
\begin{proof}
For the first $N$ returns impose the event of
Lemma~\ref{ff:fluct} with $Z$ negative if $i=X$, positive
if $i=F$. Take $K_0$ so large that on this event
\[
                m_{i'}-(\alpha_{i'}/\alpha_i)m_i
                     \le -(10+3\alpha_{i'}/\alpha_i)D .
\]
Then take $C_0$ sufficiently large. The remaining distance
$R$ to the target $m-\alpha_i K l$ is between $D$ and
a fixed multiple of $D$.

Conditionally on any current product, adding $t$ independent
returns on the right increases each magnification by its
drift times $t$ with mean absolute error $O(1+\sqrt t)$,
uniformly in that product. Indeed for the log norm use
submultiplicativity above, and below use the transpose
of the added matrix on a fixed top direction for the
transpose of the current matrix. For the inverse norm
the new inverse acts on the left. Apply the argument of
Lemma~\ref{ff:centre} to these two walks, restoring the
determinant sums. These upper and lower estimates also
give the bound for their sum.

While $R>\tau l/20$, take
$t=\lf{(R-R^{3/4})/\alpha_i}$ more returns. Reject
unless both errors are at most $R^{3/4}/4$. On success
the next distance lies in $[R^{3/4}/2,2R^{3/4}]$.
The total number of extra returns is $O(D)$ and the sum
of the errors is $O(D^{3/4})$, so both desired estimates
hold on completion. The conditional failure probability
in one round is $O(R^{-1/4})$. On every possible history,
summing these bounds up to and including the first failed
round, or to the end on success, costs $O_\tau(l^{-1/4})$,
by geometric decrease of the distances before stopping.
Taking expectations proves the probability assertion.
\end{proof}

On acceptance append $V$ of $Kl$ independent returns and
write $G=HV$. Conditional on $H$, off an event of probability
tending to zero uniformly in $H$ as $l$ increases,
\begin{equation}\label{ff:bothclock}
           |m_i(G)-m|\le\tau l/2,\qquad
                  m_{i'}(G)\le\alpha_{i'} M-4D .
\end{equation}
Use the preceding mean error bounds. Discard failures
of \eqref{ff:bothclock} as well. These tests need high
probability only for accepting the near alternative. For
the far alternative the acceptance event itself requires
both estimates. We reject if more than $C_2D^2$ original
letters are needed, with exponentially small loss for
$C_2$ sufficiently large by the return length bound.

\subsection{Which coordinate to test}
For a pair of current grid depths $r_X,r_F$ in the group
write
\[
                     h_i^0=r_i-\lf{\alpha_i M}.
\]
Assume throughout that $r_i\ge j_0$ with $D^2=o(j_0)$.
The observation grids for the next choice are based at
the depths $h_X^0,h_F^0$.
By \eqref{ff:jointinc} and \eqref{ff:twojointgap}, increasing
both by $D$ costs at most $(d+|\Phi|-\zeta)D$ for a
fixed $\zeta>0$. Thus for at least one $i$,
\begin{equation}\label{ff:chosenclock}
 H([Y_i]_{h_i^0+D}\mid [Y_i]_{h_i^0},
              [Y_{i'}]_{h_{i'}^0+D})\le(q_i-\zeta/2)D ,
\end{equation}
where $Y_X=X,Y_F=F$ and $q_X=d,q_F=|\Phi|$.
Indeed the sum of these two conditional entropies is
at most the joint increment, by using the two fine
labels as additional conditioning in the chain rule.
Fix such a choice deterministically. It applies to the
entire next block of $D$ refinements in coordinate $i$.

For each large $l=o(D)$ take $L=\lf{(1-2\tau)l}$.
Some subinterval $[h,h+L]$ of the indicated $i$ interval
has conditional entropy at most $(q_i-\zeta/4)L$ with
the same label $[Y_{i'}]_{h_{i'}^0+D}$. Indeed partition
into such subintervals and a remainder of length less
than $L$ and apply the chain rule. Make the lists of
Section~\ref{ff:lists} separately for each value of this label.
Use the argument of Lemma~\ref{ff:true} averaged over the
coarse cells and labels. The constants $\kappa,b_0$ there
can be fixed for both choices of $i$, before choosing
$\tau$ small enough.

At any step in this block write $r=r_i+u$, $0\le u<D$,
for the current depth in coordinate $i$, with the other
depth still $r_{i'}$. Apply Lemma~\ref{ff:clocks} with
$m=r-h$, which is in the permitted range. Thus a relative
motion of size $2^{-r}$ in the tested coordinate is
examined at depth $h$. A motion of size $O(2^{-r_{i'}})$
in the other coordinate remains much smaller than the
label mesh after pullback.

\subsection{The tests inside a block}
For affine products $v,w$ define
\[
 d_X(v,w)=|v^{-1}w-\id|,\qquad
 d_F(v,w)=|[A_v]^{-1}[A_w]-\id|,
\]
using homogeneous coordinates in the first distance and
the determinant-normalized lift near the identity in the
second. The letters $X,F$ here specify the group acting
on that coordinate. In particular $d_X$ sees the full
affine map.
For every pair with $d_{i'}(v,w)\le B2^{-r_{i'}}$,
we claim \eqref{ff:test} with $d_i$ in place of the norm
there, $r$ in place of depth $j$, and constants independent
of the two depths, $D,l$ and the chosen step of the block.
Use $(wY_0,\text{future letters})$ as in
Section~\ref{ff:finish}, with $Y_0=G y$ where $y$ has
the joint law and is independent of the stopped prefix
at the uncapped stopping time. In addition to the
rejections already described, test the $i$ coordinate of
\eqref{ff:tested} against the lists at depth $h$, using the
nearest net point to the leading left axis for the
appropriate inverse representation of $V$. Allow the
label of the other coordinate of \eqref{ff:tested} and
all neighbouring labels at bounded grid distance.

Indeed on \eqref{ff:bothclock} the other coordinate of
\eqref{ff:tested} is within a constant times one label mesh
of $y_{i'}$, off an event of exponentially small probability
in $l$. For $i'=F$ conjugate a logarithm of size
$O(2^{-r_{i'}})$ by $A_G^{-1}$, incurring the norm
$2^{m_F(G)}$. For $i'=X$ the displacement is at most
\[
              C2^{-r_{i'}+m_X(G)}(1+\|(Y_0)_X\|)
\]
and we can restrict $\|(Y_0)_X\|\le 2^{\tau l/2}$ by
the power moment. Thus on the near branch the true
label is allowed, and on the far branch it suffices
to consider boundedly many labels around the true one.
For the near branch in coordinate $i$ use exactly the
motion bounds of Section~\ref{ff:finish} with \eqref{ff:bothclock}.
Before discarding any failures in the final $Kl$ returns,
the direction has the required limiting law independently
of $y$ and of success up to $H$. The probability losses
on this last piece tend to zero, so we get a fixed
positive acceptance probability.

For the far branch write $v^{-1}w=\id+2^{-r}U$ in
the affine test or use
$[A_v]^{-1}[A_w]=\exp(2^{-r}U)$ in the flag test.
As before $c2^{-\tau l}\le |U|\le C$.
The vector to be acted on by the inverse of the final
piece is respectively
\[
              v_0=A_H^{-1}U(b_H)
          \quad\text{or}\quad v_0=A_H^{-1}U A_H .
\]
In either case, on the event of success up to $H$
except for a set of probability $O(2^{-c l})$,
\begin{equation}\label{ff:stopvec}
      \|v_0\|\ge 2^{m_i(H)-2\tau l},\qquad
                         \|b_H\|\le 2^{\tau l/2}.
\end{equation}
For the affine estimate use the proof of \eqref{ff:escapeH}.
For the flag estimate take the component pairing the
last and first left singular axes of $A_H$. Its value
before magnification is $n_H^{\mathsf T}U e_H$, with
$n_H$ last and $e_H$ first. On the stationary flag this
functional for $U/|U|$ has the uniform power estimate
by Section~\ref{ff:ld} in the adjoint representation.
In both arguments couple the singular axes and $b_H$
to the \emph{same infinite continuation} for every
possible length of $H$. The approximation errors are
$O(2^{-cN})$ outside sets of probability $O(2^{-cN})$
at each of the $O(D+1)$ lengths, for a possibly smaller
$c>0$. Only these error probabilities are summed over
lengths. The stationary small-value and tail bounds,
of order $O(2^{-c' l})$, are used just once. The
resulting conditions \eqref{ff:stopvec} depend only on $H$.

Now fix a successful $H$ satisfying \eqref{ff:stopvec}.
For the independent final $V$, the flag action is
exactly by $\exp(2^{-r}A_V^{-1}v_0 A_V)$. The affine
action gives \eqref{ff:approx} with $V$ and $2^{-r}$
in place of $V_0$ and $\Delta$. In fact
$\|A_H\|\le 2^{-cN}$ except for exponentially small
probability uniformly over the possible lengths, and
$V(y)_X$ has the stationary law. As in
Section~\ref{ff:finish}, the leading axis approximation
costs exponentially small probability in $l$. The
amplified vector has length at least
$2^{m_i(G)-3\tau l}$ by \eqref{ff:stopvec}, the direction
estimate on $V$ and submultiplicativity. The upper
bound is $C 2^{m_i(G)+\tau l/2}$ by applying the
whole inverse to $U(b_H)$ or $U$. On \eqref{ff:bothclock}
these bounds give the range \eqref{ff:range} with
$R=2^{-h}$. For each fixed $y$ we need only the
boundedly many labels specified above, and the possible
integer parts of the log stretch of the final piece,
including the scalar mark, lie in an interval of length
$O(l+1)$ by \eqref{ff:range} with $m$ and $v_0$ fixed.
For each such integer and label use Lemma~\ref{ff:hits}
and Corollary~\ref{ff:shorttime} as before, dropping all
restrictions on $V$ in the upper estimate. This proves
the far bound. In particular the polynomial error
probability in the stopping procedure is never added
to the far bound.

\subsection{Changing the direction of refinement}
We detail the changes to Lemma~\ref{ff:treelemma}, in particular
at switches of the tested coordinate. Use the report
$C=(C_0,T^n,\text{counts on }E)$ of that lemma, for a
fixed finite set $E$ of affine atoms. Choose $k_1,D,j_0$
tending to infinity, with
\begin{equation}\label{ff:clockrates}
          k_1=o(D),\qquad D^2=o(j_0),\qquad j_0=o(n).
\end{equation}
The choice of $k_1$ to control extreme surprises will be
made below. The observation $\cO$ consists of the pair
$(X,F)$ and the next $\cf{C_2D^2}$ letters. Just as before
\[
                  I(w;\cO\mid C)=o(n).
\]

Within each coarse cell keep the affine matrix
$z_X(w)=w_*^{-1}w$ and its linear part $z_F(w)$
normalized to determinant one. The determinant is positive
since the matrix is near the identity. As in \eqref{ff:chart},
the maximum distance on each array is comparable with
$d_i(v,w)$ for the corresponding index. Both depths
start at $j_0$, with diameters $O(2^{-j_0})$.
For each array presample a fresh independent uniform shift
at every level, as in Section~\ref{ff:tree}. All randomizations
are independent of the word and the observation.

First advance each depth by an independent uniform integer
in $\{0,\ldots,D-1\}$, recording \emph{every} answer along
the way at cost $O(D)$ by bounded arity. Then use
\eqref{ff:chosenclock} to choose one of the two arrays and
advance its depth by $D$ one-bit refinements, keeping the
other depth fixed. Repeat indefinitely at the new pair of
depths. The order depends only on the two initial offsets,
not on the products, shifts or answers. The affine depth
tends to infinity. Otherwise after some time only the flag
array advances, so \eqref{ff:chosenclock} holds on adjacent
flag intervals of length $D$ with a single fixed point
label depth. Adding these estimates contradicts full
information dimension of $F$, since the entropy of the
fixed labels is finite. Here exact dimension $|\Phi|$
gives that information dimension by Fatou's lemma on
cell surprises and the compact manifold covering bound.
Thus all distinct affine products are eventually separated.

Call the last $\cf{A k_1}+2$ steps of each block boundary
steps, with $A$ the fixed constant in the argument for
\eqref{ff:rare}. Their total expected conditional surprise
is $o_E(n)$. Indeed for any fixed depth of either array
the probability of being a boundary step, if reached,
is at most $(\cf{A k_1}+2)/D$ in the sense that the
event requires the offset to lie in that many residue
classes. Given the offsets, the mean entropy of the
answer at that depth, if used, is bounded by its entropy
given $C$, the shifts and just the preceding answers in
its own array. This upper bound is independent of the
offsets, and sums to at most $n\log |E|$ per array.
In particular there is no assumption that the path in
the two depths is typical of either marginal.

Index the remaining tree by successive individual steps
in their actual order, retaining the boundary steps.
The short-pair bound \eqref{ff:shortpair} holds for splits
in the currently tested array, with that array's distance
and depth. To see this, for every fixed shell offset $v$
run from the current step to the next $v+O(1)$ advances
of \emph{that same array}, or forever if there are fewer.
The pair must have split by the end, using eventual
separation in the latter case. Any step belongs to
$O(v+1)$ such intervals, counting both arrays. The
fresh shift argument and the summation therefore apply.
For every starting step outside the boundary, the next
$l_*$ steps, and also the next $l=A k$ for $k\le k_1$,
stay in the same block, counting the starting step.
The descendants then have the required diameter in
the tested array and stay in the parent in the other
array. We may use the tests just proved.

Consequently the Pinsker estimate first gives
\[
                 \mathcal P\le C I(w;\cO\mid C)+o_E(n),
\]
where here and below the shifts and offsets are averaged.
Indeed the boundary contribution to $\mathcal P$ is
bounded by its expected surprise, and the short-pair
term is absorbed as before. For starts outside the boundary
the proof of \eqref{ff:rare} uses the same conditional
square-root moment bounds, interval selection and fits of
whole heavy descendants inside the relaxed distance, now
in the tested array. These are intervals of the actual
tree and the moment bounds hold also across switches.
Hence the total expected surprise up to $k_1$ is $o_E(n)$
including the boundary steps.

\subsection{How many distance scales can occur?}
To finish, let $u_n=o(\sqrt n)$ bound the sum in
\eqref{ff:varietybound} outside an event of probability
tending to zero. The counts of projective classes are
known from the report. On each retained report, differences
of entries in either array are integer combinations of at most
\begin{equation}\label{ff:wordbasis}
          (n+1)^{C_E}\prod_z(1+N_z(n))^{d^2}
\end{equation}
fixed real numbers with coefficients at most $2^{C_E n}$
in absolute value. Indeed write a letter as $A_i=a_i L_z$
using one representative per projective class. Expanding
a prefix matrix product in the entries of the $L_z$ gives
the displayed monomial bound. The scalar for the prefix
has only polynomially many possibilities: specify its
length and the counts of the letters of $E$ there.
Everything else in the prefix scalar is fixed by the masks.
For the translation part use the sum of such prefixes
applied to the next translation, which has at most
$n+|E|$ possibilities in this report. The fixed inverse
reference and homogeneous matrix entries take only a
further constant factor. The determinant used to define
$z_F$ is constant in the report, by the counts and masks.
Expansion by matrix multiplication gives the stated
coefficient bound. Thus the number in \eqref{ff:wordbasis}
is $2^{o(\sqrt n)}$, uniformly.

Use the distinct subset sums argument at the end of
Section~\ref{ff:tree} separately for both arrays. There are
at most $2^{o(\sqrt n)}$ occupied shells, ignoring zero
distances, and the same bound for the number of possible
splitting levels outside the exceptional shifts there.
Each depth is visited at most once for its array, so
a deterministic $k_1=o(\sqrt n)$ suffices for all the
extreme surprises to cost $o_E(n)$. Choose $D,j_0$ as in
\eqref{ff:clockrates}. This proves $H(w\mid C)=o_E(n)$,
hence $H(W_n\mid T^n)\le nj+o_E(n)$. Section~\ref{ff:tailend}
applied to the pair now gives $a\le j$, completing the
proof under \eqref{ff:varietybound}.

\begin{rem}
The argument uses the square of the refinement length
because it separates two magnifications by typical
fluctuations. The occurrence bound is used only in
controlling the very last range of surprises. In
particular, for a finite system the proof allows
arbitrary real coefficients and does not impose any
exponential lower bound on distances between distinct
affine or projective products.
\end{rem}

\division{general}{Two observations with a common parameter}{Two observations with a common radial parameter}
When the number of possible separation scales grows
too fast for the preceding argument, we test a list of
competitors. Two times on a quadratic curve give a
two-variable estimate even if just one of the two
displacements is large.

\section{Joint information without a counting condition}\label{ff:lastcase}

The following completes the identification of the information
in Theorem~\ref{ff:jointthm}. We give the extension separately
so that readers interested in finite systems can use the
shorter argument in Section~\ref{ff:twoclocks}.

\begin{prop}\label{ff:unrestricted}
If the affine step is purely atomic and $b=p(\Phi)$, then
$j=\min(a,S_d+b)$, with no condition on the probabilities
of its atoms.
\end{prop}

Assume \eqref{ff:twojointgap}. As in Section~\ref{ff:twoclocks} it
suffices to show $H(W_n\mid C)=o_E(n)$ for the same report.
This time use the original shell count of
Section~\ref{ff:tree} separately on both arrays. It applies also
to $z_F$ since the normalization factor is fixed on a report.
Thus we can choose the cutoff $k_1=o(n)$ on surprise
independently of $j_0$. Take
\[
               k_1=o(D),\qquad D=o(j_0),\qquad j_0=o(n).
\]
The observation consists of the output pair and the next
$\cf{C_2D}$ letters, so $I(w;\cO\mid C)=o(n)$.

The square of the block length in \eqref{ff:clockrates} came
from making one displacement negligible while testing the
other. With only $O(D)$ future letters, the two displacements
may have to be tested together. We first arrange that whenever
this happens the ensuing answers refine \emph{both} arrays.
Next we exploit a single random change of scale. In suitable
coordinates it moves the point and flag along a parabola,
including in dimension two. To use the curvature we compare the
masses of the cells at the two ends of this motion. Finally we
show that the comparisons need only be made against a short
list of alternatives in each parent.

\subsection{Allocating the information shared between the two records}

Use $i=X,F$ with $i'$ the other index and write
$\alpha_X=\alpha$, $\alpha_F=\beta$ as in
Section~\ref{ff:twoclocks}. Let $U_i(t)=[Y_i]_t$ for integer
$t\ge0$ and put $B=(U_X(0),U_F(0))$. Define, for $u,v\ge1$,
\[
 m_{uv}=I(U_X(u);U_F(v)\mid U_X(u-1),U_F(v-1)).
\]
Thus the sum in a row or a column is bounded by a fixed
constant, by the chain rule and the bounded branching of
the two grids. Write $m^X_{uv}=m_{uv}$ and $m^F_{vu}=m_{uv}$.
In particular
\begin{align}
 H(U_i(u)\mid U_i(u-1),U_{i'}(t))
     &= H(U_i(u)\mid U_i(u-1),B)
                              -\sum_{1\le v\le t}m^i_{uv}.
                                                   \label{ff:crossbit}
\end{align}

At the start of a round the two array depths are $r_i^0$.
Take integer intervals
\[
 I_i=(a_i,b_i]\cap\Z,\qquad
 a_i=\lf{r_i^0-3\alpha_iD},\quad b_i=\lf{r_i^0-2\alpha_iD}.
\]
Keep these intervals fixed for the round. For real depths
$r=(r_X,r_F)$ use the two scores
\begin{align}
 J_i(r)={}&q_i|I_i|-H(U_i(b_i)\mid U_i(a_i),B) \notag\\
   &+\sum_{u\in I_i}\ \sum_{\substack{v\ge1\\
       (v-r_{i'})/\alpha_{i'}\le(u-r_i)/\alpha_i}}m^i_{uv}.
                                                   \label{ff:score}
\end{align}
They depend only on $\delta=r_X/\alpha-r_F/\beta$.
The first decreases weakly and the second increases weakly
in $\delta$. Each score is upper semicontinuous on bounded
intervals, since equality is included and the sums are
locally finite. At equality a term with both indices
inside the chosen intervals counts on both sides.

There is a fixed $\sigma>0$ such that
$J_X(r^0)+J_F(r^0)\ge 4\sigma D$ for large $D$. In fact
\eqref{ff:crossbit} shows that the sum dominates
\[
       \sum_i q_i|I_i|-
 H(U_X(b_X),U_F(b_F)\mid U_X(a_X),U_F(a_F)).
\]
Every term with indices inside the two intervals is assigned
to at least one score. Every term with one index inside
its interval and the other at or before its left endpoint
is assigned to the first of those indices. The estimate now
follows from \eqref{ff:jointinc} with length $\min_i|I_i|$,
extending the longer interval at its ambient dimension
$q_i$ with $O(1)$ overhead by the covering bound in
Section~\ref{ff:lists}.

If $|\delta-\delta^0|\le\epsilon D$ with
$\delta^0=r_X^0/\alpha-r_F^0/\beta$, the sum is still at least
$3\sigma D$ for sufficiently small fixed $\epsilon>0$.
Indeed all terms with both indices inside are still
assigned. The only required terms that can be lost are
in the first $O(\epsilon D+1)$ rows or columns of the
intervals. We fix $\epsilon<1/10$ satisfying this condition.

\subsection{Choosing the refinements}\label{ff:orderscore}

At each step advance one array depth by one with a fresh
shift as before. Use the following order, independently of
the answers and shifts. In a round, if $J_X$ at
$\delta^0+\epsilon D$ is at least $\sigma D$, advance
only $X$ for $\lf{\alpha T}$ steps with $T$ uniform on
the integers in $[\epsilon D/4,\epsilon D/2]$. Otherwise
make the corresponding choice for $F$ if $J_F$ at
$\delta^0-\epsilon D$ is at least $\sigma D$, using $\beta$
in place of $\alpha$.

In the remaining case there is a value $\delta_*$ in this
range with both scores at least $\sigma D$. Indeed
the two closed superlevel sets cover the interval and each
is nonempty by the endpoint tests. They therefore intersect.
Fix one such value deterministically.
Advance $X$ when $\delta<\delta_*$ and $F$ otherwise.
After first reaching distance at most
$B_0=1/\alpha+1/\beta$ from $\delta_*$, follow this rule
for a further number of steps uniform on the integers
in $[D,2D]$, then end the round. Use independent draws in
successive rounds. The relative depth stays within $B_0$
of $\delta_*$ in this last part. Each array advances a
positive proportion of the length in every subinterval
of this part, up to an additive constant, since
$\Delta r_X/\alpha-\Delta r_F/\beta=O(1)$.

Here are the properties of this order that we need.
\begin{enumerate}[label=(\alph*)]
\item The affine depth tends to infinity. Otherwise all
late rounds use only $F$. In those rounds \eqref{ff:crossbit}
and the lower bound for $J_F(r^0)$ give
\[
 H(U_F(b_F)\mid U_F(a_F),U_X(r_X^0))
                       \le q_F|I_F|-\sigma D .
\]
The point label is fixed, of finite entropy. The intervals
advance by between two positive multiples of $D$ and have
length comparable to $D$. Choosing every $C$th interval
for a sufficiently large fixed $C$ gives disjoint intervals
of positive lower density. Bound the entropy of each gap
at the ambient rate with $O(1)$ overhead. For $D$ large
this contradicts full information dimension of $F$.

\item For any fixed $A_1$, call the last $\cf{A_1 k_1}+1$
steps of a round boundary steps. Their total expected
surprise is $o_E(n)$. Indeed every round advancing an
array advances it by between $cD$ and $CD$ steps. For
a fixed depth of one array, only a bounded number of
such rounds along any path can start within $CD$ of
that depth. At each eligible start, conditionally on
the previous choices, the probability that this depth
is used on the boundary is $O_{A_1}(k_1/D)$. This follows
from the uniform length choice, using also the positive
proportions in the final part when both arrays advance.
Sum the conditional bounds times the indicators of
eligible starts, which are known before each draw. The
pathwise bound on the number of these starts gives the
same estimate after averaging.
Now use the bound by the entropy given just the previous
answers in that array, $C$ and the shifts, as in
Section~\ref{ff:twoclocks}. This bound is independent of
all length choices and sums to at most $n\log |E|$
per array.

\item Fix any large constants $B_1,B_2$. At a step of
array $i$ with current depths $r$, take a large integer
$l\le A k_1$. The following alternatives apply, except
within $O_{A,B_1,B_2}(k_1)$ steps of the end of the round.
Either \eqref{ff:score} is at least $\sigma D$ for $i$
even with its upper limit on $v$ decreased by $B_1 l$,
or the next $B_3 l$ steps advance \emph{both} depths by
at least $B_2 l$, with $B_3$ a fixed sufficiently large
integer. In the latter case \eqref{ff:score} for $i$ is at
least $\sigma D$ with its upper limit increased by a fixed
constant.
In fact, in a round advancing just one depth there is a
margin of at least $\epsilon D/2$ in normalized depth.
In the other rounds, until within $O_{B_1}(l)$ of
$\delta_*$ there is likewise the required margin in the
advancing direction. Closer to $\delta_*$, within
$O_{B_1}(l)$ steps the two depths start advancing in
positive proportions. The score bound follows by using
$\delta_*$ in place of $\delta$. Only a bounded overshoot
is possible.
\end{enumerate}

Take $L=\lf{(1-2\tau)l}$ as before. Let $k$ below denote
a grid depth, distinct from the surprise index in
Section~\ref{ff:tree}. In either alternative there is a
subinterval $(h,h+L]$ of $I_i$ with the following
property. Set
\[
       M=(r_i-h)/\alpha_i,\qquad
       k=\lf{r_{i'}-\alpha_{i'}M},\qquad
       L'=\cf{\alpha_{i'} L/\alpha_i}+C_3
\]
for a sufficiently large fixed $C_3$. For some fixed
$\zeta_0>0$ we have
\begin{equation}\label{ff:selectedincrement}
 H(U_i(h+L)\mid U_i(h),U_{i'}(k+L'))
                                      \le(q_i-\zeta_0)L .
\end{equation}
In the first alternative we can replace $k+L'$ by $k-2l$.
Indeed partition $I_i$ into such intervals with a remainder
shorter than $L$. For $u$ in each interval the upper limit
on $v$ in (c) is bounded by the displayed label depth,
using $B_1$ sufficiently large in the first case.
Sum \eqref{ff:crossbit}, use the chain rule and discard the
$O(l)$ remainder. Here $M$ is between positive constant
multiples of $D$. Both grid depths far exceed $D$.
Take $B_2>10+2\max(\alpha/\beta,\beta/\alpha)$.
Require also $B_3\ge B_2$. More explicitly,
use the first case in a round with both arrays only when
the initial approach still has at least $B_2 l$ steps
left as well as the required margin. All other starts
reach the final part in $O_{B_1,B_2}(l)$ steps and use
the second case.

\section{A common radial parameter}\label{ff:sharedrad}

Let $\mathcal I$ be the compact space of a line and a
hyperplane containing it. Use perpendicular unit vectors
$e,n$ along the line and normal to the hyperplane, up to
independent signs. The normalized inverse of a linear
product acts by $S$ on $e$ and by $S^{-\mathsf T}$ on
$n$, with normalization after the action. Write
\[
 u=\log\|Se\|,\qquad v=\log\|S^{-\mathsf T}n\|,\qquad
 z=\text{sum of the real marks}.
\]
For $d=2$ we have $u=v$, and we keep only $u,z$. Denote
this tuple of real variables by $t$, and the element of
$\mathcal I$ after the action by $\xi$. Use the translation
$t\mapsto t+w\mathbf e$ adding $w$ to both $u,v$ and
leaving $z$ fixed.

\begin{lem}\label{ff:smoothrad}
Fix $C,\chi>0$. Let $0\le f(\xi,t)\le C$ be smooth,
supported for $|t|\le C_K l$ and with $C^8$ norm at most
$e^{Cl}$, where $C_K$ is any constant fixed after $K$.
Use $Kl$ independent marked steps of the normalized
inverse walk, for sufficiently large fixed $K$. Uniformly
in the initial pair of lines and the mark law,
\[
 \E f(\xi,t)
 \le C'2^{\chi l}\sup_{\xi_0,t_0}
       \int_{-1}^1 f(\xi_0,t_0+w\mathbf e)\,dw
                       +O_K(2^{-c l})
\]
for some $c>0$.
\end{lem}
\begin{proof}
In the transfer estimate of Lemma~\ref{ff:twist} we may
use the phase $s_1 u+s_2 v+s_3z$ with
$T=\max(|s_1|,|s_2|)$ large and arbitrary $s_3$.
For $d=2$ take $s_2=0$. Indeed contraction in the
product metric follows from \eqref{ff:projcont} for the
two representations separately. The mark again cancels
in differences. For the two-product estimate, integrate
over the stationary law on $\mathcal I$, a projection
of the stationary flag. Use both triples of cutoffs
in the proof of \eqref{ff:pairmix}. The new phase, divided
by $T$ and up to a constant, is \eqref{ff:logphase} with
the first term multiplied by $s_1/T$ and the second by
$s_2/T$ in place of its indicator. In dimension at
least three the two simple derivatives are distinct.
For each nonzero coefficient the corresponding derivative
bound, its supremum, its Lipschitz estimate and the
contribution to the phase difference bound all scale
by its absolute value. Thus conditions (G1)--(G3) of
\cite[Definition~4.1]{Li} are uniform even for an
arbitrarily small coefficient, and (G4) uses only the
larger one. In dimension two the first term alone
suffices. The rest of that proof gives the same
exponential bound with this $T$.

Choose a Schwartz kernel of integral one on the real line
whose Fourier transform equals one in a neighbourhood
of zero and vanishes outside a compact set. Smooth in
the direction $\mathbf e$ at scale $2^{-\chi l}$ with
this kernel. The right hand side bounds the expectation
of the smoothed function, using rapid decay for $|w|>1$.
For the difference, use Fourier inversion in all the
real variables. Its multiplier vanishes unless
$|s_1+s_2|\ge c'2^{\chi l}$, hence $T\ge c'2^{\chi l}/2$.
For $|s|\ge e^{C_4 l}$ integrate by parts eight times
in a largest frequency coordinate. There are at most
three variables, so taking $C_4$ sufficiently large
gives an exponentially small integral. At the remaining
frequencies apply the transfer estimate to the Fourier
transform as a function on $\mathcal I$. Its H\"older
norm is $O((1+C_K l)^3 e^{Cl})$. Take $K$ sufficiently
large after $C,C_4,\chi$ to absorb this and the frequency
volume. This proves the assertion.
\end{proof}

\subsection{A curve in a pair of boxes}\label{ff:curve}
We give the estimate used with Lemma~\ref{ff:smoothrad}.
The two widths in each factor will be measured in its
own coarse mesh. The constants in $O(\cdot)$ below may
depend on the two dimensions and on fixed bounds for
the charts. None depend on the coarse depths.

Use $(h,k,L,L')$ from \eqref{ff:selectedincrement}. Thus the
two coarse meshes are $2^{-h},2^{-k}$ and after rescaling
the fine widths are $\rho=2^{-L},\rho'=2^{-L'}$.
The first factor here denotes the tested observation $i$.
Use the lists of Section~\ref{ff:lists} for this observation
with the second fine label given. The constants $\kappa,b_0$
are uniform by \eqref{ff:selectedincrement}. Choose a listed
direction as in that section, with the lower derivative
cutoff there. For a point $y$ let $p(y)$ be the mass of
its joint fine cell in the original ambient grids.
Write $p^*(y)$ for the largest mass of a joint fine cell
within a fixed number of grid steps of that cell.
The fixed enlargement may be increased a bounded number
of times in upper bounds.

In the chart about a coarse cell and on rescaling,
consider translation along a curve
\begin{equation}\label{ff:curvetrans}
       z(w)=z_1 2^w+z_2 2^{2w},\qquad |w|\le1 .
\end{equation}
The vector $z_1$ is in the point factor and $z_2$
in the flag factor, after applying the derivatives of
the actions in the charts. Assume that both have norm
at most $C2^{3\tau l}$ and the vector of the tested factor
has norm at least $c2^{-6\tau l}$, in the longitudinal
direction of the list. Perturbations within a fixed
number of fine widths in both factors are allowed.

\begin{lem}\label{ff:curvehit}
For each pair of coarse target cells permit its own
translation \eqref{ff:curvetrans} satisfying the preceding
bounds. In the tested factor use one net direction or a
bounded number of neighbouring net directions per cell.
Integrate in $w$ on $[-1,1]$ and in the original $y$
against $\mu$. The integral of the event that the image
$y'$ is listed in its target cell and
\begin{equation}\label{ff:tier}
                         p(y)\le 2^{\eta l}p^*(y')
\end{equation}
is $O(2^{-c l})$ for some $c>0$ if $\eta,\tau$ are
sufficiently small. The same holds upon thickening the
targets and the neighbourhood in $p^*$ by fixed multiples
of the fine widths.
\end{lem}
\begin{proof}
Fix the pair of coarse target cells and one listed
direction. Use the local product chart, dividing each
factor by its own fine width. Write $s=2^w$ and
$Z(s)=s a+s^2 b$ for the displacement in these units.
It suffices to bound Lebesgue time on $[1/2,2]$ since
$dw=ds/(s\ln 2)$. Use as input region the box of radius
$C2^{3\tau l}$ in the two \emph{coarse} units, enlarged
to include intersecting fine cells. This lies within the
charts for large $D$ since $h,k$ far exceed $D$. Denote
its mass by $m$. Take reference points $r_j$ in the
joint fine cells of a fixed enlargement of the target,
with cell masses $q_j$ of sum $m'$.

At a hit from $y$ at time $s$, some $j$ satisfies
\[
        |y+Z(s)-r_j|\le C_0,\qquad p(y)\le2^{\eta l}q_j
\]
in fine coordinates. Include all allowed perturbations
in $C_0$. Let $\Lambda$ be the listed set thickened
enough to contain the $C_0$-ball about each such
$y+Z(s)$. Along lines in the tested velocity, measured
in its scalar parameter, the total listed length is
\[
                     u=O(2^{-\kappa L+6\tau l}).
\]
Indeed the other factor permits only boundedly many
fine labels, and there are boundedly many transverse
columns for each. They have at most $2^{(1-\kappa)L}$
intervals of coarse length $O(2^{-L})$. The tested
speed in its coarse factor is at least $c2^{-6\tau l}$.
A neighbouring net direction changes the transverse
position over the target by $O(2^{-2l})$ in coarse units,
absorbed by the thickening.

Let $E_y$ be the times of a hit. If $s,t\in E_y$ then
the reference at $s$ satisfies
\[
             r_j+(t-s)a+(t^2-s^2)b\in\Lambda .
\]
For fixed $s,j$ the eligible inputs lie within $C_0$
of $r_j-Z(s)$, hence in boundedly many fine cells
of mass at most $2^{\eta l}q_j$ each. Sum these bounds
over $j$. For each $j$, the integral of $|t-s|$ over
the displayed constraint is $O(u)$. In fact first set
$d=t-s$, then at fixed $d\ne0$ set $e=2ds+d^2$.
The absolute Jacobian is $2|d|$ and $(d,e)$ ranges
in a fixed rectangle. Integrate first in the coordinate
of the tested velocity. There is no lower bound needed
for the other velocity.

For fixed $s\in E_y$ at least half the length of $E_y$
is at distance at least $|E_y|/4$ from $s$. Integrating
the preceding estimate over both times thus gives
\[
       \int |E_y|^3\,d\mu(y)\le C2^{\eta l}m'u .
\]
By H\"older the contribution of this chart is at most
$C(2^{\eta l}u)^{1/3}m^{2/3}(m')^{1/3}$. Sum by
H\"older again. The enlarged input regions have
multiplicity $O(2^{C\tau l})$ and the output regions
have bounded multiplicity. Since $L\ge l/2$, choosing
$\eta,\tau$ small enough gives the claimed decay.
\end{proof}

The two observations suffice here even with the cubic
power of the visiting time. Section~\ref{cv:sec:pair}
gives a stronger square estimate with a logarithm and
Corollary~\ref{cv:cor:chart} explains the summation over
charts. Section~\ref{cv:sec:grid} shows why the logarithm
cannot generally be omitted.

\section{Tests with a list of competing products}\label{ff:rivals}

Use the order of Section~\ref{ff:orderscore} at an interior
step in array $i$. Fix $l$ large, $l\le A k_1$. In the
first case of (c), call a true product close to a proposed
product if $d_i$ is at most $B2^{-r_i-B_2l}$. In the
second case require both such inequalities, one in each
array. Here and below all products belong to the same
parent, so $d_j\le B2^{-r_j}$ for $j=X,F$. We use $B$
large enough to include all products in a single
descendant after $B_3 l$ refinements in the stated
notion of closeness, by (c).

\begin{lem}\label{ff:roster}
There are $b_0,\gamma>0$ such that the following holds.
Given at most $2^{\gamma l}$ proposed products, one can
test each using the common observation. For any true
product close to at least one of them,
\begin{enumerate}[label=(\roman*)]
\item a proposal close to the truth is accepted with
probability at least $b_0$,
\item a proposal at distance $d_i\ge B^{-1}2^{-r_i-\tau l}$
from the truth is accepted with probability at most
$2^{-\gamma l}$.
\end{enumerate}
The tests may depend on the entire list.
\end{lem}
\begin{proof}
Use $M,h,k$ for the selected interval and take $K$ large
as specified below. The prefix $G=HV$ ends with $Kl$
independent positive returns $V$. We arrange with probability
bounded below that
\begin{align}
 |m_i(G)-\alpha_i M|&\le\tau l/2,\qquad
             m_{i'}(G)\le\alpha_{i'} M+\tau l/2 . \label{ff:linclock}
\end{align}
The choice of $H$ depends only on the letters up to its
end. To see this, start at $N=\lf{M-Kl-C_4\sqrt D}$
returns, comparable to $D$. Impose the event of
Lemma~\ref{ff:fluct} with sign making
$m_{i'}-(\alpha_{i'}/\alpha_i)m_i\le-c\sqrt D$. For
large fixed $C_4$ the distance to $\alpha_i(M-Kl)$
is between positive constant multiples of $\sqrt D$.
Use the successive corrections in Lemma~\ref{ff:clocks}
until within $\tau l/20$ below the target. If already
there, make no correction. The added errors total
$O(D^{3/8})$, and the probability of rejection during
correction is $O_\tau(l^{-1/4})$. Append $V$ and require
\eqref{ff:linclock}. The uniform mean bounds in that lemma
give a further loss tending to zero with $l$. Also
require $\|A_H\|\le 2^{-cD}$ with small fixed $c$ and
a total length at most $C_2D$ original letters, with
exponentially small losses in $D$.

For a proposal $v$ and a true product $w$ let
\[
                  y_v=G^{-1}v^{-1}wG y
\]
as in \eqref{ff:tested}. At the unrestricted stopping time
$y$ has law $\mu$ independently of $G$. Tests observe
$wG y$ and $G$. In the first case of (c) use the proof
of Section~\ref{ff:twoclocks} with the label at $k-2l$.
Indeed the other displacement is bounded by one such
mesh outside probability $O(2^{-c'l})$, by
\eqref{ff:linclock} and the moment bound for the initial
point. The estimates \eqref{ff:stopvec} hold with $N$
comparable to $D$, since the number of lengths is
$O(D)$ and only the errors exponentially small in $D$
are summed. The final marked estimate and both tests
therefore apply. No comparisons are needed in this case.

In the second case use the joint fine cells from
Section~\ref{ff:curve} and the lists from
\eqref{ff:selectedincrement}. Test whether $y_v$ is within
a fixed number of fine widths of a listed pair of cells
for the direction specified by the last piece $V$ in the
tested representation. Require in addition that
\begin{equation}\label{ff:comparetiers}
        p^*(y_{v'})\le 2^{\eta l}p^*(y_v)
                       \quad\text{for every proposal }v'.
\end{equation}
Use a fixed neighbourhood in $p^*$ large enough that
for a close proposal $v$,
\[
                         p(y)\le p^*(y_v)
\]
on \eqref{ff:linclock} whenever $\|(G y)_X\|\le2^{\tau l/2}$.
In fact both displacements from $y$ are at most a fixed
multiple of the fine widths by the near estimates in
Section~\ref{ff:twoclocks}, since $B_2l$ exceeds $L,L'$
by more than $2\tau l$.

For fixed $G$ satisfying the required bounds, each
transformation $y\mapsto y_{v'}$ is uniformly bi-Lipschitz
separately in the two factors. The flag conjugation has
logarithm of size $O(2^{-r_F+m_F(G)})$. For points the
linear part differs from the identity by
$O(2^{-r_X+m_X(G)}\|A_G\|)$, also small on imposing
$\|A_G\|\le1$. The latter costs exponentially little in
$D$ by the bounds over possible lengths.
Thus each fine cell with its fixed neighbours has preimage
meeting only boundedly many fine cells, uniformly in the
two different meshes. Summing their masses whenever each
is at most $2^{-\eta l}$ times the target mass shows that
\eqref{ff:comparetiers} costs at most $C2^{-\eta l}$ per
competitor on the near event. Use Lemma~\ref{ff:true} as
before, averaging over the labels and taking
$\gamma<\eta/2$. This gives (i).

\subsection*{The far alternative}
Under (ii), since some proposal is close to the truth,
acceptance implies \eqref{ff:tier} with $y'=y_v$, off a
set of probability $O(2^{-c l})$. We show that this and
the listed hit have exponentially small joint probability.

Write $h_i=h,h_{i'}=k$. Use the affine and projective
fields of Section~\ref{ff:twoclocks} with their respective
normalizations $2^{-r_X}$ and $2^{-r_F}$, so
\[
 v^{-1}w=\id+2^{-r_X}U_X,\qquad
 [A_v]^{-1}[A_w]=\exp(2^{-r_F}U_F).
\]
Both fields are bounded, and the norm of $U_i$ is at
least $c2^{-\tau l}$. Fix $H$. In the two representations
the vectors to be passed to the final inverse are
\[
       Z_X=A_H^{-1}U_X(b_H),\qquad Z_F=A_H^{-1}U_F A_H .
\]
As in \eqref{ff:stopvec}, outside probability $O(2^{-c l})$
we can impose $\|b_H\|\le 2^{\tau l/2}$ and
$\|Z_i\|\ge 2^{m_i(H)-2\tau l}$. For both representations
project the vectors onto the top left singular lines of
the corresponding inverse actions of $A_H$. These lines
are spanned by $e$ and $en^{\mathsf T}$ for one element
of $\mathcal I$. Explicitly, if $A_H=P\Sigma Q^{\mathsf T}$
with decreasing singular values, take $e=Qe_d$ and $n=Qe_1$,
the last and first \emph{right} singular vectors of $A_H$.
Indeed $A_H^{-1}=Q\Sigma^{-1}P^{\mathsf T}$. The left
singular vectors in \eqref{ff:stopvec} enter on the input
side of the inverse. Write the signed scalar
coefficients as $a_X,a_F$. The errors are bounded by
$2^{m_j(H)-cD}$ for $j=X,F$, by the singular gaps,
decreasing $c$ if necessary. All the assertions depending
on $H$ follow by coupling to the same infinite continuation
as in Section~\ref{ff:twoclocks}.

Let $S$ be the normalized inverse of $A_V$ and use
$u,v_*,z$ of Section~\ref{ff:sharedrad}, with $v_*$ denoting
its second stretch and $z=-d^{-1}\log|\det A_V|$. Then
the two displacements, in units of their respective coarse
widths, have signed radial parameters
\begin{equation}\label{ff:tworadii}
        2^{h_X-r_X} a_X 2^{u+z},\qquad
        2^{h_F-r_F} a_F 2^{u+v_*}.
\end{equation}
Their axes are the line and the rank-one matrix supplied
by the same $\xi$ in Lemma~\ref{ff:smoothrad}. This follows
by acting on $e$ and $en^{\mathsf T}$ in the two
representations. Both choices of signs may be allowed
in upper bounds.

We detail the approximation implicit here. We may impose
$|u|+|v_*|+|z|+\log(\|A_V\|+\|A_V^{-1}\|)\le C_K l$
outside an exponentially small event in $l$. Thus the
projection errors just bounded are negligible compared
with either fine width, since $m_j(H)\le\alpha_j(M-Kl)
+O(1+\tau l)$ on the stopped event and $l=o(D)$.
In the affine case replacing $(Gy)_X$ by $b_H$ in
$U_X$ also gives negligible error by $\|A_H\|\le2^{-cD}$
and the power moment of $(Vy)_X$. The flag action uses
the exponential of the conjugated field exactly.
On \eqref{ff:linclock} the parameters in \eqref{ff:tworadii}
are at most $C2^{2\tau l}$ in absolute value and the
tested one is at least $c2^{-4\tau l}$ outside further
exponentially small probabilities in $l$. For the upper
bounds apply the complete inverse to $U_X(b_H)$ or
$U_F$. For the lower bound use the estimate on $Z_i$
and the projection estimate on the independent $V$ as
in Section~\ref{ff:twoclocks}. The resulting tested axis
is within $2^{-2l}$ of the one observed from $V$, for
$K$ sufficiently large. None of these lower bounds is
required in the other representation.

In the rescaled charts of the target cells the actions
are translations by the two parameters times the
appropriate derivatives, up to bounded multiples of the
fine widths. Indeed both coarse depths far exceed $D$,
so the Taylor errors, even after division by the coarse
widths, are $O(2^{-\min(h,k)+C\tau l})$. In the tested
factor use the nearest prescribed net directions within
$O(2^{-2l})$ and their longitudinal derivatives. The
error is $O(2^{-L})$ in that factor. For the other factor
use the actual axis. On varying both logarithms by the
same $w$ these translations have precisely the form
\eqref{ff:curvetrans}.

To justify applying Lemma~\ref{ff:smoothrad} with the
possibly irregular lists and masses, fix $H$ as above.
Use the probability over $y$ of a hit in these linearized
charts, subject to \eqref{ff:tier}, with all fixed
enlargements just made. In the tested factor allow net
points within $C2^{-2l}$ of the axis supplied by $\xi$.
Set the function to zero outside the parameter bounds
above or the box of size $C_K l$. Smooth this bounded
function of $\xi,t$ by a nonnegative unit kernel of
radius $2^{-C_5 l}$, first increasing the fixed
enlargements, the box and the radial bounds by constant
factors. This gives a majorant on the original event.
In fact on such a neighbourhood the same cell, net point
and mass witness work, since the change in each translation
is smaller than one fine width. This follows directly
from \eqref{ff:tworadii} and the upper bounds on the radii,
with $C_5$ fixed independently of $K$. Use finitely many
smooth sign charts for $\mathcal I$ or sum over both
signs. The majorant is bounded, has $C^8$ norm at most
$e^{C l}$ independently of $K$, and is itself bounded
by a constant times the probability with one further
fixed enlargement.

Along every parameter segment in Lemma~\ref{ff:smoothrad}
that contributes, the bounds in Lemma~\ref{ff:curvehit}
hold throughout the segment, with the slack of one
factor $2^{\tau l}$ and the derivative cutoff in the tested
direction. There are boundedly many neighbouring net
directions. Thus the line integral of this majorant
is $O(2^{-c l})$ by Lemma~\ref{ff:curvehit}. Take $\chi$
smaller than that exponent, then $K$ sufficiently
large. Drop the restrictions on the independent $V$
in taking the upper bound on the expectation. This
proves (ii), decreasing $\gamma$ if needed.
\end{proof}

\subsection{Removing the light alternatives}

\begin{proof}[Proof of Proposition~\ref{ff:unrestricted}]
Use the actual order of Section~\ref{ff:orderscore}, with
all length choices and all shifts given independently
of the word. We repeat the proof of Lemma~\ref{ff:treelemma}
with the following adjustments. In particular its
notation $k$ again denotes a surprise index. Constants
in $A$ and the boundary length are chosen after the
constants in Lemma~\ref{ff:roster}.

For the first Pinsker comparison take $l_*$ a sufficiently
large constant. Two parent samples split in array $i$.
Use descendants $B_3 l_*$ steps later, and as proposals
take one representative from \emph{each of the two}
descendants being compared. For split pairs farther apart
than $2^{-r_i-\lf{\tau l_*}+2}$ in the corresponding
maximum norm, Lemma~\ref{ff:roster} separates the two
conditional observation laws in total variation.
Increase the constant in the distance threshold if
necessary to allow \eqref{ff:chart}. All members of each
descendant are close to its representative. The test
may depend on both descendants since we are estimating
their pairwise total variation. Apply \eqref{ff:shortpair}
in the two arrays as in Section~\ref{ff:twoclocks}, which
uses only the order independent of the shifts and
eventual separation. Take a boundary length sufficient
for all comparisons through $l=A k_1$. By (b) and the
same absorption as before,
\[
                        \mathcal P=o_E(n).
\]

For a child of probability $q$ with $k=\cf{-\log q}$
large and $k\le k_1$, put $l=A k$ as in Section~\ref{ff:tree}.
Take descendants $B_3 l$ steps from the parent. Keep as
heavy those of conditional probability at least
$2^{-\kappa_{\rm b}l}$ in that parent, where
$\kappa_{\rm b}<\min(\gamma/3,\tau/10)$ and $A$ is
sufficiently large. Use (i),(ii) from the proof of
\eqref{ff:rare} for this length of run, with the distance
in (ii) taken in array $i$. The same estimates apply.
For (i) use a sufficiently small constant in the bound
on $\sum p_j$ depending also on $B_3$, since the
conditional square-root moment is now multiplied over
$B_3l-1$ further steps. The interval covering argument
is unchanged. For (ii) use \eqref{ff:shortpair}.

There is just one extra deletion. Ignore this charge
if the \emph{total} mass of light descendants in the
parent exceeds $2^{-k/2}$. The sum of the expected
surprises so ignored is $O(\mathcal P)$. Indeed with
the entire ordering and shifts fixed, the same product
of conditional square-root moments, now started at the
parent, gives
\[
 \pr\left\{\sum J_j>\kappa_{\rm b} l,\
           \sum p_j<c l\ \middle|\ \text{parent}\right\}
                                               \le 2^{-c' l}
\]
over its next $B_3 l$ steps. Here $c,c'>0$ depend on
$\kappa_{\rm b},B_3$. Thus for $A$ large, in each deleted
parent the conditional expectation of $\sum p_j$ over
those steps is at least $c l\,2^{-k/2}/2$. The cost
of all its children of index $k$ is $O(k2^{-k})$ by
bounded branching. At fixed $k$ each step is counted
at most $B_3l$ times on each path. The resulting total
bound is $C\mathcal P\sum_k k2^{-k/2}$.

Now propose a representative from every heavy descendant
of the parent. For the child under consideration use
the union of the acceptance events for proposals inside
that child. Given the child its probability is at least
$b_0/2$ by (i) of the proof of \eqref{ff:rare} and
Lemma~\ref{ff:roster}. Given the parent it is at most
\[
       q+2^{-k/2}+2^{(\kappa_{\rm b}-\gamma)l}
                                  +2^{-\kappa_{\rm b}l}.
\]
The terms pay for the child, light descendants, far
comparisons and close outside points respectively.
For the last term any such outside point is within
the relaxed radius of (ii) of the proof of \eqref{ff:rare}
for an entire heavy descendant in the child. For far
comparisons the true product is close to some proposal
because light descendants have already been paid for.
Binary data processing gives the required lower bound
proportional to $k$ for the divergence at the child.

Summing as in Section~\ref{ff:tree}, including the boundary
cost, gives $o_E(n)$ for all surprises through $k_1$.
For larger surprises use the original shell estimate
as explained at the start of Section~\ref{ff:lastcase}.
At a fixed array depth there is at most one step using
that depth in that array, and the arity bound is
uniform. This proves $H(W_n\mid C)=o_E(n)$.
Section~\ref{ff:tailend} applied to the pair gives
$a\le j$ and proves the proposition.
\end{proof}

\division{plane}{Affine planes and mixed configurations}{Affine planes and mixed configurations}
Suppose a plane is observed, but the location of
the point on it is unknown. Two possible locations
respond differently to a small change of angle. This
determines the information of the plane and ultimately
of every configuration in the augmented space.

\section{What an affine plane remembers}\label{ff:suffix}
We now allow arbitrary positions in column zero, going beyond
the prefixes in \eqref{ff:mixed}. The most useful new case is
a plane with a marked direction flag. Here and in the next
section there are no additional hypotheses on the step law
in Theorem~\ref{ff:affine}. The information $j$ is the actual
joint information in Section~\ref{ff:joint}.

Let $C_I=\{(i,0):i\in I\}$ for a set of row indices, using
$C_{>k}$ for the suffix. Put
\[
       P_k=\Phi\cup C_{>k},\qquad Y_k=(F,X+L_k),
        \qquad 0\le k\le d ,
\]
where $L_0=0$ and $L_d=\R^d$. In any transverse reference
frame $B_{P_k}$ is equivalent to $Y_k$. Indeed the hidden
group consists precisely of translations on the first $k$
axes, and right multiplication translates the point along
the first $k$ columns of the linear flag.

\begin{thm}\label{ff:suffixthm}
The information and the dimensions given the linear flag satisfy
\begin{align}
 I(f_1;Y_k)&=s_{P_k}=\min\left(j,b+\sum_{i>k}c_i\right),\label{ff:suffixinfo}\\
 \dim\law(X+L_k\mid F)&=\mathcal L_{(c_{k+1},\ldots,c_d)}(j-b),
                    \label{ff:cosetgiven}\\
 \dim\law(X\mid Y_k)&=\mathcal L_{(c_1,\ldots,c_k)}(j-s_{P_k}).
                    \label{ff:pointgiven}
\end{align}
The dimensions are almost sure exact dimensions, using the
ordinary quotient metric in \eqref{ff:cosetgiven}. In particular
the marked plane determines $X$ almost surely if and only if
$j-b\le\sum_{i>k}c_i$.
\end{thm}

The position on an unknown plane has a different effect
from a hidden linear subflag. Suppose for instance $d=2$
and $k=1$. A small change in the slope of a line changes
its intercept at a rate depending on the marked point.
Two possible points on the same line give two different
rates. We will show that the same fine angular variable
can be used with either rate at negligible information cost.
Fourier decay of that variable then forces the intercept
to have full conditional dimension. In higher dimensions
we isolate one angle and one translation by a choice
of grids. This argument works even if the angle itself
has dimension much smaller than one.

\subsection{Reduction to a single payment}
We prove the following assertion. For $0<k<d$ write
\[
 P=P_k,\quad \alpha=(k+1,0),\quad \beta=(k+1,k),\quad
 t=c_{k+1},\quad a=c_{k+1}-c_k,\quad 0<a<t .
\]
Then
\begin{equation}\label{ff:payment}
 P\text{ closed for the observation}\quad\Longrightarrow\quad
            s_P-s_{P\setminus\{\alpha\}}=t .
\end{equation}
Notice that $P\setminus\{\alpha\}=P_{k+1}$.

To deduce \eqref{ff:suffixinfo}, suppose $s_P<j$ and take
the closure $J$ of $P$. All linear positions are in $J$.
Thus the hidden entries are translations only. By
\eqref{ff:response} an active linear index $i$ can have only
the response position $(i,0)$, with $(i+1,0)$ hidden.
In particular this position is not in $P$. A positive-cost
deletion there would leave $P$ intact, impossible since
$s_P=s_J$. Thus $J=P_l$ for $1\le l\le k$. If $l<k$,
applying \eqref{ff:payment} at $l$ again deletes a position
outside $P$ at positive cost. So $P$ is closed and
\eqref{ff:payment} gives $s_P=s_{P_{k+1}}+t$.
Together with $s_P\le\min(j,s_{P_{k+1}}+t)$ this gives
the recursion. Its end values are $s_{P_d}=b$ and
$s_{P_0}=j$, with $j\le b+S_d$. The dimension assertions
will also follow from the general result in the next
section.

\subsection{Two entries at the same resolution}
Assume $P$ closed. Use the augmented frame of Section~\ref{ff:aug},
writing $x$ for the full augmented matrix. For $i>h$
give the positions of $P$ resolutions
\[
 \theta_{ih}=
 \begin{cases}
       c_i & i>k,\ 0\le h\le k,\\
       w_{ih}+\delta & \text{otherwise in }P ,
 \end{cases}
\]
and use zero on the hidden translations. Here $\delta>0$
is a sufficiently small fixed number. These resolutions
are at least the weights on $P$. They are subadditive on
lower paths, strictly so when the two successive positions
are visible. Indeed for a path crossing the cut the
resolution on the crossing edge is just the cost of its
row, and the remaining within-side edge has an extra
$\delta$. The resolutions at $\alpha,\beta$ are both $t$.
Moreover
\begin{equation}\label{ff:singleslowest}
              \max_{\gamma\in P}\theta_\gamma/w_\gamma=t/a
                   \quad\text{uniquely at }\beta .
\end{equation}
For the crossing edges this follows by varying $c_i,c_h$
in $c_i/(c_i-c_h)$, taking $c_0=0$.

Use the coarse record $C$ at depths $n\theta_\gamma$,
with centre $c$ and
\[
                       x=c v u,\quad u\in H_P ,
\]
as in Section~\ref{ff:prices}. Thus $v$ has just the visible
entries below its diagonal, each starting in a cell based
at zero. Put $M=\lf{\tau n}$, $T=tM$ with $\tau>0$ small
and fixed. Use fine depths $(n+M)\theta_\gamma$ on $v$.
Write
\[
             A=2^{tn}v_\alpha,\qquad B=2^{tn}v_\beta
\]
and let $A^*,B^*$ be the cells of these two numbers of
mesh $2^{-T}$. Write $R$ for the remaining fine indices.
Here $B$ is just the rescaled simple entry $x_\beta$ after
subtracting the coarse left endpoint. We keep its initial
coarse index $C_\beta$ in $C$.

There is no need to truncate these grids. The log of
one plus the norm of the full coordinates has an
exponentially decreasing tail. Given its integer part $l$,
all the grids and centres have log count $O(n+l+1)$
by triangular recursion. This integer itself has finite
entropy. Thus failures of probability $o(1)$ cost $o(n)$
in entropy by revealing the integer and the failure bit.
We freely use bounds $2^{o(n)}$ off such failures.
Take $\tau$ small enough that every two-visible-edge
inequality still has strict margin when the direct depth
is increased to the fine one. Also require
$(1+\tau)\theta_\gamma<(t/a) w_\gamma$ on $P$ except
at $\beta$. We can decrease $\tau$ further below.

\subsection{Information from two possible marked points}
Use $W_n$ for the first $n$ affine steps. We have
\begin{align}
 I(W_n;Y_k\mid\xi,C)&=o(n),\label{ff:firstangle}\\
 H(A^*\mid\xi,C,R,B^*)&\le M(s_P-s_{P_{k+1}})+o(n).
                                                      \label{ff:singleangle}
\end{align}
For the first assertion, the relative matrix of two
samples in the coarse cell has visible entries of size
at most $2^{-n\theta_\gamma+o(n)}$. Multiplication by
the hidden translations preserves these bounds since
the first $k$ linear columns in each crossing row have
the same depth as column zero. At any time
$i\le(1-\epsilon)n$, undoing the known prefix makes
all visible differences small on typical samples, since
$\theta_\gamma\ge w_\gamma$. The finite-partition proof
of \eqref{ff:wordread} gives $I(W_n;C\mid\xi)=ns_P+o(n)$,
using \eqref{ff:wordinfo} as upper bound. This gives
\eqref{ff:firstangle}.

To see \eqref{ff:singleangle}, give $W_n$ at cost $o(n)$ by
\eqref{ff:firstangle}, since all the readings are functions of
the observation and reference. Given $W_n$, the additional
$M$ steps contain $Ms_P$ bits about the observation on
average. Of these at least $Ms_{P_{k+1}}-o(n)$ are already
in $C,R,B^*$. Indeed these records give fine relative
bounds on $P_{k+1}$. In the relative product
$u_1^{-1}v_1^{-1}v_2u_2$ the omitted position cannot reach
another visible entry through hidden translations, and
the nonlinear terms with two visible entries have strict
margin. Apply the same partition argument at times
$n\le i\le n+(1-\epsilon)M$, then let $\epsilon$ tend to
zero. Finally, given $W_{n+M}$, the relative entry at
$\alpha$ is $O(2^{-t(n+M)+o(n)})$ by forward diagonal
conjugation of a typical tail difference. Passing to
$v_1^{-1}v_2$ costs only linear entries in the same row,
already known to this accuracy. The remaining entropy of
$A^*$ is $o(n)$, proving \eqref{ff:singleangle}.

Sample two independent codings given $\xi,Y_k$. Write
$W_n^i$ for their respective prefixes, $i=1,2$, and put
\[
               \cS=(\xi,C,R,W_n^1,W_n^2).
\]
All readings of $Y_k$ are shared. Let $x_{\rm lin}$
and $c_{\rm lin}$ be the linear parts of $x$ and $c$.
The hidden translation $u_{k0}$ in sample $i$ equals
\[
                     (x_{\rm lin}^{-1}X^\xi)_k
\]
since the first $k$ entries of column zero below the
diagonal in $cv$ vanish. In particular $u$ is the hidden
factor for the exact section of $P$, independent of the
scale. Estimate $u_{k0}$ by $z_i$, the $k$th entry of
$c_{\rm lin}^{-1}$ applied to the partial sum of this
sample through time $n$ in the reference frame, truncated
in modulus at $n$. With probability tending to one the
error is at most $2^{-\epsilon_0 n}$ for a fixed
$\epsilon_0>0$. Indeed $c_{\rm lin}^{-1}x_{\rm lin}$ is
exponentially close to the identity in the coarse chart,
and the tail of the partial sum is exponentially small by
contraction and the power moment.
Require $t\tau<\epsilon_0$. Also
\begin{equation}\label{ff:sepslopes}
             |z_2-z_1|\ge2^{-o(n)}
                 \quad\text{with probability tending to one}.
\end{equation}
Indeed by Lemma~\ref{ff:tube} the conditional coordinate
has no atoms almost surely. To see this, the maximal atom
of the original law in each fibre is bounded by the
deleted mass in that fibre plus the uniform tube bound.
Integrate, then take the limit. Now use conditional
independence and the approximation of both coordinates.

Define
\[
               U_i=A+z_i B,\qquad
       U_i^*=\text{the cell of }U_i\text{ at mesh }2^{-T}.
\]
Put $r=\min(1,b/a)$, the dimension of $x_\beta$ given
$\xi$ by Corollary~\ref{ff:fibre}. We claim
\begin{align}
 H(B^*\mid\cS,U_i^*)&=H(B^*\mid \xi,C_\beta)+o(n)
                           =rT+o(n),                 \label{ff:freshangle}\\
 H(U_i^*\mid\cS)&=H(A^*\mid\cS,B^*)+o(n).
                                                      \label{ff:transverseangle}
\end{align}
The coarse and fine entropies of the single simple
entry given $\xi$ give $H(B^*\mid\xi,C_\beta)=rT+o(n)$
by \eqref{ff:exactgrid} and bounded grid multiplicity.
For the lower bound in \eqref{ff:freshangle} add the first
$m=\lf{tn/a}$ steps of sample $i$. The other short
prefix costs at most $o(n)$ information even with this
addition. Indeed given $\xi,C$ its information on the
entire sample $i$ is at most that on $Y_k$ by conditional
independence, so use \eqref{ff:firstangle}.

Given $\xi,W_m^i$, the cost of $C,R,U_i^*$ is $o(n)$.
Here are the details. For two compatible typical samples
the entries of their relative matrix on $P$ are bounded by
$2^{-mw_\gamma+o(n)}$ by the forward action. By
\eqref{ff:singleslowest} these are within subexponential
factors of the coarse bounds, giving $2^{o(n)}$ coarse
centres by the counting argument of Lemma~\ref{ff:grids}. Except
at $\beta$ they are even within the fine bounds.
Removing the hidden factors in the common coarse chart
preserves all these fine bounds outside $\alpha,\beta$,
so $R$ costs $o(n)$. At $\alpha$ the entry of
$u_1^{-1}v_1^{-1}v_2u_2$ is the corresponding entry
of $v_1^{-1}v_2$ plus the sum of the first $k$ linear
entries in that row times the hidden translations of
$u_2$. All but the last of these linear entries already
satisfy the fine bound. The last uses the hidden
translation estimated by $z_i$. Thus the differences
satisfy
\[
                    |\Delta A+z_i\Delta B|\le 2^{-T+o(n)} .
\]
Here subscripts $1,2$ on the matrices in this comparison
denote two possible continuations of the \emph{same}
prefix of sample $i$, and the products of two visible
entries are covered by the strict depth margins. This
proves the assertion about cost.

Under the conditioning by $\xi,W_m^i$ alone the simple
entry is a translation of the tail simple entry times
a signed factor of modulus $2^{-tn+o(n)}$, by
\eqref{ff:Lact}. The updated reference has stationary marginal
law and the tail is fresh. Hence $C_\beta,B^*$ together
have conditional entropy at least $rT-o(n)$ on average,
by the conditional grid formula at the tail and comparison
with grids of depth $T-o(n)$. The exceptional losses are
$o(n)$ by the same log moment bounds. This proves
\eqref{ff:freshangle}. Given $\cS,B^*$ the cells $U_i^*,A^*$
specify one another to $O(n+1)$ possibilities by the
bound on the slopes. Apply the chain rule to
$(B^*,U_i^*)$ and use \eqref{ff:freshangle} to obtain
\eqref{ff:transverseangle}.

\subsection{Replacing the angle at sublinear cost}
We replace $B$ by a variable to which Fourier decay
applies. The replacement must work inside an already
very small cell. Keep $(\cS,U_1^*)$ in both experiments.
In the original experiment give these data and the
actual $B^*$, then draw an auxiliary coding from its
posterior given only $\xi,C_\beta,B^*$. This means the
law of an ordinary coding with the prescribed simple
angle indices. In the comparison experiment give this
coding its posterior given just $\xi,C_\beta$ through step
$m$, then use a fresh independent tail. On the space
of $(\cS,U_1^*,\text{auxiliary coding})$, discarding the
separate label $B^*$, the relative entropy of the original
law with respect to the comparison law is
\begin{equation}\label{ff:replaceangle}
 I(B^*;\cS,U_1^*\mid\xi,C_\beta)
                  +H(C_\beta\mid\xi,W_m)=o(n).
\end{equation}
Indeed use the whole posterior given $\xi,C_\beta$
as intermediate law. Within the prescribed coarse cell
the likelihood ratio of the original to this intermediate
law is the conditional probability ratio for $B^*$,
since the fine label can be read from the auxiliary coding.
The ratio of the intermediate to the comparison law
on this event is the reciprocal conditional probability
of the coarse cell given $\xi$ and the auxiliary prefix.
Its log has the stated expectation even in the original
experiment, since the reference, coarse label and auxiliary
coding have their ordinary joint law there.
This proves the identity. Use \eqref{ff:freshangle} and the
coarse count at time $m$ to finish the estimate. In
particular the comparison law need not generate the
specified coarse cell.

From the auxiliary simple entry subtract the specified
coarse left endpoint and multiply by $2^{tn}$. Call the
result $\widehat B$. Given the auxiliary prefix and side
information, in the comparison law
\[
                  \widehat B=b_0+\gamma x'_{k+1,k}
\]
where the primed entry is formed from the fresh tail
in the updated reference. On typical prefixes
$|\log|\gamma||=o(n)$. Impose this bound and
\eqref{ff:sepslopes}, and use a smooth cutoff on the tail
linear flag with all leading projection volumes bounded
below as in Lemma~\ref{ff:fourier}. Use the same additional
independent uniform variable for the cutoff in both
experiments. These restrictions cost arbitrarily little
in the original law since the auxiliary marginal is
the ordinary one.

For fixed $\eta>0$, the Fourier transform of the cutoff
law of $(z_2-z_1)\widehat B$ has modulus at most
$2^{-\kappa_\eta T}$ at frequencies of modulus at least
$2^{\eta T}$, with $\kappa_\eta>0$ independent of the fixed
cutoff bounds, for large $n$. Indeed apply the proof of
Lemma~\ref{ff:fourier} to the simple entry in the orthogonal
frame. In the lower chart it depends on the $k$-plane
only and has derivative one under addition of column
$k+1$ to column $k$. The factor $(z_2-z_1)\gamma$ has
log modulus $o(n)$, which proves the assertion uniformly
on the chosen data.

\subsection{Why a loss of information is impossible}
Write $D_i=-T^{-1}\log p(U_i^*\mid\cS)$. Their means
agree by exchangeability. They lie in $[0,1+o(1)]$
except for a tail of probability and first moment $o(1)$,
since there are $O((n+1)2^T)$ cells.
On the above restrictions, off probability $o(1)$, we
claim for every fixed $\epsilon>0$ that
\begin{equation}\label{ff:angleboost}
             D_2\ge\min(D_1+\kappa_\eta,1-\eta)-\epsilon ,
\end{equation}
decreasing $\kappa_\eta$ if necessary.

Indeed condition on $\cS$ and the auxiliary prefix in
the comparison law. The conditional law of the left
endpoint of $U_1^*$, restricted to $D_1\ge v$ without
normalizing, has maximal cell mass at most $2^{-vT}$
since the auxiliary prefix only uses $\xi,C_\beta$.
Convolve it with the independent cutoff variable above.
Its collision sum at mesh $2^{-T}$ is at most
\[
                C(2^{-(v+\kappa_\eta)T}+2^{-(1-\eta)T})
\]
by the one-dimensional kernel argument of \eqref{ff:energyprod}.
Use the full integral of the squared first transform at
high frequencies and the length of the low-frequency
interval otherwise. In the original experiment the sum is
within $O((n+1)2^{-T})$ of $U_2$, since the auxiliary
variable reads $B^*$ and $U_2-U_1=(z_2-z_1)B$.
The list of $U_2^*$ having $D_2\le w$ uses at most
$2^{wT}$ cells at fixed $\cS$. Allow polynomially many
neighbours. As in Section~\ref{ff:gain}, the probability
of a restricted hit is exponentially small in the comparison
law if $w<\min(v+\kappa_\eta,1-\eta)$ with fixed gap.
Use \eqref{ff:replaceangle}, the binary information bound
and finitely many bins to get \eqref{ff:angleboost}.

If the payment in \eqref{ff:payment} were less than $t$,
then \eqref{ff:singleangle} and \eqref{ff:transverseangle}
would give $\E D_1\le 1-\delta_0$ for fixed $\delta_0>0$.
Thus $D_1\le1-\delta_0/2$ with probability bounded below.
The two-cutoff argument at the end of Section~\ref{ff:gain}
now contradicts equality of the means. Explicitly take
$\eta=\delta_0/4$ to get a fixed positive gain on this event,
then a second $\eta$ so small that the loss elsewhere
is negligible compared to the integrated gain. Finally
take $\epsilon$ and the fixed cutoff losses sufficiently
small and let $n\to\infty$. This proves \eqref{ff:payment}
and hence \eqref{ff:suffixinfo}.

\section{All configurations in the affine problem}\label{ff:affall}
For any admissible set $D$ in the augmented indices put
$D_0=D\cap C_d$ and
$D_+=D\cap\Phi$. Define
\[
              p_b(D)=p(D_0)+\min(b,p(D_+)).
\]
The two constraints in the joint problem account for
every configuration, even when the observation cannot
be split into a point projection and a linear flag.

\begin{thm}\label{ff:augformula}
Under the assumptions of Theorem~\ref{ff:affine},
\begin{equation}\label{ff:allmixed}
                       s_D=\min(j,p_b(D)).
\end{equation}
For each admissible $A\subseteq D$, the law of $B_D$ given
$\xi,B_A$ is almost surely exact dimensional. In the list
of positions in $D\setminus A$, pay in increasing order
of weight subject to a total budget of $j-s_A$, spending
at most $(b-p(A_+))_+$ on the linear positions. The sum
of the fractions paid is the dimension. The smaller
observation determines the larger given the reference
if and only if $s_A=s_D$.
\end{thm}

\begin{proof}
The upper bounds are monotonicity and the cost of adding
$D_0$ to $D_+$, using Theorem~\ref{ff:every}. Suppose we
have a strict deficit. As in Section~\ref{ff:minimal},
Proposition~\ref{ff:affineclosed} supplies a closed
configuration $P$ with no active linear indices and a
deficit. Indeed $s_D=s_P+p(D\setminus P)$ and
$p_b(D)\le p_b(P)+p(D\setminus P)$. Take $P$ minimal
under inclusion with these properties.

Its linear part is an ordinary partial flag and the
translation entries form a suffix $C_{>k}$. A purely
linear configuration has no deficit by Theorem~\ref{ff:every},
and a configuration including the full column has none
by \eqref{ff:mixed}. Thus $0<k<d$. The index $k$ is a cut
in the linear flag: otherwise the hidden positions
$(k+1,k),(k,0)$ would force $(k+1,0)$ hidden. If
$p(P_+)\ge b$, Theorem~\ref{ff:every} makes the entire
linear flag known. Closedness gives $P_+=\Phi$ and
\eqref{ff:suffixinfo} rules out the deficit. Hence
\begin{equation}\label{ff:linearcheap}
                p(P_+)<b,\qquad s_P<\min(j,p(P)).
\end{equation}
In particular $s_P>0$, since the cut at $k$ is observed.

For every admissible $A\subseteq P$ we now have
\begin{equation}\label{ff:mixedminor}
                   s_A=\min(s_P,p(A)).
\end{equation}
Indeed if $s_A<p(A)$ it also has a deficit since
$p_b(A)=p(A)$ and $s_A\le s_P<j$. Obtain a closed
minimizer $Q$ with no active linear index as above.
It is known given $\xi,B_A$ by
Proposition~\ref{ff:affineclosed}. Thus $Q\subseteq P$
by closedness of $P$, and minimality gives $Q=P$.
This proves \eqref{ff:mixedminor}.

\paragraph{The rectangles.}
Write $I_1,\ldots,I_m$ for the consecutive blocks of
$P_+$ and take the cut $k$ after $I_l$.
Use the old rectangles $I_i\times I_h$, $i>h$, except
that, for each $i>l$, we combine all the columns
$0,\ldots,k$ in its row block into one rectangle
\[
                        I_i\times\{0,\ldots,k\}.
\]
The hidden group has arbitrary lower unitriangular
linear blocks and translations in rows $1,\ldots,k$.
The visible section is also a group since $P$ itself is
transitive. In particular the product of any visible
position with a later visible position on a lower path
stays visible.

Use strictly positive resolutions constant on these
rectangles, with strict subadditivity for two visible
steps. Give hidden steps zero depth. This is subadditive
on all lower paths: adjoining a hidden linear step
keeps the same block, and a hidden translation either
ends at another hidden position after extension or
changes the column in a combined rectangle. Multiplying
the resolutions as in \eqref{ff:chosenweights}, using
$s_P$, gives $L,E,V$ with \eqref{ff:LE} by
\eqref{ff:mixedminor}. Here $L$ and $E$ are admissible
by subadditivity including the hidden steps.

We verify that Proposition~\ref{ff:blocks} still applies.
The issue is that the hidden group has some translations
but may have several distinct blocks in the first $k$
linear indices. We first give the relative matrix formula,
then check the two required properties of its action
on each rectangle.

\paragraph{Relative matrices.}
In the augmented frames write $G$ for the lower triangular
matrix of the word and $\Lambda$ for its diagonal. For
input sections $T'_1,T'_2$ and output sections $T_1,T_2$
factor
\[
        G T'_j\Lambda^{-1}=T_j h_j,\quad h_j\in H_P,\qquad
 T_1^{-1}T_2=h_1\Lambda((T'_1)^{-1}T'_2)\Lambda^{-1}h_2^{-1}.
\]
The linear parts of $h_1,h_2$ are both the block diagonal
part of the linear part of $G\Lambda^{-1}$. Write their
common blocks as $D_i$ and the hidden translation of
$h_2$ as $v$. In every old rectangle, if $Z$ denotes
the rectangular entries after diagonal conjugation,
the output entries are $D_i Z D_h^{-1}$.
In a combined rectangle they are
\begin{equation}\label{ff:combinedrect}
     D_i Z\begin{pmatrix}1&0\\v&D_-\end{pmatrix}^{-1},
              \qquad D_-=\diag(D_1,\ldots,D_l),
\end{equation}
with $v$ restricted to the first $k$ rows. Indeed $h_1$
adds no translation on those output rows. The right
multiplication in \eqref{ff:combinedrect} uses every one of
the first $k$ linear columns, explaining the combination.

Both transformations and their inverses have
subexponential norms on the usual retained ranges.
Also $h_1,h_2$ can be replaced in the direction estimates
by the hidden factor of $G\Lambda^{-1}$, known from the
word and reference. More precisely, for word length $n$
the factors differ from it by $O(2^{-c_0 n})$ on sets
of probability tending to one, for some $c_0>0$. Indeed
$\Lambda T'_j\Lambda^{-1}$ approaches the identity at
that rate up to an adjustment of $c_0$, and factorization
is polynomial. The matrix $G\Lambda^{-1}$ has subexponential
size by the same argument applied to the actual full
input and output. Using the full input in place of the
section shows also that the word estimate approaches
the true output hidden factor exponentially.

Consequently the grid calculations of
Sections~\ref{ff:blockentropy} and~\ref{ff:samples} give
\eqref{ff:both} and the two tube restrictions for these
rectangles. We list the details where the change could
matter.
\begin{itemize}
\item The relative widths in Lemma~\ref{ff:pull} follow
in both directions since \eqref{ff:combinedrect} mixes
only positions of a common output resolution. The
positive depths at the input still have transitive
zero positions. Full dimension at full cost follows
from Lemma~\ref{ff:upperall} on the augmented chain.
The information comparison uses \eqref{ff:mixedminor}
for $L,E$ and the augmented action, giving
\eqref{ff:blockinfo}.
\item Two visible factors in a path give an error below
the fine widths by strict subadditivity after the length
increment is chosen small enough. One can thus compare
ordinary and relative differences in a coarse cell.
Although $v$ in \eqref{ff:combinedrect} can depend on the
second input, the normalized relative entries in a
rectangle are bounded. Their coefficients before the
two block changes have subexponential size by inversion.
Replacing the latter changes by the short word estimates
therefore costs less than a fine width, also for the
longer prefixes, exactly as in \eqref{ff:orientation}.
\item The samples are again independent conditionally
on $\xi,B_P$. The joint conditional law of all blocks
and hidden translations has Zariski dense support in
$H_P$. The selected bases and the intersections of
the tubes can thus use every right action in
\eqref{ff:combinedrect}, by the same finite sampling
argument as in Section~\ref{ff:samples}.
\end{itemize}

\paragraph{Orbits in a combined rectangle.}
The largest weight in that rectangle is at the last
row and column zero, uniquely. Every nonzero subspace
invariant under all the changes \eqref{ff:combinedrect}
contains that matrix unit. In fact if a linear column
is nonzero, subtracting a right translation isolates
a nonzero vector in column zero. Left shears then give
the last row unit. Thus the intersection of the
translates of the coordinate space of $E$ is zero
if $E$ misses any position of the rectangle. At this
stage impose only the intersection condition in the event
$\mathcal G$ of Section~\ref{ff:samples}. No spanning condition
is used to choose the samples yet. This is all that is
needed for the upper bound of
\eqref{ff:twoineq} and for the implication that a
rectangle meeting $L$ is contained in $E$. For the
latter, the log count given a longer prefix would
lose at least one positive resolution if such a
rectangle were forced to a ball of the fine width,
contradicting \eqref{ff:both}.

Now a combined rectangle meeting $L$ lies in $E$.
Consequently $L$ contains either all its entries
or all but the unique largest one. In the latter
case right translations of the linear entries
supply the missing position. Thus the translates
of the coordinate space of $L$ span the rectangle.
For all other rectangles use the original span and
intersection arguments. Now enlarge the sample size if
necessary and impose both conditions in $\mathcal G$.
The selected-basis proof
of the lower bound in \eqref{ff:twoineq} applies without
change. Conditional on the short prefixes the
choices are fixed, and deleting a selected direction
reduces the dimension of the corresponding long-prefix
tube by one. This verifies Proposition~\ref{ff:blocks}.

Finally vary just the resolution of
$I_{l+1}\times\{0,\ldots,k\}$, with all other resolutions
one. Every positive choice is allowed. A two-visible-step
path with endpoints in this rectangle must already
use it as one step, so strict subadditivity still holds.
If it is a step and the endpoints lie elsewhere, the other
step has resolution one. The extreme weights here differ
since $k>0$. The choice in Section~\ref{ff:vary} now gives
the same contradiction to \eqref{ff:twoineq}. This proves
\eqref{ff:allmixed}.

Apply Lemma~\ref{ff:upperall} on an increasing-weight
chain from $A$ to $D$. The increments of
\eqref{ff:allmixed} give the stated rule, since until
the total bound is reached each column payment has no
further constraint, while linear payments share the
remaining linear budget. Determination follows from
\eqref{ff:known} and its converse by data processing.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{ff:suffixthm}]
Apply Theorem~\ref{ff:augformula} first from $\Phi$ to
$P_k$, then from $P_k$ to the full augmented observation.
In the first case just the quotient position is added
to the fixed flag, in the second the position on the
plane is added. The independent reference can be dropped,
since these are intrinsic observations and their coordinates
in its chart are smooth with smooth inverse. This proves
\eqref{ff:cosetgiven} and \eqref{ff:pointgiven}. The last assertion
is the criterion $s_{P_k}=j$.
\end{proof}

\begin{cor}\label{ff:movingplane}
Consider the unmarked random affine $k$-plane $X+L_k$,
$0<k<d$. Write
\[
  R_k=\{(i,h):1\le h\le k<i\le d\},\qquad
  b_k=\min(b,p(R_k)),\quad
  q_k=\min\left(j,b_k+\sum_{i>k}c_i\right).
\]
Its information is $q_k$. Its dimension is given by
the two-budget rule of Theorem~\ref{ff:augformula} on
$R_k\cup C_{>k}$, starting at the empty observation.
Moreover
\begin{align*}
 \dim\law(X\mid X+L_k)&=\mathcal L_{(c_1,\ldots,c_k)}(j-q_k),\\
 \dim\law(F\mid X+L_k)&=\mathcal L_{\Phi\setminus R_k}
                         \big(\min(j-q_k,b-b_k)\big).
\end{align*}
All these laws are exact dimensional, almost surely
for the conditional laws. The plane determines the pair
$(X,F)$ almost surely exactly when $q_k=j$.
\end{cor}
\begin{proof}
The indicated configuration is the affine plane: the
linear observation is $L_k$ and the hidden translations
move along that plane. For the conditional point formula
adjoin the missing column entries, and for the flag
formula adjoin the remaining linear positions. In each
case use Theorem~\ref{ff:augformula} and drop the independent
reference.
\end{proof}

For instance in the plane let $a=c_2-c_1$. The random
line through $X$ in direction $L_1$ has dimension
\[
            b/a+\min(1,(j-b)/c_2).
\]
Given the line, the point has dimension
$\min(1,(j-b-c_2)_+/c_1)$. The angle alone costs at most
$a$ in information. The intercept uses the faster
contraction $c_2$, while locating the point on the line
uses the slower $c_1$.

\division{analytic}{Analytic images of points and flags}{Analytic images of points and flags}
To compute the dimension of an image we must tell
which of the directions carrying information its differential
can see. One also has to decide for how long to follow the
product when two observations stop seeing new directions at
different times.

\section{Dimensions of analytic observations}\label{ff:analytic}
The formula for configurations also determines dimensions
for maps which need not intertwine the random walk. We
describe the result first for flags. For a fixed flag $z$
let $R$ be any matrix whose column flag is $z$. A position
$\alpha=(a,b)\in\Phi$ gives a tangent vector at $z$ by
taking the column flag of
\[
                            R(I+t E_{ab})
\]
and differentiating at zero. Let $\mathcal V_{\le u}(z)$
be the span for $w_{ab}\le u$. This subspace is intrinsic.
Indeed right multiplication of $R$ by an upper triangular
matrix changes each vector by scaling and adding vectors
of strictly smaller weight, by conjugation modulo upper
triangular matrices. The same holds with any subset of
the ties at $u$ included. These spaces are analytic
subbundles, with local frames given by analytic choices
of $R$.

Let $f$ be a real analytic map from a connected open set
$U$ of the real full flag manifold to a Euclidean space,
with $\nu(U)>0$. Put
\begin{equation}\label{ff:rank}
       r_f(u)=\max_{z\in U}\dim df_z(\mathcal V_{\le u}(z)).
\end{equation}
Make a list $v(f)$ by including each weight with multiplicity
the jump of $r_f$ at that weight. Denote by $\mathcal L_v$
the function of \eqref{ff:main} for a sorted list $v$.

\begin{thm}\label{ff:analyticflag}
The image under $f$ of the restriction of $\nu$ to $U$
is exact dimensional, with dimension
\begin{equation}\label{ff:analformula}
                     \mathcal L_{v(f)}(h_{\rm t}).
\end{equation}
In particular, if the observation uses only the limiting
line and has maximum rank $r$, its dimension is the smaller
of $r$ and the dimension of the line law.
\end{thm}

For a map on a partial flag space, pull the map back to the
full flag. One can also use charts on a target manifold.
The distribution of costs can depend on more than rank.

\begin{ex}\label{ff:intersection}
Fix a subspace $M$ of codimension $k-1$, $1\le k<d$.
Almost surely $L_k\cap M$ is a line. Its law has costs
\[
                    \lambda_k-\lambda_a,\qquad k<a\le d ,
\]
and budget $h_{\rm t}$. Indeed on the open set of transverse
intersections the derivative at $L_k$ acts on
$\operatorname{Hom}(L_k,\R^d/L_k)$ by restriction to the
intersection line, identifying $M/(L_k\cap M)$ with
$\R^d/L_k$. To see this, differentiate a vector in the
moving intersection modulo $L_k$. In the adapted basis
the coefficient in coordinate $k$ of the line is generically
nonzero since $L_{k-1}\cap M=0$. For each $a>k$ all roots
$(a,b)$ with $1\le b\le k$ contribute in the same target
direction. The first one for this $a$ has $b=k$, and the
directions for different $a$ are independent. The exceptional
planes have zero mass by exterior nonconcentration.
\end{ex}

For affine points the ranks simplify. Write $\mu_X$ for
the law of $X$.

\begin{thm}\label{ff:analyticpoint}
If $f$ is real analytic on a connected open $U\subseteq\R^d$
of positive $\mu_X$-mass and has maximum rank $r$, then
$f_*(\mu_X|_U)$ is exact dimensional of dimension
$\min(r,D)$. In particular this holds for each fixed linear
map. For every fixed $y\in\R^d$ the law of $\|X-y\|$ has
dimension $\min(1,D)$ and is exact dimensional.
\end{thm}

The last assertion follows by taking squared distance and
using local bi-Lipschitz equivalence off zero, a null exception
since $D>0$. These assertions concern each fixed map and
do not assert absolute continuity. In the finite planar
and line-projection settings compare \cite{Plane,BKK}.
The proofs below also explain why the rank test in
\eqref{ff:rank} is particularly simple for a line and for
affine points.

\subsection{Proper analytic subsets}
We give a local observation that covers both cases.
Use the law of $F$ for the flag problem and the joint law
of $(X,F)$ for the affine problem.
\begin{lem}\label{ff:jet}
A nonzero real analytic function on a connected open
set in the respective ambient manifold vanishes there
with probability zero.
\end{lem}
\begin{proof}
Work on a compact subset with a slightly larger compact
neighbourhood in the domain. Condition on a product of $n$
letters. In singular frames use a lower unitriangular
matrix $T$ for the independent tail flag in the right
frame and, when present, use the tail point in that frame.
Truncate both inputs at a fixed large $B$, with probability
loss tending uniformly to zero as $B\to\infty$ by the
exterior bounds and tightness. At the output, in the
left frame the flag coordinates are $\Sigma T\Sigma^{-1}$,
and the point coordinates relative to the translation of
the word transform by $\Sigma$. Thus with probability
tending to one every nonconstant coordinate is multiplied
by a factor between $2^{-C n}$ and $2^{-c n}$ for some
$C>c>0$. For points use actual singular values, all
decreasing exponentially. For flags use their ratios.

Whenever an image on the truncated domain lies in our
compact set, the centre of this chart belongs to the larger
compact set for large $n$. Uniformly in these centres and
orthogonal frames some Taylor coefficient of order at most
$m_0$ is bounded away from zero. This follows by compactness,
analyticity and the identity principle. Expand through
degree $m$ with $(m+1)c>Cm_0$. In the input coordinates
the resulting polynomial has coefficient norm at least
$c'2^{-Cm_0n}$ by diagonal substitution, and the remainder
is $O_B(2^{-(m+1)c n})$.

Each entry below the diagonal in column $j$ of $T$ is a
signed ratio of exterior coordinates of the input $j$-plane,
with a common denominator in that column. This follows by
taking the minor replacing row $j$ among the first $j$
rows. Clear denominators by their $m$th powers. These have
absolute value at most one for unit exterior representatives.
The new polynomial is a functional on the tensor space in
Lemma~\ref{ff:poly}, with norm there at least a constant
times the previous coefficient norm. Indeed this linear
substitution is injective by evaluation on the entire
chart and the orthogonal frames range over a compact set.
Now \eqref{ff:power} for the independent tail bounds the
probability of a zero on the truncated set by an exponentially
decreasing quantity plus the exceptional product probability.
Let $n$ and then $B$ tend to infinity and exhaust the domain.
\end{proof}

It follows that all ranks in \eqref{ff:rank}, also for refinements
by any subsets of ties, attain their maxima almost everywhere.
Use analytic minors on countably many small charts and
analytic continuation of rank bounds on the connected domain.
In the case of a map of the line, only the positions $(a,1)$
can contribute. The leading tangent subspaces of the line
at a given line can be any nested subspaces of its tangent
space by choice of the rest of the flag. Thus in the first
$j$ such positions the maximum rank is $\min(j,r)$, giving
the last assertion of Theorem~\ref{ff:analyticflag}. Likewise
for an affine point $df_X$ is almost surely injective on
$L_r$ when the derivative has maximum rank $r$, by the
joint version of Lemma~\ref{ff:jet}. Here $L_d=\R^d$.
These arguments are local, so one can work on countably
many connected open pieces with the same generic ranks.
Normalized restrictions can be combined since the pointwise
dimension of a measure and that of an absolutely continuous
submeasure agree almost everywhere for the latter by
differentiation.

\section{Reading a flag through a smooth map}\label{ff:reading}
Use the positive return blocks as steps throughout
Sections~\ref{ff:reading}--\ref{ff:obsend}. The weights and the information of each intrinsic limit
observation scale by the mean return length
(Sections~\ref{ff:diminput} and~\ref{ff:aug}).
Indeed, in the chain rule up to the return, survival to a step
depends only on earlier letters. Undoing these letters gives
the original information at each surviving step. Apply the
configuration formulas to the returned law. The dimension
formulas do not change. Write $\xi_i$ for the reference
after the first $i$ steps from the independent stationary
$\xi_0$. Work on the stationary ergodic two-sided extension.
In the flag case, at time $i$ use
\[
   a_\alpha(i)=\log|(\Lambda_i)_{bb}/(\Lambda_i)_{aa}|,
                       \qquad \alpha=(a,b),
\]
where $\Lambda_i$ is the diagonal of the triangular matrix
for the prefix as in \eqref{ff:Lact}. Thus
$a_\alpha(i)/i\to w_\alpha$ almost surely, by the
multiplicative ergodic theorem, or by \eqref{ff:R} with the
power bound on its exceptional angles. We order the roots
by increasing $a_\alpha(i)$.

\subsection{An order that changes with time}
\begin{lem}\label{ff:sparse}
Almost surely, for every fixed $B$, the times $i$ when
two distinct $a_\alpha(i)$ differ by at most $B$ have
density zero. The order, with any tie rule, changes at
a set of times of density zero as well.
\end{lem}
\begin{proof}
For a difference $b_i$ of two such sums we have
$\pr(|b_i|\le 2B)\to0$. For different weights this is
the law of large numbers. For equal weights it follows
from the nondegenerate central limit theorem in the proof
of Lemma~\ref{ff:tight}, since the difference is a nonzero
character with zero drift. We explain the passage to a
pathwise assertion without assuming a rate in that theorem.

In any block $i,\ldots,i+m-1$, the squared fraction of
terms with $|b_j|\le B$ is bounded by the fraction of
ordered pairs in the block with $|b_j-b_k|\le 2B$.
The latter statistic is stationary since the log diagonal
increments are stationary. Average over all starts $i$,
using Cauchy--Schwarz and the ergodic theorem. The upper
density squared is bounded almost surely by
\[
          \frac1m+\frac2{m^2}\sum_{u=1}^{m-1}
                             (m-u)\pr(|b_u|\le2B).
\]
Let $m\to\infty$. For changes of order, outside these
small differences one of the increments of a difference
must exceed $B$ in modulus. The upper density of the
latter events tends to zero as $B\to\infty$ by ergodicity.
\end{proof}

Consider any strict order that refines the order by weight
and is induced by differences of a strictly decreasing
list of numbers, as occurs at all large times with no tie.
Choose a pivot each time the generic rank of the images
under $df$ of the vectors read so far increases. Denote
their set by $P_*$, allowing it to depend on this order.
Its list of weights is $v(f)$. We restrict to the open
set where all the finitely many prefix ranks are maximal.
By Lemma~\ref{ff:jet} this omits a null set in $U$.

\begin{lem}\label{ff:pivot}
The set $P_*$ and every initial segment of its pivots
are admissible.
\end{lem}
\begin{proof}
Use the lower unitriangular chart $x$ in a fixed opposite
frame. The fields $V_\alpha(x)=x E_{ab}$ are left
invariant. For a nonpivot $\alpha$ there is locally a field
\begin{equation}\label{ff:kill}
      K_\alpha=V_\alpha+
          \sum_{\beta\text{ earlier pivot}} c_{\alpha\beta}(x)V_\beta
                                \quad\text{in }\ker df
\end{equation}
with smooth coefficients, by independence and the constant
prefix ranks. Suppose the positions $(a,b),(b,c)$ are
nonpivots. The bracket of their two fields also kills $f$.
Its leading term is $V_{ac}$ with coefficient one. Indeed
every term differentiating a coefficient uses an earlier
position, and every other nonzero commutator is strictly
earlier than $(a,c)$ by additivity of the numbers defining
the order. Thus $(a,c)$ cannot be a pivot. For any initial
segment, if $(a,c)$ belongs to it, both possible summands
are earlier, so one must also belong to it.
\end{proof}

\subsection{Elimination after pullback}
Here and below a bound on chart coordinates includes a
bound on their inverses, automatic for bounded unitriangular
matrices. Use compact subsets of the open set of maximal
ranks and bounded output charts. On such data all
coefficients in \eqref{ff:kill} have uniform bounds with
their first derivatives on a neighbourhood. This follows
by compactness of the orthogonal frames and inversion
of the independent image columns. These bounds hold over
all the finitely many orders.

Let $x'$ be the actual tail matrix at time $i$ in the
$\xi_i$ frame and $x$ its output in the $\xi_0$ frame.
For another input $x'u$ the output is exactly
\begin{equation}\label{ff:actionu}
                      x\Lambda_i u\Lambda_i^{-1}.
\end{equation}
Write $d_\alpha=(\Lambda_i)_{aa}/(\Lambda_i)_{bb}$, so
$|d_\alpha|=2^{-a_\alpha(i)}$.
The following assertion is uniform for $x'$ and $u$ in
fixed bounded sets and the compact output data above.
Take times when the order is as above and write
\[
  m_i=\min\left(\min_\alpha a_\alpha(i),
             \min_{\alpha\ne\beta}|a_\alpha(i)-a_\beta(i)|\right),
\]
with an empty minimum infinite.

\begin{lem}\label{ff:eliminate}
For $m_i$ sufficiently large there exists a bounded
unitriangular $u_*$ with entries below the diagonal only
at pivots, such that
\begin{align}
    f(x\Lambda_i u\Lambda_i^{-1})&=f(x\Lambda_i u_*\Lambda_i^{-1}),
                                                     \label{ff:unchanged}\\
        \|u_*-\pi_{P_*}(u)\|&=o(1)\qquad (m_i\to\infty).
                                                     \label{ff:nearcoset}
\end{align}
Here $\pi_{P_*}$ is the representative of \eqref{ff:factor}
and $f$ is evaluated in the output flag chart.
\end{lem}
\begin{proof}
For a nonpivot $\alpha$, flow at the output along
$d_\alpha K_\alpha$. In the variable $u$ this is the
field
\[
  uE_\alpha+
    \sum_{\beta\text{ earlier pivot}}
            (d_\alpha/d_\beta)
              c_{\alpha\beta}(x\Lambda_i u\Lambda_i^{-1})\,uE_\beta .
\]
On every fixed bounded set this converges uniformly in
$C^1$ to $uE_\alpha$, since each ratio is at most
$2^{-m_i}$ in modulus. The entire corresponding output
set lies in the chart neighbourhood for large $m_i$.
Use one flow for each nonpivot, in fixed order.
For bounded time parameters the limiting composition is
\[
                u\prod_{\alpha\notin P_*}(I+t_\alpha E_\alpha),
\]
and the actual composition is uniformly close with its
first derivatives in the parameters. Indeed all limiting
trajectories lie in a fixed bounded region. On a larger
one the integral equations and their variational equations
give this convergence by the usual Gronwall estimate,
also keeping the perturbed trajectories inside.

For the limiting composition the nonpivot entries below
the diagonal are $t_\alpha$ plus polynomials in $u$ and
parameters of smaller index difference $a-b$. They can
be set to zero uniquely, at bounded parameters and with
uniformly invertible Jacobian. The resulting matrix is
$\pi_{P_*}(u)$ by Lemma~\ref{ff:pivot} and \eqref{ff:factor}.
For the actual composition the same entries can still be
set \emph{exactly} to zero with parameters differing by
$o(1)$. For example multiply their vector by the inverse
limiting Jacobian at the zero and subtract from the
parameter vector. On a fixed small ball about the old
zero this is a contraction into the ball for large $m_i$,
uniformly by compactness. All the actual flows preserve
$f$. This proves both assertions.
\end{proof}

\subsection{Two consequences of elimination}
Suppose that a second bounded input $x'u$ has output
observation within $C 2^{-h}$ of the true one. Since the
derivative on the pivot directions is injective at $x$,
\eqref{ff:unchanged} gives
\begin{equation}\label{ff:pivotread}
          |(u_*)_\alpha|\le C'2^{a_\alpha(i)-h},
                                     \qquad \alpha\in P_* .
\end{equation}
Indeed the coordinates of the argument relative to $x$
are exactly $d_\alpha(u_*)_\alpha$ at the pivots and zero
elsewhere. On this coordinate subspace the observation
has a uniform lower Lipschitz bound from the origin by
Taylor's theorem. Put
\begin{equation}\label{ff:Etime}
                  E_i=\{\alpha\in P_*: i w_\alpha<(1-\epsilon)h\}.
\end{equation}
By Lemma~\ref{ff:pivot} this is admissible. On the almost
sure set of diagonal rates, for fixed $\epsilon>0$ and
$\epsilon h\le i\le C_0 h$, the right side of
\eqref{ff:pivotread} tends uniformly to zero for $\alpha\in E_i$.
It follows that
\begin{equation}\label{ff:readcoset}
               \pi_{E_i}(x'u)-\pi_{E_i}(x')=o(1)
\end{equation}
as $h,m_i\to\infty$, uniformly on the indicated bounded
sets. In fact $u_*$ approaches $H_{E_i}$ by \eqref{ff:pivotread},
and $u_*$ is close to $u$ modulo $H_{P_*}\subseteq H_{E_i}$
by \eqref{ff:nearcoset}. The section maps are polynomial.
This is a statement about the \emph{tail} configuration
even though the original observation was nonlinear.

For the other direction fix the prefix and initial
reference, and consider all bounded inputs with output
in the given compact data. Anchor at any one such input.
The other inputs have the form $x'u$ with $u$ uniformly
bounded. Even without an observation constraint,
\eqref{ff:unchanged} puts every possible value in the image
of a box of widths $C2^{-a_\alpha(i)}$ along just the
pivot positions at $x$. Since the map is uniformly
Lipschitz here, the number of observation cells of depth
$h$ meeting this set is at most
\begin{equation}\label{ff:readcover}
                   C\prod_{\alpha\in P_*}
                              \max(1,2^{h-a_\alpha(i)}).
\end{equation}
This uses only a sufficiently large \emph{fixed} lower
bound on $m_i$.

\subsection{The corresponding reading for affine points}
For $f$ on affine points with maximum rank $r\ge1$ use
$v=(c_1,\ldots,c_r)$ and let
\[
             k_i=\#\{1\le a\le r:i c_a<(1-\epsilon)h\}.
\]
Consider the same range of times $\epsilon h\le i\le C_0h$.
Truncate the tail point and the tail flag matrix $x'$ at
a fixed large bound. Keep compact data at the output on
which $x$ is bounded and $df_X$ is injective on $L_r$.
This is possible up to arbitrarily small losses by
Lemma~\ref{ff:jet}. Compare the true input point with any
other bounded input point giving observations within
$C2^{-h}$. In the tail row frame write their difference
as $x' u$, with $u$ bounded. By \eqref{ff:Lact} the output
difference in the initial row frame is $x\Lambda_i u$,
where the actual diagonal entries have modulus
$2^{-ic_a+o(i)}$.

For $k=k_i>0$ split off the first $k$ columns of $x$.
The part of the difference in their span, namely $L_k$,
has norm at most
\[
                  C'\big(2^{-h}+2^{-i c_{k+1}+o(i)}\big)
\]
with the second term absent for $k=d$. Indeed $f$ has
a uniform lower Lipschitz bound from $X$ on small
displacements in $L_r$, and the remaining displacement
has size at most the second term up to a constant.
Since $ic_k<(1-\epsilon)h$ and $c_{k+1}>c_k$ when present,
the first $k$ components of $u$ tend uniformly to zero.
By lower triangularity so do the first $k$ coordinates of
$x'u$. This is exactly \eqref{ff:readcoset} with $E_i$
replaced by the first $k_i$ rows of column zero. Only
the point will be needed to make the prediction. The
true flag was used to verify it.

\section{Predicting until the last visible direction}\label{ff:predictall}
For both problems let $Y$ denote the original variable
$F$ or $X$, with law $\mu$. Use $v=v(f)$ for flags and
$v=(c_1,\ldots,c_r)$ for points. The empty list corresponds
to a locally constant map, so suppose it is nonempty.
Write $g_i$ for the independent return steps of law
$\lambda$ and $s_Y=I(g_1;Y)$ in this time scale.
Use $E_i$ from \eqref{ff:Etime} or the affine version above.
For each possible fixed $E$ let $B_E$ be the corresponding
configuration record or the indicated point projection,
in the current row frame. Its one-step information is
\begin{equation}\label{ff:readinfo}
 I(g_1;B_E\mid\xi_0)=s_E=\min(s_Y,p(E)),\qquad
         p(E_i)=\sum_{j:i v_j<(1-\epsilon)h} v_j
\end{equation}
by Theorems~\ref{ff:every} and~\ref{ff:affine}, using the
appropriate weights in each case. The second identity
is independent of the order within ties.

\subsection{Likelihoods for the possible records}
For a fixed $E$ take a bounded measurable function
$\phi_E(\xi,b,g)$ uniformly Lipschitz in the Euclidean
record $b$ and set
\[
  L_E(\xi,b,g)=
   \frac{2^{\phi_E(\xi,b,g)}}
                 {\int 2^{\phi_E(\xi,b,g')}\,d\lambda(g')}.
\]
The logarithm is bounded and uniformly Lipschitz in $b$.
We can arrange that
\begin{equation}\label{ff:likeobs}
                \E\log L_E(\xi_0,B_E,g_1)\ge s_E-\eta
\end{equation}
for any prescribed $\eta>0$, with $L_\varnothing=1$.
Indeed write $P$ for the joint law and $Q$ for the law
using a fresh step independent of the pair $(\xi_0,B_E)$.
Relative entropy is the supremum of
$\int\phi\,dP-\log\int2^\phi\,dQ$ over bounded functions,
by finite partitions or truncated log densities. We can
approximate those functions, preserving the bound, in
$L^1(P+Q)$ by Lipschitz functions using a separable complete
product metric and regularity. Jensen's inequality for the
normalizing denominator gives \eqref{ff:likeobs}.

Let $Q_h$ be the depth-$h$ cell of $f(Y)$, using a separate
symbol outside $U$. For each possible cell $C$, at time
$i$ use only the prefix $g^i$ and the initial reference
$\xi_0$. The index $E_i$ is already known. For flags skip this prediction if any
$a_\alpha(i)$ is nonpositive, there is a tie or the order
fails to refine the weights. To guess the tail record, try bounded inputs
from a countable dense set, mapping by the prefix. Choose
the first whose output belongs to $U$ with observation
within $C' 2^{-h}$ of the centre of $C$, for a constant
larger than twice a unit cell diameter. Use open truncation
bounds. In the flag case take rational triangular matrices
in the $\xi_i$ frame and for the point take rational
coordinates in that frame. Use the record of this input
as $\widehat B_i(C)$, setting a default if necessary.
All choices are measurable. For $C=Q_h$ with $Y\in U$
and the true inputs within the bounds a choice exists by
continuity.

Fix $C_0>1/\min_j v_j$. Form the product
\[
       M_h(C)=\prod_{\epsilon h\le i\le C_0 h}
                     L_{E_i}(\xi_i,\widehat B_i(C),g_{i+1})
\]
with factor one at skipped times, and set $M_h(\partial)=1$
for the outside symbol. Given $\xi_0$ its
expectation is one for each deterministic $C$, by successive
conditioning. Thus with $p_C=\pr(Q_h=C)$ we have
\[
 \E[p_{Q_h}M_h(Q_h)]=\sum_C p_C\,
                \E[\ind_{\{Q_h=C\}}M_h(C)]\le1 .
\]
By Markov's inequality and Borel--Cantelli almost surely
\begin{equation}\label{ff:guessobs}
                         -\log p_{Q_h}\ge\log M_h(Q_h)-o(h).
\end{equation}

\subsection{Summing the gains}
For each $E$ let $b_E(i)$ be the log of the same factor
with the true time-$i$ record for $E$ and the actual
next letter. This is a bounded stationary ergodic sequence
of mean $\overline b_E\ge s_E-\eta$. We justify the
two replacements in
\[
 \log M_h(Q_h)\ \simeq\ \sum_i b_{E_i}(i)\
                        \simeq\ \sum_i\overline b_{E_i}
\]
at linear scale, with sums over the time range of the
product and zero for a skipped term.

For the first, work at an output in $U$ with the maximal
ranks and a finite chart. Use a countable exhaustion by
compact output data. For fixed tail truncations, the
proportion of excluded inputs along the path is bounded,
in the limit relative to $h$, by $C_0$ times their
probability by ergodicity. At the remaining times apply
\eqref{ff:readcoset} or its affine version. For flags one
may impose any sufficiently large fixed lower bound on
$m_i$ at density-zero cost by Lemma~\ref{ff:sparse}. Thus
the average log error on retained times tends to zero,
by first making this lower bound large. The boundedness
of the logs makes the remaining error arbitrarily small
after division by $h$ by taking sufficiently large tail
truncations. More precisely, take the lower limit as
$h\to\infty$ in \eqref{ff:guessobs} for each fixed truncation,
then increase the bounds through a countable sequence.

For the second, it is important that $E_i$ can depend on
the realized prefix. At each $h$ it is constant except
for changes of order, a density-zero set, and a bounded
number of crossings of the deterministic thresholds.
The same holds if a skipped prediction is recorded as
the empty configuration. Take all sliding windows of
a fixed length $m$. Those containing a change are
$o(h)$ in number. On the others bound the error of
each window average by
\[
               \sum_E\left|m^{-1}\sum_{j=0}^{m-1}b_E(i+j)
                                      -\overline b_E\right|.
\]
Averaging over starts, with $O(m)$ end loss in the
original sum, and applying ergodicity bounds the upper
error per unit $h$ by $C_0$ times the expectation of
this display. That tends to zero as $m\to\infty$ by
bounded convergence. In particular no independence of the
selected order from the reference is needed.

Apply \eqref{ff:readinfo}, \eqref{ff:likeobs} and \eqref{ff:guessobs}.
Let $\eta$ and $\epsilon$ decrease to zero through
countable values. The Riemann sums give almost surely on
$Y\in U$
\begin{equation}\label{ff:rankint}
  \liminf_{h\to\infty}\frac{-\log p_{Q_h}}h
      \ge \int_0^\infty \min\left(s_Y,\sum_{j:t v_j<1}v_j\right)dt
      =\mathcal L_v(s_Y).
\end{equation}
For the last equality, split the minimum into its
successive increments when the surviving costs are added
in increasing order. The $j$th increment is
$\min(v_j,(s_Y-\sum_{l<j}v_l)_+)$ until $1/v_j$ and
zero afterwards. This also explains why the prediction
times continue past the first loss of a direction.
The grid lower bound is a lower bound on pointwise
dimension by the neighbour comparison of
Section~\ref{ff:compare}, now using Borel--Cantelli. The
right side is unchanged by returning to original time
and substituting $h_{\rm t}$ via Theorem~\ref{ff:exact},
since all the selected costs fit under the original cap.
In the affine case it equals $\min(r,D)$.

\section{The matching upper bound for observations}\label{ff:obsend}
For points, local Lipschitz continuity gives an upper
bound $D$ at almost every observation by comparison with
balls at the original point, a positive distance inside
the domain. The rank bound $r$ holds locally by the
constant rank theorem on the maximal rank locus. Indeed
on each compact chart there the image can be covered by
$O(2^{rh})$ cells of depth $h$, so the probability of
hitting one of mass below $2^{-(r+\epsilon)h}$ is
summable. This proves Theorem~\ref{ff:analyticpoint}.
For flags the same rank argument suffices when
$s_Y\ge\sum_j v_j$.

In the remaining flag case choose $t$ in the cost list
with
\[
       \sum_{v_j<t}v_j\le s_Y\le\sum_{v_j\le t}v_j .
\]
At depth $h_i=\lf{ti}$ apply \eqref{ff:readcover}. Given
$\xi_0,g^i$, impose fixed compact output data, fixed bounds
on $x'$ and a large fixed lower bound on $m_i$ with
an order refining the weights. The number of cells meeting
these restrictions is at most
\[
                N_i=C\prod_{\alpha\in P_*}
                                 \max(1,2^{h_i-a_\alpha(i)}).
\]
Let $p_i(C)$ denote the conditional probability of cell
$C$ given just $\xi_0,g^i$, without these restrictions.
The probability of satisfying them and hitting a cell
with $p_i(C)<2^{-\epsilon i}/N_i$ is at most $2^{-\epsilon i}$.
Thus at these times almost surely
\[
           -\log p_i(Q_{h_i})
                         \le i\sum_j(t-v_j)_+ +o(i)
\]
by Borel--Cantelli and the diagonal rates, first with an
additional $\epsilon i$ and then letting $\epsilon$ decrease
to zero through a countable sequence. This holds
regardless of the order in the ties.

For clarity, to transfer this bound to the original grid
let $\nu_i$ be the law of $F$ given $\xi_0,g^i$ and let
$\rho_i=d\nu_i/d\nu$. The information is finite, and
$\log\rho_i(F)=i s_Y+o(i)$ almost surely by the chain
rule for densities along the walk and the ergodic theorem,
as in Section~\ref{ff:compare}. More explicitly, one multiplies
the one-step densities at the shifted flags, transporting
both measures by the known prefix. The negative part of
each sampled log density is integrable by the elementary
bound on $u\log(1/u)$ for $0<u\le1$. With $p(C)$ the
unconditional probability of the cell at this depth,
\[
       \int \frac{p_i(Q_{h_i})}{p(Q_{h_i})\rho_i(F)}
                              \,d\nu_i(F)\le\sum_C p_i(C)=1 .
\]
Here $\xi_0$ is independent of the future, and we cancel
the density only on its positive set. It follows that
\[
          -\log p(Q_{h_i})\le
                    i\left(s_Y+\sum_j(t-v_j)_+\right)+o(i)
\]
almost surely on the indicated times.

For almost every sample in the domain, take sufficiently
large fixed compact output data from a countable exhaustion.
For fixed large bounds on the shifted input there is a
positive limiting frequency of visits by ergodicity.
Discarding the bad orders and small separations leaves
that frequency unchanged by Lemma~\ref{ff:sparse}. The
successive retained times have ratio tending to one,
since their counting function is asymptotic to a positive
multiple of the time. Thus the bound extends by monotonicity
to all large depths. Dividing by $h_i$ gives
$\mathcal L_v(s_Y)$, proving Theorem~\ref{ff:analyticflag}.

\begin{rem}
Analyticity was used for generic ranks. The flag proof
works locally for $C^2$ maps where the ranks for all
refined prefixes are locally constant. For affine points
a $C^1$ map of locally constant rank $r$ suffices on the
set where $df_X$ is injective on $L_r$ almost surely.
The almost sure rank conditions are substantive since
a smooth map could be constant on a large part of the
support.
\end{rem}

\section{Simultaneous and conditional observations}\label{ff:simultaneous}
We give a joint extension for the affine walk. One can
measure just part of the position and use that reading as
a parameter in an observation of the linear flag. In
particular the two readings may be separate projections.
In general their dimensions do not add.

Use $X,F,s,b,j$ from Section~\ref{ff:joint}. We use the
mixed information identity \eqref{ff:mixed} with the actual
$j=I(f_1;X,F)$. In particular this section
does not depend on the proof of \eqref{ff:jointinfo}.
Work on a
connected open set $U$ of pairs $(x,z)\in\R^d\times\cF$
of positive joint mass. Use analytic maps
\[
             (x,z)\longmapsto (f(x),g(f(x),z))
\]
to Euclidean spaces, with $f$ defined on the point
projection and $g$ on an open neighbourhood of the
indicated arguments. Let $r$ be the maximum rank of $df$.
Use the two lists
\begin{equation}\label{ff:mixedlists}
       c_1,\ldots,c_r \qquad\text{and}\qquad v_1,\ldots,v_p ,
\end{equation}
where the second consists of the jumps, with multiplicity,
as in \eqref{ff:rank}, for the flag differential of $g$
with its first argument fixed. Thus use the maximum over
$(x,z)\in U$ of the rank of
$d_z g(f(x),z)$ on $\mathcal V_{\le u}(z)$, separately at each $u$.
Both lists can be empty.

\begin{thm}\label{ff:jointread}
The law of $(f(X),g(f(X),F))$, restricted at the source
to $U$, is exact dimensional with dimension
\begin{equation}\label{ff:twolp}
 \max\left\{\sum_i x_i+\sum_l y_l:
 \begin{array}{l}
 0\le x_i,y_l\le 1,\\
 \sum_i c_i x_i+\sum_l v_l y_l\le j,\quad
 \sum_l v_l y_l\le b
 \end{array}\right\}.
\end{equation}
In particular for full readings of both variables this
agrees with Theorem~\ref{ff:jointthm}.
\end{thm}

There is also a conditional version. The restrictions
below are normalized on fibres where they have positive mass.
\begin{thm}\label{ff:givenread}
For almost every $X$ the observation $g(f(X),F)$ under
the conditional law given $X$, restricted as above, is
exact dimensional with dimension $\mathcal L_v(j-s)$.
For almost every $F$ the observation $f(X)$ given $F$
has the corresponding conclusion with dimension
\[
                         \min(r,\mathcal L_{\rm aff}(j-b)).
\]
In this second assertion the reading may more generally
be an analytic function of $(X,F)$ of maximum point
rank $r$ if its point differential is injective on
$L_r$ almost surely on $U$.
\end{thm}

The last qualification matters for readings such as the
location modulo a subspace of the flag. In the joint
statement the parameter of $g$ must be an observed
quantity. It is not permissible in this proof to let
it use arbitrary hidden coordinates of $X$.

\subsection{Two forms of the dimension}
Put
\[
       C(t)=\sum_{i:t c_i<1}c_i,\qquad
       V(t)=\sum_{l:t v_l<1}v_l .
\]
Denote \eqref{ff:twolp} by $D_*$. Then
\begin{align}
 D_*&=\int_0^\infty\min\{j,C(t)+\min(b,V(t))\}\,dt \label{ff:greedyint}\\
    &=\inf_{0<A<B}\left(
       Aj+(B-A)b+\sum_i(1-Ac_i)_+
                   +\sum_l(1-Bv_l)_+\right).\label{ff:greedydual}
\end{align}
Indeed the integrand bounds the total spend in the two
active prefixes for any feasible choice. The integral of
that spend is its objective value. Paying greedily in
order of increasing weight subject to both budgets
attains the bound for every pair of active prefixes,
including when there are ties. For \eqref{ff:greedydual}, any $0\le A\le B$ gives an
upper bound by charging $A$ on total spend and an extra
$B-A$ on flag spend. Each coordinate then costs at most
its displayed positive part in excess of the charge.

Here is a direct check of equality. For an ordered list
whose costs are at least $v>0$, optimal prices may be
chosen with $B\le1/v$. Induct from the empty list with
prices zero. Let $u$ be the first cost. If its payment
exhausts the total budget, take $A=B=1/u$. Otherwise
start with prices from the remaining problem, using the
remaining budgets, so $B\le1/u$. A fully paid coordinate
then contributes exactly one, including its charge.
If the payment was partial it exhausted the flag budget.
Raise $B$ to $1/u$. This cannot increase the bill for
the remainder, since the remaining flag budget is zero,
and the first coordinate contributes exactly the fraction
paid. This proves the identity. By continuity one may
restrict to rational prices with $0<A<B$.

As before pass to positive returns for the proof, scaling
all budgets and weights together. All the required generic
ranks, including those for refined orders in the ties,
are attained almost surely by Lemma~\ref{ff:jet}. This applies
to the flag derivatives with the indicated parameter
because the minors are analytic on the original domain
of pairs. Also $df_X$ is injective on $L_r$ almost surely.
Indeed the projection of $U$ to the point variable is
open, and for each point of rank $r$ the subspaces
on which the differential is injective are dense among
the $r$-planes. Use compact subsets of this open locus
of maximal ranks, with small compact chart neighbourhoods.
All bounds in Lemma~\ref{ff:eliminate} are uniform on these
sets with the parameter $f(x)$ held fixed. In particular
the same pivot columns stay independent at nearby flags
for each such parameter, and the prefix ranks cannot
increase there. We can further restrict to small charts
so that the relevant evaluations of $g$ stay in its domain.

\subsection{Prediction and the conditional laws}
For the joint lower bound use the prediction of
Section~\ref{ff:predictall} for the combined output grid.
At time $i$ use the flag pivots up to the threshold in
\eqref{ff:Etime} and the column prefix of length $k_i$ in
the affine reading. The required record consists of the
two corresponding tail observations. In the search
use pairs of bounded inputs. When a candidate and the
true pair have readings in the prescribed enlarged cell,
their values of $f$ differ by $O(2^{-h})$. Thus the two
flag readings still differ by $O(2^{-h})$ on freezing the
parameter at the true value. All candidate output pairs
are in a small neighbourhood of the true pair at the
retained times, by the diagonal contraction in both
charts. Apply \eqref{ff:readcoset} and its point version
to recover the joint record with error tending to zero,
with the same truncations as before.

For the one-step likelihood in \eqref{ff:likeobs} the
information is now, by \eqref{ff:mixed},
\[
                  \min\{j,C(t_i)+\min(b,V(t_i))\},
                       \qquad t_i=i/((1-\epsilon)h).
\]
The skipped times and changes of this record obey the
same density-zero estimates. Use the likelihood product
and its summation exactly as in Section~\ref{ff:predictall}.
Equation~\eqref{ff:greedyint} gives the lower bound $D_*$.
Predictors may use a separate symbol off $U$, so this
proves the bound for the restricted law without changing
the stationary input.

We give the details for conditioning on a full variable
as these observations also occur within the joint proof.
Let $B$ be that variable, the point or the flag, and $Y$
the other variable. Given $B$ and the prefix, the current
base $B_i$ is known by undoing the prefix. Given also
the initial reference, the law of the next letter is the
one-step kernel conditioned on $B_i$. Indeed at a fixed
prefix the action on the base is invertible and the
continuation was independent before observing $B$.
Use the current base as an extra known variable alongside
the reference in \eqref{ff:likeobs}. In the denominator
integrate against this kernel. The proof by relative
entropy still applies, with $Q$ formed using a fresh
conditionally independent letter given the base.
The log likelihood is bounded and uniformly Lipschitz
in the guessed record, regardless of any lack of
continuity of the kernel in the known base. For each
fixed label its product has conditional expectation
one given $B$ and the initial reference. Use the label
probabilities \emph{given $B$} in \eqref{ff:guessobs}.

If $B=X$, the information from a flag configuration $D$
given the base and reference is $\min(j-s,p(D))$ by
Section~\ref{ff:joint}. If $B=F$, that from a point prefix
of length $k$ is $\min(j-b,S_k)$ by \eqref{ff:mixed}.
Use the same searches in the unknown variable only.
The approximations, ergodic averages and compact
exhaustions hold on the original stationary space,
hence on almost every conditional sample by disintegration.
This proves the lower bounds of Theorem~\ref{ff:givenread}.

For the upper bounds, the identity map on the point
variable given $F$ already has dimension
$\mathcal L_{\rm aff}(j-b)$. Use the Lipschitz and rank
bounds of Section~\ref{ff:obsend}. For the flag variable
given $X$, use the same covering proof as there at
budget $j-s$. Specifically, compare the flag laws
given the point and prefix to those given just the
point. The sampled log density is the difference of
the joint and point sampled log densities given the
prefix, by disintegration. Thus it equals
$i(j-s)+o(i)$ almost surely by the two ergodic theorems.
Each one-step log density is integrable by finite
information as in Section~\ref{ff:obsend}. Apply the cell
estimate and the density cancellation there with the
extra base. The fixed parameter is $f(X)$, and the
events selecting large gaps and bounded input charts
still have the asserted frequencies on the original
stationary process. This supplies the upper bound
also for zero budget. In all cases use the original
conditional measure before restricting to $U$, and
the outside symbol for grid probabilities, so restriction
and normalization on a positive fibre change no dimension.
This proves Theorem~\ref{ff:givenread}.

\subsection{An upper bound using two prefix lengths}
It remains to prove the joint upper bound.
Fix $0<A<B$ in \eqref{ff:greedydual} and a small $\eta>0$.
For scale $h$ choose integers
\begin{equation}\label{ff:twochoices}
     Ah\le n\le(A+\eta)h,\qquad
     (B-A)h\le t\le(B-A+\eta)h .
\end{equation}
The first $n$ letters will cover point readings. For the
flag we will use $n+t$ letters. It would cost too much
to require that the extra $t$ letters also generate
the true tail point. We specify precisely what is needed.

Fix compact output data as above, working in small charts.
Include a fixed bound in the chart of the initial inverse
reference, to be exhausted together with the compact data.
Below, shifted flag charts always refer to the shifted
inverse frames. Denote the one-step log densities for
the joint and flag laws by their stationary versions
along a coding path. For the first $l$ letters their
sums are the sampled log densities of the output pair
and flag, respectively, given these letters. Equivalently,
at almost every fixed output they are log densities of
the posterior law of the $l$ letters with respect to
the original product law. This follows from the same
Radon--Nikodym derivative on the product of the letter
and output spaces. Choose versions simultaneously at
all finite times. We work only on the full sets on
which these identities apply.

We record a uniformity in Lemma~\ref{ff:sparse}. For a
difference $b_t$ of log stretches at equal weights,
almost surely for every fixed $R$,
\begin{equation}\label{ff:shiftedgap}
     \sup_{u\in\R}\#\{1\le t\le m:|b_t-u|\le R\}=o(m).
\end{equation}
Indeed the same inequality on pairs within each window
holds for every shift $u$ with a common right hand side.
The supremum over shifts therefore obeys the same bound
on its upper density.

\paragraph{A set of base flags for continuing.}
In a fresh stationary flag experiment with independent
initial reference, write $F'$ for the initial forward
flag and $\xi'$ for the reference. Fix $R$ large enough
for the flag covering \eqref{ff:readcover} with a fixed
large bound on the terminal input chart. The chart
bound is chosen first so that it holds with probability
greater than $9/10$. On almost every path, for all large
$h$ at least half the times $t$ in the second interval
of \eqref{ff:twochoices} satisfy:
\begin{enumerate}[label=(\roman*)]
\item the input flag at time $t$ obeys the chart bound,
\item every $a_\alpha(t)$ differs from $tw_\alpha$ by at
most $\eta t$, and the log density of the $t$-letter
posterior given $F'$ is at most $(b+\eta)t$,
\item for each equal-weight pair, the stretch difference
avoids an interval of radius $R$ with arbitrary prescribed
centre for that pair.
\end{enumerate}
In this assertion the fraction bound holds simultaneously
for all choices of the centres. The sets of times themselves
may depend on the centres. Use ergodicity for (i), the
almost sure rate limits for (ii) and \eqref{ff:shiftedgap}
on the finitely many pairs for (iii). The simultaneous
bound can be imposed measurably, for instance by bounding
the largest counts for each pair separately with the
interval centred to start at one of the observed values.

Consequently there are a deterministic $h_0$ and a
measurable set $\mathcal G$ of $(\xi',F')$ of probability
greater than $9/10$ such that, on each such base, with
conditional probability at least $1/2$ the assertion
holds for every $h\ge h_0$. Indeed the events with a
fixed starting time increase to a full measure event,
and we may take conditional probabilities. Intersect $\mathcal G$
with the full set on which all finite posterior identities
hold simultaneously. All tests for
a particular $t$ need only the given flags and $t$ letters:
the terminal flag is obtained by undoing the product.
The conditional path law here is given just $F'$ since
the initial reference is independent.

\paragraph{Checking a fixed pair.}
Choose once and for all a typical initial reference.
For almost every actual path, for all large $h$ at least
half the $n$ in the first interval of \eqref{ff:twochoices}
satisfy the following conditions:
\begin{enumerate}[label=(\roman*)]
\item $X_n$ is bounded by a fixed constant and
$(\xi_n,F_n)\in\mathcal G$,
\item all stretches $a_\alpha(n)$ are within $\eta n$ of
their predictions, and all log singular values for the
point are within $\eta n$ of $-n c_i$,
\item the joint posterior log density is at most $(j+\eta)n$.
\end{enumerate}
Use the two-sided stationary realization and Fubini.
The bound on $X_n$ is taken to hold with probability
greater than $9/10$. The positive proportion follows by
subtracting initial segment counts at the two ends of
the interval. The posterior given the initial pair is
unchanged by the independent reference. Hence for almost
every fixed initial pair, for all large $h$, choosing
$n$ uniformly and the prefix from this posterior gives
these conditions with probability at least $1/4$, by
bounded convergence on the conditional path space.

Pass now to independent letters, keeping this pair fixed.
For each $n$ test the displayed conditions by undoing the
prefix at the pair. By (iii), the probability of passing,
averaged over uniform $n$, is at least
\[
                     \tfrac14 2^{-(j+\eta)(A+\eta)h}.
\]
For each passing prefix use its $(\xi_n,F_n)$ in
$\mathcal G$. For each tied pair of weights choose the
centre in condition (iii) of the continuation test to be
the negative of the stretch difference at $n$. Since
the stretches add, the final differences at $n+t$ then
have magnitude greater than $R$. Choose $t$ uniformly
in its interval and take fresh independent letters.
By the preceding paragraph on $\mathcal G$ and the
flag posterior bound, the conditional probability of
passing the continuation test is at least
\[
                     \tfrac14 2^{-(b+\eta)(B-A+\eta)h}.
\]
No requirement on $X_n$ is used in this second test.
For sufficiently small $\eta$ the unequal weights stay
in order with final gaps greater than $R$, by the rate
tests on both pieces. Thus all conditions for
\eqref{ff:readcover} hold at the final time.

\paragraph{Counting the readings.}
We have used a single experimental law independent of
the target pair: uniform choices of lengths and the
original independent letters. Fix one outcome. All
passing points are in the image by the first product of
a fixed ball. Hence the number of depth-$h$ readings of
$f$ is bounded by
\begin{equation}\label{ff:pointcounts}
                     C\prod_{i\le r}\max(1,2^h\sigma_i),
\end{equation}
where the singular values are for the first piece.
If $r=0$ this follows from local constancy.
If $\sigma_r\le 2^{-h}$ use the usual ellipsoid cover
and Lipschitz continuity. Otherwise first cover at
radius $\sigma_r$. The image of each ball at this radius
meets $O((2^h\sigma_r)^r)$ cells by the constant rank
charts on the compact data. This gives \eqref{ff:pointcounts}.

Fix one such reading cell and anchor at a passing
pair in it. The parameter for $g$ can be frozen at
that pair with error $O(2^{-h})$. All flag inputs at
time $n+t$ are bounded in their common chart. Thus
\eqref{ff:readcover} at this anchor bounds the number of
second reading cells. In all, the log count of joint
readings is at most
\[
        h\left(\sum_i(1-Ac_i)_++\sum_l(1-Bv_l)_+
                     +O_{A,B}(\eta)\right)+O(1).
\]
For each joint cell having a representative on the
compact data with success probability at least the product
of the preceding two bounds, choose one such pair.
Sum its success probability over these finitely many
cells and apply this count at each outcome. It follows
that their log number is at most
\[
 h\left(Aj+(B-A)b+\sum_i(1-Ac_i)_++\sum_l(1-Bv_l)_+
                         +O_{A,B}(\eta)\right)+O(1).
\]
Almost every target on the compact data lies in such
cells for all large $h$. Cells with surprise exceeding
the bound by $\eta h$ are summably unlikely. This
proves the upper pointwise dimension bound by
Borel--Cantelli and comparison with balls containing
the cells. Exhaust the compact data and use a countable
choice of $\eta,A,B$ in \eqref{ff:greedydual}. This
completes the proof of Theorem~\ref{ff:jointread}.

\division{singular}{When affine products lose rank}{When affine products lose rank}
A singular step can erase information about the point
that a later step had supplied. Following the image plane until
it settles isolates this loss. We first identify what the
infinite walk remembers, then use returns to a single plane
to compute the dimension. Sections~\ref{sg:unbounded}
and~\ref{nh:quotient} study what remains of the information
when the dimension has fallen to zero. For the geometric statement and
examples see Section~\ref{sg:geometry}. Section~\ref{sg:ergodic}
separates finite-time loss from superexponential decay for
general ergodic inputs.

\section{The plane and the remaining information}\label{sg:tail}

Consider iid letters of finite Shannon entropy on a countable
alphabet, with all letter probabilities positive. Each letter
acts by an affine map of a finite-dimensional real affine space
$E$ into itself. In this section we need neither contraction
nor a moment assumption on the matrices. Write $W_n$ for the
word, $P_n$ for its exact affine product, first letter on the
left, and
\[
  h=\lim_n n^{-1}H(P_n),\qquad
  \mathcal T_P=\bigcap_n\sigma(P_n,P_{n+1},\ldots).
\]
The limit exists by subadditivity. All fields are completed.
A subscript on a point or a plane, as in $X_n$ or $L_n$,
will mean that we start afresh after $n$ letters.

Let $r$ be the least linear rank of a nonempty word.
The planes $P_n E$ decrease and stabilize almost surely at a
random affine $r$-plane $L$. Indeed, a fixed word of least rank
appears in finite time. In particular $L$ is countably valued,
belongs to $\mathcal T_P$ and has finite entropy. To see the
last assertion use disjoint blocks of the given word length.
The stopped word up to and including the first matching block
has entropy equal to its mean length times the letter entropy,
by summing the letter information $-\log p_i$ up to the stop.
We have $P_n L_n=L$, and $P_n$ is injective on $L_n$.

\subsection{The exact cost of undoing a step}

Suppose $X$ is a measurable point of $E$ coded by the letters
with $X=P_1 X_1$ almost surely. In particular $X\in L$.
One can make this discussion without taking limits of
contracting maps. As in Section~\ref{rec:increments} we use
conditional Shannon entropy on countable fibres.

\begin{thm}\label{sg:offset}
Put $\lambda=I(W_1;X)-H(X_1\mid W_1,X)$. For any integrable
stopping time $\sigma$ of the letters, including zero,
\begin{align}
 I(W_\sigma;X)&=\lambda\,\E\sigma+
                  H(X_\sigma\mid W_\sigma,X),\label{sg:lost}\\
 I(W_\sigma;\mathcal T_P)&=h\,\E\sigma+
                  H(L_\sigma\mid W_\sigma,\mathcal T_P).
                  \label{sg:tlost}
\end{align}
Both corrections lie between zero and $H(L)$.
At deterministic times $\lambda$ is the limiting information
gain of Theorem~\ref{rec:rankrate} with a constant record.
\end{thm}

Corollary~\ref{rec:stoploss} already gives the form of the two
identities once the relevant forward updates are established.
We give a direct calculation as well. It identifies what must
be retained to invert the tail observation and gives the bound
on both correction terms.

\begin{proof}
First consider a variable $Z$ with measurable forward updates
$Z=f_i(Z_1)$ on the first-letter cylinders. For a fixed word $w$
write $f_w$ for their composition and put
\[
       g(w)=H(Z\mid f_w Z),\qquad e(w)=I(W_1;f_w Z).
\]
Assume for the moment that $g$ is bounded. The chain rule,
using $Z=f_i Z_1$ and independence after $i$, gives
\[
 g(w)+e(w)-e(\varnothing)
    =H(Z\mid W_1,f_w Z)
    =\sum_i p_i\big(g(wi)-g(i)\big).
\]
Indeed the loss in recovering the inner value through a
composition is the sum of the losses at the two successive
inverse steps. Thus
\[
 e(w)=\beta+\sum_i p_i g(wi)-g(w),\qquad
 \beta=e(\varnothing)-\sum_i p_i g(i).
\]
Sum along the prefixes strictly before $\sigma$. By the
stopped chain rule of Proposition~\ref{rec:stopped} the sum
of the expected $e$ terms is $I(W_\sigma;Z)$. The other
terms telescope to $\beta\,\E\sigma+\E g(W_\sigma)$.
One may first stop at $\sigma\wedge n$ and use boundedness of
$g$ and integrability of $\sigma$. Independence after stopping
identifies the correction with $H(Z_\sigma\mid W_\sigma,Z)$.

For $Z=X$ one has $g(w)\le H(L)$ since the product of $w$
is injective on each possible $L$ by minimality of $r$.
This proves \eqref{sg:lost}. For the second application let
$Z$ generate $\mathcal T_P$. Such a standard Borel generator
exists modulo null sets by separability of the measure algebra.
On a fixed prefix $w$ the field it generates consists exactly
of the tail of
\[
                    bP'_1,bP'_2,\ldots ,
\]
where $b$ is the product of $w$ and primes mean a fresh walk.
In one direction take sections. In the other direction shift
the tail representations by the length of $w$ and take a
limsup of the resulting events. This defines a tail event
on the whole space with the prescribed section. In particular
we have forward updates and may choose them simultaneously
for all words.

On the fresh walk, $Z'$ can be recovered from this last tail
together with $L'$. Indeed eventually $P'_k E=L'$, so one may
apply the fixed inverse of $b$ on $L'$ to every late position.
More precisely, for each candidate plane use that inverse in
tail representations starting at $k$ and take a limsup as
$k\to\infty$. Off the corresponding image plane extend the
inverse arbitrarily. On the event that the candidate is right
the limsup recovers the requested event. Since $L'$ is itself
a function of $Z'$, the conditional loss equals that of
$L'$ and is bounded by $H(L)$.

It remains to identify $\beta$. For $k\ge n$,
\[
 I(W_n;P_k,P_{k+1},\ldots)=I(W_n;P_k)
      \ge H(P_k)-H(P_{k-n}).
\]
Given $W_n$ the later product is a function of the independent
remaining product. The left side tends to $I(W_n;\mathcal T_P)$
by reverse martingale convergence and finite word entropy.
The right side has Ces\`aro limit $nh$. Also
$I(W_n;\mathcal T_P)\le H(P_n)$. Divide by $n$ and use the
bounded correction to get $\beta=h$.
\end{proof}

\subsection{How large is the error on a sample?}

For either $Z=X$ or a generator of $\mathcal T_P$, put
$U_\sigma=-\log\mathcal L(Z_\sigma\mid W_\sigma,Z)\{Z_\sigma\}$,
as in Section~\ref{rec:along}. Let $p_L$ be the law of the
plane. Uniformly over all almost surely finite letter stops,
\begin{equation}\label{sg:unif}
       \Pr\{U_\sigma>2t\}
       \le e^{-t}+\Pr\{-\log p_L(L)>t\},\qquad t>0.
\end{equation}
Indeed, draw a candidate terminal plane with law $p_L$
and use the inverse just constructed on that plane. Define
the prediction arbitrarily in case of incompatibility. This
assigns mass at least $p_L(L_\sigma)$ to the true target.
Apply \eqref{rec:predictmass} conditionally on the stopped
word and the initial target, and use independence after
stopping. This argument does not require a finite mean stop.

The right side is integrable in $t$, so the errors are
uniformly integrable. On a finite alphabet it decreases
exponentially. If the smallest letter probability is $p_*$
and it took $N$ letters to reach minimum rank, then
$p_L(L)\ge p_*^N$, and $N$ has an exponential tail. Thus
for deterministic times in this case
\[
 \imath(W_n;Z)=\sum_{i=0}^{n-1}\phi\circ T^i+O(\log(n+1))
                    \qquad\text{almost surely}
\]
by \eqref{rec:pointloss} and Borel--Cantelli. Only the error
concerns a terminal inverse. The stationary sum can still
have fluctuations on much larger scales.

\subsection{A walk on one fixed plane}

Choose a particular word of rank $r$, of length $m$,
with product $B$ and probability $p$. Cut the tape into
disjoint blocks of length $m$ and mark exactly that word.
Let $U_i$ be the run of unmarked blocks before the $i$th
mark and after the preceding one, with the first run starting
at the origin. The $U_i$ are iid. A possible run $u$, also
used to denote its product, has probability $p$ times the
product of its block probabilities. The empty run is allowed.
Set
\[
 F=BE,\quad T_u=(Bu)|_F,\quad Q_j=T_{U_1}\cdots T_{U_j},
 \quad S_j=m\sum_{i=1}^j(1+|U_i|),\quad a=m/p .
\]
Here $|u|$ counts blocks. The maps $T_u$ are affine
automorphisms of $F$, since $BuB$ has rank $r$.
In particular $u$ is injective on $F$. Observe that
\begin{equation}\label{sg:bridge}
 L=U_1 F,\qquad B P_{S_j}= Q_j B,\qquad
 P_{S_j}=(B|_L)^{-1} Q_j B\quad(j\ge1).
\end{equation}
Use $\mathcal T_Q$ for the position tail of $Q_j$, on this
very same tape.

\begin{thm}\label{sg:boundary}
One has, modulo null sets,
\begin{align}
 \lim_j j^{-1} H(Q_j)&=a h,\label{sg:entropy}\\
 \bigcap_n \sigma(BP_k:k\ge n)&=\mathcal T_Q,\qquad
 \mathcal T_P=\sigma(L)\vee\mathcal T_Q.\label{sg:decompose}
\end{align}
For every coded point $X$ as above,
\begin{equation}\label{sg:lift}
 I(U_1;BX)=a\lambda,\qquad
 \lambda=h\quad\Longleftrightarrow\quad
 \mathcal T_P=\sigma(L,X).
\end{equation}
In particular when $\lambda=h$, the point alone generates
the position tail exactly when the plane is readable from it.
\end{thm}

For the entropy scaling of stopped group walks compare
\cite[Theorem~2.6]{Forghani}. For the boundary question for stopping rules
see \cite{BAF,Zstop}. Here the original positions can lose
rank, and the walk on $F$ is extracted from them by two
different operations, stopping and applying $B$. We prove
equality of tail fields, keeping track of physical time.

\begin{proof}
Write $\mathcal D=\bigcap_n\sigma(BP_k:k\ge n)$.
The second assertion of \eqref{sg:decompose} with $\mathcal D$
in place of $\mathcal T_Q$ follows from the same countable
inverse argument as in Theorem~\ref{sg:offset}.

Fix the first $j$ runs. On this cylinder $\mathcal D$ has
section exactly the fresh copy of $\mathcal D$, since after
$S_j$ letters the remaining positions have the form $Q_j BP'_k$
and $Q_j$ is invertible on $F$. Use the section argument above
in both directions. Hence
\[
 I(U_1,\ldots,U_j;\mathcal D)=j I(U_1;\mathcal D).
\]
The left side differs from $I(W_{S_j};\mathcal T_P)$ by at
most $H(L)$ since runs and stopped words determine one another.
By \eqref{sg:tlost}, $I(U_1;\mathcal D)=ah$.

For clarity, record the clock in the walk
$R_j=(Q_j,S_j)$ in the product of the affine group and
$\mathbb Z$. We have $\mathcal D\subseteq\mathcal T_R$.
Recovering all later physical positions from $S_j,Q_j$
would require the intervening letters, which need not be
readable from $R$. Use the decreasing fields
\[
       \mathcal F_j=\sigma(R_j,U_{j+1},U_{j+2},\ldots).
\]
Their intersection equals $\mathcal T_R$. Indeed conditional
expectation of any bounded function of finitely many initial
runs onto $\mathcal F_j$, for $j$ beyond that prefix, is just
its conditional expectation given $R_j$, as is its projection
onto $\sigma(R_k:k\ge j)$. Pass to the limit and use density.
Now $\mathcal F_j$ gives all $BP_k$ from $S_j$ onwards, so
using the tail representations from each possible $S_j$
proves the inclusion.

Here is a one-sided comparison that avoids cancellation in the
original semigroup. Let $n=\lfloor (a-\epsilon)j\rfloor$,
$0<\epsilon<a$, and put $D_k=\sum_{i=1}^k -\log p_{\omega_i}$, where
$p_{\omega_i}$ is the probability of the $i$th letter.
To specify $P_{S_j}$, give $P_n,S_j$ and the missing suffix
when $S_j\ge n$. When $S_j<n$ give the entire stopped word
in addition. Charging the extra letters at their original
product probabilities gives
\[
 H(Q_j)\le H(P_{S_j})\le H(P_n)+H(S_j)+
      \E D_{S_j}-\E[D_n\,{\bf1}_{S_j\ge n}].
\]
The first inequality follows from \eqref{sg:bridge} by
surjectivity of $B$. The last inequality uses the entropy
bound by cross entropy at each fixed supplied length.
Now $H(S_j)=O(\log(j+1))$ by comparison with a geometric
law of the same mean, $\E D_{S_j}=aj H(W_1)$, and
$D_n/n\to H(W_1)$ in $L^1$. Since $S_j/j\to a$ almost surely,
letting $\epsilon\downarrow0$ gives
$\limsup_j H(Q_j)/j\le ah$.

For both group walks, the first-run information of the position
tail equals the entropy rate. This follows as in
\eqref{rec:increment} by reverse martingale convergence,
since $H(U_1)=a H(W_1)<\infty$. The two rates agree since
recording $S_j$ has sublinear cost. We obtain
\[
 ah= I(U_1;\mathcal D)\le I(U_1;\mathcal T_R)
    =\lim_j H(Q_j)/j\le ah .
\]
Both $\mathcal D$ and $\mathcal T_Q$ are subfields of
$\mathcal T_R$. For each of these three fields the information
of the first $j$ runs is exactly $jah$ by the section property.
Thus the conditional expectations of each cylinder indicator
onto a smaller and the larger field agree. Since the indicators
span a dense subspace, the fields are equal. This proves \eqref{sg:entropy}
and \eqref{sg:decompose}.

Finally $BX=T_{U_1}BX_{S_1}$ and $BX$ and $X$ determine
one another given $L$. Thus the information of $BX$ from
the first $j$ runs is $jI(U_1;BX)$ and differs from
$I(W_{S_j};X)$ by at most $H(L)$. Apply \eqref{sg:lost}
to obtain the first identity in \eqref{sg:lift}.

For each bounded continuous $\phi$,
$\E(\phi(BX)\mid W_n)=\int\phi(BP_n x)\,d\mu(x)$, with
$\mu$ the law of $X$. Martingale convergence for a countable
separating family shows $BX\in\mathcal D$. The same argument
gives $X\in\mathcal T_P$. If $\lambda=h$, equality of the
information of every run prefix for $BX$ and $\mathcal D$
gives $\mathcal D=\sigma(BX)$. Adjoin $L$ and invert.
Conversely adjoining $L$ to $X$ can add at most $H(L)$ to
the information of a word. Compare \eqref{sg:lost}
and \eqref{sg:tlost} at deterministic lengths.
\end{proof}

\subsection{How much can the clock cost at a finite scale?}

Here is a direct quantitative proof of \eqref{sg:entropy}.
It works for maps of sets, including a countable alphabet.
Write $M_n=P_{mn}$ for the product after $n$ blocks and
$\pi_i$ for the probability of block $i$. More generally
let the marked block act by $c\circ b$ for maps $b:E\to F$,
$c:F\to E$ between nonempty sets. Assume
\[
              T_u=b\circ u\circ c:F\longrightarrow F
\]
is bijective for each unmarked word $u$, including the empty
word. For the affine setting take $b=B$ with codomain $F$ and
$c$ the inclusion. We do not assume cancellation on $E$.

\begin{prop}\label{sg:clock}
Let $(q_i)$ be any positive probability vector on the block
alphabet. Assign costs $d_i=1-\log q_i$ and suppose
$C=\sum_i\pi_i d_i<\infty$. Put $C_0=\sum_{i\text{ unmarked}}\pi_i d_i$.
For every $n,j\ge0$,
\[
 |H(M_n)-H(Q_j)|\ \le\
 3+C\left(|n-j/p|+\frac{\sqrt{j(1-p)}}p\right)+3C_0/p.
\]
One may take $q_i=\pi_i$. On $k$ blocks the uniform choice gives
$C=1+\log k$, $C_0=(1-p)C$. In particular for $j=\lfloor np\rfloor$
the error is $O(\sqrt{n+1})$.
\end{prop}

\begin{proof}
Count time in blocks and put $s=S_j/m$. Set $\ell$ equal to
the last mark at or before $\min(n,s)$, using $0$ if none.
Give the two strings $v,w$ from $\ell$ to $n,s$ respectively,
excluding the letter at $\ell$ and including the right endpoint.
Write $R$ for the product of the returns through $\ell$.
Then
\[
         bM_n=R\,b v,\qquad Q_j b=R\,b w.
\]
For \emph{every} word $v$, the map $bv$ is onto $F$ since
$bvc$ is a composition of bijections. Thus either left side
and its string determine $R$, and $b$ is onto as well.
This converts $M_n$ into $Q_j$. For the opposite conversion
give also the initial unmarked string up to time $n$.
If it has length $n$ this specifies $M_n$ outright. Otherwise
it gives $U_1$, and the image of $M_n$ lies in $U_1 c(F)$ on
which $b$ is injective. Thus $bM_n$ suffices.

For any random string $v$, comparison with the distribution
$2^{-|v|-1}\prod_{a=1}^{|v|}q_{v_a}$ bounds its entropy by one plus
the expected sum of the costs of its letters, with repetitions.
The two strings $v,w$ count each block between $n$ and $s$
once. Their common part is empty when $s\le n$ and is the
trailing unmarked string at $n$ otherwise. The expected cost
of either the leading or the trailing unmarked string at
$n$ is bounded by
$\sum_{a\ge0}(1-p)^a C_0=C_0/p$, reading from the respective end.
For the cost between $n$ and $s$ the expectation is exactly
$C\,\E|n-s|$. Indeed whether the $a$th block contributes
is known just before it is drawn, since $s$ is a stopping time.
Finally $s$ has mean $j/p$ and variance $j(1-p)/p^2$. Apply
Cauchy--Schwarz and add the costs of the three strings.
\end{proof}

\section{Countably many similarities on a line}\label{sg:line}

A finite family of maps can have infinitely many different
returns. On a line their ratios need not even lie in a
finitely generated multiplicative group. We give the result
needed for this case. It also allows dependence.

Use a stationary ergodic two-sided sequence $(A_i)$ on a
countable alphabet of positive letter probabilities and finite
letter entropy. Assume the law of the past $(A_i)_{i<0}$ and
future $(A_i)_{i\ge0}$ is absolutely continuous with respect to
the product of their marginals. Assume also that any event
readable from either side separately has probability zero or
one. Both assumptions hold in the iid case. Let
\[
 f_i(x)=b_i+r_i\epsilon_i x,\quad
 \epsilon_i\in\{-1,1\},\quad 0<r_i\le q<1,\quad
 \sup_i|b_i|<\infty,\quad
 \chi=\E(-\log r_{A_0})<\infty.
\]
Let $Y$ be the point coded by the future, $W_n$ the first
$n$ letters of that future, $\mathcal P$ the past and
$h_*=\lim_n H(f_{W_n})/n$. This limit exists by
subadditivity.

\begin{thm}\label{sg:sim}
If the maps have no common fixed point, the law of $Y$ is
exact dimensional and
\[
  \dim\law(Y)=\frac{s}{\chi}=\min(1,h_*/\chi),
          \qquad s=I(A_0;Y\mid\mathcal P).
\]
\end{thm}

In particular this extends the line formula for finite iid
systems of \cite{KKline} to the return law. We use the
countable covering result in \cite[Proposition~2.11.1]{EOline}.
The finite spelling of the \emph{affine maps} in subsequent
parts of that argument is unnecessary here. We explain the
modifications, including the order of the limits.

\begin{proof}
Use natural logarithms throughout this proof, changing all
the rates together. Encode the names of the letters injectively
by nonempty binary strings of finite mean length, for instance
by writing in binary the indices in order of decreasing
probability, starting at one. The index of a letter of probability $p$
is at most $1/p$. All maps preserve a common interval $[-R,R]$.
The conditional point law given the past has full affine span
almost surely. Indeed, its affine dimension can only decrease
when the first letter is revealed. Inverting that letter
identifies the new dimension with the shifted one. By
stationarity and ergodicity it is constant almost surely.
If it were zero the point would be readable from each side
separately, hence constant and a common fixed point.

The conditional ball argument of \cite[\S2.9]{EOline}
gives exact dimension $D=s/\chi$. To recall the integrability
issue, divide the conditional mass of the ball on the realized
letter by its total conditional mass. At a fixed past, the
probability on a letter of conditional mass $p$ that this ratio
is less than $pv$ at \emph{some} radius is $O(pv)$ by bounded
overlap of intervals. Thus the supremum of the negative log
ratio is integrable by finite letter entropy. Differentiation
and the ergodic theorem may be used in the telescoping ball
ratios, and absolute continuity removes the past conditioning.
This part uses neither a finite list of ratios nor a bound
on their inverses.

The chain rule and invertibility give
$I(W_n;Y\mid\mathcal P)=ns$. We record carefully how to
remove the past in this calculation. For \emph{any} observation
$V$ of the future, even one varying with $n$,
\[
             I(W_n;\mathcal P\mid V)=o(n).
\]
Indeed let $Q$ be the product of the two half-laws and
$L=dp/dQ$ the density of the stationary tape law. For a
list of observations $B$ write $L_B=\E_Q(L\mid B)$.
The sampled log likelihood ratio for the last information is
\[
 \log\frac{p(W_n\mid\mathcal P,V)}{p(W_n\mid V)}
      =\log L_{\mathcal P,W_n,V}-\log L_{\mathcal P,V}.
\]
This uses that $Q$ leaves the future marginal unchanged.
Its positive part is tight under $p$, uniformly in $n,V$.
In fact $Q\{L_B>e^t\}\le e^{-t}$, so these probabilities
tend to zero uniformly also under $p\ll Q$, and
$p\{L_B<e^{-t}\}\le e^{-t}$. The positive part is bounded by
$-\log p(W_n\mid V)$. With $q(w)$ the product of the
single-letter probabilities, this is at most
\[
       -\log q(W_n)+
          \left(\log\frac{q(W_n)}{p(W_n\mid V)}\right)_+ .
\]
After division by $n$ the first term is uniformly integrable
by stationarity and integrability of letter information.
The second has an exponential tail by conditional summation.
This proves the claim by uniform integrability.

Apply this both to $V=Y$ and to a constant. Moreover
$I(W_n;A_{n:\infty})=o(n)$ by the entropy rate formula
in reverse time. Since $Y$ is determined by $f_{W_n}$
and $A_{n:\infty}$, we obtain
\begin{equation}\label{sg:rateupper}
 I(f_{W_n};Y)=ns+o(n),\qquad
 I(W_n;Y)=ns+o(n),\qquad s\le h_* .
\end{equation}
Indeed the difference of the two informations is at most
$I(W_n;A_{n:\infty}\mid f_{W_n})\le I(W_n;A_{n:\infty})$.
This argument uses neither the dimension nor the moment
assumption on the losses.

For $[y]_t=\lfloor e^t y\rfloor$ write $H_t=H([Y]_t)$.
Giving $W_n$ with $n=\lfloor b/\chi\rfloor$ yields uniformly
in $u\ge0$
\[
 H_{u+b}-H_u
 \le ns+o(n)+O(1)+\E(b+\log r_{W_n})_+
 \le Db+o(b).
\]
Indeed give the grid at depth $u$ of the subsequent point
after the word. The mean excess tends to zero after division
by $b$, by the $L^1$ ergodic theorem.

Suppose $D<1$, the only case remaining. Write
$f_w(y)=r_w(P_w+\epsilon_w y)$. Fix $0<\zeta<1/2$.
The covering result cited above now applies with transverse
exponent zero, since $0>D-1$. It supplies a finite set of
words of probability $p_n\ge1-\zeta$, boundedly many colors
and sets $B_l$ of retained words, $l\ge0$. Within a color,
an equal ratio and an equal integer part of the negative
log word probability, any pair of equal sign with
\[
          4^{-l-1}\le |P_w-P_{w'}|\le 4^{-l}
\]
meets $B_l$. Moreover $\sum_l\Pr(B_l)=o_\zeta(n)$ and
the integer parts have $O_\zeta(n+1)$ possible values.

Fix a block length $b$ now integral and take $n$ a multiple
of $b$. For one retained word give its color, integer part,
$\lfloor P_w\rfloor$ and the signed ratios of its successive
$b$-blocks. Denote this report by $J$ and use $H'$ for entropy
under the normalized retained law. Then
\[
 p_n H'(J)\le ns+(n/b) H(r_{W_b},\epsilon_{W_b})+o_\zeta(n).
\]
In fact given $Y$ and the product ratio the integer translation
has a bounded list, and $p_n$ times a restricted mutual
information is bounded by its unrestricted value plus $\log 2$
by adjoining the restriction indicator. To see that the
signed-ratio term divided by $n$ vanishes as $b\to\infty$,
give the multiplicities on a fixed finite list $D_0$ of
letters and give the individual letters outside it, with one
common blank inside. The cost per block is at most
\[
 |D_0|\log(b+1)+b H(A_0^{D_0}),
\]
where the superscript denotes this censoring. Let $b$ grow
first, then exhaust the alphabet. This replaces the logarithmic
bound on the exact ratio for finitely generated scalars.

Take $k$ independent copies \emph{given} $J$ and write
$\Sigma$ for the sum of the $k$ normalized translations.
The weights of the block translations in $P_w$ are determined
by the block ratios and signs, since
$P_{uv}=P_u/r_v+\epsilon_u P_v$. For a finite list $D_1$ of
$b$-words, give their multiplicities across the copies at
each block position and give the remaining blocks individually
with blanks. Hence
\begin{equation}\label{sg:sum}
 p_n H'(\Sigma\mid J)
   \le (n/b)\big(k H(W_b^{D_1})+|D_1|\log(k+1)\big).
\end{equation}
No independence of the blocks within a word is used.

Refine each translation by successive shifted grids of mesh
$4^{-j-1}$, $j\ge0$, keeping all answers. In a parent at
step $j$, distances in units of $4^{-j}$ are at most one,
and are bounded by $v_j(w)+v_j(w')$ where
\[
       v_j(w)=\sum_{l\ge j} 2^{j-l}{\bf1}_{B_l}(w).
\]
Indeed use the annulus containing the distance. The expected
sum of these weights under the retained law is $o_\zeta(n)$.

For completeness, the threshold estimate used here is the
geometric-mean form of \cite[Lemma~2.2]{KKline} proved in
\cite[\S2.13]{EOline}. For independent finitely supported
real $V,Z$, with primes denoting independent copies,
\[
 \int H({\bf1}_{V\le t}\mid V+Z)\,dt
       \ \ll\ \sqrt{\E|V-V'|\ \E|Z-Z'|}.
\]
At each stage condition on $J$ and the earlier answers,
before giving the sum. The copies are still independent.
In the scaled units take one coordinate as $V$ and the
sum of the others as $Z$. A shift uniform modulo $1/4$
bounds mean grid entropy given the sum by four times the
threshold integral, by subadditivity over the thresholds.
After summing over the copies and averaging the histories
this costs $O_k(\E' v_j)$, by the triangle and arithmetic
mean inequalities. Choose a shift achieving the bound at
each stage. The support is finite, so the refinement eventually
distinguishes all distinct translations. By the chain rule
\[
       k H'(f_{W_n}\mid J)
            \le H'(\Sigma\mid J)+o_{\zeta,b,k}(n).
\]
The number of stages is immaterial. There is no moving
rotation to estimate.

The complement of the retained words costs at most
$\zeta n H(A_0)+o(n)+O(1)$ in weighted entropy. For this
use the original product probabilities as a code and
$L^1$ convergence of the average letter information.
Divide by $n$ and take the limit at fixed parameters.
In \eqref{sg:sum} let $k$ tend to infinity and then exhaust
the $b$-words by $D_1$. Finally let $b$ tend to infinity
and $\zeta$ to zero. This gives $h_*\le s$.
\end{proof}

\subsection{Infinite logarithmic contraction}

A different argument applies at infinite mean. In particular,
one need not compare conditional future laws with the
unconditional one. We use natural logarithms here.

\begin{prop}\label{sg:collapse}
Let $P$ be a stationary ergodic law on two-sided sequences
over a countable alphabet with finite one-letter entropy,
and let $T$ be the shift. Let $Y$ be any measurable observation
in a separable metric space, possibly unbounded.
Suppose $L$ is a real measurable function with
$\E L^-<\infty$ and $\E L^+=\infty$. Suppose that for
$P\times P$-almost every pair with $x_0=y_0$,
\[
 d(Yx,Yy)\le e^{-L(x)}d(YTx,YTy).
\]
Then the law of $Y$ is exact dimensional of dimension zero.
\end{prop}

\begin{proof}
Take a ball of radius one hit with positive probability and
let $B$ be its inverse image under $Y$. For the initial word
$w$ of length $k$, put
\[
 m_k(w)=P([w]\cap T^{-k}B),\qquad
 q_k(w)=\prod_{i=0}^{k-1}P(x_0=w_i).
\]
The probability of a visit at time $k$ with
$m_k(w)<e^{-k}q_k(w)$ is at most $e^{-k}$ by summation.
Thus at all sufficiently late visits the restricted cylinder
has mass at least $e^{-Ck}$ along almost every sample,
by Borel--Cantelli and the ergodic theorem for the single-letter
information. Here any $C>1+H(x_0)$ suffices.

For almost every $x$ the distance inequality iterates against
almost every $y$ at every finite length, by stationarity and
Fubini. At a visit, almost the entire restricted cylinder
therefore maps within distance
\[
          2\exp\left(-\sum_{i=0}^{k-1}L(T^i x)\right)
\]
of $Yx$. The sum divided by $k$ tends to infinity, by
truncating the positive part. For each fixed $\epsilon>0$
and all large integers $n$ there is a visit between
$\epsilon n$ and $2\epsilon n$ by the positive limiting
frequency. Its restricted cylinder fits up to null sets
in the ball of radius $e^{-n}$ and has mass at least
$e^{-2C\epsilon n}$. Interpolate by monotonicity and let
$\epsilon$ decrease to zero.
\end{proof}

For instance the result applies to a stationary coded orbit
of Lipschitz maps in any dimension if the logarithm of the
Lipschitz bound has integrable positive part and infinite
negative mean. Neither the existence of the orbit nor its
measurability is deduced from this condition.

\section{Information at infinite mean contraction}\label{sg:unbounded}

A zero-dimensional point can still determine the entire
position tail. In this section the contraction has infinite
mean logarithmic loss, and we determine how much information
the point retains. The bounded-overshoot step of the covering
argument in Section~\ref{sg:line} is unavailable. Instead we
use the disappearance of renewals in a fixed distant window.
At every sufficiently fine scale a small unknown displacement
can then be estimated from a single noisy observation.

Take a stationary ergodic two-sided source on countably many
letters with finite letter entropy. With $p$ its law and
$p^-,p^+$ its two marginals at the cut, assume
\begin{equation}\label{nh:ac}
                       p\ll p^-\otimes p^+ .
\end{equation}
Here a nontrivial observation common to the two sides is
allowed. For this section use natural
logarithms and allow similarities in any finite dimension,
\[
 f_a(y)=b_a+r_a U_a y,\qquad U_a\in O(d),\qquad
 \sup_a\|b_a\|<\infty,\qquad 0<r_a\le q<1 .
\]
Write $\ell_a=-\log r_a$, $\ell_*=-\log q$ and assume
$\E\ell_{A_0}=\infty$. Use $Y$ for the point of the future,
$\past$ for the past and $W_n=A_{0:n}$ for the first $n$
letters, excluding index $n$. Denote the linear part of
$f_w$ by $M_w$, and put
\[
 h_*=\lim_n n^{-1}H(f_{W_n}),\qquad
 h_{\rm lin}=\lim_n n^{-1}H(M_{W_n}),\qquad
 s=I(A_0;Y\mid\past).
\]
Both limits exist by subadditivity.

\begin{thm}\label{nh:main}
The point law is exact dimensional of dimension zero, and
\begin{align}
 H(f_{W_n}\mid Y,M_{W_n})&=o(n),\label{nh:residual}\\
 h_*-s&=\lim_n n^{-1}H(M_{W_n}\mid Y)
                          \in[0,h_{\rm lin}].\label{nh:rates}
\end{align}
In particular $s=h_*$ if the linear parts have zero entropy
rate. This includes all systems on a line or in a plane.
No separation, irreducibility or lower bound on the ratios
is required.
\end{thm}

In the plane the orthogonal matrices may include reflections.
Indeed, for any fixed finite list of letters one can report
the product of the linear parts on a word by the counts of
the listed letters, their signed counts for the angles,
the final orientation sign, and the outlying letters with
their angle signs. In complex notation, the angle of a factor
is added with the sign of the preceding orientation. The
listed counts cost $O(\log(n+1))$ at fixed list size. Give
the remaining letters in order with blanks in the list
positions. The cost per letter of the latter report, including
signs, tends to zero as the list exhausts the alphabet by
finite entropy. This also proves the line assertion. In
higher dimensions the linear term cannot simply be omitted:
all rotations could fix the coded point while the linear
products have positive entropy rate.

\subsection{A window far from the starting time}

The renewal argument only uses \eqref{nh:ac}, stationarity
and the hypotheses on $\ell$. Write $F=(A_i)_{i\ge0}$,
$F_j=F\circ T^j$, and $S_j^-=\sum_{i=1}^j\ell_{A_{-i}}$,
including $S_0^-=0$.

\begin{lem}\label{nh:window}
For every $b<\infty$,
\[
      \lim_{t\to\infty}
       \E\#\{j\ge0:S_j^-\in[t,t+b]\}=0 .
\]
\end{lem}

\begin{proof}
Take a nonnegative compactly supported Lipschitz function
$f$ majorizing the indicator of $[-b,0]$, for $b\ge0$. Set
\[
 h(t,F)=\E\Bigl[\sum_{j\ge0}f(t-S_j^-)\,\Bigm|\, F\Bigr].
\]
The lower bound $\ell_*>0$ makes the sum uniformly bounded
and uniformly Lipschitz in $t$, before and after conditioning.
It vanishes sufficiently far to the left. With
$R(t)=h(t-\ell_{A_{-1}},F_{-1})$, the tower property gives
$h(t,F)=f(t)+\E(R(t)\mid F)$. Square and integrate. For all
real $u$ this gives
\begin{align}
 &\int_{-\infty}^u \E\operatorname{Var}(R(t)\mid F)\,dt
     +\E\int_{u-\ell_{A_0}}^u h(t,F)^2\,dt \notag\\
 &\hspace{18mm}
     =\int_{-\infty}^u\big(2f(t)\E h(t,F)-f(t)^2\big)\,dt
       \le C_f .\label{nh:square}
\end{align}
For the boundary term, shift by one and integrate $R(t)^2$
up to $u$. The upper endpoint becomes $u-\ell_{A_0}$.

Let $u_m$ tend to infinity. We extract a subsequence on
which $h(u_m+t,x)$ has a limit $v(t,x)$ locally uniformly
in $t$, for almost every future $x$. Indeed the conditional
past laws given $x$ have densities $d_x$ against $p^-$ by
\eqref{nh:ac}. They form a measurable family in the separable
space $L^1(p^-)$. For all $t$, including after translation,
\[
             |h(t,x)-h(t,y)|\le C_f\|d_x-d_y\|_1 .
\]
First extract on a countable dense family of these densities
using equicontinuity, then use this estimate. The estimate
also holds for the limit, uniformly on the whole real line.

The variance integral in \eqref{nh:square} is finite, so on
each bounded interval translated by $u_m$ it tends to zero.
On these intervals $f$ eventually vanishes. Passing to the
limit and using continuity in $t$ gives, almost surely for
all real $t$,
\begin{equation}\label{nh:translate}
                  v(t,F)=v(t-\ell_{A_{-1}},F_{-1}).
\end{equation}
Take two tapes conditionally independent given their common
past, denoting their futures by $F$ and $\widetilde F$.
Iteration of \eqref{nh:translate} shifts both arguments by
the same $S_n^-$. Thus
\[
 \sup_t|v(t,F)-v(t,\widetilde F)|
    \le C_f\|d_{F_{-n}}-d_{\widetilde F_{-n}}\|_1 .
\]
The right hand side tends to zero in mean. Both arguments
of $d$ have the usual future law and agree on their first
$n$ letters. Approximate $x\mapsto d_x$ in mean $L^1$ norm
by a function of a fixed finite prefix. This proves the claim.

Consequently the whole continuous profile, determined by its
values at rational arguments, is readable from the past as
well as the future. If the common field is trivial, this
profile is deterministic. In general its law is purely atomic:
two independent draws from this law have to dominate the
diagonal coupling by \eqref{nh:ac}, which is impossible on
any diffuse part. There are thus only countably many profiles
of positive probability.

Each such profile is periodic. On a return to the same profile
at a positive integer time, \eqref{nh:translate} gives a
strictly positive period. Such returns occur almost surely
by recurrence. Moreover all the profiles are translates of
one fixed profile, since an ergodic orbit visits each
positive-probability profile. Fatou's lemma in the boundary
term of \eqref{nh:square} gives
$\E\int_{-\ell_{A_0}}^0 v(t,F)^2\,dt\le C_f$.
If the fixed profile were nonzero, the integral of its square
over any interval of length $L$ would be at least $cL-C$,
uniformly over all translates, for some $c>0$. This contradicts
infinite mean loss. Thus every sequence has a subsequence
with zero limit. Bounded convergence finishes the proof.
\end{proof}

For iid letters the conclusion is classical, by Blackwell's
renewal theorem \cite[Theorem~1]{Blackwell}. Here a short
direct proof uses the cumulative renewal
function $G(t)=\sum_{j\ge0}\Pr\{S_j^-\le t\}$. It is finite
at every $t$ and vanishes on the negative half-line. Write
$u_b(t)=G(t)-G(t-b)$. Conditioning on the first loss gives
\begin{equation}\label{nh:payment}
        \E u_{\ell_{A_0}}(t)={\bf1}_{t\ge0}.
\end{equation}
Fix a loss $a$ of positive probability. Then $u_a$ is
bounded by the reciprocal of that probability and
$u_a(t)=\E u_a(t-\ell_{A_0})$ for $t\ge a$.

Let $t_m\to\infty$ realize the limsup $M$ of $u_a$.
The positive part of $u_a(t_m-\ell_{A_0})-M$ tends to
zero in mean by bounded convergence. The full difference
has mean $u_a(t_m)-M\to0$, so the negative part
also tends to zero in mean. In particular $u_a(t_m-a)\to M$. Iterating gives
$u_{ja}(t_m)\to jM$ for every integer $j\ge1$ by summation.
But $u_{\ell}(t)\ge u_{a\lfloor\ell/a\rfloor}(t)$,
so \eqref{nh:payment} and Fatou's lemma give
$\E[M\lfloor\ell_{A_0}/a\rfloor]\le1$. Infinite mean forces
$M=0$. Enlarge an arbitrary fixed window to one of width
a multiple of $a$ to conclude.

\subsection{Estimating a displacement}

We need an estimator uniform in the distribution of the
small displacement. It suffices that the undisplaced point
have its usual marginal law. The displacement can even
depend on that point.

\begin{lem}\label{nh:denoise}
For each $C<\infty$ and $\rho>0$ there is a deterministic
estimator $Q_\rho$ with the following property. If $Y$
has the point law and $\|D\|\le C\rho$ almost surely, then
\[
       \E\min\{1,\rho^{-1}\|Q_\rho(Y+D)-Y\|\}
                         \longrightarrow0
                     \quad(\rho\downarrow0)
\]
uniformly over all such joint laws. More precisely, writing
$\mu$ for the law of $Y$ and $K$ for its support, there are
compact sets $K_\rho\subset K$ with $\mu(K_\rho)\to1$ and
numbers $\epsilon_\rho\to0$ such that
\begin{equation}\label{nh:gaps}
 x,y\in K_\rho,\quad \|x-y\|\le C\rho
                \quad\Longrightarrow\quad
                       \|x-y\|\le\epsilon_\rho\rho .
\end{equation}
\end{lem}

\begin{proof}
Let $N$ be an independent standard Gaussian vector. Write
$I_\omega$ for information under the conditional probability
at past $\omega$ and put
\[
 F_\omega(t)=I_\omega(Y;Y+e^{-t}N),\qquad
 g_\omega(t)=I_\omega(A_0;Y+e^{-t}N).
\]
Both functions increase by Gaussian degradation. The second
is bounded by $H_\omega(A_0)$, integrable over the past.
The first is bounded by $C_0 e^{2t}$, uniformly in the past:
compare each translated Gaussian with the centred Gaussian
of the same covariance and use boundedness of $Y$. The
functions are continuous. For instance the increase in either
between $t$ and $t'>t$ is at most the information supplied by
an additional independent noisy measurement of precision
$e^{2t'}-e^{2t}$, bounded by $C_0(e^{2t'}-e^{2t})$. Here
precision denotes reciprocal variance in each coordinate.
The precision-weighted mean is sufficient for two measurements
since their difference is independent of this mean and the
input.

Given the first letter and the past, invert the first
similarity. Rotational invariance of the noise and the chain
rule give
\[
 F_\omega(t)=g_\omega(t)+
      \E_\omega F_{\past\circ T}(t-\ell_{A_0}).
\]
Iterate, average over the past and recenter each term at
its own letter. The remainder after $j$ terms is at most
$C_0 e^{2(t-j\ell_*)}$. For every fixed $b>0$ this gives
\begin{align}
 \E(F_{\past}(t+b)-F_{\past}(t))
 &=\E\sum_{j\ge0}\big(g_{\past}(t+b-S_j^-)
                          -g_{\past}(t-S_j^-)\big)\notag\\
 &=\E\int \#\{j:t-x<S_j^-\le t+b-x\}\,dg_{\past}(x)
                   \longrightarrow0 . \label{nh:windowinfo}
\end{align}
The count in a window of length $b$ is uniformly bounded.
For $|x|\le L$ bound it by the count in
$[t-L,t+b+L]$, which tends to zero in mean by
Lemma~\ref{nh:window}. The factor $H_{\past}(A_0)$ is
integrable, so the weighted mean tends to zero as well.
The expected mass of the remaining tails of $dg_{\past}$
tends to zero as $L\to\infty$.

Set $\rho=e^{-t}$. Given $Y$, take two independent
observations $U=Y+\rho N_1$ and $V=Y+\rho N_2$ with noise
also independent of the tape. By sufficiency of the mean
and \eqref{nh:windowinfo} with $b=\log\sqrt2$,
\[
                     I(Y;V\mid\past,U)\longrightarrow0 .
\]
Draw $Y'$ independently from the conditional law of $Y$
given $(\past,U)$. Pinsker's inequality and the triangle
inequality show that the expected total variation distance
of the Gaussians of covariance $\rho^2 I$ centred at $Y$
and $Y'$ tends to zero. Indeed both are close in mean to
the conditional law of $V$ given $(\past,U)$. Testing the
half-space bisecting the two centres bounds the distance
below by $c\min(1,\|Y-Y'\|/\rho)$ for an absolute $c>0$.

The past can be removed from this estimator. By
\eqref{nh:ac}, the law of the past given $Y=y$ has
density $k_y$ against $p^-$ for almost every $y$.
In the norm of $L^1(p^-)$ we have
\[
       \E\|k_Y-\E(k_Y\mid U)\|_1\longrightarrow0 .
\]
Approximate the integrable density-valued function in mean
by a bounded continuous one, using simple functions and
regularity on Euclidean space. For the approximation replace
$Y$ by $U$, which differs by a term tending to zero in
probability. Conditional expectation costs at most a factor
two in this comparison. Since the conditional density of
the past given $U,Y$ is $k_Y$, we can now draw a past
from its conditional law given $U$ alone, then draw the
point given this past and $U$. This changes the joint law
used in the preceding estimate by $o(1)$ in total variation.
We have obtained an estimator from $U$ alone.

Let $R_\rho$ be this randomized rule and choose $a_\rho>0$
tending to zero slowly enough that
$\Pr(\|R_\rho(U)-Y\|>a_\rho\rho)=o(1)$. Fix $C$.
Two Gaussians with covariance $\rho^2 I$ and means within
$C\rho$ of each other have common mass at least a constant
$\kappa_C>0$. For example, integrate the smaller density
over the ball of radius $\rho$ about the first centre.
By Markov's inequality and inner regularity we can keep
a compact $K_\rho\subset K$ of mass tending to one on which
the failure probability at each fixed input $Y=x$ is less
than $\kappa_C/3$. If $x,y\in K_\rho$ are within $C\rho$,
apply the rule to the common part of the two observation laws
with the same auxiliary randomness. Both estimates must be
correct on a set of positive mass. This gives \eqref{nh:gaps}
with $\epsilon_\rho=2a_\rho$.

For the deterministic assertion use \eqref{nh:gaps} with
$2C+1$ in place of $C$. From a finite $\rho$-net in $K_\rho$
return the first point within $(C+1)\rho$ of the observation,
with any default if there is none. On $Y\in K_\rho$ a point
is found, and the error is at most $\epsilon_\rho\rho$.
\end{proof}

\subsection{Paying for the occupied scales}

A countable word law of finite entropy can place its
translations at extremely many different scales. Even if
each individual scale costs very little, we still have to
bound the total. Here is the counting argument.

For fixed $0<\zeta<1/2$, retain a finite set of words of
length $n$ of mass $p_n\ge1-\zeta$, each having probability
at least $e^{-C_\zeta n}$. This is possible by
$H(W_n)\le nH(A_0)$ and Markov's inequality. Write primes
on expectations and entropies for restriction to these words
and normalization. Use
\[
       f_w(y)=r_w(P_w+U_w y),\qquad P=P_{W_n}.
\]
Give any report $J$ determined by the word, including $M_{W_n}$
and the integer parts of the coordinates of $P$. Starting
with $J$, refine $P$ by remembering every answer to successive
shifted cubical grids of sides $4^{-1},4^{-2},\ldots$.
The shifts are arbitrary deterministic vectors. At depth $j$
the previous answers including $J$ specify a node $C$ of
diameter at most $\rho_j=4^{-j}$ in the maximum norm.
For each node define
\[
 d(C)=\rho_j^{-1}\E'\big[\|P-\widetilde P\|_\infty\mid C\big],
\]
using two independent words given that node. Let $C_j$
be the node of the sampled word and let $d^+(C,Y)$ denote
the same normalized mean distance when both draws are made
independently given the node \emph{and the initial point} $Y$.

\begin{lem}\label{nh:tree}
Uniformly in these grids and reports,
\[
                 \sum_{j\ge0}\E' d^+(C_j,Y)=o_\zeta(n).
\]
\end{lem}

\begin{proof}
For $\psi(x)=x\log(e/x)$ on $[0,1]$, with $\psi(0)=0$,
we first show
\begin{equation}\label{nh:rare}
               \sum_{j\ge0}\E'\psi(d(C_j))
                      \le C\, H'(W_n).
\end{equation}
At a node $C$ let $a_l$ be the chance that the two words
have different descendants $l$ levels later. Then
$d(C)\le\sum_{l\ge1}4^{1-l}a_l$ by the first level of
separation. If $H_l$ is the entropy of that descendant,
$\psi(a_l)\le C H_l$. Indeed, writing $1-u$ for the largest
descendant mass gives $a_l\le2u$ and
$H_l\ge\max(u,-u\log u)$. Monotonicity and subadditivity of
$\psi$ on its interval now give
\[
               \psi(d(C))\le C\sum_{l\ge1}l4^{1-l} H_l.
\]
If the sum bounding $d(C)$ exceeds one, use $\psi(x)\ge x$
on each summand. On averaging and summing over $j$, each
one-level conditional entropy appears at most $l$ times in
the sum of the $l$-level costs, by the chain rule. This proves
\eqref{nh:rare}.

Fix $0<\eta<1$. At nodes with $d(C)\le\eta$ the contribution
to the lemma is at most $2C H'(W_n)/\log(e/\eta)$.
Indeed, in the triangle inequality use a third draw from the
law given the node alone and average out $Y$. Use
\eqref{nh:rare} and $H'(W_n)\le C_\zeta n$.

On each path there are at most $C_{\zeta,\eta}n$ nodes with
$d(C)>\eta$. To see this choose $l$ with $4^{-l}<\eta/2$.
If a descendant $l$ levels down has conditional mass $p$,
then $d(C)\le4^{-l}+1-p^2$. Thus each of the indicated
nodes forces a fixed decrease in mass within $l$ levels.
Count separately in the $l$ residue classes and use the
lower bound $e^{-C_\zeta n}$ for the path probability.

At a node choose any one translation $p_C$ of it. Knowing $Y$
and the node gives the observation
\[
 U_{W_n}^{-1}(Y/r_{W_n}-p_C)
       =Y\circ T^n+U_{W_n}^{-1}(P-p_C).
\]
The displacement has Euclidean norm at most $\sqrt d\,\rho_j$.
Apply Lemma~\ref{nh:denoise} at $\rho_j$ and subtract the
estimate of the terminal point, using the known rotation,
to predict $P$. The normalized distance between two posterior
draws is bounded in mean by twice the expected prediction
loss with distance divided by $\rho_j$ and capped at one.
This is just the triangle inequality in the capped metric,
using a common prediction for both draws.

First replace the tape at the cut after $W_n$ by two
independent halves. For every retained word the expected
prediction loss at level $j$ is then at most $e_j$, where
$e_j\to0$ uniformly in the word and node. By the path count,
the expected sum at nodes with $d(C)>\eta$ is $o_{\zeta,\eta}(n)$:
ignore finitely many initial levels and use the supremum
of the remaining $e_j$. Return to the actual tape by
\eqref{nh:ac}. The sum of the capped losses divided by $n$,
set to zero on discarded words, is bounded by
$C_{\zeta,\eta}$ pointwise. At every cut the change of law
uses the same integrable density, by stationarity. Truncate
that density at a constant, then let the constant tend to
infinity. Division by $p_n$ is harmless. This proves the
same estimate under the retained law. Here the prediction
rule is held fixed under the change of law. We never compare
posterior laws under the two experiments.

Let $n$ tend to infinity and then $\eta$ to zero.
\end{proof}

\subsection{From the observation to the affine product}

\begin{proof}[Proof of Theorem~\ref{nh:main}]
Apply Proposition~\ref{sg:collapse} with $L=\ell_{A_0}$ for
the dimension. The chain-rule argument in
\eqref{sg:rateupper} works in any dimension without a loss
moment, so $s\le h_*$ and $I(W_n;Y)\le ns+o(n)$.

Fix an integer $b\ge1$ and take $n$ a multiple of $b$. Retain
the words of Lemma~\ref{nh:tree}. Let $J$ give the integer
parts of $P$ and the exact linear products of the $b$-blocks.
For our argument the price of the block report will be its
entropy \emph{given the final linear product}.

Given $(J,Y)$ draw $k$ independent words from the retained
conditional law. Let $P_i$ denote their normalized translations
and $\Sigma=\sum_{i=1}^k P_i$. For a finite list $D$ of
$b$-words, the counting argument of \eqref{sg:sum} gives
\begin{equation}\label{nh:count}
 p_n H'(\Sigma\mid J,Y)
 \le (n/b)\big(|D|\log(k+1)+kH(W_b^D)\big),
\end{equation}
where $W_b^D$ uses one common blank on $D$. In fact
$P_{uv}=P_u/r_v+U_u P_v$. All matrix coefficients in the
sum over block positions are common to the copies and
known given $J$. At each position give the numbers of
occurrences of the listed words and the censored words of
the individual copies. Each copy has the retained marginal,
also when the conditioning includes the point.

Refine all translations as in Lemma~\ref{nh:tree}. We claim
\begin{equation}\label{nh:sumcost}
              k H'(P\mid J,Y)
                \le H'(\Sigma\mid J,Y)+o_{\zeta,b,k}(n).
\end{equation}
At one stage condition on $J,Y$ and the respective earlier
answers of all the copies, before giving $\Sigma$. The copies
are still independent. Normalize by $\rho_j$ and choose a
coordinate. In the scalar threshold inequality of
Section~\ref{sg:line}, take one copy's coordinate for the
first variable and the sum of the other coordinates in that
same direction for the second variable. Given the vector sum
we know this scalar sum. The two mean distances in the
inequality are bounded by the first copy's $d^+$ and the
sum of the others' $d^+$, respectively. Thus after averaging
over a common grid shift the cost of the new answers given
$\Sigma$ is bounded by a constant depending on $k,d$ times
the sum of these mean distances. Here we used subadditivity
over thresholds, coordinates and copies, as in the line
case. At each stage choose one deterministic shift attaining
this upper bound after averaging the histories. Summing the
chain rule and applying Lemma~\ref{nh:tree} proves
\eqref{nh:sumcost}. All words retained at this length form a
finite set, so the grids eventually separate their distinct
translations.

Let $B$ be the report of the $b$-block linear products.
Given the final linear product and $Y$, the integer parts
of $P$ have bounded ambiguity since the terminal point is
bounded. Therefore
\[
 H'(f_{W_n}\mid Y,M_{W_n})\le H'(B\mid M_{W_n})
                          +O(1)+H'(P\mid J,Y).
\]
Multiplying the first term by $p_n$ gives at most
\[
  H(B\mid M_{W_n})=H(B)-H(M_{W_n})
          \le (n/b)H(M_{W_b})-H(M_{W_n}) .
\]
Use \eqref{nh:count} and \eqref{nh:sumcost}. The discarded
words cost at most $\zeta nH(A_0)+o(n)+O(1)$ as in
Section~\ref{sg:line}. It follows that
\begin{align*}
 \limsup_n\frac1n H(f_{W_n}\mid Y,M_{W_n})
 &\le\frac{H(M_{W_b})}{b}-h_{\rm lin}\\
 &\quad+\frac{|D|\log(k+1)}{bk}
            +\frac{H(W_b^D)}{b}+\zeta H(A_0).
\end{align*}
Initially this bound is along multiples of $b$. For an
arbitrary $n$ give also the final incomplete block at cost at
most $bH(A_0)$. The linear product of the complete blocks
is recovered by right cancellation. This proves the same
bound for all $n$. Let $k$ tend to infinity, then exhaust
the $b$-words, let $b$ grow and finally let $\zeta$ decrease
to zero. This proves \eqref{nh:residual}. For
\eqref{nh:rates} use \eqref{sg:rateupper} and the chain
rule
\[
 H(f_{W_n})-I(f_{W_n};Y)
   = H(M_{W_n}\mid Y)+H(f_{W_n}\mid Y,M_{W_n}).
\]
\end{proof}

\subsection{What the position tail contains}

Use $\mathcal T_f$ and $\mathcal T_M$ for the tails of the
successive exact affine and linear products, respectively.
Thus, for example,
$\mathcal T_f=\bigcap_n\sigma(f_{W_k}:k\ge n)$.
The following also gives a relative version for sources with
memory.

\begin{cor}\label{nh:boundary}
Under the hypotheses of Theorem~\ref{nh:main},
\[
          \sigma(\past)\vee\mathcal T_f
             =\sigma(\past,Y)\vee\mathcal T_M .
\]
If $p$ is equivalent to the product of its two half-laws,
in particular for iid letters, then
\[
              \mathcal T_f=\sigma(Y)\vee\mathcal T_M .
\]
When $h_{\rm lin}=0$ the field $\mathcal T_M$ is trivial
in the latter statement.
\end{cor}

\begin{proof}
Write $B_n$ for either product and $\mathcal T$ for its
position tail, with entropy rate $h_B$. For each fixed $n$
and $m>n$,
\[
      I(W_n;B_m)\ge H(B_m)-H(B_{m-n}).
\]
Indeed given the first word, the remaining product suffices
to compute $B_m$ and has the indicated marginal entropy.
Bounding the left side by the information in all positions
from $m$ on and taking Ces\`aro means gives
$I(W_n;\mathcal T)\ge nh_B$ by reverse martingale convergence
and finite word entropy. Conversely
\[
 I(W_n;\mathcal T)\le H(B_n)+I(W_n;A_{n:\infty})
                              =nh_B+o(n),
\]
since the positions from $n$ on are functions of the two
reports. The same argument gives
$I(B_n;\mathcal T)\ge I(W_n;\mathcal T)-o(n)$, so
$H(B_n\mid\mathcal T)=o(n)$.

Let $\mathcal D=\sigma(Y)\vee\mathcal T_M\subseteq\mathcal T_f$.
The inclusion uses convergence of the affine translation parts
to $Y$. Theorem~\ref{nh:main} gives
\[
 H(f_{W_n}\mid\mathcal D)
 \le H(M_{W_n}\mid\mathcal T_M)+H(f_{W_n}\mid Y,M_{W_n})
 =o(n).
\]
For either $\mathcal E=\mathcal D$ or $\mathcal T_f$ we
therefore have $I(W_n;\mathcal E)=nh_*+o(n)$. The asymptotic
statement holds given $\past$ too, by the uniform past
comparison preceding \eqref{sg:rateupper}.

Each of these fields at successive times determines the other
given the letter. For a position tail, on a specified first
letter remove or adjoin the initial factor in representations
by arbitrarily late positions. The factor is invertible and
the letter is countably valued, so the representations can
be chosen simultaneously. More explicitly, for each fixed
letter take the limsup of the translated representations
as the starting index goes to infinity, as in the proof of
Theorem~\ref{sg:offset}. The law of the remaining tape on a
positive first-letter event is dominated by its original
marginal. For $Y$ use the invertible similarity. Thus by
stationarity and the chain rule
$I(W_n;\mathcal E\mid\past)=nI(A_0;\mathcal E\mid\past)$
exactly. The two rates agree, so
$I(W_n;\mathcal T_f\mid\past,\mathcal D)=0$ for every $n$.
Increasing the word to the entire future proves the first
identity.

Under equivalence the same measurability holds for the
product law. There $\past$ is independent of the entire
future, so it can be dropped. The resulting identity of
future fields also holds for the original law. If $h_{\rm lin}=0$,
the same proof with the linear tail and the trivial observation
shows that the linear tail is trivial under equivalence.
\end{proof}

\begin{ex}\label{nh:rotations}
The linear term in \eqref{nh:rates} can be necessary in
dimension three. Choose a fair bit $b$ and independently
$j\ge1$ with probabilities $1/(j(j+1))$. Use the linear maps
$2^{-j} R_b$, where
\[
  5R_0=\biggl(\begin{smallmatrix}3&-4&0\\4&3&0\\0&0&5\end{smallmatrix}\biggr),
  \qquad
  5R_1=\biggl(\begin{smallmatrix}5&0&0\\0&3&-4\\0&4&3\end{smallmatrix}\biggr).
\]
Modulo five the two integer matrices have rank one,
distinct images, and all four two-factor products are
nonzero. Hence any product of them is nonzero modulo five
and its image identifies the first bit. Cancelling the
corresponding rotation over the reals recovers all the
bits at each given length. The scalar is known from the
norm and has entropy rate zero by the count argument
above. For the iid source we get $h_*=h_{\rm lin}=\log 2$
but $Y=0$ almost surely.
\end{ex}

\subsection{Common mass under small changes of coordinates}\label{nh:deform}

The geometry behind Lemma~\ref{nh:denoise} also distinguishes
two very close copies of the point law. For finite measures
$\alpha,\beta$ on the same Euclidean space let
\[
     c(\alpha,\beta)=(\alpha\wedge\beta)(\mathbb R^m)
\]
be the largest mass of a measure dominated by both. This is
the integral of the smaller of their densities against
$\alpha+\beta$. Thus $c=0$ means mutual singularity.

\begin{thm}\label{nh:deformations}
Let $\mu$ be the point law in this section, $K=\operatorname{supp}\mu$,
and $\nu$ any finite Borel measure on $\mathbb R^m$.
For translations $\tau_v(x)=x+v$ in the original space,
\[
 \lim_{0<\|v\|\to0} c(\mu,(\tau_v)_*\mu)=0 .
\]
For each $b>0$ only finitely many translates have common
mass at least $b$ with a given finite measure on that space.

For iid letters there is a further conclusion. Consider
polynomials $f:\mathbb R^d\to\mathbb R^m$ whose differential
has rank $d$ at some point of $K$. Identify maps which agree
on $K$. Only countably many such restrictions satisfy
\[
                         c(f_*\mu,\nu)>0 .
\]
In each fixed degree bound, for any compact family of these
restrictions in the uniform norm on $K$ and any $b>0$, the
number with $c(f_*\mu,\nu)\ge b$ is finite. The bound on the
number can be taken uniform over $\nu$ of bounded total mass.
\end{thm}

This includes invertible affine maps and allows $K$ to lie
in a proper affine subspace. In the latter case identification
on $K$ is essential. The rank condition permits folds and
multiple sheets. On a line with a nonconstant iid point it
allows every nonconstant polynomial. A continuum of coincidences
of supports need not give even a single coincidence of
positive mass.

\begin{proof}
For a fixed $C$ use the compact sets $K_\rho$ of
Lemma~\ref{nh:denoise}. Suppose first that $f,g$ on a compact
$A\subset K$ satisfy
\[
   L^{-1}\|x-y\|\le\|f(x)-f(y)\|\le L\|x-y\|
\]
and the same inequalities for $g$, with $L\ge1$. Write
$\rho=\|f-g\|_{\infty,K}>0$. If $f(x)=g(y)$ with $x,y$
in $A\cap K_\rho$, then $\|x-y\|\le L\rho$. With $C=L$
the lemma gives
\begin{equation}\label{nh:common}
       \|f(y)-g(y)\|\le L\|x-y\|=o(\rho)
\end{equation}
uniformly in this coincidence. For translations take $A=K$
and $L=1$. The left side is exactly $\rho$, so the two
images of $K_\rho$ are disjoint for small enough $\rho$.
Discarding their complements costs $o(1)$ in each copy,
proving the limit.

Here is the needed uniform substitute for constant separation
in the polynomial case. Fix a degree bound $D$. For iid
letters, any scalar polynomial $P$ of degree at most $D$
which is nonzero somewhere on $K$ satisfies
\begin{equation}\label{nh:zero}
                         \mu\{P=0\}=0 .
\end{equation}
Indeed a positive probability for the event gives prefixes
$w$ along which $\mu\{P\circ f_w=0\}\to1$, by martingale
convergence and independence. Use only positive-probability
prefixes, so that $f_w(K)\subset K$. Composition by $f_w$
is an invertible linear map on the space of polynomials of
degree at most $D$, carrying the subspace vanishing on $K$
into and hence onto itself. Thus no $P\circ f_w$ vanishes
identically on $K$. Normalize each restriction to uniform
norm one. A subsequence converges uniformly on $K$ by finite
dimensionality. The limit vanishes almost everywhere, hence
on $K$, a contradiction. In particular for vector polynomials
in the same degree bound,
\begin{equation}\label{nh:sublevel}
 \sup_{\|P\|_{\infty,K}=1}\mu\{\|P\|\le u\}
                     \longrightarrow0\quad(u\downarrow0).
\end{equation}
Otherwise take a uniformly converging subsequence and apply
\eqref{nh:zero} to a nonzero coordinate of its limit.

Apply \eqref{nh:sublevel} to $(f-g)/\rho$. For any $\eta>0$
and all sufficiently small $\rho>0$, we can discard mass
less than $\eta$ from $\mu|_A$ in each of the two copies
and keep disjoint compact images. Indeed first restrict to
$A\cap K_\rho$, then in the second copy keep only points
with $\|f-g\|\ge u\rho$ for a sufficiently small fixed $u>0$.
Equation~\eqref{nh:common} rules out a common image. The
bounds depend only on $L$, the degree, $\mu$ and $\eta$.

We give the counting argument explicitly. Fix a threshold
$a>0$ for common mass with $\nu$ on this patch. Choose an
integer $N$ with $Na/2>\nu(\mathbb R^m)$ and set
$\eta=a/(2N)$. A sufficiently small ball in parameter space
cannot contain $N$ distinct restrictions reaching the
threshold. Otherwise apply the preceding construction to
each pair, intersecting the retained compact sets for each
fixed map. Each of the $N$ final images has $\nu$-mass at
least $a-(N-1)\eta>a/2$, by testing a common submeasure
on that image. They are pairwise disjoint, a contradiction.
This proves the translation assertion too, since all shifts
reaching a positive threshold lie in a bounded set by
compactness of $K$ and finiteness of the target measure.

Finally fix an admissible polynomial $f$. Some maximal minor
of its derivative is nonzero at a point of $K$, hence almost
everywhere by \eqref{nh:zero}, applied with a suitable degree.
At every such point the restriction to a small closed ball
is bi-Lipschitz, by projecting to those $d$ output coordinates
and using the inverse function theorem. Finitely many such
compact patches in $K$ cover all but $b/2$ of $\mu$.
On the finite-dimensional space of restrictions of bounded
degree the Lipschitz seminorm on $K$ is bounded by a constant
times the uniform norm. Thus on those same patches every
sufficiently close restriction satisfies the two metric
inequalities with a common $L$. If there are $J$ patches,
common mass at least $b$ forces common mass at least
$b/(2J)$ on some patch by subadditivity in the first measure.
Apply the counting argument with that threshold and shrink
the neighbourhood once more. This proves local finiteness
and the compact assertion, uniformly under a bound on the
mass of $\nu$. Second countability, followed by a union
over integer degree bounds and reciprocal integer thresholds,
proves countability.
\end{proof}

\section{Recovering a point from a projection}\label{nh:quotient}

Here is a use of the infinite-mean theorem where all the
dimensions are zero. In Example~\ref{nh:squarelaw} the point
law has support an entire square. The projection $x+t y$
determines the point almost surely for every fixed irrational
$t$, whereas for each rational $t$ the conditional laws on
the lines have no atoms. The distinction is detected by
finite words.

The almost-every-direction assertion by itself follows from
the probabilistic injective projection theorem of
Bara\'nski, Gutman and \'Spiewak
\cite[Corollary~3.4]{BGS}, also stated in
\cite[Theorem~1.3]{BGSR}. Apply it on a full-measure Borel
set of Hausdorff dimension zero. It is the dimension of
this set that matters there, even when the topological
support has interior. Here we determine individual directions
and quantify the failure of recovery.

Keep the hypotheses and natural logarithms of
Section~\ref{sg:unbounded}, taking the letters iid. Discard
letters of probability zero. Write $b_w=f_w(0)$ and let $V$
be a linear subspace with finite orbit
\[
    \mathcal V=\{U_w^{-1}V:w\text{ a finite word}\},
         \qquad m=|\mathcal V| .
\]
Include the empty word. Write $\pi_D$ for orthogonal projection
onto $D^\perp$, so $D$ denotes the \emph{kernel}. Set
$Z_D=\pi_D Y$ and let $K$ be the support of the point law. We retain the linear tail $\mathcal T_M$.
The formula applies to any linear observation with kernel $V$
by changing coordinates on the range.

\begin{thm}\label{nh:criterion}
For $D\in\mathcal V$ put
$\lambda(D)=I(A_0;Y\mid Z_D,\mathcal T_M)$. Then
\begin{equation}\label{nh:price}
 \lim_n\frac1n H(f_{W_n}\mid \pi_V b_{W_n},M_{W_n})
         =\frac1m\sum_{D\in\mathcal V}\lambda(D).
\end{equation}
The following are equivalent.
\begin{enumerate}
\item The limit is zero.
\item The point $Y$ can be recovered almost surely from
$(Z_V,\mathcal T_M)$.
\item There are no equal-length words $v,w$ with
\begin{equation}\label{nh:hidden}
            M_v=M_w,\qquad 0\ne b_v-b_w\in V .
\end{equation}
\end{enumerate}
If \eqref{nh:hidden} holds for some such pair, the conditional
law of $Y$ given $(Z_V,\mathcal T_M)$ is almost surely
nonatomic. If $h_{\rm lin}=0$, all assertions hold with the
linear tail omitted.
\end{thm}

\begin{proof}
Abbreviate $Z=Z_V$, $C_n=(\pi_V b_{W_n},M_{W_n})$ and
$\mathcal D=\sigma(Z)\vee\mathcal T_M$. We first prove
\begin{equation}\label{nh:smallproj}
                          H(C_n\mid\mathcal D)=o(n).
\end{equation}
Consider the chain $V_j=U_{W_j}^{-1}V$. Its transitions
act by permutations on the finite orbit. Their inverses
are positive powers there, so the chain is irreducible.
Let $T_k$ be the $k$th positive return to $V$ and
$e=\E T_1<\infty$ (a path to $V$ with a uniform positive
chance in bounded time suffices). The return words are iid,
of entropy $e H(A_0)$ by the stopped word probabilities.
Their lengths have finite second moment and
$\E|T_k-ke|=O(\sqrt k)$.

Each complete return $w$ induces a similarity on $V^\perp$,
\[
                 z\mapsto\pi_V b_w+M_w z .
\]
The translation parts are uniformly bounded, the contraction
bound persists, and the mean loss is infinite already on
the first letter. The point of the return system is $Z$.
Theorem~\ref{nh:main} on that system yields
\[
      H(\pi_V b_{W_{T_k}}\mid Z,M_{W_{T_k}})=o(k),
\]
since the full matrix gives its restriction. For $V^\perp=0$
the displayed bound is immediate.

Take $k=\lfloor n/e\rfloor$. Give $T_k$ and the letters
between $n$ and $T_k$, in either order of the two times.
The cost is at most
\[
       H(T_k)+H(A_0)\E|T_k-n|=o(n).
\]
Indeed $H(T_k)=O(\log(n+1))$ by comparison with a geometric
law of the same mean. Given the length, use product
probabilities for the intervening word. Whether a given
letter is charged is known just before it is read, so the
expected cross entropy is the second term. From this report
and $M_{W_n}$ we have $M_{W_{T_k}}$. Given also the projected
translation at $T_k$, right composition or right cancellation
by the intervening word supplies $\pi_V b_{W_n}$.
Since $H(M_{W_n}\mid\mathcal T_M)=o(n)$ by the argument for
Corollary~\ref{nh:boundary}, this proves \eqref{nh:smallproj}.

Given $C_n$, the pair consisting of $Z$ and the linear tail
is generated by the independent suffix. In particular
$I(W_n;\mathcal D)=H(C_n)-H(C_n\mid\mathcal D)$.
With the whole product in place of $C_n$ the analogous
identity holds for $\mathcal E=\sigma(Y)\vee\mathcal T_M$,
and $H(f_{W_n}\mid\mathcal E)=o(n)$ by
Corollary~\ref{nh:boundary} and its proof. Subtract to get
\[
 I(W_n;Y\mid\mathcal D)
          = H(f_{W_n}\mid C_n)+o(n).
\]
On the other hand the chain rule gives exactly
\begin{equation}\label{nh:state}
       I(W_n;Y\mid\mathcal D)=\sum_{j=0}^{n-1}\E\lambda(V_j).
\end{equation}
Given a prefix, undo its invertible product on $Y$ and
its orthogonal change of coordinates and scaling on the
observed quotient. The linear tail is equivalent there to
the tail for the suffix, as in Corollary~\ref{nh:boundary}.
The remaining letters have their original law. The Ces\`aro
occupation probabilities converge to $1/m$ even in the
periodic case. This proves \eqref{nh:price}.

If the limit vanishes, all $\lambda(D)$ vanish. Increase $n$
in \eqref{nh:state} to see that $Y$, a function of the
whole future, is $\mathcal D$-measurable. Recovery conversely
makes the left side zero. In the absence of \eqref{nh:hidden}
the report $C_n$ determines the whole product at every $n$,
which also gives zero.

Suppose now that \eqref{nh:hidden} holds. Take any measurable
guess for the point based on $\mathcal D$, using a countable
generating variable for the linear tail modulo null sets.
Following any prefix with $V_j=V$, put either $v$ or $w$
next and then use the same infinite suffix in both cases.
All sufficiently late linear positions agree exactly, and
the two projected points agree. The original points differ
by the prefix matrix applied to $b_v-b_w$. For almost every
suffix at most one guess is correct. Thus the conditional
success probability at each such prefix is at most
$1-\min(p_v,p_w)$, where $p_v,p_w$ are the word probabilities.
These prefixes recur infinitely often. Martingale convergence
of the conditional success probabilities forces success
probability zero.

For clarity, a positive chance of atoms would give a guess
of positive success probability. Encode the point by a
Borel injection into $[0,1]$ with Borel inverse on its image.
Some rational quantile of the conditional law must hit an
atom on a set of positive probability, since every jump
straddles a rational. Invert this quantile there, using a
fixed default elsewhere. This proves the nonatomic assertion.
The last statement follows from Corollary~\ref{nh:boundary}.
\end{proof}

The proof gives a quantitative test. Let $v,w$ in
\eqref{nh:hidden} have length $j$ and take $l\ge0$ so that
$q^{j+l}\operatorname{diam}K<\|b_v-b_w\|$.
Write $H_2$ for binary entropy in nats and put
$\Delta=(p_v+p_w)H_2(p_v/(p_v+p_w))$. Then
\begin{equation}\label{nh:witness}
              \frac1m\sum_{D\in\mathcal V}\lambda(D)
                         \ge \frac{\Delta}{m(j+l)}.
\end{equation}
Indeed, partition the length $j+l$ words into pairs $vu,wu$
with $|u|=l$, and the remaining singletons. Given a pair,
the two choices have identical laws of the projected point
and linear tail but disjoint point sets. The pair label is
a function of the word. Its contribution to the chain rule
is nonnegative and the remaining information is $\Delta$.
Hence the sum in \eqref{nh:state} at $n=j+l$ is at least
$\Delta$, and is at most $(j+l)\sum_D\lambda(D)$.

\subsection{How accurately can the point be guessed?}

A hidden pair gives more than the absence of atoms. The
accuracy of any estimator can be bounded at the contraction
scale of the actual word. Write $r_w=\|M_w\|$ and use
$\mathcal D=\sigma(Z_V)\vee\mathcal T_M$ as above.

\begin{thm}\label{nh:decay}
If \eqref{nh:hidden} holds, there are $L\ge1$,
$\gamma>0$ and $0<\kappa<1$ such that for all $n\ge1$
and all $\mathcal D$-measurable guesses $G$,
\begin{equation}\label{nh:randomrisk}
       \Pr\{\|Y-G\|\le\gamma r_{W_{nL}}\}\le\kappa^n.
\end{equation}
For $t\ge0$ put $A(t)=\sup_G\Pr\{\|Y-G\|\le\gamma e^{-t}\}$.
With $S_L=-\log r_{W_L}$ we have
\begin{equation}\label{nh:fixedrisk}
        A(t)\le\sum_{k\ge1} k\kappa^{k-1}\Pr\{S_L>t/k\}.
\end{equation}
In particular if $\Pr\{\ell_{A_0}>t\}\le C(1+t)^{-a}$
for some $a>0$, then $A(t)=O((1+t)^{-a})$.
These estimates use just the iid, uniform contraction,
bounded translation and finite orbit assumptions. Neither
an entropy assumption nor a loss moment is needed.
\end{thm}

\begin{proof}
At state $D\in\mathcal V$ call two tapes equivalent if
their $Z_D$ agree and all sufficiently late linear products
agree at the same times. A guess from the observation has
a version constant on each equivalence class. Indeed a
linear tail event has representatives in every late position
field. The limsup of these representatives is unchanged by
an eventual equality. Use countably many tests for a
measurable guess, replacing the needed tail events as above.
Equivalently use the class of events agreeing modulo null
sets with invariant Borel events, which is a sigma field.
Such versions suffice even for completed fields.

For each $D$ choose a word $a_D$ with $U_{a_D}^{-1}D=V$.
Take blocks of a common length $L$. At state $D$ distinguish
the two blocks
\[
                 v_D=a_D v c_D,\qquad w_D=a_D w c_D ,
\]
where $c_D$ is a fixed padding of length at least $l$ as
in \eqref{nh:witness}. Their linear parts are equal. With
a common suffix they give equivalent tapes, and even with
arbitrary suffixes their point sets have distance bounded
below by
\[
 r_{a_D}\big(\|b_v-b_w\|-q^{j+l}\operatorname{diam}K\big).
\]
Choose $2\gamma$ smaller than the minimum of these positive
bounds. Take $\delta=\min_D\min(p_{v_D},p_{w_D})>0$ and
$\kappa=1-\delta$. After a block $u$ the new state is
$D_u=U_u^{-1}D$. Equivalent tails at $D_u$ give equivalent
tapes at $D$ after prepending $u$.

For \eqref{nh:randomrisk} bound the probability of any
measurable set on which equivalent tapes $x,y$ satisfy
\[
       \|Y(x)-Y(y)\|\le
           \gamma\big(r_{W_{nL}(x)}+r_{W_{nL}(y)}\big).
\]
The success set has this property. At $n=0$ use the bound
one. Restricting such a set to an initial block and deleting
that block gives the property at $n-1$ and the new state,
by similarity. The two sets of tails at the distinguished
blocks are disjoint. Their union still has the property at
$n-1$, since equivalent tails from opposite branches would
give equivalent tapes at distance greater than $2\gamma$.
By induction their probabilities therefore sum to at most
$\kappa^{n-1}$. Weight the two together by the larger of
their probabilities as blocks, charging every other block
its usual weight. The total weight is at most $\kappa$,
as claimed.

For fixed precision let $B_D(t)$ be the supremal probability
of a measurable set on which equivalent tapes have point
distance at most $2\gamma e^{-t}$. Use the upper bound one
at negative $t$. For $t\ge0$ the identical restriction and
union argument gives
\[
 B_D(t)\le \sum_{|u|=L} p_D'(u)\, B_{D_u}(t+\log r_u),
\]
where $p_D'$ is the block law with the less probable
distinguished block deleted, breaking ties arbitrarily.
Both distinguished blocks have the same contraction ratio
and the same next state. Each row has mass at most $\kappa$
and is dominated by the original block law.

Iterate until the total loss exceeds $t$. This takes at
most $1+\lfloor t/(L\ell_*)\rfloor$ steps. If the first
crossing is on step $k$, some step has loss greater than
$t/k$. For each of the $k$ possible locations, charge this
step its original tail probability and all others a factor
$\kappa$ each, summing backwards over steps. This proves
\eqref{nh:fixedrisk}. Under the stated power bound the tail
is at most $CL(1+t/(kL))^{-a}$. The geometric weights absorb
the resulting factor $k^a$.
\end{proof}

For instance let $\mu_{\mathcal D}$ denote the conditional
point law. Drawing an independent guess from this law given
$\mathcal D$ is allowed in \eqref{nh:randomrisk} by conditioning
on its auxiliary random seed. It follows by Markov's inequality
and Borel--Cantelli that, almost surely for all large $n$,
\[
 \mu_{\mathcal D}\big(\overline B(Y,\gamma r_{W_{nL}})\big)
                              \le \kappa^{n/2}.
\]
An exponential estimate in the \emph{number of letters} is
consistent with dimension zero when the mean loss is infinite.

\begin{ex}\label{nh:squarelaw}
Choose two independent fair bits $B,C$, and independently
$J\ge1$ with $\Pr(J=j)=1/(j(j+1))$. Use
\[
                     f(x)=(B,C)+2^{-J}x
                          \quad (x\in\mathbb R^2).
\]
The support is $[0,2]^2$. Every image lies in this square,
and using just $J=1$ gives every dyadic subsquare at the
corresponding level. The linear entropy rate vanishes.
A difference of finite translations has dyadic rational
coordinates, so a projection $x_1+t x_2$ for irrational $t$
cannot hide a nonzero such difference. For $t=a/b$ with
integers $a,b$, $b\ne0$, take words of a sufficiently large
length $n$ with every $J=1$. Their translation grid realizes
the difference $2^{1-n}(a,-b)$, with equal linear parts.
This proves the announced dichotomy, also giving nonatomic
fibres for the projection onto the second coordinate.
The exceptional directions are dense. The null set in the
recovery assertion may depend on $t$.

In fact for each fixed rational $t$, as $\rho\downarrow0$,
\begin{equation}\label{nh:squareaccuracy}
 \sup_g\Pr\{\|Y-g(Y_1+tY_2)\|\le\rho\}
                           \asymp_t\frac1{\log(1/\rho)},
\end{equation}
where $g$ ranges over Borel maps. The upper bound follows
from \eqref{nh:fixedrisk} since $\Pr(J\ge j)=1/j$.
For the lower bound always guess the origin. The event
that the first digit is $(0,0)$ and
$J\ge\lceil\log_2(2\sqrt2/\rho)\rceil$ suffices. At every
fixed irrational $t$ the same supremum is one even at
zero error.
\end{ex}

In dimension $d$, take all vectors of digits
$\{0,\ldots,q_0-1\}^d$ in an integer base $q_0\ge2$,
each of positive probability, with the same independent $J$
and ratio $q_0^{-J}$. The support is $[0,q_0]^d$. The test
for any linear observation with kernel $V$ becomes
\[
         \text{almost sure recovery}
                    \quad\Longleftrightarrow\quad
                    V\cap\mathbb Z^d=\{0\}.
\]
Indeed all translations are rational, and the shortest
jumps alone at level $n$ give all vectors in
$q_0^{1-n}\{0,\ldots,q_0^n-1\}^d$. To realize an integer
direction subtract the negative part from the positive part
coordinate by coordinate in this grid. If the test fails,
almost all conditional laws are nonatomic.

The accuracy statement has the same extension and allows
dependence between the digit and the jump within a letter.
Suppose every combination has positive probability and
$\Pr(J\ge k+1)=1/(k+1)$ for $k\ge0$. For a kernel meeting
the lattice nontrivially there is a constant $C$ such that
\[
 \frac{1}{q_0^d(k+1)}
 \le\sup_g\Pr\{\|Y-g(\pi_VY)\|_\infty\le q_0^{-k}\}
 \le\frac{C}{k+1}.
\]
For the lower bound choose the most probable first digit
on the event $J\ge k+1$. For the upper bound apply
Theorem~\ref{nh:decay} in the maximum norm (all maps have
scalar linear part), or change norms by a constant.
An alternative direct induction helps explain why no
$\log k$ is lost. At precision $\gamma q_0^{-k}$ discard
blocks with total jump greater than $\theta(k+1)$,
where $0<\theta<1-\kappa$. By a union bound these blocks
cost at most $L^2/(\theta(k+1))$. For the others the next
integer index $k'$ is smaller than $k$ and satisfies
$k'+1\ge(1-\theta)(k+1)$. Under the inductive estimate
$M/(k'+1)$ the merged contribution is at most
$\kappa M/((1-\theta)(k+1))$. Choose $M$ large enough
to absorb the discarded contribution. A fixed shift of
$k$ then removes $\gamma$.

The linear tail can matter even if the observation is
constant. Using the matrices of Example~\ref{nh:rotations},
assign each possible letter its own rotation in a free
semigroup. Take $R_0^j R_1$ for letter
$j\ge1$, scalar $2^{-j}$, probability $1/(j(j+1))$ and
translation $e_1$ for $j=1$ and zero otherwise. The
prefix-free bit codes determine all letters from each
linear product: its norm gives the scalar, and the rotations
generate a free semigroup. Indeed the proof modulo five
also rules out a nonempty word giving the identity, after
clearing denominators. The tail therefore recovers the
nonconstant point while the constant projection alone cannot.

\subsection{Common mass for projections of arbitrary rank}

We return to the question in Theorem~\ref{nh:deformations}.
There the local inverse was needed to turn proximity of two
images into proximity of two inputs. When the \emph{image law}
itself satisfies \eqref{nh:gaps}, no inverse is needed.

\begin{lem}\label{nh:fixed}
Let $f,g_i:K\to\mathbb R^m$ be continuous maps on the compact
support of a probability $\mu$, with
$0<\rho_i=\|g_i-f\|_{\infty,K}\to0$. Suppose the law
$\alpha=f_*\mu$ has the property \eqref{nh:gaps} for $C=1$,
and
\[
 \lim_{u\downarrow0}\limsup_i
       \mu\{x:\|g_i(x)-f(x)\|\le u\rho_i\}=0 .
\]
Then for every fixed finite measure $\nu$,
$c((g_i)_*\mu,\nu)\to0$.
\end{lem}

\begin{proof}
Take compact sets $B_i$ for $\alpha$ as in \eqref{nh:gaps}
at scale $\rho_i$. Write $\beta_i=(g_i)_*\mu$.
If $f(x),g_i(x)$ both belong to $B_i$, their distance is at
most $\epsilon_{\rho_i}\rho_i$. Hence $\beta_i(B_i)\to0$
while $\alpha(B_i^c)\to0$. This already treats $\nu=\alpha$.

Fix $\epsilon>0$ and choose $L$ so large that
$\nu(\mathbb R^m)/L<\epsilon$. By Hahn decomposition take
a Borel set $E$ on which $\nu\ge L\alpha$, with
$\nu\le L\alpha$ off $E$. Take compact $J\subset E$ with
$\nu(E\setminus J)<\epsilon$. Then
$\limsup_i\beta_i(J)\le\alpha(J)<\epsilon$ by uniform
convergence and closedness. Consequently
\[
 c(\beta_i,\nu)
 \le\beta_i(B_i)+\beta_i(J)+\nu(E\setminus J)+L\alpha(B_i^c).
\]
Let $i$ tend to infinity and then $\epsilon$ to zero.
\end{proof}

\begin{cor}\label{nh:affine}
In the iid setting of Theorem~\ref{nh:main}, suppose the
orthogonal parts generate a finite group. Fix a finite measure
$\nu$ on $\mathbb R^m$. Among \emph{all} affine maps
$f:\mathbb R^d\to\mathbb R^m$, modulo agreement on $K$,
only finitely many have $c(f_*\mu,\nu)\ge b$ for a given
$b>0$. In particular only countably many images fail to be
singular to $\nu$.
\end{cor}

\begin{proof}
The law of any fixed affine image has \eqref{nh:gaps}.
For a nonconstant linear part return to its kernel as in
the proof of Theorem~\ref{nh:criterion}. Apply
Lemma~\ref{nh:denoise} on the quotient and follow by the
fixed bi-Lipschitz affine map on the range. The same gap
property holds trivially for a point mass.

Use the finite-dimensional space of affine restrictions,
with the uniform norm on $K$. An unbounded sequence admits
a subsequence with norms tending to infinity and normalized
restrictions converging to a unit vector in this space.
By \eqref{nh:zero} the image norms tend to infinity at
almost every point. Their common masses with $\nu$ tend to
zero, by first testing on a large ball and then exhausting
the target. An infinite bounded sequence of distinct
restrictions has a convergent subsequence. Apply
Lemma~\ref{nh:fixed} with its limit, using \eqref{nh:sublevel}.
Both alternatives preclude infinitely many maps at a positive
threshold.
\end{proof}

More generally the same conclusion holds on any closed
family of affine restrictions each of which has a representative
with finite kernel orbit. On the full class with finite
kernel orbit the positive-common-mass assertion still gives
countability. Indeed for each admissible map the lemma
excludes every other map sufficiently near it at a fixed
threshold. A discrete subset of a second countable space is
countable. No uniform bound on return times across the family
is needed.

\section{Dimension with a rank drop}\label{sg:geometry}

Let a finite family of strict affine contractions be sampled
independently with positive probabilities. Let $X$ be the
point of the infinite word and $\mu$ its law. Work on
$E=\operatorname{aff}\operatorname{supp}\mu$, which each map
preserves. All products, ranks and rates of
Section~\ref{sg:tail} refer to restrictions to this space.
In particular it is the entropy of the \emph{actual maps}
on $E$ that enters the answer. For work on the dimensions
of planar self-affine sets with singular maps see
\cite{KNsing,BKsing}. Here we consider the measure and allow
arbitrary coincidences of products.

The endpoint $r=0$ has a useful version beyond affine systems.

\begin{prop}\label{sg:zero}
Let iid letters of finite Shannon entropy act by measurable
maps on a separable metric space. If a word of positive
probability gives a constant map, there is a unique
stationary probability. It has finite Shannon entropy and is
exact dimensional of dimension zero. The entropies of the
length-$n$ products are bounded uniformly in $n$.
\end{prop}

\begin{proof}
Divide the tape into disjoint blocks the length of the given
word. Stop at the end of the first matching block. The
stopped word $W_S$ has entropy $\E S$ times the letter entropy.
For every input the successive products give the same point
from this time on. Its law is stationary by deleting the
first letter and using independence. Applying the products
to an independent point with any stationary law shows
uniqueness by bounded convergence. Both the point and
every fixed-length product are functions of $W_S$, so their
entropies are bounded by $H(W_S)$. At every atom ball masses
are bounded below by its mass.
\end{proof}

Take $B,F,U_i,T_u$ as above, and give $F$ Euclidean
coordinates. Let $C_u$ be the linear part of $T_u$. If
$r\ge2$ assume
\begin{enumerate}[label=(\roman*)]
\item the positive-determinant words generated by
$C_u/|\det C_u|^{1/r}$ are Zariski dense in $\SL_r(\R)$,
\item $\E\|C_{U_1}^{-1}\|^\tau<\infty$ for some $\tau>0$.
\end{enumerate}
For $r\le1$ there are no additional hypotheses.
Write $-c_i$, in decreasing order, for the limiting base-two
logarithmic singular values per letter of the original
products, up to index $r$. We allow $c_1=\infty$ if $r=1$.

\begin{thm}\label{sg:main}
The measure $\mu$ is exact dimensional.
If $r=0$, the point has finite entropy and $h=\lambda=0$.
If $r>0$, the measure has no atoms and $0<\lambda\le h$.
For $r>0$ we have, using $h/\infty=0$ if $r=1$,
\begin{align}
 \lambda&=\min\left(h,\sum_{i=1}^r c_i\right),&
 D=\dim\mu&=\sum_{i=1}^r
  \min\left(1,\frac{(h-\sum_{k<i}c_k)_+}{c_i}\right).
 \label{sg:dim}
\end{align}
The point generates the position tail precisely when
$h\le\sum_{i=1}^r c_i$. In particular if $r=1$ and $c_1=\infty$,
then $D=0$ but the point generates the position tail.

When $0<D<r$, the point determines all the limiting leading
left singular subspaces of dimensions $1,\ldots,r$.
The affine plane $L$ itself is readable from $X$ for
every $r$.
\end{thm}

\begin{proof}
For $r=0$ apply Proposition~\ref{sg:zero} and use $0\le\lambda\le h$.
Suppose $r>0$. An atom would give a positive chance of an
exact guess. By Theorem~\ref{rec:atoms}, on the initial
word giving $B$ the point would be a constant almost surely.
But $B_*\mu$ spans $F$ of dimension $r$. The same theorem
gives $\lambda>0$, and Proposition~\ref{rec:retain} gives
$\lambda\le h$.

The variable $Y=BX$ has law $\nu=B_*\mu$ and satisfies
$Y=T_{U_1}Y_{S_1}$. The returns are uniformly contracting and
have uniformly bounded translations in fixed coordinates,
since all original finite products move each fixed point
a bounded distance. Thus $\nu$ is the point law of the
return system, with no common fixed point by its affine span.
Moreover
\begin{equation}\label{sg:mix}
             \mu=\sum_u\Pr(U_1=u)\,u_*\nu .
\end{equation}
An exact dimension of $\nu$ is also an exact dimension of
$\mu$. In fact use only that $B$ and all $u$ are nonexpanding.
For $x=u y$ with $y$ sampled from $\nu$ and $p_u=\Pr(U_1=u)$,
\[
  p_u\,\nu(\mathbb B(y,t))\ \le\
     \mu(\mathbb B(x,t))\ \le\ \nu(\mathbb B(Bx,t)).
\]
The lower bound uses the single summand in \eqref{sg:mix}
and the upper bound uses $B_*\mu=\nu$. Both $y$ and $Bx$ are
typical for the exponent of $\nu$, the latter because
$p_u\,u_*\nu\le\mu$. This argument requires neither disjoint
components nor differentiation.

Let $A_n$ be the linear part of $P_n$.
On exterior powers of orders $1\le i\le r$ we have
\[
 \|\textstyle\bigwedge^i A_{S_j}\|
 \asymp_{B,L,i}
 \|\textstyle\bigwedge^i(C_{U_1}\cdots C_{U_j})\|.
\]
Use \eqref{sg:bridge}, a fixed right inverse on the direction
of $F$ and the inverse of $B|_L$. The comparison constants
are finite for each sample and do not depend on $j$.
For $r\ge2$ the return exponents exist and are finite by
the moment hypothesis. For $r=1$ use the strong law on
the nonnegative logarithmic losses, with truncation if
their mean is infinite. Since $S_j/j\to a$, $S_{j+1}/S_j\to1$
and the norms on the left decrease between returns, this
also proves existence for the original products. The return
costs are $ac_i$, and the original costs are strictly positive.

In rank one one can avoid choosing either inverse in the
comparison. Put $\rho_i=\|C_{U_i}\|$. The identity
$B P_{S_j}=Q_j B$ and the fact that $Q_j$ is a similarity
give
\begin{equation}\label{sg:direct}
  \prod_{i=1}^j\rho_i\ \le\ \|A_{S_j}\|\
    \le\ \prod_{i=2}^j\rho_i .
\end{equation}
Indeed, take Lipschitz constants on both sides and cancel
the positive Lipschitz constant of $B$. For the upper bound
write $P_{S_j}=U_1 T_{U_2}\cdots T_{U_j}B$, writing $U_1$
also for the unmarked product. The two bounds differ by a
single sample-dependent factor for all $j$. The argument
works for nonexpanding maps of metric spaces whenever the
return maps act by similarities and $B$ is nonconstant.

For $r\ge2$ apply Theorems~\ref{ff:affine} and~\ref{ff:exact}
to the return walk. For $r=1$ and $c_1<\infty$ apply
Theorem~\ref{sg:sim}. The entropy of a run is finite and
the entropy rate of its products is $ah$.
In both applications first-step information is
$I(U_1;Y)$, since under the iid law a run affects the point
only through its map. Divide the rates by $a$ and use
\eqref{sg:lift}. This proves \eqref{sg:dim}.

For $r=1$ and $c_1=\infty$, apply Theorem~\ref{nh:main}
on the iid return tape, converting to bits throughout. The
line has zero linear entropy rate. Thus $\nu$ has dimension
zero and $I(U_1;Y)=ah$. Now \eqref{sg:lift} gives
$\lambda=h$ even in this case, and the ball comparison gives
dimension zero for $\mu$.

To read $L$, observe that each summand in \eqref{sg:mix}
charges no proper affine subspace of its own plane.
For $r\ge2$ use Lemma~\ref{ff:jet} for the return walk.
For $r=1$ use absence of atoms, which passes to $\nu$ by
\eqref{sg:mix}. The countable family of distinct planes
therefore identifies $L$ at almost every point of $\mu$.
For $r=0$ we have $L=\{X\}$. The assertion about the tail
now follows from \eqref{sg:lift} and \eqref{sg:dim}.

Finally the leading $r$-space is the direction of $L$ from
the first mark onwards. For $i<r$ the return spectrum has
a gap at $i$. The leading left $i$-space along $S_j$ tends
to the image of the return limiting $i$-space under the
linear part of $(B|_L)^{-1}$. To see this, on the $i$th
exterior power divide the return product by its norm.
Its distance from the leading rank-one term tends to zero.
The fixed right factor is surjective and the fixed left
factor injective, so the leading term after multiplication
remains bounded away from zero. Between $S_j$ and $S_{j+1}$
the additional right factor has norm at most one on every
exterior power. The remainder relative to the norm at the
intermediate time is still exponentially small by the gap
and the already proved limits, since $S_{j+1}-S_j=o(j)$.
When $D<r$ Theorem~\ref{ff:affine} reads the return flag
from $BX$, giving the assertion.
\end{proof}

\subsection{Checking the moment and the dimension of an image}

If the original linear parts have real algebraic entries,
condition (ii) is automatic. Work in a fixed number field.
The direction of $F$ has an algebraic basis, and a fixed
algebraic left inverse gives coordinates in that basis.
For a word of length $n$ the entries of its restriction have
denominators cleared by $M^{n+1}$ for some integer $M$, in
the sense of algebraic integers. Under every embedding the
cleared entries are bounded by $K^{n+1}$ for a fixed $K$.
The nonzero determinant after clearing is therefore bounded
below exponentially in the given embedding, by taking its
field norm. Cofactors give the required exponential upper
bound on the inverse, also after a fixed change to orthonormal
coordinates. The length of a return has an exponential tail.
This observation gives a finite logarithmic moment also for
$r=1$. For a system initially presented in a larger ambient
space one may use this argument whenever the direction of
the working space $E$ has an algebraic basis. This holds in
particular for algebraic affine maps, by spanning with
differences of their periodic points, which are dense in
the support.

\begin{cor}\label{sg:analytic}
Let $g:E\to\R^k$ be real analytic and set
\[
   d_g(L)=\min\big(D,\max_{x\in L}\operatorname{rank}
                                  D(g|_L)(x)\big).
\]
The local dimension of $g_*\mu$ at $g(X)$ is $d_g(L)$
almost surely. Thus this image is exact dimensional if and
only if the displayed value is almost surely constant.
For every fixed $y$ the distance law is exact dimensional
of dimension $\min(1,D)$.
\end{cor}

\begin{proof}
Apply Theorem~\ref{ff:analyticpoint} on each component of
\eqref{sg:mix} for $r\ge2$. For $r=1$ a nonconstant restriction
is locally bi-Lipschitz outside a discrete set of zero mass,
and a constant one is immediate. Use countably many local
pieces and differentiate their image measures against the
full image measure. The density is finite and positive almost
everywhere for the corresponding piece.
For $r=0$ use countable support. For distances apply the
formula to squared distance, nonconstant on every plane of
positive dimension, and take square roots away from zero.
\end{proof}

\begin{ex}\label{sg:axes}
With equal probabilities take
\[
       (x,y)\longmapsto ((x+y)/3,0),\qquad
       (x,y)\longmapsto (0,(2+x+y)/3).
\]
Both operator norms are $\sqrt2/3$. The sum of the coordinates
has the usual middle-thirds law and the first letter chooses
the axis. Reading the sum of the coordinates of each product
at zero distinguishes all words of a fixed length. Thus
$h=1$ and $D=1/\log 3$. Projection onto the second axis
has an atom of mass $1/2$ and a continuous part of dimension
$D$. The sum itself encodes every digit.
\end{ex}

\begin{ex}\label{sg:layers}
The correction in \eqref{sg:lost} can attain its upper bound
even for a non-atomic point law. Take four maps of the plane
with equal probabilities
\[
             f_{ij}(x,y)=((2i+x)/3,j),\qquad i,j\in\{0,1\}.
\]
The point gives all the first-coordinate digits and only the
first second-coordinate digit. At each $n\ge1$ we have
\[
    H(P_n)=I(W_n;X)=n+1,\qquad H(L)=1.
\]
Indeed the second coordinate identifies which of the two
horizontal lines contains the point. To invert a nonempty
prefix one needs exactly the next second-coordinate digit.
It is still a fair bit at any positive integrable stopping
time, so $I(W_\sigma;X)=\E\sigma+1$ at every such time.
\end{ex}

\begin{ex}\label{sg:inf}
Positive exact-product entropy and absence of atoms can
coexist with dimension zero even with just two letters.
Take
\[
       f_0(x,y)=(x/3,0),\qquad
       f_1(z)=e_1+\tfrac13 R_\theta z,
\]
where $R_\theta$ is a rotation and the probabilities are equal.
Choose $\theta$ so that no $\cos(n\theta)$ vanishes, $\sin\theta$
is nonzero, all distinct words of equal length give different
maps, and
\[
               |\cos(n\theta)|<2^{-4^n}
                      \quad\text{for infinitely many }n.
\]
Indeed the last condition is a countable intersection of
dense open sets by the spacing of the zeros. The other
exclusions are countable. For each pair of words the difference
of first coordinates at zero is a trigonometric polynomial
nonzero at $\theta=0$ by ternary expansion. The support spans
the plane since it contains $0,e_1,f_1(e_1)$.
All products have positive rank, as every intervening string
of $n$ rotations between projections contributes a nonzero
cosine. With marker $0$ the return of $n$ ones has probability
$2^{-n-1}$ and ratio $3^{-n-1}|\cos(n\theta)|$. Thus $h=1$
and $c_1=\infty$. In particular the zero-dimensional point
reads the entire position tail in this example.
\end{ex}

\section{Ergodic affine series without inverse moments}\label{sg:ergodic}

There are two ways for a direction to have exponent $-\infty$.
A finite product might kill it. Alternatively the direction
can survive every finite product, with its scale decaying
faster than any exponential. These have the same effect on
dimension but very different effects on information. We
separate them by using two quotients defined by the past.

We return to the setting of Theorem~\ref{dy:affthm}, now
allowing arbitrary linear parts. A direction killed in finite time can still
contribute to the dimension if the law of a single step is
continuous. The formula below isolates its contribution as
a conditional local dimension. The other terms use conditional
information, evaluated in terms of finite coincidences only
in special settings such as Theorem~\ref{sg:main}.
For finite alphabets, including singular
maps, the dimension conclusions are due to Feng
\cite[Theorems~1.3 and 1.4]{Feng}. We allow standard Borel
alphabets, without assuming finite letter entropy or a moment
for the inverse on the directions that survive finite products.

\subsection{Two quotients}

Let $(a_i)_{i\in\mathbb Z}$ be stationary ergodic with
standard Borel letters, $T$ the left shift, $\past$ the past
through time zero, and $W_n=(a_1,\ldots,a_n)$. The affine
map associated to $a_i$ is $x\mapsto A_i x+b_i$ on $\R^d$,
measurably in the letter. Write $G_n=A_1\cdots A_n$ and
$H_n=A_{1-n}\cdots A_0$. Assume
\begin{equation}\label{sg:onlyplus}
 \E\log^+\|A_1\|+\E\log^+\|b_1\|<\infty,\qquad
 \lim_n n^{-1}\log\|G_n\|<0
\end{equation}
almost surely, allowing $-\infty$. In this section we use
base two, including for the quantities of
Section~\ref{rec:increments}. Put
\[
 X=\sum_{n\ge0}G_n b_{n+1},\qquad G_0=1,\qquad
 X^{(n)}=X\circ T^n .
\]
As before the partial sums approximate $X$ with exponentially
small error almost surely. Define
\begin{align*}
 K&=\bigcup_{n\ge1}\ker H_n,\\
 V&=\{v:\lim_n n^{-1}\log\|H_nv\|=-\infty\}.
\end{align*}
Write $s=\operatorname{codim} K$ and $r=\operatorname{codim} V$.
These are constants almost surely with $0\le r\le s\le d$.
For a subspace $U$ write $\pi_U$ for orthogonal projection
onto $U^\perp$, with measurable orthonormal coordinates.
Use
\[
                Z=\pi_K X,\qquad Y=\pi_V X.
\]
Given the past, $Y$ is a projection of $Z$.
We will verify below that the induced actions on both
quotients are invertible and that the action on the second
one has precisely the finite Lyapunov exponents of $G_n$.
Denote these by $\chi_1>\cdots>\chi_\ell$ with multiplicities
$r_j$. Choose the coordinates of $Y$ in blocks $Y_j$ adapted
to the decreasing flag of this quotient as in
Section~\ref{dy:results}. All our projections and frames at
time zero depend only on $\past$.

\begin{thm}\label{sg:general}
Assume \eqref{sg:onlyplus}. Put
\[
   \mathcal B_i=(\past,Y_{\le i}),\qquad
   c_j=I(a_1;Y_j\mid\mathcal B_{j-1}).
\]
Then $c_j\le r_j|\chi_j|$. Given $\mathcal B_i$, the law
of $Y_{i+1:k}$, $0\le i<k\le\ell$, is almost surely exact
dimensional of dimension $\sum_{j=i+1}^k c_j/|\chi_j|$.

Assume in addition
\begin{equation}\label{sg:retained}
                \beta=I(a_1;Z\mid\past)<\infty .
\end{equation}
For $0\le i\le\ell$ set
\[
 D_i=\sum_{j=i+1}^{\ell}c_j/|\chi_j|,\qquad
 \rho_i=\mathcal L(X\mid\mathcal B_i),\qquad
 \eta=\mathcal L(X\mid\past,Z).
\]
The law of $Z$ given $\mathcal B_i$ is almost surely exact
dimensional of dimension $D_i$. For the original point,
almost surely
\begin{equation}\label{sg:weight}
   d_{\pm}(\rho_i,X)=D_i+d_{\pm}(\eta,X).
\end{equation}
Here $d_-$ and $d_+$ denote lower and upper local dimension,
respectively. Empty sums are zero. If $I(a_1;\past)<\infty$
then \eqref{sg:weight} holds also with $i=0$ and $\rho_0$
replaced by the unconditional law of $X$.

The conditional probability $\eta$ is countably supported
almost surely if and only if
\begin{equation}\label{sg:dom}
  \mathcal L(X\mid\past,a_1)\ll\mathcal L(X\mid\past)
                         \qquad\text{almost surely}.
\end{equation}
In this case the last term in \eqref{sg:weight} vanishes.
\end{thm}

Both \eqref{sg:retained} and \eqref{sg:dom} follow from
$I(a_1;X\mid\past)<\infty$ by disintegration and data
processing. For countably many letters \eqref{sg:dom} is
automatic. When $s=r$, \eqref{sg:retained} is automatic too
by the first assertion of the theorem, even with a continuous
letter law. Thus, for instance, when $s=r$ the unconditional
law is exact dimensional of dimension $D_0$ for every iid
countable input satisfying \eqref{sg:onlyplus}, including
ones of infinite entropy.

\subsection{A cut in the middle of a product}

Here is an elementary way to get the needed quotient estimates.
We give the details because the determinant on the first
quotient can have an infinite negative logarithmic moment.

\begin{lem}\label{sg:double}
The spaces $K,V$ are past measurable. For either space $U$,
\[
        A_1^{-1}(U)=U\circ T
\]
where the left side denotes a preimage. On the quotient by
$V$ the induced one-step map has integrable positive logarithms
of both norm and inverse norm. The spectrum there consists of
all finite exponents, with multiplicities. Moreover
\begin{equation}\label{sg:veryfast}
 \lim_n n^{-1}\log\|G_n|_{V\circ T^n}\|=-\infty .
\end{equation}
\end{lem}

\begin{proof}
By subadditivity applied to exterior powers, the exponential
rates $\alpha_j$ of $\|\bigwedge^j H_n\|$ exist and are
constant, with value $-\infty$ allowed. They agree with those
for $G_n$ since the two products have the same law at each
$n$ and both sets of limits exist. Use $\alpha_0=0$.
Let $r_0$ be the largest $j$ with $\alpha_j>-\infty$.
The first $r_0$ singular values have finite logarithmic rates
$\alpha_j-\alpha_{j-1}$ and all the others are
superexponentially small.

To see the filtration directly, take $0<r_0<d$. Let $V_n$
be the space of the last $d-r_0$ right singular vectors of
$H_n$. Write $\sigma_j$ for the $j$th singular value in
decreasing order. The gap is strict eventually, and for every
unit vector $v\in V_n$,
\[
 \operatorname{dist}(v,V_{n+1})
 \le\frac{\|H_{n+1}v\|}{\sigma_{r_0}(H_{n+1})}
 \le\frac{\|A_{-n}\|\sigma_{r_0+1}(H_n)}
           {\sigma_{r_0}(H_{n+1})}.
\]
The last bound is superexponentially small, since
$\log^+\|A_{-n}\|=o(n)$ almost surely. For equal dimensions
the supremum on the left over unit vectors is the norm
distance of the two orthogonal projections. Summation gives
a past measurable limiting space with superexponentially small
error. The product $H_n$ is superexponentially small on this
space, and has at least an exponential lower bound on each
fixed vector outside it by the singular value gap. Thus the
limit is $V$ and $r=r_0$. The cases $r_0=0,d$ follow directly
from the extreme singular values.

The kernels in the definition of $K$ increase and stabilize.
The preimage identities follow by including the rightmost
letter in the products defining the two spaces. They give
injections between the successive quotients. Their dimensions
therefore agree by stationarity and are constant by ergodicity,
so these injections are isomorphisms. The norm on the left
of \eqref{sg:veryfast} has the same law as $\|H_n|_V\|$.
The logarithms are subadditive by invariance, so convergence
to $-\infty$ after division by $n$ holds almost surely as
well as in probability.

Write $\pi=\pi_V$, $\pi_n=\pi\circ T^n$ for the projections
at the two ends and $\bar G_n$ for the induced product,
so $\pi G_n=\bar G_n\pi_n$. Let $\bar\alpha_j$ denote the
rates on the quotient, which again exist by subadditivity.
We have $\bar\alpha_j\le\alpha_j$ by orthogonal compression.
In the middle of $G_{2n}$ insert the projection onto
$(V\circ T^n)^\perp$. This gives
\[
         G_{2n}=G_n\pi_n^*(\bar G_n\circ T^n)\pi_{2n}+E_n,
 \qquad \|E_n\|\le
       \|G_n|_{V\circ T^n}\|\,\|G_n\circ T^n\|.
\]
The error is superexponentially small, also after taking any
fixed exterior power of the two products and subtracting, by
multilinearity. Indeed the product norms grow at most
exponentially by the positive moment and the ergodic theorem.
For $1\le j\le r$, the left exterior norm has finite rate
$2\alpha_j$ per $n$. On the right the shifted quotient norm
has rate $\bar\alpha_j$ in probability. Hence
\[
                    2\alpha_j\le\alpha_j+\bar\alpha_j .
\]
This proves equality at every finite rate. For $r>0$,
$\log|\det\bar G_1|$ has integrable positive part. Its
negative part is integrable too, since otherwise truncation
and the ergodic theorem would give $\bar\alpha_r=-\infty$.
Use $\|\bar G_1^{-1}\|\le
\|\bar G_1\|^{r-1}/|\det\bar G_1|$ to finish.
\end{proof}

To deduce the assertions about $Y$, apply the linear estimates
of Section~\ref{dy:linear} to the induced cocycle on the
quotient by $V$. Its past steps are past measurable, so its
decreasing flag is available from the original past. The
one-step translation there is $\pi b_1$. The maps in the
adapted frame depend only on the original past and $a_1$.
Thus Theorem~\ref{dy:triangular} applies with the \emph{original}
letters and base $\past$, exactly as in the affine-coordinate
argument in that section. This proves the first part of
Theorem~\ref{sg:general} without \eqref{sg:retained}.

\subsection{Lifting through the two quotients}

\begin{lem}\label{sg:graphs}
Let $\pi:\R^d\to\R^s$ be a linear contraction. Suppose
$X=g_W(Z)$ with $\pi g_w(z)=z$, where $W$ is standard Borel
and $g_w:\R^s\to\R^d$ are jointly measurable and Lipschitz
with a finite measurable bound on each Lipschitz constant.
Suppose
\[
 \mathcal L(W,Z)\ll \mathcal L(W)\otimes\mu,\qquad
                  \mu=\mathcal L(Z)
\]
and $\mu$ is exact dimensional of dimension $D$. Put
$\rho=\mathcal L(X)$ and $\eta_z=\mathcal L(X\mid Z=z)$.
Then almost surely
\[
            d_\pm(\rho,X)=D+d_\pm(\eta_Z,X).
\]
\end{lem}

\begin{proof}
Partition the parameters $w$ into countably many sets on
each of which the Lipschitz constants are bounded by some
$L\ge1$. On a set of positive probability, let $\alpha$
be the normalized restriction of $\mathcal L(W)$. First
replace the joint law on this set by $\alpha\otimes\mu$.
Write $\gamma_z$ for the law of $g_w(z)$ with $w$ drawn
from $\alpha$, and $\gamma=\int\gamma_z\,d\mu(z)$.
For $\pi x=z$ and $t>0$,
\begin{align*}
 \mu(\mathbb B(z,t/(2L)))\,\gamma_z(\mathbb B(x,t/2))
  &\le\gamma(\mathbb B(x,t))\\
  &\le\mu(\mathbb B(z,t))\,\gamma_z(\mathbb B(x,(1+L)t)).
\end{align*}
For the upper bound, a point $g_w(z')$ in the middle ball
has $\|z'-z\|<t$ and hence $\|g_w(z)-x\|<(1+L)t$.
For the lower bound use the same Lipschitz estimate in the
other direction. Taking local dimensions proves the formula
for $\gamma,\gamma_z$ wherever the dimension of $\mu$ at
$z$ is $D$ and $x$ belongs to the support of $\gamma_z$.

Now let $\rho'$ be the law of $X$ under the actual joint
law conditioned on this parameter set. Then $\rho'\ll\rho$
and $\rho'\ll\gamma$. The same two dominations hold for
the conditional measures over $\pi$, at $\pi_*\rho'$-almost
every $z$, by disintegration. Differentiation of measures
identifies the local dimensions of $\rho$ and $\gamma$ at
$\rho'$-almost every point, since each agrees with that
of $\rho'$. On the fibres apply the same argument to
$\eta_z$ and $\gamma_z$. This transfers the formula back to
the actual law on this set. Take the countable union.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{sg:general}]
Fix $i$, put $S=\mathcal B_i$, and let $\mu,\nu$ be the
conditional laws of $Z,Y$ given $S$, respectively. Put
$\mu_k=\mathcal L(Z\mid S,W_k)$. We start with the projection
from $Z$ to $Y$. We claim almost surely that
\begin{equation}\label{sg:expense}
 \log\frac{d\mu_k}{d\mu}(Z)=O(k).
\end{equation}
In fact, given the past, $Y_{\le i}$ is a function of $Z$,
so $I(a_1;Z\mid S)\le I(a_1;Z\mid\past)<\infty$. The
initial $i$ blocks update in both directions across each
known step, and so does $Z$. The shifted record contains
the first letter, and $Z$ is coded by the past and future.
Apply Theorem~\ref{rec:sample} with record $S$ and target
$Z$. Here $U_k=0$, so in this application the log likelihood
is simply a stationary sum. The limit after division by $k$
is a finite constant.

Select $R$ so that $\Pr\{\|X\|\le R\}>0$. For two continuations
of the same past and $k$ letters, both having terminal points
of norm at most $R$, we have
\begin{equation}\label{sg:graph}
 \|Z-\widetilde Z\|\le
   \|G_k\|\,\|\bar G_k^{-1}\|\,\|Y-\widetilde Y\|
        +2R\|G_k|_{V\circ T^k}\|.
\end{equation}
Indeed decompose the difference of the terminal points into its
component in $V\circ T^k$ and its orthogonal component. The
latter is recovered from the initial quotient difference by
inverting $\bar G_k$. Omit the first term if $r=0$.

Let $B$ be the dyadic cell of $Y$ at level $n+bk$, and $C$
the dyadic cell of $Z$ at level $n$. Here $b$ is a positive
integer so large that the coefficient of the first term in
\eqref{sg:graph} is at most $2^{bk}$ eventually, by
Lemma~\ref{sg:double} and the ergodic theorem. Fix rational
$\epsilon>0$ and take
$\epsilon n\le k\le 2\epsilon n$.
Eventually the last term in \eqref{sg:graph} is at most
$2^{-n}$ by \eqref{sg:veryfast}. These two bounds are known
given $S,W_k$. When they hold, for any one cell $B$ there are
at most $M=M(d)$ cells $C$ of positive conditional probability
together with $B$ and the terminal bound $\|X^{(k)}\|\le R$.
Indeed the corresponding $Z$ values have diameter at most
$(1+\sqrt d)2^{-n}$.

Choose $L$ so that the left side of \eqref{sg:expense} is
eventually at most $(L-1)k$. Conditional on $S,W_k$, when the
geometric bounds hold, consider the event
\[
 \|X^{(k)}\|\le R,\qquad
 \frac{d\mu_k}{d\mu}(Z)\le 2^{(L-1)k},\qquad
             \mu(C)<2^{-Lk}\nu(B).
\]
Its probability is at most $M2^{-k}$. For fixed $B,C$ the
probability is bounded by $2^{(L-1)k}\mu(C)$, hence by
$2^{-k}\nu(B)$ for a pair in question. Sum over the at most
$M$ possibilities for $C$, then over $B$. There is no
independence assumption in this count.

The estimates are summable over $n,k$ in the indicated range.
Almost surely, for every large $n$ some such $k$ has
$\|X^{(k)}\|\le R$, by the ergodic theorem. Borel--Cantelli
then gives for that $k$
\[
      -\log\mu([Z]_n)
       \le Lk-\log\nu([Y]_{n+bk}).
\]
The cell formula of Section~\ref{dy:tri} and exact dimensionality
of $\nu$ bound the upper pointwise dimension of $\mu$ by
$2L\epsilon+(1+2b\epsilon)D_i$. Let $\epsilon$ decrease to zero.
The reverse bound for the lower dimension follows by orthogonal
projection. This also works if $i=\ell$ or if $Y$ is empty,
using unit mass for the certain cell.

It remains to pass from $Z$ to $X$. Almost surely
$\operatorname{rank}G_k=s$ eventually. Indeed the ranks
decrease and at each $k$ the rank has the law of the rank
of $H_k$, which stabilizes at $s$. Stop at the first such
positive $k$, writing $W$ for the stopped prefix. At that
time $\pi_K$ is one-to-one and onto from the affine image
of the prefix to $\R^s$, since the product on the quotient
has rank $s$. Its inverse $g_W$ is affine with finite
Lipschitz constant. The past and the prefix determine it
measurably, for example by matrix inversion on a nonzero
minor. We have $X=g_W(Z)$.

For almost every fixed $S$, the conditional law of
$(W,Z)$ is absolutely continuous with respect to the
product of its conditional marginals. Indeed $\mu_k\ll\mu$
at each fixed $k$ by the finite information used in
\eqref{sg:expense}, and the stopping event is known from
the prefix. Apply Lemma~\ref{sg:graphs} for this $S$ with
$\pi=\pi_K$ and base dimension $D_i$. Given the past and
$Z$, all revealed initial blocks are already known, so the
fibre law is exactly $\eta$ for every $i$. This proves
\eqref{sg:weight}. For the unconditional assertion apply
Lemma~\ref{dy:approx} to the affine partial sums. Its
cell estimate identifies both local dimensions with those
given the past, without requiring that they coincide.

Assume \eqref{sg:dom}. It gives
\begin{equation}\label{sg:allprefix}
 \mathcal L(X\mid\past,W_k)\ll\mathcal L(X\mid\past)
                           \qquad(k\ge1)
\end{equation}
almost surely. Indeed, at time $k$ the shifted past is
$(\past,W_k)$. Push one-step domination there through
the first $k$ affine maps and use transitivity. Disintegrate
\eqref{sg:allprefix} over $Z$. At the stopping time the
refined law is a point mass. Hence $\eta\{X\}>0$ almost
surely. Conversely, if $\eta$ is countably supported then,
even after conditioning also on $a_1$, the sampled point
almost surely belongs to the set of its atoms. Thus on these
fibres the refined law is dominated by $\eta$. The refined
law of $Z$ is itself dominated given the past by
\eqref{sg:retained}. Integrating gives \eqref{sg:dom}.
\end{proof}

\subsection{A projection of the original measure}

For a past $p$, the projection of the original law of $X$
need not be the projection of its law given $p$. The following
observation allows us to use the former at the sampled point.
The choice of the map may depend on the past.

\begin{prop}\label{sg:observe}
Suppose \eqref{sg:onlyplus} and $I(a_1;\past)<\infty$ hold.
Write $\rho_p=\mathcal L(X\mid\past=p)$ and $\rho=\mathcal L(X)$.
Let $f_p:\R^d\to\R^q$ be a jointly measurable family of
Lipschitz maps. For almost every sample with past $p$, the
lower and upper local dimensions of $(f_p)_*\rho$ at $f_p(X)$
agree with the corresponding ones of $(f_p)_*\rho_p$.
In particular, for the projection to the first $k$ blocks
of $Y$, the former local dimension exists and equals
$\sum_{j\le k}c_j/|\chi_j|$.
\end{prop}

\begin{proof}
By Lemma~\ref{dy:approx}, for almost every $p$, at
$\rho_p$-almost every $x$ one has
\[
            \rho_p([x]_n)\le 2^{o(n)}\rho([x]_n).
\]
Fix such a $p$ and abbreviate
$\theta=(f_p)_*\rho_p$, $\gamma=(f_p)_*\rho$.
For each $\delta>0$ and integer $m$ let $E_m$ be the Borel
set where this inequality holds with $2^{\delta n}$ in
place of $2^{o(n)}$ for all $n\ge m$. These sets increase
to a set of full $\rho_p$-measure. The pushforwards
$\theta_m=(f_p)_*(\rho_p|_{E_m})$ increase to $\theta$.
For $\theta$-almost every $y$, some $m$ therefore has
$\theta_m(B(y,t))\ge\frac12\theta(B(y,t))$ for all sufficiently
small $t$, by differentiation. Cover
$E_m\cap f_p^{-1}B(y,2^{-n})$ by all meeting level-$n$
cells. Their images lie in $B(y,C_p2^{-n})$ for a constant
$C_p$ by the Lipschitz property. Thus eventually
\[
           \theta(B(y,2^{-n}))\le
                    2^{1+\delta n}\gamma(B(y,C_p2^{-n})).
\]
Conversely $\gamma(B(y,t))/\theta(B(y,t))$ has finite limit
at $\theta$-almost every $y$, again by differentiation. Let
$\delta$ decrease to zero through a countable sequence.
\end{proof}

For the block projections this is the analogue of
\cite[(1.9)]{Feng}. The conclusion concerns points sampled
from the joint process. It need not describe typical points
of the projection of $\rho$ for a separately fixed past.

\subsection{Which information survives?}

\begin{prop}\label{sg:splitloss}
Assume \eqref{sg:onlyplus}, \eqref{sg:retained} and \eqref{sg:dom}.
Write $J_n=I(W_n;X\mid\past)$ and $\beta=I(a_1;Z\mid\past)$.
Almost surely the law of $X$ given $(\past,Z)$ is countably
supported. Moreover
\begin{align}
 \lim_n\frac{\imath(W_n;X\mid\past)}{n}
    &=\beta
      =\sum_j c_j+ I(a_1;Z\mid\past,Y)
                    \quad\text{almost surely},\label{sg:localspeed}\\
 J_n&=n\beta+H(X^{(n)}\mid\past,W_n,X).
                    \label{sg:totalspeed}
\end{align}
Here information density denotes the sampled log likelihood
ratio, even if it has infinite mean. The last identity holds
in $[0,\infty]$. If $J_1<\infty$ the first convergence holds
also in $L^1$ and $\beta$ is the limiting gain from the letters.
\end{prop}

\begin{proof}
By \eqref{sg:allprefix}, conditionally on the past and $Z$,
revealing a prefix preserves domination. As soon as its rank
is $s$, the refined law of $X$ is a point mass. Taking the
union over the times shows that the conditional mass at the
sampled $X$ is positive almost surely. Define the finite
nonnegative random variable
\[
             L=-\log\mathcal L(X\mid\past,Z)\{X\}.
\]
Let $L_n^*=-\log\mathcal L(X\mid\past,Z,W_n)\{X\}$. By
disintegration on the atomic fibres,
\[
 \imath(W_n;X\mid\past)=
                \imath(W_n;Z\mid\past)+L-L_n^* .
\]
Almost surely $L_n^*=0$ from the first prefix of rank $s$
onwards. The first term on the right is a stationary sum with
mean $n\beta$ by Theorem~\ref{rec:sample} and invertibility
on the quotient. This proves \eqref{sg:localspeed}, including
the chain rule decomposition since $Y$ is known given
$(\past,Z)$. In particular the discrepancy in the two sampled
log likelihoods is \emph{eventually constant}.

For the expectation statement write
$U_n=-\log\mathcal L(X^{(n)}\mid\past,W_n,X)\{X^{(n)}\}$.
Given the past and the letters, $Z$ and $Z\circ T^n$
determine one another. The terminal point has a countably
supported law under this conditioning with $Z$ given. It
determines the initial point. Taking the negative logarithm
of its mass in two stages gives
\[
                  L\circ T^n=L_n^*+U_n.
\]
In particular $U_n$ is almost surely finite. The difference
$L-L_n^*$ is a sampled log likelihood ratio on the fibres, so
its negative part is integrable. It is equal to
$U_n+L-L\circ T^n$. Since $L$ and $L\circ T^n$ have the
same law, the positive and negative parts of their difference
have equal integrals, possibly infinite. This follows by
truncating both at the same height and using monotone
convergence on each part. If the integrals are finite, take
expectations directly. Otherwise both $\E(L-L_n^*)$ and
$\E U_n$ are infinite, the latter because
$(L\circ T^n-L)^+\le U_n+(L-L_n^*)^-$. This proves
\eqref{sg:totalspeed}. For $J_1<\infty$ apply
Theorem~\ref{rec:sample} to $X$ as well.
\end{proof}

Thus in the case of finite information the first letter pays for three
different things. The terms $c_j$ carry dimension at their
respective rates. The residual $I(a_1;Z\mid\past,Y)$ can
persist forever while carrying zero dimension. The term
$H(X^{(1)}\mid\past,a_1,X)$ pays for the ambiguity of the
inverse. The next example makes all three visible at once.

\begin{ex}\label{sg:threeprices}
Take iid letters $(b,j,m)$ with independent coordinates.
Let $b$ be a fair bit, $j\ge1$ have probabilities
$p_j=1/(j(j+1))$, and $m\ge2$ have a countable law $q$.
Use the maps
\[
 (x,y,z)\longmapsto
       \big((x+2b)/3,\;2^{-j}+2^{-j-2}y,\;1/m\big).
\]
The first coordinate has exponent $-\log 3$ and exposes
one bit. The second exponent is $-\infty$ since $\E j=\infty$,
but the coordinate is never killed. Its images of $[0,1]$
are pairwise disjoint and expose the letter $j$, with
$0<H(p)<\infty$. The last coordinate is reset at each step.
Here $s=2$, $r=1$, $\beta=1+H(p)$ and the dimension is
$1/\log 3$. At every $n\ge1$ the inverse loss is precisely
$H(q)$, as only the fresh reset coordinate is missing.
Taking $q_m$ proportional to $1/(m(\log m)^2)$ makes
$J_n=\infty$ at every positive length while the sampled
information still has finite speed $\beta$.

Replace $1/m$ by an independent reset with an arbitrary
law on $[0,1]$. Both quotients and their information are
unchanged. Formula~\eqref{sg:weight} now adds precisely the
two local dimensions of the reset law to $1/\log 3$.
A uniform reset adds one. A continuous law of dimension
zero adds nothing, even though \eqref{sg:dom} fails.
\end{ex}

\begin{ex}\label{sg:retainedneeded}
The finiteness in \eqref{sg:retained} matters even on a
line with a countable iid input. Use the same law $p_j$
and, given $j$, pick $b$ uniformly from
$\{0,\ldots,2^j-1\}$. Take $x\mapsto 2^{-j}(x+b)$.
All letters are invertible, but the exponent is $-\infty$.
Thus $Z=X$ and $Y$ is empty. The point has the uniform law
on $[0,1]$ by concatenation of independent fair bits. Given
$j$ it identifies $b$ almost surely, so $\beta=\infty$.
Here $D_0$ and the fibre dimension are both zero, whereas
the point law has dimension one.
\end{ex}

\division{pressure}{Attractors and distinct affine maps}{Attractors and distinct affine maps}
Counting each affine map once at a given length gives
a natural upper bound on the dimension of an attractor.
The reverse inequality requires a measure that keeps its
entropy after many blocks are joined. We use the coefficient
field to measure the loss at those joins.

\section{Attractors and the singular-value pressure}\label{ff:sets}
Here $d\ge2$. Take a finite family of invertible strict affine
contractions satisfying the density and fixed point
hypotheses of Theorem~\ref{ff:affine}, with compact attractor
$K$. Write $f_w$ for composition along a word $w$,
$A_w$ for its linear part and $\Hd$ for Hausdorff dimension.
Label the original maps by a finite alphabet $\mathcal A$.
Call a coincidence of distinct words of the same length
an exact overlap. Use $\overline{\dim}_{\rm B}$ and
$\underline{\dim}_{\rm B}$ for the box dimensions. Put
$\Gamma_n=\{f_w:|w|=n\}$, a set of affine maps. For
$t\in[0,d]$ define
\begin{align}
 \varphi^t(A)&=\prod_{i=1}^d
               \sigma_i(A)^{\min(1,(t-i+1)_+)},\nonumber\\
 Z_n(t)&=\sum_{g\in\Gamma_n}\varphi^t(A_g),\qquad
 P_*(t)=\lim_{n\to\infty}\frac1n\log Z_n(t),\qquad
 s_*=\sup\{t\in[0,d]:P_*(t)\ge0\}.                    \label{ff:redpress}
\end{align}
Each distinct map is counted once, including when it
has many addresses. Write $P_{\rm w},s_{\rm aff}$ for
the same quantities counting all \emph{words} instead.
Thus $s_{\rm aff}$ is the usual affinity dimension.
The limits exist by submultiplicativity, since $\varphi^t$
interpolates geometrically between successive exterior
norms. Both pressures are continuous and strictly decreasing
by the fixed one-letter bounds on largest and smallest
stretch.

\begin{thm}\label{ff:set}
Under the above assumptions, with arbitrary real coefficients,
\begin{equation}\label{ff:setvalue}
            \Hd K=\underline{\dim}_{\rm B}K
                     =\overline{\dim}_{\rm B}K=s_* .
\end{equation}
This is also the limit, as $m\to\infty$, of the suprema of
the dimensions of Bernoulli measures giving positive weight
to every length-$m$ word. For every real analytic map $f$
of maximum rank $r$ on a connected open neighbourhood of
$K$, the three dimensions of $f(K)$ equal $\min(r,s_*)$.
If there is no exact overlap then $s_*=s_{\rm aff}$. In
the presence of an exact overlap one has
$P_*(t)<P_{\rm w}(t)$ for every $t\in[0,d]$, hence
$s_*<s_{\rm aff}$ whenever $P_{\rm w}(d)\le0$.
\end{thm}

For comparison, \cite[Theorem~1.1]{LPZ} treats the
strong open set condition. Morris and Sert
\cite[Theorem~1.4]{MS} approximate affinity dimension by
Lyapunov dimensions of block measures in a more general
linear setting. For diagonal systems see Rapaport \cite{RD}.
The equality of box dimensions cannot be expected without
hypotheses on the linear parts, as shown by Banaji's
diagonal example \cite{Ban}. In \eqref{ff:redpress} the issue
is that distinct representatives at one level may collide
again under arbitrary concatenation. We need to retain
the entropy of the actual maps through this operation.
For real similarities the use of short guards and a
product formula appears in \cite{Guard}. We will need
a different argument for noncommuting linear parts and
will also allow coefficients transcendental over $\mathbb Q$.

\subsection{An approximation theorem for exact products}
Consider an arbitrary stationary ergodic process $\rho$ on
$\mathcal A^{\mathbb Z}$ with initial words $W_n$. Write
\[
       h_{\rm a}(\rho)=\lim_n n^{-1}H(f_{W_n}),\qquad
       h_{\rm l}(\rho)=\lim_n n^{-1}H(A_{W_n}),\qquad
       \Lambda_t(\rho)=\lim_n n^{-1}\E\log\varphi^t(A_{W_n}).
\]
All limits exist by subadditivity. When the input letters
are length-$m$ blocks, rates are per block.

\begin{thm}\label{ff:blocksapprox}
There are full-support laws on $\mathcal A^m$, giving
independent block processes $\rho_m$, for which
\begin{equation}\label{ff:apprates}
  \frac1m\big(h_{\rm a}(\rho_m),h_{\rm l}(\rho_m),
           (\Lambda_j(\rho_m))_{j=1}^d\big)
     \longrightarrow
    \big(h_{\rm a}(\rho),h_{\rm l}(\rho),
              (\Lambda_j(\rho))_{j=1}^d\big).
\end{equation}
Here only strict contraction, invertibility and Zariski
density of the linear semigroup in $\GL_d$ are required.
\end{thm}

For the equivalence of the density assumptions here use
Lemma~\ref{ff:afftight} in one direction. In the other, the
positive words of a Zariski dense semigroup in $\GL_d$
are already Zariski dense there. Otherwise translating the
negative words by one negative word would put the semigroup
in the union of two proper closed subsets. The scalar
multiples of a proper algebraic subset of $\SL_d$ cannot be
dense in $\GL_d$, by dimension. This proves the converse.

\subsection{Proof of the set formula from block approximation}
The upper bound on $\overline{\dim}_{\rm B}K$ is immediate
if $s_*=d$. Otherwise fix $s_*<t\le d$. Stop each address
the first time $\sigma_{\cf t}(A_w)\le r$ for a small
radius $r$. At stopping this singular value is comparable
to $r$ and the lengths are comparable to $|\log r|$ by the
uniform one-step bounds. A stopped cylinder can be covered
by $C r^{-t}\varphi^t(A_w)$ balls of radius $r$ by its
axes. At each length use only the distinct functions. Since
$\sum_n Z_n(t)<\infty$ this proves the upper bound.

Choose the lexicographically first word representing
each map at each length. A subword of a chosen word is
chosen for its own map by replacement. For each $t$
there exists a stationary ergodic law $\rho$ supported
on sequences all of whose finite subwords are chosen,
with
\begin{equation}\label{ff:pvar}
                         h_{\rm a}(\rho)+\Lambda_t(\rho)=P_*(t).
\end{equation}
Indeed give the chosen length-$n$ words probabilities
proportional to their singular-value weights. The entropy
of this law plus its mean log weight is $\log Z_n(t)$.
Extend arbitrarily on both sides and average its translates
over the $n$ positions. Any subsequential weak limit is
invariant and almost surely all finite subwords are chosen.
For any fixed $k$, tile by $k$-blocks at each of the $k$
offsets. By subadditivity the two terms are bounded above
by the sums of block entropies and mean block log weights,
with end losses $O(k)$. Average over offsets, using concavity
of entropy. After dividing by $n$ and passing to the limit
the result is at most the entropy plus mean log weight
of the length-$k$ marginal of the limit law, divided by $k$.
Let $k\to\infty$. The reverse inequality is the finite
entropy variational inequality applied to the exact maps
at each length. On this closed shift space word and map
entropies agree. The two rates are upper semicontinuous
by subadditivity and affine on finite mixtures, since the
extra entropy of a mixing label is bounded. The maximizing
laws therefore form a nonempty compact face. An extreme
point is ergodic, giving \eqref{ff:pvar}.

Now take $0<t<s_*$. Theorem~\ref{ff:blocksapprox} and
linear interpolation of log exterior norms give
$h_{\rm a}(\rho_m)+\Lambda_t(\rho_m)>0$ for all large $m$.
The semigroup generated by length-$m$ products is Zariski
dense in $\GL_d$, since finitely many right translates
cover all original products of length at least $m$. The
powers of individual contractions exclude a common fixed
point. Thus Theorem~\ref{ff:exact} gives measures on $K$ of
dimension at least $t$, as $-\Lambda_t(\rho_m)$ is the cost
of the first $t$ dimensions, with a fractional last payment.
This proves \eqref{ff:setvalue} and the stated limit.

Apply Theorem~\ref{ff:analyticpoint} to the same measures for a lower
bound on $\Hd f(K)$. The Lipschitz upper bound gives
$\overline{\dim}_{\rm B} f(K)\le s_*$. When the target
dimension is larger than $r$, one also needs the upper bound
$r$ on the box dimension of the analytic image. Cover $K$
by finitely many closed boxes inside the domain. After
rescaling each box, the restriction of $f$ to it is definable
in the o-minimal expansion of the real field by restricted
analytic functions (see \cite[Theorem~5.7]{KUY}). Each box
has compact definable image. All projections of that image onto
$r+1$ coordinate axes have empty interior by Sard's theorem,
since the composite has rank at most $r$. The definable
dimension is therefore at most $r$. By Hieronymi and Miller
\cite[Theorem~A and \S1.2]{HM} this bounds the Assouad
dimension, hence also the upper box dimension. Taking the
finite union gives the required upper bound.

\section{Two estimates over the coefficient field}\label{ff:coeff}
We turn to Theorem~\ref{ff:blocksapprox}. Here is the idea.
Take long words from the given process. At each join a
random short connecting word prevents large cancellations
of exterior norms, with high probability for each of several
absolute values. From the whole product and the preceding
words, these estimates leave few choices for the next
linear matrix. For the translation we will need a different
estimate. We put a shorter independent word, the \emph{guard},
after the connector. Two possible translations for the
same linear matrix must then be extremely close in the
original absolute value, even after varying the coefficients
on the original real branch. The other absolute values
will prevent this unless the translations coincide.

\subsection{The absolute values}
Let $\mathbb K$ be the field generated over $\mathbb Q$
by the coefficients of the finite family. Choose a
transcendence basis $z=(z_1,\ldots,z_b)$, so $\mathbb K$
is finite separable of degree $e$ over $\mathbb Q(z)$.
Fix a vector space basis of this extension containing one.
Choose a nonzero integer polynomial $D_0$ so that the
multiplication table and all coordinates of entries of
the homogeneous letter matrices and their inverses belong to
\[
                          \mathcal R=\mathbb Z[z,1/D_0].
\]
This holds for entries of every group product. We call
elements with coordinates in $\mathcal R$ integral over
this chart, meaning only membership in this fixed finite
free $\mathcal R$-algebra. Their field norms belong to
$\mathcal R$ by the determinant of multiplication.

Use a finite list $\mathcal S$ of nonarchimedean absolute
values. On the base field take:
\begin{itemize}
\item the orders at nonconstant primitive irreducible
factors of $D_0$,
\item for each prime dividing its content, the minimum
$p$-adic order of the coefficients of a polynomial,
\item minus total degree when $b>0$.
\end{itemize}
All are additive orders on products by unique factorization,
Gauss's lemma and additivity of total degree respectively,
extended by subtraction to fractions. Use two to the
negative order as absolute value. For each base absolute
value use all $e$ embeddings of the extension into an
algebraic closure of the completion with its extended
absolute value, retaining repetitions of the absolute
values if necessary.

There is also a real parameter box $J$ of positive side
length near the physical values of the transcendence
basis, with normalized Lebesgue measure. Take $J$ compact
and sufficiently small. On it all $e$ complex branches
of the field can be used simultaneously at almost every
parameter, with one real branch, number one, on which all
the original linear maps have norm at most a fixed
$\theta<1$. Indeed use a primitive element and its simple
roots at the physical parameter. Shrinking the box makes
the roots analytic and the relevant denominators nonzero.
On the first branch use the actual embedding at the
physical parameter and continuity of strict contraction.
All generator matrices and inverses, basis images and
the inverse of the matrix of basis images are uniformly
bounded on $J$. For almost every parameter the coordinates
are algebraically independent, giving field embeddings
$\sigma_{u,j}$ at $u\in J$, $1\le j\le e$. When $b=0$
use just one parameter with mass one, all complex embeddings
and no degree or polynomial-factor orders.

\begin{lem}\label{ff:arith}
For an element $y$ with coordinates in $\mathcal R$ suppose
$\log^+|y|_v\le H$ for all $v\in\mathcal S$, with $H\ge0$.
\begin{enumerate}[label=(\roman*)]
\item If $y\ne0$, then
\begin{equation}\label{ff:avnorm}
             \int_J\sum_{j=1}^e\log|\sigma_{u,j}(y)|\,du
                                                   \ge-C(1+H).
\end{equation}
\item For $H$ fixed and $a\ge0$, there are at most
$2^{C_H(1+a)}$ possible elements if, in addition,
$|\sigma_{u,j}(y)|\le2^a$ for all $j$ on some subset
of $J$ of measure at least $1/2$. This subset may depend
on the element.
\end{enumerate}
\end{lem}
\begin{proof}
The matrix of images of the basis in all embeddings above
each base absolute value is invertible by separability.
Thus the same discrete bounds hold for the rational
function coordinates with $H+O(1)$ in place of $H$.
For the field norm use $eH$. It follows that each
coordinate and the field norm can be written with common
denominator $D_0^m$, $m\le C(1+H)$, and numerator an
integer polynomial of total degree at most $C(1+H)$.
In fact multiplication by such a power clears every
irreducible denominator over $\mathbb Q$ and makes the
Gauss orders at the indicated primes nonnegative.
All other orders at primes are already nonnegative.
The remaining degree bound follows from the degree
valuation. This also works for constants with $b=0$.

The integral of $\log|P|$ on $J$ for a nonzero integer
polynomial is bounded below by $-C_J\deg P$. Integrate
first in one variable, factoring out the leading
coefficient. The mean of $\log|x-\alpha|$ on a fixed
interval is bounded below uniformly for complex $\alpha$.
Continue on the leading coefficient in the other variables,
ending with a nonzero integer. This proof also gives
integrability since the positive part is bounded and
the exceptional zero sets are null. Apply it to the
numerator of the field norm and bound the denominator
above to get \eqref{ff:avnorm}.

For fixed $H$ all the degrees and the denominator are
bounded independently of $a$. On the indicated subset
the integer numerators of the coordinates have absolute
value at most $C_H 2^a$ by inversion of the embedding
matrix. Their coefficients are bounded by $C'_H 2^a$.
Otherwise normalizing and taking a limit in the fixed
finite-dimensional polynomial space would give a nonzero
polynomial vanishing on a set of measure at least $1/2$.
Indeed the normalized polynomials converge uniformly, so
every sublevel set of the limit at a positive threshold
has at least that measure. Counting integer coefficients
proves (ii).
\end{proof}

The fixed bound on $H$ in (ii) matters. When a degree is
allowed to grow sublinearly we use (i) instead.

\section{Losses of exterior norms at joins}\label{ff:losses}
Use the absolute values of Section~\ref{ff:coeff} and also
the original physical embedding. For an invertible matrix
of size $D$ use Euclidean norms over the real or complex
numbers and coordinate maximum norms at the nonarchimedean
places, with the corresponding exterior norms. At each
place set
\[
       L_j(U)=\log\|\textstyle\bigwedge^j U\|,\quad L_0=0,
       \qquad
       \ell_j(U,V)=L_j(U)+L_j(V)-L_j(UV)\ge0 .
\]
Dependence on the place is suppressed. The $L_j$ for
individual generators and their inverses are uniformly
bounded over this collection of places.

\subsection{Reading a left factor}
\begin{lem}\label{ff:leftfactor}
If $F=UV=U'V'$ are two factorizations, then at each place
\[
 \log^+\|U^{-1}U'\|
  \le C_D+C_D\sum_{j=1}^D\big(\ell_j(U,V)+\ell_j(U',V')
                                    +|L_j(U)-L_j(U')|\big).
\]
\end{lem}
\begin{proof}
Use an orthogonal or unitary singular frame, or the
analogous decomposition into isometries and a diagonal
matrix over a nonarchimedean field. The latter follows
by successively pivoting at a largest entry and clearing
its row and column by operations over the valuation ring
with integral inverses. No local compactness is required.
The decreasing diagonal moduli for $U$ are
$2^{L_j(U)-L_{j-1}(U)}$. Write $\Sigma_U$ for such a
diagonal and take a left singular frame $R$ of $F$,
common to both factorizations. On its first $j$ columns
the exterior volume under $U^{-1}$ is at most
$2^{L_j(V)-L_j(F)}$, by applying $U^{-1}F=V$ on the
corresponding right columns. The norm on this $j$-space
is therefore at most
\[
                     2^{L_j(V)-L_j(F)+L_{j-1}(U)} .
\]
Indeed the product of the other $j-1$ stretches is at
least $2^{-L_{j-1}(U)}$ by applying the inverse on their
images. The same singular decomposition works on the
rectangular restriction. Consequently
$\|U^{-1}R\Sigma_U\|\le 2^{\max_j\ell_j(U,V)}$ at a
nonarchimedean place, and the column bound alone would
give an additional factor $\sqrt D$ in the Euclidean
case. In either case the determinant
has modulus one, hence the inverse norm is at most the
$(D-1)$st power of the norm. Comparing the two factorizations
using the diagonal ratio proves the estimate with a possible
additive constant depending only on $D$.
\end{proof}

\subsection{A finite list of connectors}
\begin{lem}\label{ff:connections}
For each sufficiently large integer $N$ there are $N$
words of bounded length depending on $N$, such that
for a uniformly chosen one $B$, at each place and for
any pair of invertible $d$-by-$d$ matrices $A,C$,
\begin{equation}\label{ff:join}
         L_j(A A_B C)\ge L_j(A)+L_j(C)-C_{N,v}
                                    \quad (1\le j\le d)
\end{equation}
except with probability at most $C_d/N$. The constants
$C_{N,v}$ are finite for every discrete place, at the
physical place and at almost every parameter on every
branch, where they can be taken measurable.
\end{lem}
\begin{proof}
Choose the list so that for each $j$ any $\binom dj^2$
of the matrices $\bigwedge^j A_B$ form a basis of the
corresponding endomorphism space. Indeed the exterior
actions of $\GL_d$ span this space. Diagonal matrices
span all diagonal coordinate projections in the exterior
basis by independence of the different square-free monomials,
and permutations give the other matrix units. In choosing
each new word we have finitely many proper subspaces to
avoid in these representations. The simultaneous conditions
give a nonempty Zariski open set by irreducibility of
$\GL_d$ as a variety. Use density of the linear products.
The basis conditions are nonzero determinants in
$\mathbb K$, so persist in all the indicated embeddings.

On the $j$th exterior space take a unit covector and a
unit vector, given by a leading right covector of
$\bigwedge^j A$ and leading left vector of
$\bigwedge^j C$. The resulting matrix-entry functional has
norm one. By inversion of each finite basis, fewer than
$\binom dj^2$ words can give it absolute value below a
sufficiently small positive place-dependent bound.
This proves \eqref{ff:join} by a union over $j$. Bounds via
the inverse matrices of the finitely many bases are
measurable.
\end{proof}

If a segment $U$ of at most $n$ letters is followed by
such an independent connector $B$ and a suffix $V$,
its linear loss $\ell_j(A_U,A_B A_V)$ is at most
$C'_{N,v}$ off the same exception, by submultiplicativity.
For all choices it is at most $C n$ by the inverse norm
of the segment itself, independently of the suffix and $N$.
Thus conditional on $U,V$ its expectation is bounded by
\begin{equation}\label{ff:expectedloss}
                 C n/N+\min(C n,C'_{N,v}).
\end{equation}
The same bound after integration over the branches and
the box is $O(n/N)+o_N(n)$ by dominated convergence.
Throughout this proof $o_N(n)/n\to0$ for fixed $N$
and other fixed construction parameters. The constants
in front of $n/N$ are independent of $N$.

\subsection{Strict loss in the presence of an overlap}
Here we finish the remaining assertion of Theorem~\ref{ff:set}.
At the physical place \eqref{ff:join} gives a fixed finite
list of connecting words of length at most $b$ such that
some choice preserves $\varphi^t$ of a pair up to a
uniform positive factor, simultaneously in $t$. Let $w$
be the later representative of a coincident pair, so
no lexicographically chosen word contains $w$.
In the law on all length-$n$ words proportional to
$\varphi^t(A_u)$, every given prefix leaving at least
$L=2b+|w|$ positions has a uniformly positive conditional
probability of seeing $w$ within the next $L$ positions.
Indeed for a prefix $u$ and any tail $v$ of length
$n-|u|-L$, form
\[
                             u B_1 w B_2 v p
\]
using two connections and padding at the end by at most
$2b$ fixed letters to reach length $n$. Connect $u$ to
$w$, then the resulting word to $v$. The weight is at
least $c\varphi^t(A_u)\varphi^t(A_v)$ since the padding
has bounded inverse norm. Multiplicity is bounded by
the possible connecting lengths. All continuations together
have weight at most $\varphi^t(A_u)$ times the all-word
sums at lengths $L$ and $n-|u|-L$. This proves the claim.
Using successive disjoint length-$L$ intervals gives
exponentially small relative weight of the chosen words,
hence strict inequality of pressures. This implies the
asserted strict dimension drop by continuity when
$P_{\rm w}(d)\le0$.

\section{Recovering the independent blocks}\label{ff:readblocks}
We give the construction and prove Theorem~\ref{ff:blocksapprox}.
We must control not only the linear products, but also the
homogeneous matrices
\[
              \widetilde A_w=\begin{pmatrix}1&0\\ b_w&A_w\end{pmatrix}
                       \quad\text{for}\quad f_w(x)=A_w x+b_w .
\]
At any one place abbreviate $L_j(A_w)$ to $L_j(w)$
and use a tilde for homogeneous matrices, also on losses.
Use the sum of estimates over the finite list $\mathcal S$
and the physical place, and the integral of their sum over
the $e$ branches on $J$. We denote this combined operation
on functions of the place by $\mathcal I$. Its total mass
is fixed independently of $N$.

\subsection{Rates in the two representations}
At each place put
\[
         \lambda_j(v)=\lim_n \frac{L_j(W_n)}n,\quad 0\le j\le d,
       \qquad \lambda_0(v)=0
\]
for the given ergodic source $\rho$. The limits are constant
almost surely at each place by the subadditive ergodic
theorem, with convergence also in $L^1$. We claim for
$1\le j\le d+1$
\begin{equation}\label{ff:augmax}
         \frac{\widetilde L_j(W_n)}n\longrightarrow
    \widetilde\lambda_j(v)=\max(\lambda_j(v),\lambda_{j-1}(v)),
\end{equation}
omitting the nonexistent first term at $d+1$. To see this,
the $j$th exterior matrix of each homogeneous letter is
block triangular with diagonal blocks the $j$th and
$(j-1)$st exterior actions of the linear part. This proves
the lower bound for the product. The other block is a
sum of at most $n$ products with one off-diagonal letter
block and the two corresponding diagonal actions on the
prefix and suffix.

For clarity, for almost every sequence each linear log
norm on an interval $[a,b)\subset[0,n)$ is at most
$(b-a)\lambda_j(v)+o(n)$ uniformly over these intervals.
For fixed $k$ use subadditivity by tiling from each of
the $k$ offsets, with end costs $O(k)$. The resulting
average of length-$k$ log norms is bounded by
$(b-a)\E L_j(W_k)/k+o_k(n)+O(k)$ by the ergodic theorem,
subtracting two prefix sums and bounding the maximal error
up to $n$. Then let $k\to\infty$. This proves the upper
bound in \eqref{ff:augmax} on expanding the off-diagonal block.
All normalized log norms are uniformly bounded, so the
absolute errors in both convergence statements also tend
to zero in mean after applying $\mathcal I$ by dominated
convergence. The rates are measurable, for instance as
limits of averaged log norms.

\subsection{An independent block of exactly prescribed length}
Fix $0<\tau<1/4$ and the finite list in Lemma~\ref{ff:connections}.
Write $b_N$ for its maximum length. For large $m$ put
\[
           n=\lf{(m-2b_N)/(1+\tau)},\qquad l=\lf{\tau n}.
\]
With probability $1-1/n$ take a block of the form
\begin{equation}\label{ff:guarded}
                             P\, W\, B\, G\, B'.
\end{equation}
Here $W,G$ have the length-$n$ and length-$l$ marginals of
$\rho$ respectively, $B,B'$ are uniform connectors, and
these four choices are mutually independent. The padding
$P$ consists of the required number of copies of a fixed
letter to bring the length to $m$. It has length at most
$2b_N+3$. The guard $G$ has the \emph{same source} as $W$.
With the remaining probability $1/n$ take a uniform word
of length $m$. This gives full support and we call such
an extra block exceptional. Use independent repetitions.

For a string of $k$ blocks take the segments in
\eqref{ff:guarded} separately, and each exceptional block
as a single segment. For each segment $U$ let $V$ be
the product strictly after it, with identity for the
last segment. Define
\[
   D^{\rm loss}_j=\sum_U\ell_j(U,V)
       =\sum_U L_j(U)-L_j(\text{whole string})
\]
and similarly $\widetilde D^{\rm loss}_j$. Though the padding may
depend on the connectors, it is on the left, so the
independence in \eqref{ff:expectedloss} holds for both
$W$ and $G$. A connector or padding has loss $O_N(1)$
by its bounded length. At an exceptional block the
loss is $O(m)$, with expected contribution $O(1)$
per block. Therefore
\begin{equation}\label{ff:budgetjoins}
          \E\mathcal I(D^{\rm loss}_j)\le k\big(C n/N+o_N(n)\big)
\end{equation}
uniformly in $k$. In particular in the physical embedding,
using the means of the log norms on $W,G$, the linear
exterior rates per block differ from $(n+l)\Lambda_j(\rho)$
by at most $C n/N+o_N(n)$. This holds also after taking
the limit in $k$ since the errors per block are uniform.

We have the same bound \eqref{ff:budgetjoins} for
$\widetilde D^{\rm loss}_j$, despite reducibility of the augmented
action. At each place choose $q=j$ or $j-1$ realizing
the maximum in \eqref{ff:augmax}. Then
\[
             0\le\widetilde D^{\rm loss}_j
                   \le D^{\rm loss}_q+\sum_U(\widetilde L_j(U)-L_q(U)).
\]
Indeed $\widetilde L_j\ge L_q$ on the whole string.
The last sum has expectation $k\,o_N(n)$ after applying
$\mathcal I$. This follows from \eqref{ff:augmax} for
\emph{both} long segments, with the same choice of $q$.
For the remaining segments use their expected lengths.
The same proof allows $q=0$, for which $D^{\rm loss}_0=0$ in
this display. This is why an independent guard of the
same source was chosen.

\subsection{Reading the next matrix}
Give as side information the indicators and full choices
of exceptional blocks and all choices in \eqref{ff:guarded}
except $W$. Suppose first that the entire linear product
is known. Read the linear matrices $A_W$ in order in the
ordinary blocks, giving the true preceding ones before
each step. Thus the current linear product from $W$
onwards is known, by cancellation, including cancellation
of the current padding. We will bound the conditional
entropy left in each $A_W$.

Call an occurrence good for the linear estimate if:
\begin{enumerate}[label=(\roman*)]
\item At every place in $\mathcal S$, its losses
$\ell_j(W,V)$ are at most the constants $C'_{N,v}$
following \eqref{ff:join}, for all $j$.
\item On a subset of $J$ of measure at least $4/5$,
simultaneously in all branches and $j$, these losses
are at most $\sqrt n$ and
$|L_j(W)-n\lambda_j(v)|\le u_n$, for a deterministic
$u_n=o(n)$.
\end{enumerate}
The probability of failure conditional on an ordinary
block is $O(1/N)+o_N(1)$, uniformly in its position and
the length of the string. For (i) use independence of the
connector from $W$ and everything to its right after that
connector. For (ii) let $a_n$ be the integral over the box of the
sum over branches and $j$ of the expectations of
$|L_j(W)/n-\lambda_j(v)|$. Take $u_n=n\sqrt{a_n+1/n}$.
Then $a_n\to0$ by the convergence above, and Markov's
inequality gives integrated probability $o(1)$ for
the rate exception. At each branch the loss exception has
probability at most
\[
                        C_d/N+\ind_{\{C'_{N,v}>\sqrt n\}}.
\]
Integrate and apply Markov's inequality to the measure of
bad parameters. This uses the probability estimate in the
connector lemma, not just the mean loss. Both tests are
on the original probability space. We do not condition
on the side information in estimating their failure
probabilities.

On a good occurrence give also the integer parts of $L_j(W)$
at the places of $\mathcal S$, at cost $O(\log(n+1))$.
For any two good candidates $W,W'$ compatible with these
data and the known current linear product, the entries
of
\[
                              A_W^{-1}A_{W'}
\]
are bounded at the discrete places by a constant depending
only on $N$ and the fixed system, by Lemma~\ref{ff:leftfactor}.
On a common subset of measure at least $3/5$ they are
bounded by $2^{O(1+\sqrt n+u_n)}$ on all branches, by the
same lemma. These comparisons use equality of the current
product at every embedding because it is equality in
$\mathbb K$. Fix one possible candidate and compare the
others with it. Lemma~\ref{ff:arith}(ii) entry by entry leaves
only $2^{o_N(n)}$ possibilities for the matrix.
On a bad occurrence use the crude entropy bound
$n\log|\mathcal A|$. Including a bit for goodness, the
remaining entropy per position averaged over the side
information is at most $C n/N+o_N(n)$. The claim uses
averages of conditional entropies, so a failure bound
for each fixed value of the revealed data is unnecessary.

\subsection{Reading the translation}
Now suppose we know the entire affine product and take
the same side information. Give the true preceding affine
maps before each step. The linear analysis still applies,
as we can ignore the additional information for this
part. Next give the true $A_W$. For a second test call
an ordinary occurrence good if
\begin{equation}\label{ff:affgood}
 \mathcal I\left(\sum_{j=1}^{d+1}
       \big(\widetilde\ell_j(W,V)+
               |\widetilde L_j(W)-n\widetilde\lambda_j(v)|\big)
                \right)\le\delta n .
\end{equation}
Here $\delta>0$ will be small compared with $\tau$ but
independent of $N$. By \eqref{ff:augmax} and the homogeneous
version of \eqref{ff:budgetjoins}, the expected number of
ordinary occurrences failing this test is at most
\[
                         k\left(C/(\delta N)+o_{N,\delta}(1)\right).
\]

For two candidates $W,W'$ passing \eqref{ff:affgood} with
the same linear part, same current affine product and
same auxiliary data, the relative map $f_W^{-1}f_{W'}$
is translation by $y$. The homogeneous version of
Lemma~\ref{ff:leftfactor} gives, for each coordinate $y_i$,
\begin{equation}\label{ff:smallheight}
                        \mathcal I(\log^+|y_i|_v)
                              \le C(1+\delta n).
\end{equation}
All constants here are independent of $N$. At almost every
parameter on branch one, apply the two identical current
products to zero and cancel the first maps. The two
remaining strings start with the \emph{same} $B G$, so
\[
                  |\sigma_{u,1}(y_i)|\le C\theta^l .
\]
Indeed the images of zero by all suffixes lie in a common
bounded ball on that branch and $B G$ contracts by at
least this factor in the sense $\|A_{B G}\|\le\theta^l$.
If $y_i\ne0$, Lemma~\ref{ff:arith}(i) and \eqref{ff:smallheight}
give
\[
   -C_1(1+\delta n)
        \le\int_J\sum_{j=1}^e\log|\sigma_{u,j}(y_i)|\,du
        \le l\log\theta+C_2(1+\delta n).
\]
Choose $\delta$ sufficiently small relative to $\tau$.
This is impossible for large $n$. Thus all good
translations coincide. This step uses \eqref{ff:avnorm}
with a growing bound on the orders. Counting polynomials
of that degree by the fixed-degree argument in
Lemma~\ref{ff:arith}(ii) would not suffice.

\subsection{Entropy and the order of the limits}
Let $C$ collect the auxiliary data above and $Z$ be the
list of exact affine maps $f_W$ at ordinary blocks. For
the entire affine product $F$ we have
\[
 H(F)\ge I(Z;F\mid C)
       = k(1-1/n)H(f_{W_n})-H(Z\mid F,C).
\]
The equality uses independence before revealing $F$.
By the chain rule the last entropy is bounded by the
cost of reading the matrices, then the translations, at
each position. One bit for \eqref{ff:affgood} and at most
$n\log|\mathcal A|$ bits at each second-test failure
suffice for the translation part. The bounds above give
\[
 \frac1kH(F)\ge (1-1/n)H(f_{W_n})
                -C n/N-C n/(\delta N)-o_{N,\delta}(n).
\]
For the entire linear product the first test alone gives
the analogous estimate with $H(A_{W_n})$. For upper bounds
communicate $Z$ (or just the linear matrices) together
with $C$, costing at most the corresponding $k$-fold
main entropy plus $k(l\log|\mathcal A|+O_N(1))$.

Pass first to the rate in $k$. For a given accuracy
choose $\tau$ small, then $\delta$ as above, then $N$
large, and finally take $m$ large. Since
$m=n+l+O_N(1)$, the entropy rates per original letter
approach the required limits to within that accuracy,
as do the exterior rates by \eqref{ff:budgetjoins}. Diagonalizing
over accuracies proves Theorem~\ref{ff:blocksapprox} and
completes Theorem~\ref{ff:set}.

\section{An example in every dimension}\label{ff:ex}
For each $d\ge2$ there are systems covered by
Theorems~\ref{ff:affine} and~\ref{ff:exact} having the following three properties.
\begin{itemize}
\item there are exact overlaps of distinct equal-length words,
\item distinct maps at a sequence of lengths are closer than
      any exponential in the length,
\item $d-1<\Hd\mu<d$.
\end{itemize}

Choose $c$ strictly between $1/d$ and $1/(d-1)$. Take two
matrices $A=\diag(\lambda_1,\ldots,\lambda_d)$ and $B$ very
close to $2^{-c}I$, with the $d$ diagonal entries of $A$ and
all $d^2$ entries of $B$ together algebraically independent
over the rationals. In this example the $\lambda_i$ denote the entries of $A$. Such choices exist by avoiding countably
many polynomial zero sets. We may require that all singular
values of both matrices have negative binary logarithms in
$(c-\epsilon,c+\epsilon)$, with $\epsilon$ so small that
\[
     (d-1)(c+\epsilon)<1<d(c-\epsilon),
     \qquad 2\epsilon\binom d2<1.
\]

The semigroup is Zariski dense. The powers of $A$ are dense
in the diagonal torus in the Zariski topology by multiplicative
independence and the Vandermonde determinant on distinct
monomials. The algebraic group closure also contains the
conjugate torus by $B$. Its Lie algebra contains the diagonal
matrices and $B E_{11} B^{-1}$, whose entries are all nonzero.
Conjugating by the diagonal torus isolates every off-diagonal
matrix unit, by independence of its distinct characters.
This gives the full Lie algebra, hence Zariski density.
Here the Zariski closure of a matrix semigroup in $\GL_d$ is
a group because the descending sequence of its translates by
successive powers of one member stabilizes, so it contains
that member's inverse.

The two matrices generate a projectively free semigroup. For any proposed
word identity, specialize the first two coordinates to
\[
      A_0=\begin{pmatrix}4&0\\0&1\end{pmatrix},
        \qquad B_0=\begin{pmatrix}1&0\\1/2&1/4\end{pmatrix},
\]
and use the identity on the remaining coordinates. In slope
coordinates the two maps send $[0,1]$ into disjoint proper
subintervals. Cancellation proves projective freeness at this specialization.
Thus equality even up to scalar, tested by cross-products of
entries, cannot hold at the chosen matrices.

Put $\lambda=\lambda_1$, take positive integers $n_j$ with
$n_1\ge 2$ and $n_{j+1}/n_j\to\infty$, strictly increasing,
and write $u=\sum_j\lambda^{n_j}$. Take $n_1$ sufficiently
large that $0<u<\lambda$. Use four letters
$F_v(x)=Ax+v\mathbf e_1$ with $v=0,1,\lambda,u$,
and one letter $Bx$. Give the two linear choices equal mass.
Conditional on $A$, put positive probabilities so concentrated
on zero that the full letter entropy is less than
$d(c-\epsilon)$. The distinct translations for $A$ exclude
a common fixed point. We have $F_0F_1=F_\lambda F_0$. At
length $n_j+1$, compare the word starting with $F_u$ and
otherwise using $F_0$ to the one with $F_1$ at positions
$n_i+1$ for $i\le j$ and $F_0$ elsewhere. Their difference
is a translation of length
\[
             0<\sum_{i>j}\lambda^{n_i}
                      \le \lambda^{n_{j+1}}/(1-\lambda).
\]
Write $\hp,\hm$ for the projective and affine entropy rates
and $\Vol=p(\Phi)$ for the total flag cost. Then
$\hp=1>\Vol$, since all affine costs lie in the chosen interval.
Also
\[
     \sum_{i<d}c_i<1=\hp\le\hm\le H(p)<\sum_{i\le d}c_i .
\]
The claimed dimension range follows. This argument needs
only bounds on the exact affine entropy rate.

\subsection{Computing the entropy rate}
One can insist that $u$ be transcendental over the countable
field of matrix entries. Indeed choose each $n_i$ from
$\{N_i,N_i+1\}$ with $N_i$ growing so rapidly that the
first differing term dominates all later differences. This
gives uncountably many possible values of $u$, with the same
superexponential approximation property.

Given the linear word, let $a_i,b_i,h_i$ indicate the letters
$F_1,F_\lambda,F_u$, respectively. Use zero outside the word.
The exact translation is equivalent to the labels
\begin{equation}\label{ff:carry}
                  (a_i+b_{i-1},h_i),\qquad 1\le i\le n+1.
\end{equation}
Indeed $\lambda\mathbf e_1=A\mathbf e_1$, so the coefficient
of the product of the preceding $i-1$ matrices applied to
$\mathbf e_1$ is $a_i+b_{i-1}+u h_i$. Conversely equality of
translations separates the two parts by transcendence of $u$.
Each resulting polynomial identity holds in the formal matrix
entries. Specializing both matrices to $z I$ distinguishes every
position by its power of $z$.

Let $H_l$ be the entropy of the labels on a run of $l$
independent $A$-letters, including the final carry. Each $B$
terminates a run and records its carry without starting a
new one. Given the linear word, the different runs contribute
independently. The mean number per letter of runs of length $l$
with a $B$ on each side tends to $2^{-l-2}$. End runs have bounded
expected length, and $H_l\le 2l$ controls the tail. Hence
\[
                 \hm=1+\sum_{l\ge1}2^{-l-2}H_l .
\]
After $l=M$ the omitted part is at most
$(M+2)2^{-M-1}$.

For example take $d=4$, $c=3/10$, $\epsilon=10^{-6}$ and
conditional weights $(61,1,1,1)/64$ in the order $0,1,\lambda,u$.
Evaluation through $M=72$ gives
\[
       1.1661646289908281<\hm<1.1661646289908282,\qquad
       3.88720247<\Hd\mu<3.88722839 .
\]
Here is a second expression which explains the loss of entropy.
Read the hidden carries backwards, given the labels and the
linear word. The last carry is recorded and specifying the
others recovers all the letters. Before an $A$-step let
$v,w$ be the forward likelihoods of the previous carry being
zero or one. The five labels $(0,0),(1,0),(2,0),(0,1),(1,1)$
give the new likelihoods, before division by $64$,
\[
       (61v,v),\quad (v+61w,w),\quad (w,0),\quad(v,0),\quad(w,0).
\]
At a $B$-step the old carry is read off and the new carry is
zero. At an $A$-step the only ambiguity in the old carry,
given the new one, is at label $(1,0)$ with new carry zero.
Future labels and carries give no further information once
the new carry is known.

Positive likelihoods for both old values require a most recent
$A$-label $(0,0)$ followed by $m-1$ consecutive $A$-labels
$(1,0)$, for some $m\ge1$, before the step in question.
Then $v:w=61m:1$. The loss at this step is the binary entropy
of $1/(m+1)$ on the ambiguity event. In the stationary input
the probability of the specified history \emph{and} this event is
\[
      \frac{127}{128}\frac{61(m+1)}{128^{m+1}} .
\]
Indeed the carry just before the zero label must vanish, and
the two terminal possibilities have unnormalized weights
$61m$ and $61$ over the $m+1$ letters. At the left boundary
the factor $127/128$ becomes one, a negligible correction by
geometric summability. The chain rule in reverse order and a
telescoping sum therefore give
\[
 H(p)-\hm
   =61\left(\frac{127}{128}\right)^2
        \sum_{n\ge2}\frac{n\log n}{128^n}
   =0.00746835857685885\ldots .
\]
For the numerical bounds it suffices to sum through $n=15$,
bound the remaining numerators by $n^2$ and sum a geometric
majorant of ratio $4/128$. Reduce logarithms to $[1,2]$
by powers of two and use $112$ terms of
$-\log_{\rm e}(1-x)=\sum_{i\ge1}x^i/i$ for $0\le x\le1/2$
with the geometric remainder. This agrees with the run formula.
The dimension interval uses $\hm/(c+\epsilon)$ and
$\hm/(c-\epsilon)$ as endpoints. Thus the entropy and dimension
bounds distinguish the cost of actual coincidences from the
arbitrarily close distinct products in this family.

\division{marked}{Conditioning on an entire environment}{Conditioning on an entire environment}
A mark may reveal any part of a step. We now give
the observer every mark and ask which products can still
be distinguished. The position tail must include the
marks before the decreasing intersection is taken.

\section{Products in a given environment}\label{mk:results}
Consider a probability kernel of invertible affine maps on
$\R^d$ indexed by a mark. Sample i.i.d.\ marks $M_i$ and then
independent maps $f_i$ from their respective kernels. Equivalently
the pairs $(f_i,M_i)$ are i.i.d., with arbitrary dependence
within a pair. All spaces are standard Borel. Put
\[
       \envmarks=\sigma(M_i:i\ge 1),\qquad
       M^n=(M_1,\ldots,M_n).
\]
We ask for dimensions under the conditional law given $\envmarks$,
for almost every value of the marks. Even for a fixed finite
list of linear parts one could reveal all these parts and
choose a different finite set of translations at every time.
Exact coincidences of words must then be checked with the
marks held fixed.

The estimates for configurations and the tests from
Chapters~\ref{ch:charts}--\ref{ch:general} will be used
on the original probability space. We condition the
dimension calculation in Chapter~\ref{ch:dynamical} on the
marks as well. The distinction is essential for Fourier
estimates, which need not survive fixing the environment.

The main new probabilistic
argument is in Sections~\ref{mk:future} and~\ref{mk:truncate}. The set results are
in Section~\ref{mk:sets}.

\subsection{The two walks}
Write $f_i(x)=A_i x+b_i$. Assume $d\ge2$, and require that
the determinant-one normalizations of the positive-determinant
words from the linear support are Zariski dense in $\SL_d(\R)$.
For the affine problem assume also that the top linear
Lyapunov exponent is negative, there is no common fixed point
of the affine support, and for some $\tau>0$
\[
           \E(\|A_1\|+\|A_1^{-1}\|+\|b_1\|)^\tau<\infty.
\]
Write $-c_1>\cdots>-c_d$ for the exponents, put
$S_r=\sum_{i=1}^r c_i$ and let $X=\lim_n f_1\cdots f_n(0)$.
The assertion on distinct exponents follows from the density
assumption as in Section~\ref{ff:conf}. For the purely linear problem
we need only the same density and a positive power moment
of the norms of the normalized matrices and their inverses,
dividing each matrix by $|\det A|^{1/d}$. Write the exponents
as $\lambda_1>\cdots>\lambda_d$ in this case. In the affine
case set $\lambda_i=-c_i$. We use base two throughout.
Let $F=(L_k)_{1\le k<d}$ denote the limiting flag of the
leading left singular spaces of $A_1\cdots A_n$. Use $L_0=0$,
$L_d=\R^d$.

For $g_i=f_i$ or $g_i=[A_i]$ (projective class), put
\begin{equation}\label{mk:taildef}
 W_n=g_1\cdots g_n,\qquad
 \tail_g=\bigcap_{n\ge1}(\envmarks\vee\sigma(W_j:j\ge n)),
 \qquad h_g=I(g_1;\tail_g\mid\envmarks).
\end{equation}
All sigma fields are completed. The marks go \emph{inside}
the intersection. Write $a=h_f$ and $h=h_{[A]}$.
These are defined without a Shannon entropy hypothesis.
In particular
\begin{align}
 h_g&=\sup_\pi\lim_{n\to\infty}I(\pi(g_1);W_n\mid M^n),
                                                        \label{mk:partition}\\
 h_g&=\lim_{n\to\infty}\frac1n H(W_n\mid M^n)
                      \qquad\text{if }H(g_1\mid M_1)<\infty .
                                                        \label{mk:rate}
\end{align}
Here $\pi$ ranges over finite Borel partitions and $H$ is
conditional Shannon entropy, equivalently the supremum over
finite partitions, with the outer expectation over the
conditioning data. It can be finite for continuously varying
conditional atoms. To see \eqref{mk:partition}, given $\envmarks$
the letters are independent. Positions from $n$ onwards
give $W_n$ and the later letters. These extra letters give
no information about the first $n$ given the marks and
$W_n$. Apply reverse martingale convergence to each finite
partition, then take the supremum. For \eqref{mk:rate} the
approximation error is uniformly bounded by the remaining
conditional letter entropy, tending to zero along finite
generating partitions. Also
\[
    H(W_n\mid M^n)-H(W_{n-1}\mid M^{n-1})
                           =I(g_1;W_n\mid M^n)
\]
for finite entropies, by removing the initial letter.

\subsection{Dimension and recovery}
For a list $v$ of positive numbers sort it as
$v_1\le\cdots\le v_N$ and set
\[
   \cL_v(H)=\sum_{i=1}^N\min\{1,(H-\textstyle\sum_{j<i}v_j)_+/v_i\}.
\]
The empty list gives zero and an infinite $H$ fills the list.
On $\Phi=\{(i,j):1\le j<i\le d\}$ attach the weights
$w_{ij}=\lambda_j-\lambda_i$, and write $p(E)=\sum_E w_{ij}$,
$\cL_E=\cL_{(w_{ij})_{(i,j)\in E}}$. An ordinary partial flag
$F_E$ is given by cuts between adjacent indices, with $E$
the set of pairs crossing at least one cut. The spaces at
the cuts are retained. All dimensions of measures in the
statements are exact dimensions, meaning the common almost
sure limit of log ball mass divided by log radius. Conditional
assertions hold almost surely in the indicated data.

\begin{thm}\label{mk:flag}
For every partial flag,
\[
  I([A_1];F_E\mid\envmarks)=\min(h,p(E)),\qquad
        \dim\law(F_E\mid\envmarks)=\cL_E(h).
\]
In particular put $b=\min(h,p(\Phi))$. The flag $F$ is
determined by $\envmarks,F_E$ if and only if $p(E)\ge b$.
If $h\le p(\Phi)$ then $\tail_{[A]}=\envmarks\vee\sigma(F)$
modulo null sets. If the conditional law of the projective
step has a non-atomic component for a set of marks of
positive probability, then $b=p(\Phi)$.
\end{thm}

\begin{thm}\label{mk:aff}
In the affine setting, with $c=(c_1,\ldots,c_d)$,
\begin{align*}
   s:=I(f_1;X\mid\envmarks)&=\min(a,S_d),&
         \dim\law(X\mid\envmarks)&=\cL_c(a),\\
   j:=I(f_1;X,F\mid\envmarks)&=\min(a,S_d+b),&
         \dim\law(X\mid\envmarks,F)&=\cL_c(j-b),\\
   I(f_1;F\mid\envmarks)&=b,&
         \dim\law(F\mid\envmarks,X)&=\cL_\Phi(j-s).
\end{align*}
If $a\le S_d+b$, then $\tail_f=\envmarks\vee\sigma(X,F)$
modulo null sets. If $a\le S_d$, then
$\tail_f=\envmarks\vee\sigma(X)$. In particular below full
point dimension the point and the marks determine the
whole flag. If the conditional affine step law has a
non-atomic component on a set of marks of positive
probability, then $j-b=S_d$.

For $0\le k\le d$,
\begin{align}
 I(f_1;F,X+L_k\mid\envmarks)&=\min\{j,b+S_d-S_k\}, \label{mk:coset}\\
 \dim\law(X+L_k\mid\envmarks,F)
             &=\cL_{(c_{k+1},\ldots,c_d)}(j-b).
\end{align}
Given $\envmarks,F$, knowledge of the coset $X+L_k$
determines $X$ exactly when $j-b\le S_d-S_k$.
\end{thm}

Here and below determination means existence of a Borel
function agreeing almost surely. In Theorem~\ref{mk:aff}
the law of the coset uses the usual quotient metric with
$F$ fixed. For instance the last coordinate, in a
direction normal to the limiting hyperplane, is read
at cost $c_d$, the most rapid contraction. In contrast,
for any fixed nonzero linear functional on the point
the first cost is $c_1$ by Section~\ref{mk:analytic}.

\begin{ex}\label{mk:digits}
Take $A$ satisfying the affine hypotheses on the linear
part. Take independent bounded real variables $U,D$,
independent of $A$, with $U$ non-atomic and $D$ discrete
with at least two values. Fix $v\ne0$. Use the affine map
and mark
\[
             x\longmapsto Ax+UDv,\qquad M=(A,U).
\]
These steps have no common fixed point. Conditional on the
marks the point is a sum of independent scalar digits in
known directions with known coefficients. The entire
linear sequence is known, so $b=0$. The affine entropy
$a$ equals $H(D)$ even when infinite. Indeed a collision
between two distinct length-$n$ digit words imposes
\[
       \sum_{i=1}^n A_1\cdots A_{i-1}v\,
                         (D_i-\widetilde D_i)U_i=0.
\]
Given the matrices and the other coefficients, one of
the $U_i$ would be prescribed. With probability one
there is no collision, by countability over pairs and
lengths. Each product therefore recovers the first digit
given the marks, and \eqref{mk:partition} gives the claim.
In particular the conditional point dimension is
$\cL_c(H(D))$, and its image modulo $L_k$ has dimension
$\cL_{(c_{k+1},\ldots,c_d)}(H(D))$.

This works even for a law of $U$ carried by a set of
dimension zero. One can take $\sum_{j\ge1}\epsilon_j2^{-j^2}$
with independent fair bits. The leading differing bit
dominates the remaining tail and the first $m$ bits give
a cover by $2^m$ intervals of length $O(2^{-m^2})$.
\end{ex}

\section{Relative configurations}\label{mk:config}

We use the coordinates of Ledrappier and Lessa
\cite{LL,LLD} in the convention of Sections~\ref{ff:conf} and~\ref{ff:aug}.
Take an independent inverse stationary flag $\xi$, with
orthonormal rows ordered so their first $j$ common kernels
give its $(d-j)$-space. In this frame the increasing flag
$F$ has a unique lower unitriangular column representative
$x$. This holds almost surely by transversality for the
unconditional law. In the affine setting use indices $0$
through $d$, with extra positions $(i,0)$ of weight $c_i$.
The augmented representative is
\[
                  \begin{pmatrix}1&0\\X^\xi&x\end{pmatrix}
\]
where $X^\xi$ is the point in the row frame.

A set $E$ of lower positions is admissible if its
complement in the strict lower triangle is transitive
under composition $(i,j),(j,k)\mapsto(i,k)$. Write
$H_E$ for the subgroup of lower unitriangular matrices
vanishing on $E$, and write $B_E$ for the right coset
of the representative modulo $H_E$, using the polynomial
section supported on $E$. Define
\[
        s_E=I(g_1;B_E\mid\xi,\envmarks),\qquad
        E_+=E\cap\Phi,\quad E_0=E\setminus E_+ .
\]
Here $g$ stands for the projective or affine walk as
appropriate. For either walk linear configurations
give the same conditional informations when based on the
same linear steps and marks. Given the first mark, what
the first step tells us about the limiting flag depends
only on its projective action.

\begin{thm}\label{mk:all}
In the linear problem $s_E=\min(b,p(E))$. In the affine
problem, extending $p$ with the column weights, we have
\begin{equation}\label{mk:mix}
             s_E=\min\{j,p(E_0)+\min(b,p(E_+))\}.
\end{equation}
For every admissible pair $A\subseteq E$, order the new
entries in $E\setminus A$ by increasing weight and write
$A=A_0\subset\cdots\subset A_m=E$ for the successive
sets and $v_i$ for the new weights. Then
\begin{equation}\label{mk:chain}
      \dim\law(B_E\mid\xi,\envmarks,B_A)
                        =\sum_{i=1}^m (s_{A_i}-s_{A_{i-1}})/v_i.
\end{equation}
The conditional law is a point mass if and only if
$s_A=s_E$.
\end{thm}

For instance the affine plane alone, without the rest
of the flag, uses $E=\{(i,h):0\le h\le k<i\le d\}$.
Its cost is $\min(j,S_d-S_k+\min(b,p(E_+)))$.
The independent reference is dispensable for intrinsic
observations such as the plane or an ordinary partial
flag, using the smooth changes of coordinates on the
open charts. In recovering one intrinsic observation
from another, independence from the entire future permits
the same deletion of the reference.

\subsection{The dimension input and its base}
For now use the letters $s,b,j$ for the three actual
conditional one-step informations, without their proposed
values in terms of $a,h$. We first obtain \eqref{mk:chain}
and the cost bounds
\begin{equation}\label{mk:bounds}
          0\le s_E-s_A\le p(E\setminus A).
\end{equation}
In particular all the informations in question are finite.

Use the two-sided shift of \emph{pairs}. Its past
$\mathcal P$ supplies $\xi$. Include the entire future
mark sequence in the base together with the past.
Writing $\mathcal S=\mathcal P\vee\envmarks$, we have
\[
    \mathcal S\vee\sigma((g_i,M_i):1\le i\le n)
                           =\mathcal S\circ T^n
\]
for canonical letters $g_i$ and the left shift $T$.
If using the original matrices as letters, take their
past in the definition of $\mathcal P$ as well.
This equality persists with $B_A$ adjoined at the
corresponding times. Indeed the word and initial
reference transport the coset bijectively. The past
beyond the reference is independent of the future
pairs conditionally on the reference. The triangular
dimension theorem of Sections~\ref{dy:tri}--\ref{dy:linear} applies on this
base. The geometric verification there is unchanged
since it is on the original stationary probability
space. For the augmented problem the affine splitting
with line $(1,X)$ and the linear splitting at infinity
give the exponents $0,-c_1,\ldots,-c_d$ as in
Section~\ref{ff:aug}. In particular the proof of the triangular
theorem uses invertible changes of the fibre coordinates
and requires no irreducibility in this augmented group.
Each new entry is one real coordinate with rate $v_i$.
The order keeps the sets admissible, since a hidden pair
composing to a visible entry would need a new hidden
member of strictly smaller weight. This proves
\eqref{mk:chain} and \eqref{mk:bounds}.

Write $g^n=(g_1,\ldots,g_n)$. We have
\begin{equation}\label{mk:word}
 I(g^n;B_E\mid\xi,\envmarks)
       =I(W_n;B_E\mid\xi,\envmarks)=n s_E .
\end{equation}
Apply Proposition~\ref{rec:retain} to letters consisting of
the step and its mark, with $C=(\xi,\envmarks)$ and
$Y=(C,B_E)$. The target is $F$ or $(X,F)$ and the product
discards the marks. They are already in the conditioning.
The coarser configuration over $C$ pulls back and pushes
forward by the triangular action. With $A\subseteq E$,
Theorem~\ref{rec:one} applied over $(C,B_A)$ gives residual
information $(\ln 2)(s_E-s_A)$ in nats for $B_E$ and
the point-mass criterion in Theorem~\ref{mk:all}.

\subsection{Closure and the change of reference}
Call $E$ closed when conditional on $\xi,\envmarks,B_E$ the
support is Zariski dense in the indicated coset in the
full chart. We detail the relative form of the reduction
of Sections~\ref{ff:closure}--\ref{ff:gain} and~\ref{ff:aug}, since conditioning the matrix
estimates separately at a fixed mark sequence would
give no reason for them to hold.

\begin{prop}\label{mk:closed}
For each admissible $E$ there are closed $J,P$ with
$J=E\cup P$ such that $B_J$ is determined by
$\xi,\envmarks,B_E$, the linear part of $P$ is an ordinary
partial flag, the observed part of column zero of $P$
in the affine case is a suffix, and
\begin{equation}\label{mk:remove}
                 s_E=s_J=s_P+p(E\setminus P).
\end{equation}
The set $J$ contains every admissible configuration
determined by the same data.
\end{prop}
\begin{proof}
We describe the changes in the proof of the closure
and deletion propositions in Sections~\ref{ff:closure}--\ref{ff:gain}.

\paragraph{Closure.}
Pulling back a conditional law given a letter, the marks,
the reference and the record gives the conditional law
at the updated reference, shifted marks and pulled-back
record. This follows by disintegration from independence
of the pairs. In particular the translated Zariski
closures of the conditional supports obey the same
diagonal inclusion as in Section~\ref{ff:closure}. Their degree
spaces have stationary dimensions, so the inclusion is
equality. Use ergodicity of the original shift of pairs.
In comparing two nonzero Pl\"ucker coordinates, stop at
successive positive returns of the original walk. At
such a time the remaining pairs are fresh, independently
of the updated inverse flag, which has stationary law.
Thus the log ratios at the beginning and end have the
same distribution. The tightness tests of
Sections~\ref{ff:closure} and~\ref{ff:aug} concern only the original distribution
of the diagonal stretches and are unchanged. The
translated closure is therefore a fixed coordinate
subgroup, yielding the maximal $J$ as there. The stopping
argument concerns the distribution of the two endpoints
of a pathwise identity. We have made no assertion about
the sign process for a fixed environment.

\paragraph{Escape.}
In Section~\ref{ff:escape} put the marks in the base. The affine
map of the free entries, also after lifting to monomials
of any fixed bounded degree, is unchanged. The probability
of a good predictor at a base is computed in this
conditional law. Approximation by the base and finitely
many actual letters still has arbitrarily small error,
and the pullback above gives the law of the next block.
Frequencies of good bases and small errors hold by
ergodicity of the shift of pairs and its fixed positive
powers. The bound on the expansion of each hyperplane
test uses the ordinary law of large numbers. Thus the
same deletion of probability tending to zero gives
uniform exponentially small conditional mass of the
tested tubes. This procedure does not assert a uniform
estimate for the original laws at every base.

\paragraph{Information in a short interval.}
Use the grids, directed costs and choices of lengths in
Sections~\ref{ff:change}--\ref{ff:window} with $\envmarks$ in every conditioning.
The expectation of the one-letter information, as a
function of the reference and current future marks,
equals $s_E$ by \eqref{mk:word}. It is nonnegative and
integrable by \eqref{mk:bounds}. The $L^1$ ergodic theorem
therefore gives the required convergence of window
averages, uniformly in the deterministic starting time
by stationarity. Equivalently one can truncate and use
stationarity to bound the discarded mean. Under the
tilted law of the initial reference the error is still
$o(1)$ for each fixed tilt bound. Prediction of finite
partitions uses only the original diagonal and chart
bounds and the known prefix, and is still available
with the marks given. Finite partitions of the letter
and record approximate the conditional information by
monotone convergence. Thus both inequalities for reading
a short word apply. The information remaining in the past
telescopes with the same marks in all terms. The
prediction of the whole flag or point by a short prefix
has the original error probability. Giving the marks can
only decrease the entropy of its grid given this prefix.
These facts give both conclusions of the window estimate
of Section~\ref{ff:window}.

\paragraph{Deletion.}
Use the independent \emph{unconditional} change of the
inverse flag in Section~\ref{ff:probe}. In particular the two
references have the same marginal independently of the
entire forward sequence of pairs. The unused fresh
reference still has its ordinary stationary law after
adjoining the marks to the side information. Thus the
simple-root estimate from Li's Fourier theorem
\cite[Theorem~1.7]{Li} in that argument is unchanged.
The expansions of Section~\ref{ff:move} are deterministic. In
Section~\ref{ff:gain}, the conditional law on a closed coset
given the marks is unchanged by the tilt at fixed old
reference. The tube estimate just established and the
short-word estimate apply with this additional base.
In particular the retention bit is formed before giving
the fresh reference. The equality of marginal means,
the two grid mass bounds and the comparison of the two
experiments retain exactly their proofs. This gives the
full information difference at each active deletion.
The augmented calculation in Section~\ref{ff:aug} uses the
same independent linear reference and only linear simple
roots. The iteration and the combinatorial description
of the inactive positions now give \eqref{mk:remove}.
\end{proof}

\subsection{Partial flags and the column}
We next prove
\begin{align}
 s_E&=\min(b,p(E)) \qquad (E\subseteq\Phi),\label{mk:linear}\\
 s&=\min(j,S_d),\quad
 s_{C_r\cup E}=\min\{j,S_r+\min(b,p(E))\}
          \qquad (E\subseteq\Phi),                    \label{mk:prefix}
\end{align}
where $C_r=\{(i,0):1\le i\le r\}$ and $E$ is admissible.
This is before identifying the budgets with the entropy
of products.

If $b>0$, every nonempty ordinary partial flag has positive
relative information. Otherwise some $L_k$ is determined
by the marks, by \eqref{mk:word} and independence of the
reference. At a fixed first mark take two independent
conditional first steps and the \emph{same} independent
future pairs. The two steps take the same tail $k$-plane
to the same $L_k$. For almost every such pair their
projective quotient thus fixes almost every $k$-plane of
the unconditional stationary law. Its support is Zariski
dense in the Grassmannian. Indeed the support is forward
invariant for the support semigroup by stationarity and
continuity. The positive words acting on any support
point give a Zariski dense subset by the density
hypothesis and transitivity. Fixing a plane is an
algebraic condition. A map fixing all $k$-planes fixes
every line by intersection, so its projective class is
trivial. Thus the projective step is determined by its
mark, contradicting $b>0$.

With this positivity, Proposition~\ref{mk:closed} and
\eqref{mk:bounds} give the minimal deficit argument of
Section~\ref{ff:minimal}. For a minimal closed ordinary partial
flag $P$ with $s_P<\min(b,p(P))$ we have $s_P>0$ and
$s_A=\min(s_P,p(A))$ for every admissible $A\subseteq P$.
Here we record the conditional inputs to the rectangle
argument of Sections~\ref{ff:blockentropy}--\ref{ff:vary}.
\begin{itemize}
\item The equal-length and longer-prefix grid comparisons
use the original stretch estimates. Given a word, reference
and marks, the tail has the law at the shifted marks, in
the updated reference. Averaged over the pairs, its base
has the original stationary distribution. Full dimension
at full cost follows from \eqref{mk:chain}. Thus the small
conditional cell deletion in the pullback estimate holds
on a set of original probability tending to one.
The information cost of the word given its grid uses
\eqref{mk:word} and the finite-partition prediction above.
\item Draw the several codings independently given
$(\xi,\envmarks,B_P)$. The short prefixes have the same
sublinear information cost with the marks also in the
conditioning on the coarse grid. Adding the other short
prefixes cannot increase that cost because they are
conditionally independent given the whole record and
base. All diagonal blocks are still Zariski dense jointly
on the hidden fibre by closedness. Consequently the
intersection and spanning selections have positive
probability under this conditional sampling after
averaging. The fixed positive lower bounds on the
selected minors can be taken on a set of positive
probability just as in Section~\ref{ff:samples}.
\item Both tube constraints are deterministic on the
retained sets. Their entropy estimates with a polynomial
cutoff lose only $o(n)$ on the exceptional sets since
the fine indices have $O(n)$ log cardinality. This gives
both rectangle inequalities there, with the relative
costs. The variation of one resolution in Section~\ref{ff:vary}
is purely numerical and yields the same contradiction.
\end{itemize}
This proves \eqref{mk:linear} when $b>0$. When $b=0$ it
is immediate from monotonicity.

For the point, if $s=0$ then $X$ is determined by $\envmarks$.
The same two-step comparison now gives equality of two
conditional affine steps on the unconditional point
support. Its affine span is full. Indeed that span is
invariant for each invertible step, so its direction
is either zero or all of $\R^d$, and the first case
would give a common fixed point. Hence $s=0$ forces
the entire affine step to be given by its mark and
$j=0$. We may take $s>0$ below.

Apply Proposition~\ref{mk:closed} first to $C_r$. If $P$
meets $C_r$ the suffix property puts the whole column
in $J$, giving $s_{C_r}=s$. Otherwise \eqref{mk:remove}
and the upper bound $S_r$ give $s_{C_r}=S_r$ and
$s_P=0$. This proves $s_{C_r}=\min(s,S_r)$ even when
$b=0$. In that case $F$ is given by the marks, $s=j$
and \eqref{mk:prefix} follows. If $b>0$ and $s_{C_r}<s$,
the linear part of $P$ must be empty by positivity.
Transitivity of the hidden entries then forces its
suffix to be empty or the full column. The latter is
excluded by $s>0$. Hence $C_r$ is closed in this case.

Take $b>0$. If $s<S_d$, Section~\ref{ff:first} applied to
the single column rectangle shows that $C_d$ cannot
be closed. The inputs are the prefix costs just proved
and the two-length estimates above. The closure of
$C_d$ can add only an ordinary partial flag, since an
active deletion would have positive cost and leave the
whole column. Thus $X,\envmarks$ determine a nontrivial
subspace. The propagation argument of Section~\ref{ff:propagate}
gives the whole flag. More explicitly, use
$q$ with $S_q<s\le S_{q+1}$, also allowing $s=S_d$
for this implication. The column grid at depth $nc_{q+1}$
leaves $o(n)$ information in the point about the first
$n$ steps given the reference and marks. Compare two
prefixes given the exact point with a second prefix
given this grid, retaining the marks and reference.
If there is a missing neighbouring block, the two
directions are separated with probability bounded below
by closedness of the enlarged column. In the comparison
law first fix the original prefix and the first $q$
tail coordinates in its updated frame. The tube bound
for the closed $C_q$ applies to the free simple entry
at the shifted marks. Sum over the subexponentially many
possible grid cells \emph{after} using this bound
against the second prefix kernel. The exponential
upper estimate and the sublinear comparison cost are
incompatible. This proves $j=s$ if $s<S_d$, and also
proves that $C_d$ is closed whenever $j>s$.

Finally, in the case $j>s$ repeat the linear argument
relative to $X$ as in Section~\ref{ff:joint}. The linear costs
are now $s_{C_d\cup E}-s$. Closure takes place above
$C_d$ with only linear deletions. Every nontrivial ordinary
partial flag has positive cost here by closedness of
$C_d$. For the pullback the extra base point is known
at the shifted time by undoing the word, and has the
stationary joint law together with the shifted marks
and updated reference. All other inputs listed above
are unchanged. Thus
$s_{C_d\cup E}=s+\min(j-s,p(E))$. If $j=s$ the same
identity follows directly. This proves \eqref{mk:prefix}
at $r=d$ using $j\le S_d+b$. For smaller $r$ apply
\eqref{mk:remove} to $C_r\cup E$. A meeting of the suffix
with $C_r$ gives the full-column value. Otherwise the
entire prefix costs $S_r$ and the rest costs at least
$s_E$ by \eqref{mk:bounds}. The two matching upper bounds
give \eqref{mk:prefix} in all cases.

\section{Recovering part of the future}\label{mk:future}

We now identify the information in terms of exact products.
Take $Y=F$ for projective products and $Y=X$ or $(X,F)$
for affine products. Write $u=I(g_1;Y\mid\envmarks)$.
Then $I(g^n;Y\mid\envmarks)=I(W_n;Y\mid\envmarks)=nu$
and $u\le h_g$, by \eqref{mk:word} or directly by invertible
transport, independence of the pairs and tail measurability.
In the case $Y=X$ we will use this section only for
$s<S_d$, so that $F$ is known given $Y,\envmarks$.

Write $w$ for the homogeneous matrix or a fixed measurable
determinant-normalized projective lift of $W_n$, using
determinant of absolute value one. Take the countable
report $C_0(w)$ of Section~\ref{ff:coarse} with representative
$w_*$ satisfying
\begin{equation}\label{mk:report}
         |w_*^{-1}w-\id|\le 2^{-j_0},\qquad
         H(C_0\mid M^n)\le nu+O(j_0+\log(n+1)).
\end{equation}
Here $j_0\ge1$ is an integer. To verify the entropy bound,
first give $Y,\envmarks$. The output frame required in that
proof is then known. The singular logarithms have first
absolute moments $O(n)$, and the input projection volumes
and log size of the tail point have exactly the original
averaged estimates. Thus the packing bound there gives
$H(C_0\mid Y,\envmarks)=O(j_0+\log(n+1))$. Now use
$I(C_0;Y\mid\envmarks)\le nu$ and independence from later
marks.

For $j_0\ge\sqrt n$ include in $C_0$ also the report $C_*$
at depth $\lf{\sqrt n}$, with its own representative.
This still satisfies \eqref{mk:report} by the same conditional
packing bound at each depth. Enlarge the report to $C$ by including $M^n$ and any
further data depending on the first $n$ pairs. The
observation will include future marks, \emph{outside}
the report. In particular, for a fixed report and
true product the future supplied to a test will have
its original law.

\begin{lem}\label{mk:credit}
For some $c_0>0$ and a deterministic $R_n=o(n)$, uniformly
over $\sqrt n\le j_0\le n$ and integers $0\le m\le c_0j_0$,
\begin{equation}\label{mk:creditbound}
       I(w;\cO\mid C)\le R_n,\qquad
       \cO=(Y,(M_i)_{i>n},g_{n+1},\ldots,g_{n+m}).
\end{equation}
\end{lem}

The point of the uniformity is that a word of length
comparable to $j_0$ is allowed, yet $R_n$ can be used in
\emph{choosing} $j_0$. Just bounding the extra information
by $mu$ would lead to a circular choice of scales.

\begin{proof}
Let $V=(g_{n+1},\ldots,g_{n+m})$. The report is independent
of the future pairs given the product and $M^n$, and $Y$
is obtained from the product and that future. Hence
\begin{align}
 I(w;\cO\mid C)
   &\le I(w;\cO\mid C_0,M^n)\notag\\
   &=(n+m)u-I(C_0;Y\mid\envmarks)
                     -I(V;Y\mid C_0,\envmarks).              \label{mk:debit}
\end{align}
Here $V$ is independent of $w,C_0$ conditionally on
$\envmarks$, and the information about $Y$ given by $w,V$
equals that given by all $n+m$ letters.

The first subtracted term is at least $nu-o(n)$.
Use only $C_*$. Given it and the first $i-1$ letters,
apply its representative to an independent uniform flag
or to zero as appropriate and undo these letters. For
the pair use both procedures. This predicts a fixed
finite continuity partition of the time-$(i-1)$
observation with error tending to zero as $n-i\to\infty$.
The input perturbation is in a fixed compact neighbourhood
of the identity for large $n$, so the singular gap and
contraction estimates of Section~\ref{ff:coarse} apply in the
original law. For a partition $\pi$ with $N$ cells
and error probability $p_i$,
\[
 I(g_i;C_*\mid\envmarks,g^{i-1})
   \ge I(g_1;\pi(Y)\mid\envmarks)-h_2(p_i)-p_i\log N.
\]
Indeed the shifted pair sequence is independent of the
preceding pairs. Sum and exhaust by generating partitions
to get $H(C_*\mid\envmarks)\ge nu-o(n)$. By packing,
$H(C_*\mid Y,\envmarks)=o(n)$, proving the assertion.

For the second subtraction note that $w_*^{-1}Y$
approximates the true shifted observation $w^{-1}Y$
to within $2^{-3j_0/4}$ with probability tending to one,
uniformly over the indicated depths. This follows from
\eqref{mk:report}, tightness of the shifted point and the
bounded derivative on flags near the identity.
The sum of log positive Lipschitz constants for the
inverses of the next $\lf{c_0j_0}$ steps is at most
$j_0/2$ with probability tending to one for small enough
$c_0$, by the integrable log norms. Here take the
logarithm of the maximum of one and each constant.
These estimates are uniform by $j_0\ge\sqrt n$ and
the law of large numbers.

Thus, given $C_0,Y$ and the first $i-1$ letters of $V$,
undo those $i-1$ letters in the approximation to predict
the same partition starting at letter $n+i$. Error
probabilities tend uniformly to zero for $1\le i\le m$.
This time use the chain rule for $I(V;Y\mid C_0,\envmarks)$.
The true current observation and current letter, given
the marks, have their shifted conditional law independently
of $C_0$ and these earlier letters. Each term is therefore
at least $I(g_1;\pi(Y)\mid\envmarks)-o_\pi(1)$. Taking
the partitions to exhaust and $m\le n$ gives the lower
bound $mu-o(n)$ uniformly. This proves \eqref{mk:creditbound}.
\end{proof}

\section{A truncated surprise estimate}\label{mk:truncate}

We give the modified testing argument. It is useful
when the finite sets of possible steps can differ at
every location. In particular the distances between
possible products need not lie in a subexponential
number of annuli. The argument uses the shifted grids
and entropy tests of \cite{PR} and Sections~\ref{ff:tree} and~\ref{ff:rivals}.

Given a report $C$ suppose there are at most $K^n$
possible products $w$, with $K\ge2$ fixed. For this
section it suffices to work in the following setting.
\begin{itemize}
\item There are one or two Euclidean arrays of fixed
dimensions representing $w$ injectively together, of
diameters at most $B2^{-j_0}$. A step advances one
array, currently at depth $r$, by giving its cell in
a grid of mesh $2^{-r-1}$ with a fresh independent
uniform shift modulo the mesh, in each coordinate.
All previous answers are retained. Both depths start
at $j_0$. The order is independent of shifts, products
and observations given $C$ and separates all the
products eventually. Write $d_i$ for a distance
comparable to maximum coordinate distance in the
current array $i$. The arity is uniformly bounded.
\item Let $l$ be any sufficiently large integer through
$A k_1$ with $A$ a sufficiently large fixed integer
and $k_1\to\infty$. For each $l$ we may except boundary
steps, increasing with $l$ and specified by the report
and presampled order, of total expected surprise
at most $C' n l/D$ for some $D\to\infty$. In the
one-array case there is no boundary. Constants in the
bound can depend on the other fixed parameters.
\item At any other step, take up to $2^{\gamma l}$
proposals in the current parent. From $\cO$ test
each proposal as in Section~\ref{ff:rivals}. For any true
product in the same descendant after $B_3 l$ steps
as some proposal, each proposal in its descendant is
accepted with probability at least $b_0$. Each proposal
at distance $d_i\ge B^{-1}2^{-r-\tau l}$ from the truth
is accepted with probability at most $2^{-\gamma l}$.
Here $B_3$ is a fixed positive integer, and $\tau,\gamma,b_0$
are fixed positive constants with $\tau<1$. The steps
to a descendant include the current step. Each such
descendant has diameter at most $B2^{-r-l}$ in the
tested array. The tests may
depend on the list. Conditional on $C,w$ the observation
has its original testing law, independently of the order
and shifts.
\end{itemize}
All the randomization for the order and the shifts may be
given in advance. At each step denote by $q_j$ the conditional
probability of the actual child, by $J_j=-\log q_j$ its
surprise, and by $p_j$ one minus the largest conditional
child probability. The conditioning includes the report,
all randomizations and all earlier answers. Put
$\mathcal P=\sum_j\E p_j$ and $I_0=I(w;\cO\mid C)$.
The number of branchings on each path is finite.

\begin{lem}\label{mk:trunc}
Suppose $k_1=o(D)$, $I_0+n/D=o(k_1)$ and $k_1\le n$.
Then $H(w\mid C)=o(n)$.
\end{lem}
\begin{proof}
We include the details of the truncation since capping an
index without changing the lists of proposals would fail
on a very small child.

\paragraph{First comparison.}
Let $N_j(v)$ be the averaged probability that independent
samples in the current parent split at this step and have
maximum coordinate distance at most $2^{-r-v}$ in its
array. For $v\ge1$,
\begin{equation}\label{mk:near}
          \sum_j N_j(v)\le C''(1+v)2^{-v}\mathcal P.
\end{equation}
For distances between $2^{-r-u-1}$ and $2^{-r-u}$ the
fresh shift splits with probability $O(2^{-u})$.
The shell event before this shift has probability bounded
by twice the expected sum of the $p$'s until the next
$u+O(1)$ advances of that array, including the given
step, or through the rest of the path if necessary.
Indeed the two samples must then have separated, so at
least one has missed a most probable child, choosing ties
consistently. Each sample separately follows the correct
law at every later step. This argument first averages
over the fresh and later shifts. The parent and the
shell before the split are independent of those shifts
given the report and earlier choices. A step belongs to
$O(1+u)$ such runs per array, since starts are counted
only in that array. Sum over shells to get \eqref{mk:near}.

Take a fixed large $l_*$ and put $v=\lf{\tau l_*}-C_4$
with $C_4$ fixed large. The split probability is at least
$p_j$. For splitting samples farther apart than
$2^{-r-v}$ the laws of $\cO$ at the two descendants
$B_3l_*$ steps down have total variation distance at least
$b_0/2$ away from the boundary. Use one proposal per
descendant. The diameter bound and the choice
of $C_4$ ensure separation for all the comparisons.
Using the parent law and Pinsker's inequality, the
mean squared distance is bounded by a constant times
the information from these $B_3 l_*$ answers about
$\cO$. The chain rule counts each answer at most
$B_3l_*$ times. The fixed boundary costs $O(n/D)$
since the conditional mean of $J_j$ dominates $p_j$.
Taking $l_*$ large in \eqref{mk:near} and absorbing gives
\begin{equation}\label{mk:pins}
                  \mathcal P=O(I_0+n/D)=o(k_1).
\end{equation}

\paragraph{Two lists.}
Ignore for now the boundary for $l=A k_1$. We prove
\begin{equation}\label{mk:truncated}
       \sum_{j\ {\rm interior}}\E\min(J_j,k_1)
                                      =O(I_0+\mathcal P).
\end{equation}
The notation includes the interior indicator inside the
expectation. A largest child contributes $O(p_j)$ in
conditional mean. The same bound, with a fixed constant,
holds for the other children with $J_j\le k_0$, for a
large fixed $k_0$. For any remaining child $v$ of parent
$P$ with probability $q$ put
\[
            k=\min(\cf{-\log q},k_1),\qquad l=A k .
\]
In particular the \emph{entire} class $k=k_1$ has
probability $O(2^{-k_1})$ in $P$ by bounded arity.
Use $0<\kappa<\min(\tau/10,\gamma/4)$ and $A>4/\kappa$.
At distance $B_3 l$ steps from $P$ form the two lists
of descendants
\[
 \mathcal H_v=\{U\subseteq v:\pr(U\mid v)\ge2^{-\kappa l}\},
 \qquad
 \mathcal H_P=\{U\subseteq P : \pr(U\mid P)\ge2^{-\kappa l}\}.
\]
The first threshold is \emph{relative to the child}.
Use the following requirements.
\begin{enumerate}[label=(\roman*)]
\item The $\mathcal H_v$ descendants have mass at least
$1/2$ in $v$.
\item For independent draws in $v$ and in $P$, the
probability that the second lies outside $v$ but within
$2^{-r-\tau l/2}$ of the first in maximum norm in
array $i$ is at most $2^{-2\kappa l}$.
\item The descendants outside $\mathcal H_P$ have
total mass at most $2^{-k/2}$ in $P$.
\end{enumerate}

We show that failures charge at most $O(\mathcal P)$
in total expected truncated surprise. For (ii) use
\eqref{mk:near}. The first sample in $P$ supplies the
probability $q$ of the specified child, so a bound is
\[
        \sum_{k=k_0}^{k_1} k2^{2\kappa l}
                  \sum_j N_j(\tau l/2)=O(\mathcal P).
\]

For (i) and (iii) fix the report, order and shifts.
With at most $D_0$ children we have, for every $t>0$,
\begin{equation}\label{mk:predictcost}
              \E(J_j\mid P)\le t p_j+D_0(\log_2 e)2^{-t}.
\end{equation}
Assign weight $1$ to a largest child and $2^{-t}$
to all others. For each probability $a$ and assigned
weight $w$ use $a\log(w/a)\le(w-a)\log_2 e$ and sum.

For a failure of (i) the expected sum of the \emph{next}
$B_3l-1$ surprises given $v$ is at least $\kappa l/2$.
Indeed this is the entropy of the descendants relative
to $v$, of which the light ones carry at least half
the mass. Sum \eqref{mk:predictcost} over these steps with
$t$ a sufficiently large constant. The conditional
expected sum of the $p_i$ there is at least $c l$.

Start at the first failure of (i) on the path and
take the interval of $B_3l$ steps including this split.
Resume the search immediately after this interval,
using the value of $l$ at each new start. Selection of
a start is known upon entering its child, since the lists
involve only the fixed tree law. Given this entry,
the expected sum of \emph{all} truncated surprises in
the interval is at most $k+(B_3l-1)\log D_0=O(l)$.
Here the cap pays for the first step, even if the
selected child is extremely rare. The preceding
conditional lower bound pays for the interval from
the $p_i$'s within it. Sum over possible selected
children. On each path these intervals are disjoint
and contain every failure, giving $O(\mathcal P)$.

For a failure of (iii) the analogous entropy from
the parent through all $B_3l$ steps is at least
$\kappa l 2^{-k/2}$. This time take $t=k$ in
\eqref{mk:predictcost}. For $k_0$ large the conditional
expected sum of the $p_i$ in this interval is at
least $c(l/k)2^{-k/2}$. The expected truncated
surprise in the entire class $k$ in this parent
is $O(k2^{-k})$. At fixed $k$ the intervals count
each step at most $B_3l$ times. The bound for these
failures is therefore
$C\mathcal P\sum_k k^2 2^{-k/2}=O(\mathcal P)$.
One may first pay for failures in a finite prefix,
keeping the complete intervals, then increase the
prefix.

\paragraph{Testing and restoring the missing surprise.}
For the remaining child propose one representative
of each descendant in the union of the two lists,
at most $2\cdot2^{\kappa l}$ proposals. Use the event
of acceptance of any proposal in $\mathcal H_v$.
It has probability at least $b_0/2$ given $v$. Given
$P$ its probability is at most
\[
             q+2^{-k/2}+2^{(\kappa-\gamma)l}
                                         +2^{-\kappa l}.
\]
The first two terms allow the child and all light
parent descendants. Separated comparisons account for
the third term. For any outside point too close to a
proposal from $\mathcal H_v$, its entire descendant
in that list is within the relaxed distance in (ii),
and has mass at least $2^{-\kappa l}$ in $v$. This
gives the last term. Since $q\le 2^{1-k}$, binary data
processing gives a lower bound proportional to $k$ for
the divergence of the observation law in $v$ from
that in $P$. Sum by the chain rule to obtain
\eqref{mk:truncated}.

For fixed report, order and shifts the path sum
$J=\sum J_i$ is the surprise of the exact product.
Write $B$ for the full boundary cost on the path and
$T$ for the truncated interior sum. For $h=n\log K$ we have
\[
                \E J\le \E B+(1+h/k_1)\E T+\log_2 e .
\]
Indeed at a leaf of mass $p>0$ either $J=B+T$ or $T\ge k_1$.
In the second case $(1+h/k_1)T\ge h$, so the possible
excess in the weighted estimate is at most
$p\log(2^{-h}/p)\le 2^{-h}\log_2 e$.
Sum over at most $2^h$ leaves. Averaging also over the
data, we have $\E T=o(k_1)$ by \eqref{mk:truncated} and
\eqref{mk:pins}, while $\E B=O(n k_1/D)=o(n)$ enters
\emph{without} the factor $1+h/k_1$. Hence $\E J=o(n)$.
This proves the lemma.
\end{proof}

\section{Application to the position tails}\label{mk:applications}
For each of the three observations choose scales as follows.
Using $R_n$ of Lemma~\ref{mk:credit}, take integers satisfying
\begin{equation}\label{mk:choose}
 R_n+\sqrt n=o(k_1),\qquad k_1=o(D),\qquad
                 D=o(j_0),\qquad j_0=o(n).
\end{equation}
Such choices follow by taking successive geometric means
with $n$. Lemma~\ref{mk:credit} will cover the next $O(D)$
letters as well as all future marks. In applying
Lemma~\ref{mk:trunc} we choose the testing constants first,
and only then the fixed integer $A$ multiplying the
surprise index.

\subsection{One array}
Use $Y=F$ or $Y=X$. Write $B_Y=p(\Phi)$ or $B_Y=S_d$,
respectively. Suppose $u<B_Y$. In the point case we
have $s=j$ and $F$ is determined by $X,\envmarks$ as proved
in Section~\ref{mk:config}. By Section~\ref{dy:diffuse} the law of
$g_1$ given $M_1$ is purely atomic almost surely.

For each mark select measurably a list of at most $K$
possible transformations. Give $T_i=g_i$ outside this
list and a blank on the list. In particular such lists
can be made to increase to all the atoms almost surely.
One construction codes the group by a Borel subset of
the unit interval, takes the quantiles of the conditional
law at the first $K$ members of an enumeration of the
rationals in $(0,1)$ and keeps the values in the coding
space. Every jump is caught eventually. Write $T^n$
for all these reports. We prove
\begin{equation}\label{mk:mask}
               H(W_n\mid M^n,T^n)\le nu+o_K(n).
\end{equation}
Take $C=(C_0,M^n,T^n)$ and the single array $w_*^{-1}w$.
Use $d_i=|v^{-1}w-\id|$ for a comparison to $v$. This
is comparable to maximum array distance since the relative
matrices are near the identity. Given $C$ there are at
most $K^n$ possibilities and all splits use bounded arity.

We verify the test assumption from
Sections~\ref{ff:lists}--\ref{ff:finish}. The only change is in selecting
the lists. Take a prefix of the independent future with
product $G$ and let $y$ be the observation after it.
For the moment work at the uncapped stopping time
of the test. Write $\mathcal M'$ for the marks
\emph{after} $G$. Then $(y,\mathcal M')$ has its
original joint law independently of $G$. In each coarse
cell and for each net direction make the lists with the
additional label $\mathcal M'$, using regular conditional
probabilities. Their required entropy bound is
\[
 H([y]_{h+L}\mid [y]_h,\mathcal M')
                         \le(\dim_{\rm amb}Y-\zeta)L
\]
for all large $L$, uniformly in $h$. This is the
increment lemma of Section~\ref{dy:diffuse}, with ambient dimension
$d$ for the point and $|\Phi|$ for the flag. The
argument using a basis of possible directions now averages
over the cell and label. It gives the same positive
probability of a true list entry since the direction
is independent of both. On the far branch fix both
$y$ and its label in the hit estimate. Each longitudinal
list has exactly the same size restriction for every
label. The norm, angular and radial estimates are for
the original distribution of the tested word $G$.
They require no estimate conditional on its marks.
In particular the additive determinant term in the
radial calculation is still the actual determinant
of the letter used in that walk. The rejection if the
stopping time exceeds $C_2 l$ letters costs the same
exponentially small probability. All the required
observations are available by \eqref{mk:choose}.

This gives the test with one proposal at a time even
without the covering condition in Section~\ref{mk:truncate}.
It suffices to take descendants after $l$ steps.
Lemma~\ref{mk:trunc} gives $H(W_n\mid C)=o_K(n)$. Adding
the cost in \eqref{mk:report} proves \eqref{mk:mask}.

\subsection{From masked entropy to the relative tail}\label{mk:unmask}
The letters in Theorem~\ref{rec:walk} are the pairs
$(M_i,g_i)$ and the old marks are $M_i$. Products use the
second coordinates only. Since the first coordinates are
given, the conditional information of the first pair equals
that of $g_1$. The later masks beyond $n$ are independent
of the prefix given the marks. Thus \eqref{mk:mask} gives
\eqref{rec:masked} with the appropriate change of units.
First take $K$ large to make the probability of a nonblank
small, then take $n$ large with $K$ fixed. The same argument
allows an additional cost per letter tending to zero as
$K\to\infty$ after $n\to\infty$.

It follows that $h_g\le u$ under the strict deficit.
We have proved $b=\min(h,p(\Phi))$ and $s=\min(a,S_d)$.
If $h_g=u$, apply Proposition~\ref{rec:tailtest} to the
equivariant limit $Y$ and the full mark sequence. This gives
$\tail_g=\envmarks\vee\sigma(Y)$ modulo null sets.
We will also use this argument for the joint observation.

\subsection{Testing the pair when the flag has a deficit}
Take $Y=(X,F)$. We have $j\le\min(a,S_d+b)$.
It remains to show $a\le j$ when $j-b<S_d$. Under this
strict inequality the conditional affine step laws are
purely atomic by Section~\ref{dy:together}. Continue to use
\eqref{mk:choose} and the affine masks on lists of size
at most $K$.

Suppose first $b<p(\Phi)$. Include the exact projective
product $U_n=[A_1\cdots A_n]$ in the report. All proposals
and true products in a report have the same projective
part. Use the affine test just proved with lists labelled
by the exact shifted flag as in Section~\ref{ff:joint}, also
giving the shifted marks. Indeed for $k=\lf{L/c_d}$
the forward covering of the point cell alone gives
\[
 H([X]_{r+L}\mid [X]_r,F,\envmarks)
            \le k(j-b)+\sum_i(L-kc_i)_++o(L).
\]
Given the first $k$ letters and $F$ one knows the
shifted flag. The conditional entropy cost of giving
the point cell at depth $r$ at that shifted time
averages to $H([X]_r\mid F,\envmarks)$ by independence
of the pairs, and cancels the original coarse entropy.
The word information is $k(j-b)$ by \eqref{mk:word}.
Hence the required deficit is uniform, and the shifted
flag serving as label is read correctly under every
proposal since the projective parts agree. We obtain
\[
                    H(W_n\mid C_0,M^n,T^n,U_n)=o_K(n).
\]

For each mark take as projective list the image of
its affine list. The corresponding projective mask
is known from that mark and the affine mask, even if
several affine steps have the same projection. By
\eqref{mk:mask},
$H(U_n\mid\envmarks,T^n)\le nb+o_K(n)$. Also, given
$\envmarks,U_n$, the flag is independent of the affine
prefix. Thus
\begin{align*}
 H(U_n\mid C_0,\envmarks,T^n)
  &\le H(U_n\mid F,\envmarks,T^n)+I(W_n;F\mid C_0,\envmarks,T^n)\\
  &\le I(T^n;F\mid\envmarks)+o_K(n)+I(W_n;Y\mid C_0,\envmarks)\\
  &\le n I(T_1;F\mid\envmarks)+o_K(n).
\end{align*}
The first information in the last line uses the chain
rule, adjoining earlier full letters and undoing them.
The other error is from Lemma~\ref{mk:credit}. The mask
information tends to zero as $K$ increases along
exhausting lists. Indeed for a finite partition $\pi$ of the step,
\[
 I(T_1;F\mid\envmarks)
 \le I(T_1;\pi(f_1)\mid\envmarks)
      + I(f_1;F\mid\envmarks,\pi(f_1)).
\]
The second term can be made small since
$I(f_1;F\mid\envmarks)<\infty$. With this partition fixed
the first term tends to zero by the indicator estimate in
Remark~\ref{rec:finiteprice}.

This proves the masked bound
with vanishing additional cost per letter. Hence $a\le j$.

\subsection{Testing the pair when the flag is full}\label{mk:twotests}
Now $b=p(\Phi)$ and $j<S_d+p(\Phi)$. Use the
two-array tests of Sections~\ref{ff:lastcase}--\ref{ff:rivals}. We check their
application, including the boundary term of
Section~\ref{mk:truncate}. There is no multiplicity or
counting hypothesis on the matrix entries. Take
$C=(C_0,M^n,T^n)$ and the two arrays
\[
      w_*^{-1}w,\qquad
  \text{its linear part normalized to determinant one}.
\]
The determinant is positive within this chart. The
distances are those of Section~\ref{ff:twoclocks}, on the affine
group and its projective linear quotient. They have
the required comparability within the chart.

\paragraph{The order.}
Use grid entropies and mutual informations in
Section~\ref{ff:lastcase} with the future marks also conditioned
upon. These are numbers averaged over the marks,
so the choices of array and intervals do not use the
realized future. The joint two-mesh deficit is
\[
 H([X]_{r+L},[F]_{t+L}\mid [X]_r,[F]_t,\envmarks)
                      \le (d+|\Phi|-\zeta)L
\]
for some fixed $\zeta>0$, all sufficiently large $L$ and
all $r,t\ge0$. Use the two-grid comparison of
Section~\ref{dy:together} with the present value of $j$. The row
and column bounds on the mutual informations and the
allocation to the two scores use only the chain rule.
This gives the same order and the selected interval
with the required conditional deficit in Section~\ref{ff:lastcase}.
In particular the entropy of a fixed point label is
finite and the conditional flag measure is full
dimensional by \eqref{mk:linear}, \eqref{mk:chain}. Its
conditional grid entropy divided by the depth tends to
$|\Phi|$, by Fatou's lemma and compact covering. The
argument ruling out eventual exclusive refinement of
the flag therefore applies. All products are separated.

For every $l$ use as boundary the last $C_6l+O(1)$ steps
of a round for a sufficiently large fixed $C_6$. For
any depth of either array the probability of being used
in this boundary is $O(l/D)$. Indeed each round advancing
that array advances it by between two positive multiples
of $D$, and at an eligible start its random length gives
this probability bound conditionally on previous rounds.
In a mixed round the final segment advances both arrays
in positive proportions up to a constant error. There
are boundedly many eligible starts along each path for
a given depth. As in Section~\ref{ff:lastcase}, the entropy at
that depth is bounded by its entropy given the report,
the shifts and just the earlier answers in the same
array. This upper bound is independent of the order and
sums to at most $n\log K$ per array. Hence the boundary
estimate is $O_K(nl/D)$, including at fixed $l_*$.
Off this boundary the order advances the tested array
by at least $B_2 l$ steps during the next $B_3 l$ steps,
using the constants of Section~\ref{ff:lastcase}. In the one-array
alternative in a mixed round this is ensured by requiring
at least $B_2 l$ steps of approach still to go. In the
simultaneous alternative both arrays advance by at least
$B_2 l$ steps.

\paragraph{The tests.}
Apply the test with a list of competing products in
Section~\ref{ff:rivals}. The stopping rule depends on the true
future letters it reads and the chosen depths. The
choices of intervals and lengths are made with the
conditional entropies just described. The prefix and
the remaining marked sequence are independent at
the uncapped stopping time. Use the marks in that
remaining sequence as an extra label in every list,
including the conditional probabilities $p,p^*$ of
the joint cells and their neighbours. The near
estimate averages the resulting success probability
over these marks. For the comparison to another proposal,
the bounded multiplicity estimate for the relative
transformation holds at \emph{each} fixed value of the
marks, by summation of cell masses. In particular using
$2^{\eta l}$ as the allowed mass ratio still costs at
most $O(2^{-\eta l})$ per competitor. For each specified
close proposal, the event that the true pair is listed
and all these comparisons succeed gives its acceptance.
The positive lower bound applies to each such proposal.

For the far estimate, after fixing the initial piece of
the stopped prefix, keep the mark label of the remaining
tail fixed when applying the estimate for a curve in a
pair of boxes in Section~\ref{ff:sharedrad}. This estimate is uniform
in the probability measure on the cells, with the
neighbourhood and derivative bounds there. The conditional
law with this label is the law used for the mass
comparison as well. For precision about the order of
integration, independently sample the final short piece
of the prefix and the untouched tail of pairs. The test
uses the tail label and observation but does not condition
the short piece on its marks. In the smoothed parameter
majorant integrate over the tail observation with that
label. All size, derivative and line integral bounds
are uniform in the label. Apply the common radial
estimate to the short piece with its \emph{original} law,
then average over the tail labels. The estimates using
the moment of the point apply before or after this
averaging as bounds on the total exceptional probability.
Thus the two acceptance bounds are the ones required in
Section~\ref{mk:truncate}, using at most $C_2D$ future
letters and the given marks. This verifies the last
hypothesis of Lemma~\ref{mk:trunc}.

We conclude that $H(W_n\mid C)=o_K(n)$, so again
\eqref{mk:mask} holds with $u=j$. Section~\ref{mk:unmask}
gives $a\le j$, completing the proof of the three
information identities. The tail assertions follow
there as well. This proves Theorem~\ref{mk:flag} and
Theorem~\ref{mk:aff} apart from the assertions on cosets,
by \eqref{mk:chain} and \eqref{mk:prefix}.

\division{environment}{Observations and sets in a fixed environment}{Observations and sets in a fixed environment}
A point and a direction can require different lengths
of the observed environment. Keeping track of the two
lengths gives a projection estimate, then formulas for
analytic images and random homogeneous attractors.

\section{How long to reveal the environment}\label{mk:lastmark}

It remains to prove the formula \eqref{mk:coset} for suffixes
of the affine column. The original proof uses angular
Fourier decay in the \emph{forward} flag. With all marks
given the law of that flag may even be a point mass.
We give the finite-time argument that permits the use
of the original Fourier estimate.

Use $P_k=\Phi\cup\{(i,0):i>k\}$, so that $B_{P_k}$
is equivalent to $Y_k=(F,X+L_k)$ given the reference.
The reduction of Section~\ref{ff:suffix}, using
Proposition~\ref{mk:closed}, is as follows. It suffices
for $0<k<d$ to prove
\begin{equation}\label{mk:payment}
     P_k\text{ closed}\quad\Longrightarrow\quad
                      s_{P_k}-s_{P_{k+1}}=c_{k+1}.
\end{equation}
Indeed if $s_{P_k}<j$, its closure must be some $P_l$
with $1\le l\le k$. An active deletion in the closure
would be outside $P_k$, contradicting its equal cost.
If $l<k$, \eqref{mk:payment} at $l$ also contradicts equal
cost. Thus $s_{P_k}=\min(j,s_{P_{k+1}}+c_{k+1})$.
Use the endpoint costs $j,b$.

\subsection{The two times}
Assume $P=P_k$ closed. Write
\[
  \alpha=(k+1,0),\quad \beta=(k+1,k),\quad
  t=c_{k+1},\qquad e=c_{k+1}-c_k<t .
\]
Use the resolutions of Section~\ref{ff:suffix}. The positions
$(i,h)$ with $i>k$, $0\le h\le k$ have resolution
$c_i$, and all other visible positions have resolution
$w_{ih}+\delta$ with $\delta>0$ sufficiently small.
Write these resolutions as $\theta_\gamma$. The unique
maximizer of $\theta_\gamma/w_\gamma$ is $\beta$ at
$t/e$. Both $\alpha,\beta$ have resolution $t$.
Take
\[
    N=\lf{\tau n},\quad T=tN,\quad m=\lf{tn/e},\qquad
                 \mathcal E_n=\sigma(M_1,\ldots,M_m).
\]
Choose $\tau>0$ small enough that $m-(n+N)$ is at
least a positive multiple of $n$ for large $n$ and
all strict depth margins in that proof hold.

Use the coarse chart $x=c v u$ there, with $u\in H_P$,
centre $c$ and visible coordinates of $v$ based at
zero. Here $x$ denotes the full augmented matrix.
Let $C$ be the coarse record at depths $n\theta_\gamma$,
$C_\beta$ its simple-angle label, and let $R,A^*,B^*$
be the fine records at $(n+N)\theta_\gamma$ relative
to this chart. More precisely $A^*,B^*$ are the
$2^{-T}$-cells of
\[
                 A=2^{tn} v_\alpha,\qquad B=2^{tn}v_\beta,
\]
and $R$ consists of all other fine indices.
In the simple entry $B$ uses only the ordinary angle
$x_\beta$ and $C_\beta$. The geometry and log counts
of these grids are unchanged. The log norm of the
chart still has an exponentially decaying tail in the
averaged law. Hence the estimates discarding events
of probability $o(1)$ still have cost $o(n)$.

\begin{lem}\label{mk:partial}
With the \emph{finite} environment $\mathcal E_n$,
\begin{align}
 I(f^n;Y_k\mid\xi,\mathcal E_n,C)&=o(n),              \label{mk:partial1}\\
 H(A^*\mid\xi,\mathcal E_n,C,R,B^*)
     &\le N(s_P-s_{P_{k+1}})+o(n).                     \label{mk:partial2}
\end{align}
The two costs on the right still use all marks.
\end{lem}
\begin{proof}
For the information upper bounds on the first $n$
letters and on the next $N$ given the first $n$,
add the missing marks. They are independent of the
letters in question conditionally on the earlier data,
before giving $Y_k$. Thus the upper bounds are
$ns_P$ and $Ns_P$ by \eqref{mk:word}.

For the matching lower readings of $P$ from $C$ and of
$P_{k+1}$ from $(C,R,B^*)$, use the deterministic
prediction after undoing prefixes in Section~\ref{ff:suffix}.
It applies up to $(1-\epsilon)n$ and through the first
$(1-\epsilon)N$ steps of the second piece respectively.
In the latter the omitted position $\alpha$ cannot reach
another visible entry through hidden translations.
Prediction of any fixed continuity partition of the
current record has error tending uniformly to zero
on the indicated times, averaged over the pairs.
At time $i$ the information of the next step about
this true partition given the reference, $f^i$ and
$\mathcal E_n$ is computed at the updated reference
with $m-i$ future marks. It tends to the fully
conditioned value uniformly as $m-i\to\infty$. In fact
for a finite record partition both conditional entropies
in this information converge by martingale convergence,
with and without the letter given. The averaging uses
independence of the later pairs from the preceding
pairs and stationarity of the updated reference.
The partition error costs at most the binary error
entropy plus error times log cardinality.
Exhaust by partitions and let $\epsilon$ decrease.
This proves the lower readings $ns_P-o(n)$ and
$Ns_{P_{k+1}}-o(n)$.

Now subtract to obtain \eqref{mk:partial1}. Giving $f^n$
in \eqref{mk:partial2} costs at most \eqref{mk:partial1} since
all the readings are functions of $Y_k,\xi$. The
information supplied by the next $N$ letters is at
most the difference of the two second-piece estimates.
Given both pieces the remaining entropy is $o(n)$
by the fine relative bound at $\alpha$ from
Section~\ref{ff:suffix}, which is deterministic on the typical
sets. This proves \eqref{mk:partial2}.
\end{proof}

\subsection{The free angle}
Take two independent samples given
$(\xi,\mathcal E_n,Y_k)$. Set
\[
      \cS=(\xi,\mathcal E_n,C,R,f^{n,1},f^{n,2})
\]
with the last two entries denoting their length-$n$
prefixes. As in Section~\ref{ff:suffix}, use the $k$th coordinate
of the partial sum in the inverse linear frame of the
centre, truncated at $n$, for the estimate $z_i$ of
the hidden translation in sample $i$. This translation
is the $k$th coordinate of $x_{\rm lin}^{-1}X^\xi$.
Each estimate has error at most $2^{-\epsilon_0 n}$
off a set of probability tending to zero by the same
ordinary contraction and chart estimates. Take
$t\tau<\epsilon_0$.

The estimates obey $|z_1-z_2|\ge 2^{-o(n)}$ with
probability tending to one. Indeed closedness gives
atomless conditional law of the hidden coordinate
given $\xi,\envmarks,Y_k$, by the escape estimate above.
For two samples under the coarser conditioning, the
expected sum of squares of the conditional masses of
intervals of a fixed mesh is at most the corresponding
expectation with all marks, by conditional Jensen.
Allowing adjacent intervals costs a factor at most
three by Cauchy--Schwarz. The latter sum tends to zero
with the mesh, by atomlessness and dominated convergence.
Use the approximation by $z_i$ and diagonalize.

Write $U_i=A+z_i B$ and use a star for the cell of
mesh $2^{-T}$. Let $r_0$ be the dimension of the
ordinary simple entry given $\xi$, \emph{without}
marks. It equals $\min(1,I([A_1];F)/e)$ by
Section~\ref{ff:intro}. We claim
\begin{align}
 H(B^*\mid\cS,U_i^*)&=H(B^*\mid \xi,C_\beta)+o(n)
                                     =r_0T+o(n),          \label{mk:ang}\\
 H(U_i^*\mid\cS)&=H(A^*\mid\cS,B^*)+o(n).                 \label{mk:tr}
\end{align}
The upper bound in \eqref{mk:ang} drops the marks and
uses the ordinary simple-coordinate grid formula.
For the lower bound give the first $m$ letters of
sample $i$. The other short prefix costs at most
\eqref{mk:partial1}. More explicitly, given
$(\xi,\mathcal E_n,C)$ it supplies at most that
much information about the entire sample $i$, by
conditional independence given $Y_k$. The bound
therefore applies also to the term remaining after
giving any readings of that sample.

Given $\xi,\mathcal E_n,f^{m,i}$ the entropy of
$C,R,U_i^*$ is $o(n)$. To check the geometry, the
relative entries of two typical continuations have
sizes at most $2^{-mw_\gamma+o(n)}$. At $\beta$ this
is the coarse bound and everywhere else on $P$ it
meets the fine bounds by the strict margin. Thus
there are subexponentially many coarse charts and
the same bound on $R$ within one such chart.
Removing the hidden translations in row $k+1$ mixes
the first $k$ linear entries into the translation.
All but the $k$th already have fine precision. For
the latter the coefficient is estimated by $z_i$
to within $2^{-\epsilon_0 n}$, and the same prefix
is used for the two continuations. Hence
$|\Delta A+z_i\Delta B|\le 2^{-T+o(n)}$ by the
two-entry calculation of Section~\ref{ff:suffix}.
This proves the entropy bound.

At this point the choice of $\mathcal E_n$ matters.
Given just $\xi,\mathcal E_n,f^{m,i}$ the simple
entry is a translation of the ordinary fresh tail
entry times a signed scalar of modulus $2^{-tn+o(n)}$
on typical data. There are \emph{no} conditioning marks
left at the new time. The updated reference has stationary
law before discarding the exceptional sets. Thus the
pair $C_\beta,B^*$ has entropy at least $r_0T-o(n)$
on average given these data, by comparing with a
tail grid of depth $T-o(n)$. The loss on exceptional
sets is $o(n)$ by the log counts. This proves
\eqref{mk:ang}. Given $\cS,B^*$ the two labels $U_i^*,A^*$
determine one another up to $O(n+1)$ choices. The
chain rule with \eqref{mk:ang} gives \eqref{mk:tr}.

\paragraph{Comparison at the original angular law.}
The remaining argument of Section~\ref{ff:suffix} now applies.
Here is why it gives a payment of the full weight even
if $b=0$. Keep $\cS,U_1^*$ and sample an auxiliary
coding with the \emph{ordinary} conditional law given
$\xi,C_\beta,B^*$, using no conditioning on marks.
In the comparison law draw the auxiliary prefix through
$m$ given only $\xi,C_\beta$, then continue independently.
The relative entropy on the kept data and the auxiliary
coding is
\[
 I(B^*;\cS,U_1^*\mid \xi,C_\beta)+
                         H(C_\beta\mid\xi,f^m)=o(n).
\]
Indeed use the full ordinary posterior given
$\xi,C_\beta$ as intermediate law. The two likelihood
ratios are the updated probability of the fine cell
divided by its ordinary probability in the coarse cell,
and the reciprocal probability of the coarse cell given
the auxiliary prefix and reference. The auxiliary coding,
coarse label and reference have their ordinary joint
law in the first experiment. The estimate follows from
\eqref{mk:ang} and the coarse count. The finite marks
inside $\cS$ thus enter only the first probability
in the first ratio.

The fresh angle in the comparison law has exactly
the cutoff Fourier estimate of Section~\ref{ff:suffix}, since
its tail is independent, and the slope difference and
the rescaled diagonal multiplier have log moduli $o(n)$.
The mass and list comparison there gives, for
$D_i=-T^{-1}\log\pr(U_i^*\mid\cS)$ and every small
$\eta>0$, a $\kappa_\eta>0$ such that
\[
             D_2\ge\min(D_1+\kappa_\eta,1-\eta)-\epsilon
\]
outside arbitrarily small losses, for any fixed
$\epsilon>0$ and large $n$. The exponent is independent
of the fixed chart cutoffs. The two means agree by
exchangeability. If the payment in \eqref{mk:payment}
were deficient, \eqref{mk:partial2} and \eqref{mk:tr} would
give $\E D_1\le1-\delta$ for some $\delta>0$.
On the set $D_1\le1-\delta/2$ of uniformly positive
probability use $\eta=\delta/4$ for a fixed gain.
Use a second, sufficiently small $\eta$ on the
remaining set for an arbitrarily small loss, then
choose $\epsilon$ and the exceptional losses. This
contradicts the equal means, since $D_i\le1+o(1)$
up to tails of vanishing first moment by the cell
count. This proves \eqref{mk:payment}.

\subsection{Completing the configuration formula}
Now Section~\ref{ff:affall} gives \eqref{mk:mix}. To make explicit
the hypotheses of that reduction, take a minimal closed
inactive deficit using Proposition~\ref{mk:closed}. Purely
linear configurations and those containing all of
column zero have already been treated. The remaining
suffix requires a cut at $k$. If the linear part has
weight at least $b$, its record gives the full flag
by \eqref{mk:linear} and \eqref{mk:word}. Closedness then
includes all the linear positions, contradicting the
suffix calculation. Otherwise the linear part costs
its full weight and in particular has positive cost.
Minimality gives $s_A=\min(s_P,p(A))$ on every admissible
subset of this $P$ as in that proof. The merged
rectangles use exactly the conditional inputs listed in
Section~\ref{mk:config}. The hidden translation and linear
blocks are jointly Zariski dense in the prescribed
coset, and the relative matrix calculation is unchanged.
The same intersection and spanning inequalities therefore
give the contradiction. Finally apply \eqref{mk:chain}
between the linear flag and the suffix, and between
the suffix and the full observation, to finish
Theorems~\ref{mk:all} and~\ref{mk:aff}.

\section{Fixed analytic images}\label{mk:analytic}

The formulas for analytic images in Sections~\ref{ff:analytic}--\ref{ff:simultaneous}
also hold with the relative costs. We spell this out
because both the sign of the steps and the law of a
given letter in an information test require care.

On the flag manifold use the tangent filtration
$\mathcal V_{\le u}$ of Section~\ref{ff:analytic}. At a flag
represented by a matrix $R$ this is spanned by the
derivatives of the column flags of $R(I+t E_{ij})$
for $w_{ij}\le u$. It is independent of the choice of
$R$ by triangular conjugation. For an analytic map $g$
on flags write $v(g)$ for the ordered list of weights
with multiplicities the jumps in the maximum rank of
$dg$ on this filtration. In a family $g(f(x),z)$ use
only the differential in $z$ and take the maximum over
the given domain of pairs $(x,z)$.

\begin{thm}\label{mk:analyticthm}
Take a fixed connected open domain of positive
unconditional measure, and restrict the source to it.
Use real analytic maps to Euclidean spaces, and normalize
restrictions on the fibres of positive mass.
\begin{enumerate}[label=(\roman*)]
\item Given $\envmarks$, an observation $g(F)$ has dimension
$\cL_{v(g)}(b)$. An observation $f(X)$ of maximum rank
$r$ has dimension $\min(r,\cL_c(s))$.
\item In the affine case take
$(x,z)\mapsto (f(x),g(f(x),z))$ on a domain of pairs,
with $f$ defined on the point projection and $g$ on a
neighbourhood of the indicated arguments. The dimension
given $\envmarks$ is
\[
   \max\left\{\sum_{i=1}^r x_i+\sum_{l=1}^{|v|}y_l:
     \begin{array}{l}
       0\le x_i,y_l\le 1,\quad \sum_l v_l y_l\le b,\\
       \sum_i c_i x_i+\sum_l v_l y_l\le j
     \end{array}\right\}
\]
where $v=v(g)$ and $r$ is the maximum rank of $f$.
\item Given $\envmarks,X$ the second observation has
dimension $\cL_v(j-s)$. Given $\envmarks,F$ the first
observation has dimension $\min(r,\cL_c(j-b))$.
\end{enumerate}
These dimensions are exact. The almost sure assertion
is for each fixed choice of maps and domain.
\end{thm}

\begin{proof}
The exceptional analytic rank sets are null for the
ordinary laws by the polynomial estimate and Taylor
argument of Section~\ref{ff:analytic}, hence also on almost all
conditional fibres. In particular the derivative of
$f$ on the point at $X$ is injective on $L_r$ at
almost every point of the domain. The pivot calculations,
predictions and covers in the singular charts are
deterministic.

\paragraph{Work in original time.}
The positive-return blocks may themselves disclose
information about the steps given the marks. We do
not reveal their lengths. Use all original steps in
the information identities. We need that the times
of small differences between two distinct accumulated
root stretches have density zero, uniformly on translating
a fixed bounded interval in the case of equal weights.
For the sequence at successive positive returns this
is Sections~\ref{ff:reading} and~\ref{ff:simultaneous}. To pass to ordinary time,
bound the length of a block and the sum of its
absolute increments by a fixed $B$. On retained blocks
any such visit forces a visit at the block start to
the interval enlarged by $B$ on each side. Each block
contributes at most $B$ visits. On discarded blocks
charge the full length. The discarded proportion tends
to zero as $B\to\infty$ by the law of large numbers,
using the integrable return length and the bound on
absolute increments by a sum of log norms of the letters
and their inverses. The argument is simultaneous over
translated intervals. The last unfinished block is
negligible by finite mean length. Unequal weights
separate by the ordinary rate limits. Large single
increments have arbitrarily small upper density by
ergodicity. Thus the changes of order also have density
zero, with no return data supplied to the observer.

\paragraph{Prediction.}
In the tests of Sections~\ref{ff:predictall} and~\ref{ff:simultaneous}, include all
current and future marks in each base. The additional
base can be the full point or the full flag as well.
For a possible record $B_E$ given base $S$ use a test
of the form
\[
   \frac{2^{\phi(S,B_E,g_1)}}
        {\int 2^{\phi(S,B_E,g')}\,d\law(g_1\mid S)(g')}.
\]
Here $S$ includes the current inverse reference and
$\phi$ is bounded and uniformly Lipschitz in the record
coordinate. Its expected log score can approach
$I(g_1;B_E\mid S)$ by bounded approximation in the
relative entropy formula, using a compatible standard
Borel model with the Euclidean record factor. Given
the marks and previous letters, with any additional
base updated by inverse transport, the conditional
letter kernel is exactly the one in the denominator.
This follows by disintegrating the product of the
conditional letter laws. Thus for every fixed grid
label the product test still has conditional expectation
one. The probability of each grid label used in the
likelihood inequality is now its conditional probability
given the starting data.

The stationary log scores for true records are bounded
functions of the shift of pairs. The moving-window
argument of Section~\ref{ff:predictall} uses the density-zero
estimates above. In the flag problem the one-step
scores approach \eqref{mk:linear}. For joint readings
use \eqref{mk:prefix}. With the full point given, the
linear cost is $\min(j-s,p(E))$, and with the full
flag given the first $i$ point entries cost
$\min(j-b,S_i)$. These are exactly the inputs to the
same integrals of the active costs there, giving the
stated lower bounds.

\paragraph{Covers.}
The point upper bound uses the conditional source
dimension and the local rank bound. For flag covers
use the log density given a prefix relative to the
initial law with the marks given. The posterior of
the prefix now uses the product of the conditional
letter laws as reference. Chain multiplication after
inverting the prefix and the ergodic theorem give
limiting log densities per step $b$ on flags and $j$
on pairs. The negative part of each sampled one-step
log density has an exponential tail by integration
against the reference law. Finite information thus
gives integrability. With the other variable revealed,
use the difference of the corresponding log densities.
The single-prefix bound and likelihood transfer in
Sections~\ref{ff:obsend} and~\ref{ff:simultaneous} now apply on almost every fibre.

For the two-prefix bound of Section~\ref{ff:simultaneous} form
the good set for continuing from a flag on triples
of inverse reference, forward flag and \emph{remaining
marks}. The high probability estimates are on the
original shift of pairs, and disintegration gives a
set of triples of probability greater than $9/10$ with
the required conditional success bound at all sufficiently
large depths. The uniform avoidance of translated
intervals just proved holds on this same shift. At
the end of the first piece the triple is reached with
the required positive frequency by ergodicity. At a
fixed typical mark sequence, compare the first-piece
posterior given the pair to the independent letters
from their given kernels. In the second piece compare
only the posterior given the updated flag to the next
independent letters from their kernels. Their costs
per step are $j$ and $b$ up to the same arbitrarily
small errors. For fixed lengths the two independent
pieces use disjoint segments of the marks, so this
defines one experiment independent of the target pair
on that fibre. Counting the readings for a fixed
outcome gives the identical two-prefix cover. In
particular with lengths near $Ah$ and $(B-A)h$ at
grid depth $h$, $0<A<B$, its limiting exponent is
bounded by
\[
          Aj+(B-A)b+\sum_{i\le r}(1-Ac_i)_+
                                  +\sum_l(1-Bv_l)_+ .
\]
Take the infimum over a countable dense set of lengths
in this formula. By the two-constraint duality of
Section~\ref{ff:simultaneous} this gives the upper bound in (ii),
including when one or both budgets vanish. All
statements pass to normalized restrictions by
differentiation of measures in the target.
\end{proof}

In particular the distance to any \emph{fixed} centre
has conditional dimension $\min(1,\cL_c(s))$ almost
surely. Apply the result to squared distance and work
locally away from zero, a null exception in the
unconditional law. The estimate does not assert
absolute continuity.

\section{Random homogeneous affine constructions}\label{mk:sets}

We apply the conditional formula to compact sets. At each
level draw a fresh mark $M_i$ and use the same list
$\mathcal A(M_i)$ of affine maps at every node of that
level. The marks are i.i.d.\ and the lists are Borel,
ordered, nonempty and of length at most $K$. Assume
uniformly for all available maps $g(x)=A_g x+b_g$ that
\[
    0<\alpha\le\sigma_d(A_g)\le\|A_g\|\le\theta<1,
                          \qquad |b_g|\le C .
\]
Use as reference step the uniform choice from the list
after sampling the mark. Its support is assumed to have
no common fixed point, and its linear part satisfies the
density hypothesis of Section~\ref{mk:results}. Write
$K_{\mathbf m}$ for the compact set of limits of the
allowed compositions applied to zero at environment
$\mathbf m$. Put $\Gamma_n(\mathbf m)$ equal to the
set of \emph{distinct maps} obtained through level $n$.
For $0\le t\le d$ set
\begin{align}
 \varphi^t(A)&=\prod_{i=1}^d
                  \sigma_i(A)^{\min(1,(t-i+1)_+)},\notag\\
 Z_n(t,\mathbf m)&=\sum_{g\in\Gamma_n(\mathbf m)}
                               \varphi^t(A_g),\qquad
 P_*(t)=\lim_n \frac1n\E\log Z_n(t,\mathbf M),\label{mk:randomP}\\
 s_*&=\sup\{t\in[0,d]:P_*(t)\ge0\}.\notag
\end{align}
These are almost sure pressures. Indeed submultiplicativity
and the subadditive ergodic theorem give the same limit
without the expectation almost surely, first at rational
$t$ and then simultaneously everywhere by the uniform
singular value bounds. They also give continuity and
strict decrease in $t$. Write $P_{\rm w}$ for the analogous
pressure counting every allowed index word, even when
different words give the same map.

\begin{thm}\label{mk:set}
Suppose at least one of the following conditions holds.
\begin{enumerate}[label=(\roman*)]
\item Almost surely no distinct words of the same
length coincide as maps, at any length.
\item The distribution of the actual linear matrix of
the reference step has a non-atomic component of positive
mass.
\item The environment has finitely many types as
specified below. In particular this includes all
finite collections of finite systems.
\end{enumerate}
Then almost surely
\begin{equation}\label{mk:setdim}
       \Hd K_{\mathbf M}=\underline{\dim}_{\rm B} K_{\mathbf M}
                        =\overline{\dim}_{\rm B} K_{\mathbf M}=s_* .
\end{equation}
For each fixed real analytic map on a connected open
neighbourhood of a common containing ball, of maximum
rank $r$, the same dimensions of the image equal
$\min(r,s_*)$ almost surely. In (ii) and (iii) exact
overlaps are allowed. In all three cases if an overlap
occurs at some level with positive probability, then
$P_*(t)<P_{\rm w}(t)$ for every $0\le t\le d$.
\end{thm}

In (iii) the type is a measurable function taking
finitely many values. The number and order of the
linear parts are fixed by the type. Given that type,
the joint vector of translations has a law supported
on an affine subspace and giving mass zero to every
proper affine subspace therein. The subspace can be a
single point. Thus one may also use dependent
translations with a continuous parameter at each
level. In (ii) the actual matrices, including scalar
factors, are used. In particular the source of
non-atomicity can be scalar.

For comparison, J\"arvenp\"a\"a, J\"arvenp\"a\"a,
Wu and Wu \cite[Theorem~3.5]{JJWW} give a pressure
formula for a general class of random affine code
trees for almost every translation parameter, under
their contraction bound. Here the environments
are homogeneous within levels. The lists, including
translations, are prescribed, and the pressure in
\eqref{mk:randomP} incorporates exact map coincidences.

\subsection{The upper bound and a common lower-bound criterion}
If $s_*<t\le d$, the series of $Z_n(t,\mathbf M)$ is
almost surely finite. Stop each address at the first
length with $\sigma_{\cf t}(A_g)\le r$ for small $r$.
This singular value at stopping is at least $\alpha r$.
Cover the image of the containing ball by
$O(r^{-t}\varphi^t(A_g))$ balls of radius $r$, using
the singular axes. Use one cover per distinct map
at each length. This proves the upper box bound.
For the analytic image use Lipschitz continuity and
the rank bound on the box dimension of the image of
a compact set in the domain from Section~\ref{ff:sets}.

For the lower bound fix $0<t<s_*$. It suffices to
produce a block length $m$ and a law on marked blocks
of that length such that the marks have their original
product law, every allowed word has positive conditional
probability almost surely and, for independent blocks,
\begin{equation}\label{mk:sufficient}
  \lim_{k\to\infty}\frac1k
  \left(H(W_{km}\mid M^{km})+\E\log\varphi^t(A_{W_{km}})\right)>0 .
\end{equation}
Here $W_{km}$ is the entire affine product.
Indeed use as a single step the block product paired
with its mark string. The density hypothesis persists
for the support of products of any fixed length by
Section~\ref{ff:sets}. For an infinite support, use one
fixed support matrix $A$ and append fewer than $m$
copies to each word to reach a multiple of $m$.
Thus the original semigroup lies in a finite union
of right translates of the block semigroup, as needed
in the Zariski closure argument. Every word from the original support
belongs to the support of the corresponding length by
conditional positivity and the product law of the marks.
Powers of individual strict contractions exclude a
common fixed point. Thus Theorem~\ref{mk:aff} and
\eqref{mk:rate} give a conditional measure on $K_{\mathbf M}$
of dimension at least $t$, since the negative of the
linear rate is the interpolated cost of $t$ dimensions.
Apply Theorem~\ref{mk:analyticthm} for the image and let
$t$ increase through a countable set. The case $s_*=0$
needs only the upper bound.

\subsection{A random connecting word}
For the real matrix estimates we will use the following
fact. For each $\epsilon>0$ there is a length $b$ and
a constant $C_\epsilon$ such that the product $B$ of $b$
independent reference steps satisfies, for any two fixed
invertible matrices $U,V$,
\begin{equation}\label{mk:connect}
    L_j(U A_B V)\ge L_j(U)+L_j(V)-C_\epsilon
                    \quad(1\le j\le d),\qquad
    L_j(A)=\log\|\textstyle\bigwedge^j A\|,
\end{equation}
with probability at least $1-\epsilon$.
Indeed, in each proper exterior power the leading
left and right singular directions of $A_B$ converge
in law as $b\to\infty$ to the corresponding forward
and transpose stationary directions. This uses only
the marginal convergence on each side, with reversal
of the i.i.d.\ sequence for the transpose. Both
limiting laws give zero mass to every hyperplane
by Section~\ref{ff:conf}. Compactness makes the probability
of lying near a prescribed hyperplane uniformly small
for all sufficiently large $b$. The ratio of the second
singular value to the first tends to zero in probability.
Pair the normalized exterior product with a top right
covector of the exterior action of $U$ and a top left
vector for $V$. The leading term is bounded below
in modulus off the indicated exceptions. Use a union
over the proper powers and the uniform bound on
inverse norms for the fixed length, including the
determinant. This proves \eqref{mk:connect}.

\subsection{Separating products by a non-atomic linear component}
Here we prove a second property of finite pieces of
the reference walk in case (ii). We write composition
multiplicatively in the affine group.

\begin{lem}\label{mk:separator}
Under (ii), a word of some fixed length drawn from
independent reference steps has an event $\mathcal G$
of positive probability such that, writing $G$ for
the product, for every fixed pair of affine maps
$P,Q$ in the group with $(P,Q)\ne(\id,\id)$ one has
\[
                           \pr(\mathcal G,\ P G=G Q)=0 .
\]
The event is the same for every such pair.
\end{lem}
\begin{proof}
On the part of the step law projecting off the atoms
of the linear law, take a linear subspace of homogeneous
matrices of minimal dimension carrying positive mass of
this part. Restrict to it and normalize, obtaining a law
$\rho$ with span $E$ and zero mass on each proper
subspace of $E$. If a multilinear expression on $E^k$
vanishes on a set of positive $\rho^{\otimes k}$-measure,
it vanishes identically. Indeed for positive measure
of the last $k-1$ arguments it vanishes identically in
the first. Evaluate at a finite basis and proceed by
induction. This applies entry by entry to matrix
identities.

Take two support points $R,R'$ of this law with distinct
linear parts and set $D=R^{-1}R'$. The following property
of conjugates will be used. The only affine field
$Z(x)=Hx+v$ invariant under the adjoint actions of
all affine conjugates of $D$ is zero. In fact write
$D(x)=Ax+b$ with $A\ne I$. Translating the conjugate
changes the constant term by $(I-A)y$. Invariance
$Z(Dx)=A Z(x)$ for all these translates implies
$H(I-A)=0$. Varying the linear conjugation shows
$H=0$, since the images of these nonzero maps span
$\R^d$. Then $v$ is fixed by every linear conjugate
of $A$, hence zero.

The affine support semigroup is Zariski dense in the
affine group. Its Zariski closure is a group, its
linear image is dense by Section~\ref{ff:aug}, and it
contains all translations by the unipotent radical
argument of Section~\ref{dy:diffuse}. Therefore for any fixed
invertible affine map $T$ it is enough to take the
conjugates $(U T)^{-1}D(U T)$ with $U$ a support word.
Here the invariance equations are algebraic after
clearing determinants.

Form a product
\[
                  R_1 U_1 R_2 U_2\cdots R_k U_k .
\]
Temporarily set all $R_i=R$ and choose support words
$U_i$ from right to left. At each step let $T$ be the
already constructed suffix. Choose $U_i$ so that adding
the invariance equation for $(U_i T)^{-1}D(U_i T)$
strictly reduces the common fixed space of fields if
it is still nonzero. This is possible by the preceding
paragraph, so finitely many steps make it zero.
This is a full rank condition and persists for products
in sufficiently small neighbourhoods of the selected
$U_i$.

For $\mathcal G$ require the individual random steps
at the $R_i$ positions to lie in the restriction defining
$\rho$, and the intervening subwords of the prescribed
lengths to give products in those neighbourhoods. This
has positive probability by independence. Now fix the
intervening products in those neighbourhoods. If $PG=GQ$
has positive probability under this restriction it holds
for all choices of the $R_i$ in the support of $\rho$
by multilinearity. Use all $R_i=R$, then change just one
to $R'$. Comparing the two identities gives commutation
of $Q$ with the corresponding conjugate of $D$. The
same holds for every position. In homogeneous matrices
$Q-I$ is an affine field, invariant under the same
conjugates, so $Q=I$ and then $P=I$. Integrating over
the intervening products proves the lemma.
\end{proof}

Concatenate independently enough copies of this word
that the probability of no success is at most
$\epsilon$. The whole product, still denoted by $G$,
has the separation property on the event of at least
one success. For each possible successful copy fix
the products on both sides and transfer $P,Q$ by
conjugation to that copy. At least one of them stays
nonidentity. Use the lemma and a finite union.

\subsection{Proof in cases (i) and (ii)}
Given $n$ marks use a word $U$ chosen by giving
each \emph{distinct} map probability proportional to
$\varphi^t$ and using its first representative.
Independently with probability $1/n$ replace the
choice by independent uniform indices at these marks.
Uniform bounds and concavity of entropy show
\[
 H(f_U\mid M^n)+\E\log\varphi^t(A_U)
                         \ge\E\log Z_n(t,\mathbf M)-O(1).
\]
Complete a block by appending $B$ from \eqref{mk:connect}
and, in case (ii), $G$ just constructed. These pieces
use independent fresh pairs and have fixed lengths
depending only on $\epsilon$. Take independent blocks.
For any number $k$ of blocks the mean log singular
weight of the whole product is at least
\[
             k\big(\E\log\varphi^t(A_U)-C\epsilon n-O_\epsilon(1)\big).
\]
Indeed use \eqref{mk:connect} at each $B$ with the product
on its right held fixed, starting with $U$ on its left.
Use interpolation between exterior powers. On failure
use the inverse norm bound on the left segment, losing
at most $C n+O_\epsilon(1)$ regardless of the suffix.
The additional $G$ costs $O_\epsilon(1)$ per block.

Give all marks and all the intervening $B,G$ words and
success bits. The list of $k$ main maps has conditional
entropy $kH(f_U\mid M^n)$ before seeing the whole
product. With that product, read each main map given the
actual previous ones. There is no ambiguity in case (i).
In case (ii), at a successful $G$ consider a possible
equality
\[
                     f_U B G V=f_{U'} B G V' .
\]
Condition first on the exterior marks and on $B$,
leaving the random pairs of this $G$ untouched. The
possible main maps and suffixes $V,V'$ are then in
fixed finite sets. If $f_U\ne f_{U'}$ this would give
$P G=G Q$ with $P=B^{-1}f_U^{-1}f_{U'}B\ne\id$
and $Q=V(V')^{-1}$. The probability of any such
equality on success is zero. This is a joint null
event, so the assertion holds also after the marks
and words in $G$ are given. At failure use the bound
$n\log K$. The remaining conditional entropy is
at most $k\epsilon n\log K$ by the chain rule.
The information about the main maps given by the
whole product is a lower bound for its entropy given
just the marks. Since $P_*(t)>0$, first choosing
$\epsilon$ small, then $n$ large, gives \eqref{mk:sufficient}.

\subsection{Finite types and coincidences}\label{mk:fintype}
We treat case (iii). Discard types of probability zero.
Use symbols $(z,i)$ consisting of a type and an allowed
index. For each type choose one vector of translations
in its prescribed affine subspace. Call the resulting
finite family the fixed family. It keeps the true linear
parts. In a given type string the product along an index
word has constant linear part and translation affine in
the separate vectors of translations at the successive
positions. Call two words equivalent if these functions
agree identically on the product of the prescribed
affine subspaces.

With probability one, simultaneously on every finite
segment, two words give the same actual affine product
if and only if they are equivalent for that type string.
Indeed if two linear parts agree and a translation
coordinate has nonconstant difference, condition on
the other positions and use the proper affine subspace
hypothesis at one position where it varies. A nonzero
constant difference already rules out equality.
Take a countable union. In particular the pressure
can be computed using these equivalence classes.
We will also use the following consequence.
Suppose two entire words are equivalent and that their
initial segments of a given length have the same map
in the fixed family. Then those initial segments
are equivalent. They have the same linear part, and
their translation difference must be constant in the
initial variables by varying these with the remaining
variables fixed. Its value at the fixed choice is zero.
The assertion can be applied after removing any common
initial product function by cancellation.

\paragraph{A stationary law on the finite symbols.}
Choose the first index word in every equivalence class
for each type string. Each subword of a chosen word
is chosen, by substitution. There exists an ergodic
stationary process $\rho$ on the symbols, projecting
to the given i.i.d.\ type law, supported on sequences
all of whose finite subwords are chosen, with
\begin{equation}\label{mk:var}
  \lim_n \frac{H_\rho(I^n\mid Z^n)
                    +\E_\rho\log\varphi^t(A_{I^n})}{n}=P_*(t).
\end{equation}
Here $Z^n$ records the types and $I^n$ the indices,
and the matrix product uses both. Indeed sample the
types at length $n$ with the prescribed law and
the chosen words conditionally with probabilities
proportional to the weights. The numerator at this
length for that law is $\E\log Z_n(t,\mathbf M)$.
Extend on both sides by independent symbols with
the given type marginal. Average the $n$ translates
and take a weak limit. Its projection is the required
type process, and the subword property holds almost
surely. At each fixed length $l$, tiling from all
$l$ offsets bounds the limiting pressure by the
length-$l$ expression divided by $l$. This uses
subadditivity of the log weight, subadditivity of
conditional block entropy and its concavity in the
joint block law, with end costs $O(l)$. Take the
infimum in $l$. The other inequality follows from
the finite conditional entropy variational inequality
on the chosen words. The rate is upper semicontinuous
by subadditivity and affine on finite mixtures since
the cost of a mixing label is bounded. A maximizing
extreme point is ergodic. Indeed the given type law
is ergodic, so any invariant decomposition of such a
point still projects to it and stays in the same
closed subshift. This proves \eqref{mk:var}.

\paragraph{Keeping the environmental distribution at joins.}
We use the product estimates of Sections~\ref{ff:coeff}--\ref{ff:readblocks}
on the fixed family. We explain why one can retain the
type law in using the finite list of connecting words.
Fix a large $N$. At every place of that argument,
for any exterior degree, a uniformly chosen word from
the specified list of $N$ words satisfies the analogue
of \eqref{mk:connect} except for probability $O_d(1/N)$,
with constants depending on $N$ and the place.
Those words use our finite symbols. In particular every
one has positive probability under an i.i.d.\ reference
law on the symbols with the given type probabilities
and uniform conditional index probabilities.

Make an elementary random piece by choosing its length
uniformly from zero through the maximum length of the
list, then sampling that many independent reference
symbols. Its distribution has as a component of positive
weight the uniform distribution on the list. Form a
connector by concatenating enough independent elementary
pieces that, in this mixture representation, absence of
that component has probability at most $1/N$. All
lengths and the resulting total length are bounded
in terms of $N$. The resulting connector has the same
join estimate with failure probability $O_d(1/N)$.
Indeed for the first successful mixture choice fix all
pieces on both sides, leaving the selected word uniform.
Apply the estimate to the two adjusted products. The
extra factors have bounded norms and inverse norms at
each place, with the same measurability of the constants
as in Section~\ref{ff:losses}. This reasoning does not condition
the successful word on its length. The mixture is used
only to prove an estimate for the original random
piece distribution.

For an arbitrary sufficiently large total length $m$
use the block construction of Section~\ref{ff:readblocks},
\[
                            P\,W\,B\,G\,B' .
\]
Here $W,G$ are independent segments of $\rho$ of lengths
$n,\lf{\tau n}$ respectively, $B,B'$ are independent
connectors just defined, and $P$ is the necessary
padding on the left. Fix $0<\tau<1/4$. Take $n$ maximal
so that even with both maximum connector lengths the
total does not exceed $m$. Sample the padding from the
reference symbol law. With probability $1/n$ use instead
an exceptional block of length $m$ entirely from the
reference law. The block gives positive probability
to every admissible sequence of symbols. Conditional
on the elementary \emph{lengths} in the original
sampling procedure, the concatenated types have the
required product law, so this holds also unconditionally.
After drawing the symbols sample the actual marks
independently given their respective types. This
recovers exactly the prescribed environment.

\paragraph{The entropy retained in the actual products.}
Take $k$ independent blocks. Write $C$ for all auxiliary
choices other than the main words $W$, including
padding, lengths, connectors, guards and whole exceptional
blocks, with only the finite symbols used for these
choices. We recall the estimates for the fixed family.
Given its entire affine product $\bar F$ and $C$, the
conditional entropy of the list $\bar Z$ of its main
maps satisfies
\begin{equation}\label{mk:readfinite}
     H(\bar Z\mid\bar F,C)
                 \le k n\big(O(1/N)+O(1/(\delta N))+o_{N,\delta}(1)\big)
\end{equation}
for each sufficiently small $\delta>0$ relative to
$\tau$. Also the mean log weight of the entire product
divided by $k$ differs from $(n+\lf{\tau n})$ times
the limiting mean log weight per letter of $\rho$ by
$O(n/N)+o_N(n)$. These are the matrix and translation
reading estimates of Section~\ref{ff:readblocks}. For clarity, the
new connector is independent of $W,G$ and of the string
to its right. Its bounded length and the simultaneous
exterior power bound at each fixed place give precisely
the two inputs there: failure probability $O_d(1/N)$
at a constant depending measurably on the place, and
expected loss at most $C n/N+\min(C n,C'_{N,v})$.
The length-dependent padding is on the left. The two
long pieces come from the same ergodic process, so
the comparison of linear and homogeneous losses in
that proof applies. The two readings therefore give
\eqref{mk:readfinite} uniformly in $k$ before any
conditioning on types or actual marks.

Now give the entire actual product $F_*$ and the
marks $M^{km}$. These determine $\bar F$ almost
surely by the equivalence property, using the first
compatible word for example. Given also $C,\bar Z$,
the list $Z$ of actual main maps is determined. Remove
the padding, apply the initial-segment observation at
the start of this subsection, then cancel this segment
and the known connectors and guard. Repeat in order.
Consequently
\[
    H(Z\mid F_*,M^{km},C)\le H(\bar Z\mid\bar F,C).
\]
Before giving $F_*$ we have
\[
    H(Z\mid M^{km},C)=k(1-1/n)H_\rho(I^n\mid Z^n)
\]
where $Z^n$ here denotes the type string in \eqref{mk:var}.
Indeed the main index words are chosen representatives,
are independent given their type strings and the auxiliary
data, and the actual marks give only the types as
information about these indices. Taking the difference
gives a lower bound on $H(F_*\mid M^{km})$.
The log weights have not changed on replacing the
translations. By \eqref{mk:var} and \eqref{mk:readfinite},
taking $\tau$ small, then $\delta$ small, $N$ large,
and finally $m$ large yields \eqref{mk:sufficient}.
This proves \eqref{mk:setdim} in case (iii).

\subsection{Strict loss from an exact overlap}
This argument works for all the environments of
Section~\ref{mk:sets}, irrespective of (i)--(iii).
Suppose two distinct index words of length $l$ give
the same map on an event of probability $p>0$ in
the marks for those $l$ levels. Such fixed words
exist by countability if an overlap has positive
probability. Use the later of them in lexicographic
order, denoted by $w$.

Choose $b$ as in \eqref{mk:connect} with
$\epsilon<1/4$ and put $L=2b+l$. In each disjoint
interval of length $L$ forbid $w$ in the middle
$l$ positions when the mark event holds. At each
length $n$, every first representative of an exact
map obeys all these restrictions by substitution.
Impose them one interval at a time in the partition
sum counting all words.

Fix the marks outside a new interval. The weighted
sum before the new restriction is at most
$K^L Z_{\rm L} Z_{\rm R}$, where the factors denote
the two exterior sums with any restrictions already
imposed. This uses only submultiplicativity and
contraction. Its lost weight, averaged in the
independent interval marks, is at least
$c p Z_{\rm L} Z_{\rm R}$ for some $c>0$.
Indeed fix one outside word on each side. When the
middle event holds, use $w$ between two independently
sampled reference words of length $b$ on the two
sides in the interval. By two uses of \eqref{mk:connect}
and the uniform lower stretch of $w$, with probability
at least $1-2\epsilon$ their concatenation with the
outside words has weight at least a fixed positive
multiple of the product of the two outside weights.
First connect the left word to $w$, then the result
to the right word. For fixed interval marks the sum
of forbidden weights dominates this conditional average,
and summation over the exterior words proves the claim.

The restricted sum stays positive, since first
representatives remain. As $-\ln(1-x)\ge x$ for
$0\le x<1$, the drop in expected log sum at this
step is at least a fixed positive number, uniformly
in $n$ and the previous restrictions. Sum over
$\lf{n/L}$ intervals and pass to rates. This proves
$P_*(t)<P_{\rm w}(t)$ and finishes Theorem~\ref{mk:set}.
In particular when $P_{\rm w}(d)\le0$ such an overlap
strictly lowers the dimension in \eqref{mk:setdim} from
the all-word prediction.

\subsection{An example with an explicit loss}
Fix $0<p<1$ and $0<a<1$. At each level independently,
with probability $p$ use the two maps
\[
                            x\mapsto ax,\qquad x\mapsto a^2 x .
\]
Call these levels scalar. At every other level the list
contains just one map
\[
                            x\mapsto q T x+v .
\]
Here $v\ne0$ is fixed, $T$ is uniform over the elementary
shears $I+E_{ij}$, $i\ne j$, and $q$ is independent of
$T$ with any non-atomic law in a compact subinterval
of $(0,1/\max_T\|T\|)$. Both $q$ and $T$ belong to the mark.
The elementary shears generate a Zariski dense semigroup
in $\SL_d$: the powers give each full elementary one-parameter
group in the closure. The two kinds of levels have no common
fixed point. Case (ii) of Theorem~\ref{mk:set} applies, although
the normalized linear matrices take only finitely many values.

In a run of $r$ consecutive scalar levels there are just $r+1$
different products, with powers of $a$ from $r$ through $2r$.
Almost surely there are no other identifications than agreement
of these powers, run by run. To see this, number the nonscalar
levels from $1$ to $m$ and fix their shears. The translation of
the product is
\[
              \sum_{i=1}^m a^{h_i}
                  (q_1\cdots q_{i-1})\, T_1\cdots T_{i-1}v ,
\]
where $h_i$ is the cumulative scalar power before level $i$
in this numbering. The monomials are distinct, with nonzero
vector coefficients. A nonzero polynomial of independent
non-atomic variables vanishes with probability zero, by
induction on the number of variables. Thus equality forces
agreement of all $h_i$ almost surely. The linear part detects
the final total, including the last run. This covers $m=0$
as well. Take the countable union over lengths and word pairs.

Write $\Lambda_t$ for the almost sure limit of
$m^{-1}\log\varphi^t(q_1T_1\cdots q_mT_m)$ in the nonscalar
sequence. The two pressures are
\begin{align*}
 P_*(t)&=(1-p)\Lambda_t+(1-p)^2
              \sum_{r\ge1}p^r\log\left(\sum_{i=0}^r a^{t(r+i)}\right),\\
 P_{\rm w}(t)&=(1-p)\Lambda_t+p\log(a^t+a^{2t}).
\end{align*}
Indeed the singular weight factors into that of the
nonscalar product and one scalar weight per run. Runs of
length $r$ between two nonscalar levels have frequency
$(1-p)^2p^r$. End runs cost a bounded amount in expectation,
and the series of expected contributions is dominated by a
constant times $\sum r p^r$. In particular the pressure
difference has no dependence on the Lyapunov exponents of
the shear product. The length-two run alone gives
\[
 P_{\rm w}(t)-P_*(t)\ \ge\
 (1-p)^2 p^2\log\left(1+
            \frac{a^{3t}}{a^{2t}+a^{3t}+a^{4t}}\right)>0 .
\]
One can make $P_{\rm w}(d)<0$ by taking $a$ small, so that
the two roots differ even after capping the dimension at $d$.

\division{incidence}{Visiting a sparse set along a curve}{Visiting a sparse set along a curve}
Here we study the geometric question behind
Lemma~\ref{ff:curvehit} independently of any random walk.
For the quadratic estimate alone one can go directly to
Sections~\ref{cv:sec:pair} and~\ref{cv:sec:grid}. Throughout
this chapter $\log$ denotes the natural logarithm.

\section{An incidence problem}\label{cv:sec:statement}

Fix a compact interval $I$ of positive length, a smooth
map $\gamma:I\to\R^d$ and a unit vector $a$. Smoothness
at endpoints is understood by extension. Write $\pi$ for
orthogonal projection onto $a^\perp$. Take two finite sets
$T\subset P\subset\R^d$, with $P$ nonempty, satisfying
\begin{equation}\label{cv:eq:sites}
 |p-p'|\ge h \quad(p\ne p'\in P),\qquad
 |\pi(q-q')|\ge 5h\quad(q\ne q'\in T).
\end{equation}
For each input $p$ record the times when $p+\gamma(s)$
is close to a target $q$. Define
\[
 \AAh=\sup_{P,T}\frac{1}{\#P}
       \sum_{p\in P}|\{s\in I: \exists q\in T,\ |p+\gamma(s)-q|<h\}|.
\]
Here and below length means Lebesgue measure. Requiring the
targets themselves to count as inputs sets a price on
adding targets. There is no restriction on the size of $P$.

Let $V$ be the linear span of $\gamma(I)-\gamma(I)$,
and put $k=\dim V$. Our finite type hypothesis is
\begin{equation}\label{cv:eq:ft}
       \spanof\{\gamma^{(j)}(s):j\ge1\}=V
                           \qquad(s\in I).
\end{equation}
This holds for every real analytic curve, by testing with
linear functionals. If $a\in V$, define
\begin{equation}\label{cv:eq:m}
 m=\max_{s\in I}\min\{j\ge1:
            a\in\spanof(\gamma'(s),\ldots,\gamma^{(j)}(s))\}.
\end{equation}
The maximum is finite by compactness, using a full set of
independent derivatives in a neighbourhood of each point.
For $a\notin V$ put $m=\infty$.

\begin{thm}\label{cv:thm:main}
Assume \eqref{cv:eq:ft}. If $m<\infty$, then $k\le m$.
As $h\downarrow0$,
\begin{equation}\label{cv:eq:main}
 \AAh\asymp
 \begin{cases}
  1 & m=\infty,\\
  \sqrt{h\log(1/h)} & k=m=2,\\
  h^{1/m} & \text{otherwise}.
 \end{cases}
\end{equation}
The comparison constants can depend on the fixed curve,
interval, direction and ambient dimension.
\end{thm}

For the moment curve $(s,s^2,\ldots,s^d)$, every direction
has $m=d$. More instructively, let $\gamma(s)=(s^2,s^D)$
on $[-1,1]$ with $D>2$ an integer. The first coordinate
direction has $m=2$, while every other direction has $m=D$.
In the first case a bound obtained using the full type $D$
can be arbitrarily far from the answer. Already for $D=3$,
expressing $(1,0)$ as a combination of the first two
derivatives at $s\ne0$ requires a coefficient $1/s$ on
the first derivative.

\subsection*{Approach and relation to earlier work}
In Section~\ref{cv:sec:osc} we recover one linear functional
from values on an interval. This gives an oscillatory
integral estimate in the single frequency that the target
condition controls. The usual finite type estimate in the
full frequency, as in the van der Corput theory of
\cite[Chapter~VIII]{Stein}, suffices when the whole
space $V$ is generated by the first $m$ derivatives at
every point. The interval argument also handles the example
above. Section~\ref{cv:sec:mass} uses square roots of two
densities to pass from unequal masses to an $L^2$ estimate.

The planar logarithm has the same origin as in the
Kakeya maximal inequality of C\'ordoba \cite{Cordoba}.
For instance, write an input as $(u,v)$ and a target
as $(X,Y)$. For the parabola, exact coincidence means
\[
                v+u^2=(Y-X^2)+2Xu,\qquad s=X-u .
\]
A thin arrangement of lines can therefore force many
visits. In Sections~\ref{cv:sec:lower} and~\ref{cv:sec:grid}
we use the Schoenberg construction \cite{Schoenberg}
in the binary form of Keich \cite[Theorem~1 and its
proof]{Keich}. We account for the curvature error of a
general graph, the cost of every input and target, and in
the discrete version both coordinate roundings.

Section~\ref{cv:sec:pair} gives an elementary alternative for
quadratics, useful when each pair of coordinate charts
comes with its own velocities and fine scales. It needs
only one sparse direction. The proof and its sharpness on
a square grid are also given in Lean. The reader interested
in this case can go directly to the setup of
Section~\ref{cv:sec:mass}, then Sections~\ref{cv:sec:pair}
and~\ref{cv:sec:grid}.

Sections~\ref{cv:sec:qual} and~\ref{cv:sec:boundary} examine
which conclusions survive without finite type. In particular,
a pointwise bound on the number of derivatives needed to
span $a$ is sufficient for decay, yet even the bound two
allows arbitrarily slow decay for smooth planar graphs.

\section{Recovering one functional on a short interval}\label{cv:sec:osc}

Let $F\subset C^\infty(I,\R)$ have dimension $k\ge1$
and suppose no nonzero member is flat at any point of $I$.
Fix a nonzero linear functional $\ell$ on $F$. For $x\in I$
let $r(x)$ be the least $j\ge0$ for which
\[
      f(x)=f'(x)=\cdots=f^{(j)}(x)=0
                   \quad\Longrightarrow\quad \ell(f)=0 .
\]
Finite dimensionality and compactness give $r=\max_I r(x)<\infty$.
Indeed the full map to finitely many derivatives is injective
in a neighbourhood of each point, for a sufficiently long
list. We will only use $r$ in the exponent.

\begin{lem}\label{cv:lem:one}
We have $r\ge k-1$. For every subinterval $J\subset I$
of positive length and every $f\in F$,
\begin{equation}\label{cv:eq:one}
       |\ell(f)|\le C |J|^{-r}\sup_J |f|.
\end{equation}
The exponent cannot be decreased.
\end{lem}

\begin{proof}
At any fixed $x_0$ there is a basis $f_1,\ldots,f_k$
of strictly increasing orders $d_1<\cdots<d_k$ at $x_0$,
with leading Taylor coefficients one. Use the successive
kernels of evaluation of derivatives. Their dimensions
drop by at most one at each step and the final intersection
is zero. In particular
\begin{equation}\label{cv:eq:taylor}
 \rho^{-d_i} f_i(x_0+\rho y)\longrightarrow y^{d_i}
                 \quad\text{in }C^{k-1}([-1,1])
                 \quad(\rho\downarrow0).
\end{equation}
This follows by Taylor expansion of the derivatives of
order at most $d_i$. Higher derivatives in the rescaled
variable carry a positive power of $\rho$.

The same argument applies to any subspace of dimension
$j\ge1$, using $C^{j-1}$ convergence. At $y=1$ and
$y=-1$ the first $j$ jets, starting at order zero, of
$j$ monomials of distinct degrees form an invertible
matrix. Up to signs its determinant is a Vandermonde
determinant, since the falling factorials are monic of
successive degrees. Thus the first $j$ jets of this
subspace are independent somewhere in $I$, by choosing
the sign pointing into $I$ in \eqref{cv:eq:taylor}.
If $k\ge2$, use this with $\ker\ell$ of dimension $k-1$.
At such a point any $f$ with $\ell(f)=1$ agrees through
order $k-2$ with a member of $\ker\ell$. Subtracting it
shows $r\ge k-1$.

Suppose \eqref{cv:eq:one} fails. There are closed intervals
$J_i$ of lengths $h_i>0$ and functions $g_i$ with
$\ell(g_i)=1$ and $\sup_{J_i}|g_i|=o(h_i^r)$. Pass to a
subsequence with convergent endpoints. A limiting interval
of positive length would contain a fixed subinterval on
which the sup norm is a norm on $F$. So $J_i$ shrink to
a point $x_0$, possibly from just one side. Write
\[
 \rho_i=\max_{x\in J_i}|x-x_0|,\quad
 U_i=(J_i-x_0)/\rho_i,\quad u_i=h_i/\rho_i,\quad
 g_i=\sum_{j=1}^k c_{ij} f_j
\]
in the basis at $x_0$. Each $U_i\subset[-1,1]$ has
an endpoint in $\{-1,1\}$. Because $\ell(f_j)=0$ for
$d_j>r$,
\[
      M_i=\max_j |c_{ij}|\rho_i^{d_j}\ \ge c\rho_i^r .
\]
Indeed $1\le\sum_{d_j\le r}|c_{ij}\ell(f_j)|$.
After a subsequence the functions
\[
        G_i(y)=g_i(x_0+\rho_i y)/M_i
\]
converge in $C^{k-1}$ to a nonzero linear combination
$G$ of the monomials $y^{d_j}$. At least one limiting
coefficient has absolute value one.

We have $\sup_{U_i}|G_i|=o(u_i^r)$. Thus $u_i\to0$,
since otherwise $G$ would vanish on an interval.
Take the common endpoint to be $\sigma\in\{-1,1\}$.
For $1\le j\le k-1$ the $j$th divided difference at
$j+1$ equispaced points across $U_i$ is
$o(u_i^{r-j})=o(1)$. By the mean value theorem it is
$G_i^{(j)}(y_i)/j!$ for some $y_i\in U_i$. Hence
$G(\sigma)=\cdots=G^{(k-1)}(\sigma)=0$, contradicting
the determinant above. Finally, at a point with $r(x)=r$
take a function with $\ell(f)=1$ vanishing to order $r$.
For $r>0$ this exists by minimality, and for $r=0$ take
any such normalized function. Intervals with an endpoint
there show sharpness.
\end{proof}

\begin{lem}\label{cv:lem:sub}
Assume $r\ge1$. For $f\in F$ with $\ell(f)\ne0$
and $H>0$ one has
\begin{equation}\label{cv:eq:sub}
       |\{s\in I:|f(s)|\le H\}|
                   \le C(H/|\ell(f)|)^{1/r}.
\end{equation}
For all $f\in F$ and $H>0$ one also has
\begin{equation}\label{cv:eq:var}
       \int_{\{|f|\le H\}} |f'(s)|\dd s\le C H .
\end{equation}
\end{lem}

\begin{proof}
Take a norm on $F$. Cover its unit sphere times $I$ by
finitely many products $U\times J$ of relatively open
sets with $J$ an interval. On each product some derivative
of order $j\ge0$ has absolute value at least a common
$c>0$. This follows from the no-flatness assumption.
Consider all the intervals that apply to $f/\|f\|$,
omitting the trivial case $f=0$. Where $j=0$, the
sublevel set is empty unless $H\ge c\|f\|$. In that
case both conclusions follow on this interval from
$\|f'\|_\infty+|\ell(f)|\le C\|f\|$.
Where $j\ge1$, Rolle's theorem gives at most $j$
intervals of monotonicity of $f$. The sublevel set on
each is an interval of variation at most $2H$. Its
length is bounded by \eqref{cv:eq:one}. Sum the estimates.
\end{proof}

\begin{prop}\label{cv:prop:fourier}
Assume \eqref{cv:eq:ft} and $a\in V$. Then $k\le m$. For
$\xi\in\R^d$, uniformly over all intervals $J\subset I$,
\begin{equation}\label{cv:eq:fourier}
  \left|\int_J e^{2\pi i\ip{\xi}{\gamma(s)}}\dd s\right|
                    \le C(1+|\ip{\xi}{a}|)^{-1/m}.
\end{equation}
The exponent is sharp for this uniform assertion.
\end{prop}

\begin{proof}
Use $F=\{s\mapsto\ip{\xi}{\gamma'(s)}:\xi\in\R^d\}$
and $\ell(f)=\ip{\xi}{a}$. The kernel of the map from
$\xi$ to $f$ is $V^\perp$, so the functional is well
defined, $F$ has dimension $k$, and \eqref{cv:eq:ft} gives
the required nonflatness. Linear duality gives $r=m-1$.
Thus $k\le m$. For $m=1$ the curve runs along a line
with speed bounded away from zero. Integration by parts
after the scalar change of variables proves the claim.

Let $m\ge2$, $\lambda=|\ell(f)|\ge1$,
$H=\lambda^{1/m}$ and $\phi=\ip{\xi}{\gamma}$.
Insert a smooth cutoff $\chi(f/H)$, equal to zero for
$|f|\le H$ and one for $|f|\ge2H$. The part omitted
is $O(H^{-1})$ by \eqref{cv:eq:sub}. In the remaining
part integrate by parts using
$(e^{2\pi i\phi})'=2\pi i f e^{2\pi i\phi}$. The
endpoints cost $O(H^{-1})$, and the integral of the
absolute derivative of the amplitude $\chi(f/H)/f$
is at most
\[
      C\sum_{j\ge0}(2^jH)^{-2}
               \int_{|f|\le2^{j+1}H}|f'(s)|\dd s
                     \ \lesssim\ H^{-1}
\]
by \eqref{cv:eq:var}. This proves \eqref{cv:eq:fourier}.
At a point $s_*$ attaining \eqref{cv:eq:m} choose $\zeta$
with $\ip{\zeta}{a}=1$ and $\ip{\zeta}{\gamma^{(j)}(s_*)}=0$
for $1\le j<m$. For $\xi=\lambda\zeta$ the phase changes
by at most $1/8$ in cycles over a one-sided interval at
$s_*$ of length $c\lambda^{-1/m}$ for small fixed $c$.
Rotating by the initial phase proves sharpness.
\end{proof}

\section{Mass comparison and one-dimensional slices}\label{cv:sec:mass}

Here is a weighted form of the upper estimate. Let
$(\Omega,\mu)$ be a finite measure space of mass $b$, with
locations $x\mapsto y_x\in\R^d$ and a partition into
input cells. Denote the mass of the cell containing $x$
by $p(x)$. There are finitely many reference locations $z_j$
with masses $q_j\ge0$, of sum $b'$. Take a radius $R>0$,
a factor $M\ge0$, a positive integer $N$ and a Borel
set $L\subset\R^d$. Suppose every closed ball of radius
$R$ meets the locations of at most $N$ input cells.

The event $E\subset\Omega\times I$ is measurable. At a hit
$(x,s)\in E$, put $y=y_x+\gamma(s)$ and require
\begin{equation}\label{cv:eq:bill}
   \overline B(y,R)\subset L,\qquad
   \exists j\quad |y-z_j|\le R,\quad p(x)\le Mq_j .
\end{equation}
The list $L$ and the reference masses play separate roles.
In particular the certificate for membership in the list
may come from a different cell than the mass comparison.
Let
\[
                A=\int_\Omega |E_x|\dd\mu(x),
       \qquad E_x=\{s\in I:(x,s)\in E\}.
\]
Assume the location map and each cell are measurable.
Section~\ref{cv:sec:pair} will drop both requirements.

\begin{prop}\label{cv:prop:weighted}
Assume \eqref{cv:eq:ft} and $a\in V$. Suppose for all $z$,
\begin{equation}\label{cv:eq:sparse}
                |\{v:z+va\in L\}|\le u,\qquad 0<u\le1/2 .
\end{equation}
If $k=1$ then $A\le C b u^{1/m}$. For $k\ge2$,
\[
        A\le C\sqrt{NMbb'}\,
            \begin{cases}
             \sqrt{u\log(1/u)} & m=2,\\
             u^{1/m} & m>2 .
            \end{cases}
\]
Here $C$ is independent of $R$, all masses and all cell
counts.
\end{prop}

\begin{proof}
For $k=1$, write $\gamma(s)=z_0+\psi(s)a$.
The measure of the preimage under $\psi$ of a set of
length $u$ is $O(u^{1/m})$. For $m=1$ use the speed
lower bound. Otherwise $\psi'$ has finitely many zeros
by \eqref{cv:eq:ft} and compactness, so there are only
finitely many monotone pieces. The set $|\psi'|\le H$
has length $O(H^{1/(m-1)})$ by Lemma~\ref{cv:lem:sub}
applied to $\spanof\{\psi'\}$ with $\ell(\psi')=1$.
On the rest, change variables on the monotone pieces
at cost $O(u/H)$. Set $H=u^{(m-1)/m}$ and apply this
to the appropriate slice of $L$ for each input.

For $k\ge2$ let $v$ be the volume of the radius $R$
ball, and form two densities
\[
 f(y)=v^{-1}\int\ind_{\{|y-y_x|\le R\}}\dd\mu(x),\qquad
 g(y)=v^{-1}\ind_L(y)\sum_j q_j\ind_{\{|y-z_j|\le2R\}} .
\]
Their integrals are $b$ and at most $2^d b'$.
Restrict the integral defining $f$ to hits at time $s$,
giving $f_s$. Clearly $f_s(y)\le f(y)$. If an input
contributes to $f_s(y)$ then $y+\gamma(s)\in L$ and
a reference in \eqref{cv:eq:bill} is within $2R$ of
$y+\gamma(s)$. Each contributing cell therefore has
mass at most $M v g(y+\gamma(s))$. There are at most $N$.
The geometric mean of the two bounds yields
\begin{equation}\label{cv:eq:sqrt}
     A\le\sqrt{NM}\int_{\R^d} f^{1/2}(y)
                 \int_I g^{1/2}(y+\gamma(s))\dd s\dd y .
\end{equation}
This comparison allows arbitrary mass ratios among the
different inputs. There is no sum over levels of masses.

Write $G=g^{1/2}$ and let $\mathcal TG$ denote its inner
average in \eqref{cv:eq:sqrt}, with Lebesgue time. In
orthogonal coordinates $\xi=\eta+\tau a$ the partial
Fourier transform in the direction $a$ satisfies, by
Cauchy--Schwarz on each slice and Plancherel in $a^\perp$,
\[
 \int_{a^\perp}|\widehat G(\eta+\tau a)|^2\dd\eta
 \le u\|G\|_2^2
                    \quad\text{for almost every }\tau.
\]
Indeed the integral on the left equals the squared norm
on $a^\perp$ of $z\mapsto\int G(z+va)e^{-2\pi i\tau v}\dd v$.
Use Proposition~\ref{cv:prop:fourier} on the multiplier of
$\mathcal T$. Up to $|\tau|=1/u$ integrate the slice
estimate. Beyond it use the uniform multiplier bound and
Plancherel in all variables. This gives
\[
 \|\mathcal TG\|_2^2\lesssim
 \left(u\int_0^{1/u}(1+t)^{-2/m}\dd t+u^{2/m}\right)
       \|G\|_2^2 .
\]
The integral gives exactly the stated alternatives after
Cauchy--Schwarz in \eqref{cv:eq:sqrt}.
\end{proof}

\begin{proof}[Upper bound of Theorem~\ref{cv:thm:main}]
For $a\notin V$ use $|I|$. Otherwise put uniform mass on
$P$, use singleton cells and give each $q\in T$ mass
$1/\#P$. Take $R=h$, $M=1$, and let $L$ be the union
of closed $2h$-balls about $T$. By \eqref{cv:eq:sites} we
can take $N=3^d$ by volume comparison, and every line
parallel to $a$ meets at most one such ball. Apply
Proposition~\ref{cv:prop:weighted} with $u=4h$.
\end{proof}

\section{Contact and the planar logarithm}\label{cv:sec:lower}

We now construct finite sets in \eqref{cv:eq:sites} at
every small $h$. A scalar contact gives all the lower
bounds except the logarithmic gain.

\begin{lem}\label{cv:lem:contact}
Let $\zeta$ be a linear functional with $\zeta(a)=1$.
Suppose on an interval $J\subset I$ that
\[
             |\zeta(\gamma(s))-c|\le h/4,\qquad
             |\gamma(s)|\ge 3h .
\]
Then $\AAh\gtrsim |J|$, with constant independent of
$h\in(0,1)$, $c$ and $J$.
\end{lem}
\begin{proof}
Let $B:a^\perp\to\ker\zeta$ be $By=y-\zeta(y)a$.
Use coordinates on $a^\perp$ and let $\Lambda$ be the
lattice of mesh $6h$. Use the set $P_{\rm in}$ of inputs $p=By$ for lattice
points $y$ in the closed unit cube based at zero. Targets have the form
$q=Bz+ca$ for $z\in\Lambda+\theta$ in a fixed larger
cube. Take $\theta$ uniform in a fundamental cube.
The larger cube contains all points within distance one of
$y+\pi\gamma(s)$ in question. The inputs have cardinality comparable
to $h^{1-d}$ and the targets have cardinality $O(h^{1-d})$. In dimension one
the two parameter sets consist of the unique point
in the zero space.

For each $(p,s)\in P_{\rm in}\times J$, with probability
bounded below there is a $z$ within
$h/(4(1+\|B\|))$ of $y+\pi\gamma(s)$. Indeed the ball
fits injectively modulo the lattice. The identity
$w=B\pi w+\zeta(w)a$ then gives $|p+\gamma(s)-q|<h$.
Integrating, we can fix the shift so that the sum of
visit times is at least $c_1 h^{1-d}|J|$.

The two collections are separately $6h$-separated and
the targets are separated after projection as well. Join
each input and target at distance less than $h$, counting
an exact coincidence as a pair of labelled points. These
edges form a matching. Keep one endpoint of each edge,
independently and uniformly, and all unmatched points.
A visiting pair has distance at least $2h$, so both
endpoints survive with probability at least $1/4$.
There is at most one visited target for each input and
time. Taking expectations preserves at least a quarter
of the sum for some choice. Let $P$ consist of all
remaining points and $T$ of the remaining targets.
They satisfy \eqref{cv:eq:sites}, proving the lemma.
\end{proof}

If $a\notin V$, take $\zeta$ vanishing on $V$ with
$\zeta(a)=1$. The scalar function is constant. Use a
fixed interval where $|\gamma|$ is bounded below, or a
singleton input and target if $\gamma$ is identically
zero. For finite $m$, choose $s_*,\zeta$ as at the end
of Proposition~\ref{cv:prop:fourier}. Set $c=\zeta(\gamma(s_*))$.
On a one-sided interval
\[
    b_0 h^{1/m}\le |s-s_*|\le2 b_0 h^{1/m}
\]
inside $I$, the first inequality of Lemma~\ref{cv:lem:contact}
holds for sufficiently small fixed $b_0>0$. If $\gamma(s_*)$
is nonzero or its first nonvanishing derivative has
order less than $m$, then $|\gamma(s)|/h\to\infty$
uniformly there. Otherwise $|\gamma(s)|<h$ on the
interval by decreasing $b_0$, and $P=T=\{0\}$ suffices.
This proves the lower bound $h^{1/m}$.

\subsection{A binary arrangement of slopes}

For $n\ge1$ and $0\le x<1$, put
\begin{equation}\label{cv:eq:g}
     g_n(x)=-x+\frac1n\sum_{i=1}^n
                           2^{-i}\lfloor2^i x\rfloor .
\end{equation}
On the $2^{-n}$-mesh, if $x=\sum_{i=1}^n e_i 2^{-i}$,
then $g_n(x)=-\sum_{i=1}^n(i-1)e_i2^{-i}/n$.
This is the intercept in the binary line arrangement of
\cite{Keich}. We use \eqref{cv:eq:g} on a finer mesh.

\begin{lem}\label{cv:lem:bucket}
If $0\le j<n$ and $j/n\le r\le(j+1)/n$, then
$x\mapsto rx+g_n(x)$ has oscillation at most $2^{1-j}/n$
on each half-open dyadic interval of length $2^{-j}$
in $[0,1)$. Also $x+g_n(x)$ is nondecreasing.
\end{lem}
\begin{proof}
The first $j$ truncated terms are constant on the
interval. Replacing each remaining truncation by $x$
leaves slope $r-j/n$, with an error of one sign of
absolute value at most $2^{-j}/n$. Monotonicity follows
from the truncations.
\end{proof}

\subsection{A curved graph}

Suppose $k=m=2$. Choose a unit $v\in V$ perpendicular
to $a$. On a subinterval the curve has the form
\[
        \gamma(s)=z_0+x(s)v+F(x(s))a,\qquad z_0\in V^\perp,
\]
with $x,x'$ and $F''$ bounded away from zero in absolute
value. In fact $x'$ is nonzero somewhere since $k=2$.
Where $x'\ne0$, the spanning condition at order two
forces the curvature to be nonzero. Shrink the interval
to avoid $x=0$ and keep all subsequent choices in its
interior. Use a fixed closed range $[A,A+B]$ strictly
inside the range of $F'$, with $B>0$.

Set $N=2^n$, $Q=nN^2$ and choose $n$ so that
\[
                c_0/((n+1)4^{n+1})<h\le c_0/Q
\]
for a small fixed $c_0>0$. Thus $h\asymp 1/Q$.
For $0\le i<Q$ put $\theta_i=i/Q$ and define
\[
      F'(X_i)=A+B\theta_i,\qquad
      Y_i=F(X_i)+N^{-1}g_n(\theta_i),\qquad
      q_i=z_0+X_i v+Y_i a .
\]
The $X_i$ are spaced by at least $B/(Q\sup |F''|)$,
so the projected target separation holds if $c_0$
is small enough.

For $0\le l<nN$ take
\[
    r_l=\frac{l}{nN},\qquad u_l=\frac{r_l}{BN},\qquad
    V_{li}=Y_i-F(X_i-u_l).
\]
Round $V_{li}$ to a nearest multiple $v_{li}$ of $h$.
The inputs $p_{li}=u_l v+v_{li}a$ are taken once each.
Distinct rows differ in first coordinate by at least
$1/(BQ)\ge h$. They stay away from the targets since
$u_l\to0$ uniformly and $|X_i|$ stays away from zero.

\paragraph{Counting the inputs.}
Write $X(\theta)=(F')^{-1}(A+B\theta)$ and
\[
 V_{li}=A u_l+N^{-1}\big(r_l\theta_i+g_n(\theta_i)\big)
                         +D_l(\theta_i),\qquad
 D_l(\theta)=F(X)-F(X-u_l)-u_l F'(X)
\]
with $X=X(\theta)$. The error need not be $O(h)$.
What matters is its variation. Differentiating in
$\theta$ gives $\|D_l'\|_\infty\lesssim u_l^2$ since
$X'$ and $F'''$ are bounded. Set $j=\lfloor l/N\rfloor$.
By Lemma~\ref{cv:lem:bucket}, on a dyadic interval of
length $2^{-j}$ the values of $V_{li}$ vary by at most
\[
    C2^{-j}\big((nN)^{-1}+N^{-2}\big)
                            \lesssim 2^{-j}/(nN).
\]
Thus the number of rounded ordinates in this interval
is $O(1+N2^{-j})$. There are $2^j\le N$ intervals, so
there are $O(N)$ inputs on the row. All rows together
cost $O(Q)$ inputs.

\paragraph{Counting visits.}
For each $(l,i)$ take $s_{li}$ with
$x(s_{li})=X_i-u_l$. These parameters exist in the
chosen interval for all large $n$. The visit misses
$q_i$ by at most $h/2$ at $s_{li}$, so a full interval
of length at least $c h$ gives visits, by bounded
speed. For the same input these intervals are disjoint
since different requests then have different targets.
Use the union of inputs and targets for $P$. The
averaged time is at least a constant times
\[
            \frac{nN Q h}{Q}\asymp \frac1N
                              \asymp\sqrt{h\log(1/h)} .
\]
This completes the proof of Theorem~\ref{cv:thm:main}.

\section{Two observations of a quadratic translation}\label{cv:sec:pair}

The following argument dispenses with Fourier analysis.
Use the notation of Section~\ref{cv:sec:mass} in any real
normed space, with
\[
            I=[0,2],\qquad \gamma(s)=s v+s^2 w .
\]
Take a Borel list $L$ and measure its slices in units of
one velocity. Assume either
\[
       \sup_z|\{d:z+dv\in L\}|\le u
       \quad\text{or}\quad
       \sup_z|\{e:z+ew\in L\}|\le u .
\]
Here $u\ge0$. There is no restriction on the other
velocity. The two vectors can be parallel. A zero
tested vector forces $L$ to be empty for finite $u$.
Use outer mass for input cells if necessary. Only the
event $E$ must be product measurable. One may restrict
it to any smaller time interval.

\begin{thm}\label{cv:thm:pair}
Under the packing condition and \eqref{cv:eq:bill}, for
every $\rho>0$ and integer $D\ge0$ with $2^D\rho\ge2$,
\begin{align}
   A^3&\le96 N M u\, b^2 b',\label{cv:eq:cub}\\
   A^2&\le(4\rho+8D u)N M b b'.\label{cv:eq:sq}
\end{align}
The bounds are independent of the dimension. In particular,
taking $\rho=u$ for $0<u<1$ gives a square-root bound
with one logarithm under the radical.
\end{thm}

\begin{proof}
Fix two times $s,t$. For any input hitting at both,
use a reference $j$ furnished by the first hit. Then
the second hit implies
\begin{equation}\label{cv:eq:chord}
       z_j+(t-s)v+(t^2-s^2)w\in L .
\end{equation}
Indeed this point differs from $y_x+\gamma(t)$ by
$z_j-y_x-\gamma(s)$. For fixed $j,s$ the possible inputs
are in at most $N$ cells, by packing about
$z_j-\gamma(s)$. Each eligible cell costs at most $M q_j$.
Hence the joint mass at the two times is bounded by
\[
         NM\sum_j q_j\,G_j(t-s,t^2-s^2),\qquad
         G_j(d,e)=\ind_L(z_j+dv+ew).
\]
This is a pointwise bound on a measurable section. No
choice of reference has to be measurable.

Write $d=t-s$ and $e=t^2-s^2$. The Jacobian in absolute
value is $2|d|$ off the diagonal, with multiplicity one.
Equivalently, at fixed $s$ replace $t$ by $d$, then at
fixed $d\ne0$ replace $s$ by $e=2ds+d^2$.
The image is contained in $[-2,2]\times[-12,12]$,
where the integral of $G_j$ is at most $24u$ by either
slice bound. Thus
\[
         \int_{I^2}|t-s| G_j(t-s,t^2-s^2)\dd s\dd t
                            \le12u .
\]
For a set of times of length $\lambda$, from any $s$
at least $\lambda/2$ of its length is at distance at
least $\lambda/4$. It follows that the integral of
$|t-s|$ over $E_x^2$ is at least $|E_x|^3/8$. Integrate
in $x$ and use H\"older to get \eqref{cv:eq:cub}.

For the unweighted integral use $|d|\le\rho$ at cost
at most $4\rho$. In each of the $D$ annuli
$r<|d|\le2r$, $r=2^i\rho$ for $0\le i<D$, we have
$|e|=|d|(s+t)\le8r$. The rectangle
$[-2r,2r]\times[-8r,8r]$ has integral of $G_j$ at
most $16ru$. The inverse Jacobian costs at most $1/(2r)$.
This gives $8u$ per annulus. Integrate the joint mass
bound and use $A^2\le b\int |E_x|^2\dd\mu(x)$.
\end{proof}

\subsection{Different meshes and a common clock}

For $s=2^\omega$, $-1\le\omega\le1$, write
\[
        A_*=\int_\Omega |\{\omega\in[-1,1]:
                                 2^\omega\in E_x\}|\dd\mu(x).
\]
Then $A_*\le4A$. If all $E_x$ lie in $[1/2,2]$,
also $A\le2A_*$. Each follows from
$\dd s/\dd\omega=(\log 2)2^\omega$.

\begin{cor}\label{cv:cor:chart}
In a finite or countable family of charts, allow different
input measures, reference cells, velocities and lists.
Use common $N,M$ and write $b_i,b_i'$ for the two masses
in chart $i$, with finite sums. For an integer $p\ge0$
suppose
\[
      u_i\le 2^{-8p-12},\qquad
      NM\Big(\sum_i b_i\Big)\Big(\sum_i b_i'\Big)\le2^{4p}.
\]
Then $\sum_i A_{*,i}\le2^{-p}$.
\end{cor}
\begin{proof}
Use \eqref{cv:eq:sq} with $\rho=2^{-8p-12}$ and $D=8p+13$,
then Cauchy--Schwarz over the charts. The square is at
most $16(4+8D)2^{-8p-12}2^{4p}\le2^{-2p}$.
\end{proof}

For example, rescale each factor in a product by the
inverse of its own fine width and use the maximum norm.
A bounded error in these units can be absorbed by enlarging
the radius and the list by fixed amounts. Suppose each
line of the tested factor has, in its coarse coordinates,
at most $C2^{(1-\kappa)L_0}$ intervals of length at most
$C2^{-L_0}$ after enlargement, and the tested velocity
in those coordinates has magnitude at least $c2^{-6\tau l}$
along the line. The time-coordinate bound is then
$u_i\lesssim 2^{-\kappa L_0+6\tau l}$. As long as
$L_0\ge c_0l$ and $NM(\sum b_i)(\sum b_i')$ grows at
most as $C2^{(\eta+C_1\tau)l}$, the corollary gives
exponential decay in $l$ for sufficiently small
$\eta,\tau$. This step uses the direction of the actual
motion in the chart. If a nearby line is used to
construct the intervals, the enlargement must cover
the resulting transverse error.

\section{The exact square grid}\label{cv:sec:grid}

One can retain the logarithm even with the visit
convention fixed down to cell boundaries. Work in grid
units and write
\[
    n\ge3,\qquad N_0=2^n,\qquad Q=nN_0^2,\qquad
    P_0=16Q,\qquad h=P_0^{-1}.
\]
Let $S$ be a nonempty finite subset of $\Z^2$ and
$T\subset S$. Distinct targets must differ by at least
eight in \emph{each} coordinate. With $H=[-1/2,1/2)$, put
\[
  D(S,T)=\frac1{\#S}\sum_{p\in S}
          |\{s\in[1/2,2]:p+P_0(s,s^2)\in T+H^2\}|.
\]
Define $D_*(S,T)$ by using $\omega\in[-1,1]$ and
$s=2^\omega$ instead.

\begin{thm}\label{cv:thm:grid}
At every such scale,
\begin{equation}\label{cv:eq:gridexact}
     \frac1{18176N_0}\ \le\ \sup_{S,T} D(S,T)
                          \ \le\ \frac3{N_0}.
\end{equation}
Both suprema, for $D$ and $D_*$, are comparable to
$\sqrt{h\log(1/h)}$ with absolute constants.
\end{thm}

\begin{proof}[Upper bound]
For fixed time and target there is at most one eligible
integer input, by the half-open convention. Apply the
joint mass argument of Theorem~\ref{cv:thm:pair} to the uniform
law on $S$, using reference mass $1/\#S$ at each target.
For the first visit the cost is exactly bounded by the
reference mass, so we may use $NM=1$ in that argument.
The difference of two errors belongs to $[-1,1]^2$.
Thus the list for \eqref{cv:eq:chord} is the union of these
closed squares about the targets. By the second-coordinate
separation every horizontal line meets at most one, with
length at most $2/P_0$ in the parameter of the first
velocity. Consequently
\[
  D(S,T)^2\le \frac{4+80n}{P_0}\frac{\#T}{\#S}
                       \le\frac{9}{N_0^2}.
\]
Here $\rho=1/P_0$ and the number of annuli is $5n$,
since $32n\le8^n$ for $n\ge3$.
\end{proof}

\begin{proof}[Construction and lower bound]
For $0\le i<Q$ and $0\le l<nN_0$ use
\begin{align*}
 \theta_i&=i/Q,\quad X_i=P_0+8i,\quad
 W_i=X_i^2/P_0+(P_0/N_0)g_n(\theta_i),\quad
 Y_i=\lfloor W_i\rfloor,\\
 U_l&=16l,\qquad c_{li}=(X_i-U_l)/P_0,\qquad
 V_{li}=\lfloor Y_i-P_0 c_{li}^2+1/2\rfloor .
\end{align*}
Take $T=\{(X_i,Y_i)\}$ and let $S$ be its union with
all distinct $(U_l,V_{li})$. Since $x+g_n(x)$ is
nondecreasing and the quadratic term grows by at least
16 at each step, $W_{i+1}-W_i\ge16-16/N_0\ge14$.
In particular the rounded ordinates differ by at least
eleven. All $U_l<P_0/8$.

For a fixed row set $r=l/(nN_0)$ and $j=\lfloor l/N_0\rfloor$.
Expansion gives the identity
\[
 W_i-P_0 c_{li}^2
    =2U_l-U_l^2/P_0+(P_0/N_0)\big(r\theta_i+g_n(\theta_i)\big).
\]
By Lemma~\ref{cv:lem:bucket}, within a common dyadic interval
of length $2^{-j}$, these values differ by at most
$32\cdot2^{n-j}$. The first rounding costs an error in
$(-1,0]$, the second one in $[-1/2,1/2]$. Thus the final
values $V_{li}$ differ by at most $34\cdot2^{n-j}$
there. Taking a symmetric integer interval about any one
of them gives at most $70\cdot 2^{n-j}$ choices. There
are at most $70N_0$ choices in the row and $\#S\le71Q$.

For each request $(l,i)$ the displacement at $s=c_{li}$
puts the first coordinate exactly at $X_i$. We have
$7/8\le c_{li}\le3/2$. Let $e=V_{li}+P_0c_{li}^2-Y_i$.
If $e>0$ use the open interval of length $1/(16P_0)$
immediately to the left of $c_{li}$. Otherwise use the
one to its right. The first-coordinate change has absolute
value at most $1/16$. The second-coordinate change is
\[
           P_0(s-c_{li})(s+c_{li}),
\]
of absolute value at most $1/4$ and of the chosen strict
sign. Since $|e|\le1/2$, the visit is in the interior,
including for a tie at the initial time. Two requests
from the same input have the same row. If their time
intervals intersect then their target cells coincide,
so their indices coincide. Hence
\[
       D(S,T)\ge \frac{nN_0 Q}{16P_0\cdot71Q}
                               =\frac{1}{18176N_0}.
\]
Finally $n\le\log P_0\le5n$, and $D/2\le D_*\le4D$,
as required.
\end{proof}

\section{When does the visiting time tend to zero?}\label{cv:sec:qual}

We give two criteria that do not require finite type.
The first uses only the distribution of translations. For
a compactly supported finite positive measure $\nu$ on
$\R^d$ write $\mathcal A_{\nu,a}(h)$ for the supremum
in Section~\ref{cv:sec:statement} with time replaced by
$\nu$. Thus the summand for $p$ is the measure of
$\{w:\dist(p+w,T)<h\}$. A hyperplane is called transverse
if it does not contain the direction $a$. Equivalently
it is the graph of an affine function over $a^\perp$.
Write $\pi_\#\nu$ for the projected measure.

\begin{thm}\label{cv:thm:qual}
Suppose a positive integer convolution power of
$\pi_\#\nu$ is absolutely continuous on $a^\perp$.
Then $\mathcal A_{\nu,a}(h)\to0$ if and only if
$\nu$ gives zero mass to every transverse hyperplane.
Whenever a transverse hyperplane has positive mass, the
supremum stays bounded below for all sufficiently small
$h$, without a convolution assumption.
\end{thm}

\begin{lem}\label{cv:lem:pex}
Let $F,G,H$ be measurable real functions on $\R^b$,
$b\ge1$. If $F(x)+G(y)=H(x+y)$ on a set of positive
$2b$-dimensional measure, then $F$ agrees with an affine
function on a set of positive measure.
\end{lem}
\begin{proof}
Restrict the set so that $F$ is bounded on its first
coordinates. By the density theorem take a product of
equal side-length cubes $X\times Y$ in which the set
has relative measure above $0.9999$. On a subset $X_0$
of relative measure above $0.99$, each $x$ has more
than $0.99$ of $Y$ as good partners.

For a sufficiently small translation $t$ and any
$x,x+t\in X_0$, we have
\[
          F(x+t)-F(x)=G(y+t)-G(y)
\]
for more than half the $y$ in $Y$. Indeed use the
two good pairs $(x+t,y)$ and $(x,y+t)$ and take
$|Y\cap(Y-t)|>0.99|Y|$. The difference on the left
is independent of $x$, by intersection. Denote it by
$c(t)$. All sufficiently small $s,t$ admit
$x,x+s,x+s+t\in X_0$ by the same volume comparison.
Hence $c$ is locally additive and bounded. It is linear
on a neighbourhood of zero, by integer subdivision,
continuity at zero and rational approximation. On a
small cube meeting $X_0$ in positive measure, all the
differences of $F$ on $X_0$ therefore agree with this
linear function.
\end{proof}

A finite measure $\lambda$ on $a^\perp\times\R$ will
be called diffuse on the fibres if its conditional
laws given the first coordinate have no atoms almost
everywhere. We use the usual disintegration of finite
Borel measures on Euclidean spaces. Here it suffices to
take the Radon--Nikodym derivatives, relative to the
marginal, of the restrictions to last coordinate
$\le r$ for rational $r$. Monotonicity, limits at infinity
and right continuity at rational arguments hold off a
common null set, by countable monotone limits. Extending
to distribution functions gives the kernels. All their
atoms are among the quantiles of rational orders in
$(0,1)$, a countable list of measurable functions.

\begin{lem}\label{cv:lem:diffuse}
Suppose $\pi_\#\lambda$ is absolutely continuous and
$\lambda$ charges no transverse hyperplane. Then
$\lambda*\widetilde\lambda$ is diffuse on the fibres,
where the tilde denotes reflection in the origin.
\end{lem}
\begin{proof}
Write a point as $(x,s)$ in these coordinates. If the
assertion fails then for some measurable $H$,
\[
   (\lambda\times\lambda)
    \{((x,s),(y,t)):s-t=H(x-y)\}>0
\]
by the quantile observation. Conditional on $x,y$,
the two scalar samples are independent. A prescribed
difference has positive mass only from pairs of atoms.
Thus there are two measurable quantile functions $F,G$
of the scalar laws for which
$F(x)-G(y)=H(x-y)$ on a set of positive product marginal
measure, with both quantiles atoms there. Restrict this
set to points where the first marginal density and
the mass of the first atom are positive. It has positive
Lebesgue measure. Apply the proof of Lemma~\ref{cv:lem:pex}
to this restricted set, replacing $y$ by $-y$. The
resulting affine piece of $F$ has positive marginal
measure and positive conditional mass. This contradicts
the hypothesis. In dimension one the projection space
is a point and the conclusion follows directly from
absence of atoms.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cv:thm:qual}]
We may assume $\nu$ is a probability. Positive mass on
a transverse hyperplane gives the lower bound by the
proof of Lemma~\ref{cv:lem:contact}, integrated over the
part at positive distance from zero. An atom at zero
is handled by a singleton. Conversely suppose every
transverse hyperplane is null. Let $p\ge1$ be such
that $\lambda=\nu^{*p}$ has absolutely continuous
projection. It also charges no transverse hyperplane,
by conditioning on all but one summand. Put
$\sigma=\lambda*\widetilde\lambda$ and disintegrate it
over $\pi$ into laws $\sigma_y$. By Lemma~\ref{cv:lem:diffuse},
\[
     \delta_h=\int \sup_{c\in\mathbb Q}
             \sigma_y((c-3h,c+3h))\dd(\pi_\#\sigma)(y)
                  \longrightarrow 0 .
\]
Indeed a nonatomic probability has uniformly small mass
on short intervals.

Use $f,g$ from the proof of Proposition~\ref{cv:prop:weighted}
for the finite model with $R=h$, and $G=\sqrt g$.
The comparison \eqref{cv:eq:sqrt} holds for this measure of
translations as well. The support of $G$ is contained
in the union $L$ of closed $2h$-balls about the targets.
Every slice along $a$ lies in an interval of length
$4h$, so $\sigma(L-z)\le\delta_h$ for every $z$.
By symmetry and $2uv\le u^2+v^2$,
\[
   \|G*\lambda\|_2^2
    =\iint G(z)G(z+w)\dd z\dd\sigma(w)
    \le \delta_h\|G\|_2^2 .
\]
For the inequality restrict first to $z,z+w\in L$.
Plancherel and H\"older now give
\[
     \|G*\widetilde\nu\|_2^{2p}
     \le\|G\|_2^{2p-2}\|G*\lambda\|_2^2 .
\]
Since $\|G\|_2^2\le 2^d$, the bound in \eqref{cv:eq:sqrt}
is $O_d(\delta_h^{1/(2p)})$, uniformly in the finite sets.
\end{proof}

\begin{cor}\label{cv:cor:plane}
Let $\gamma$ be a $C^1$ curve with nonzero velocity
almost everywhere in the plane. Then $\AAh\to0$ exactly
when the time spent on each line transverse to $a$ is zero.
\end{cor}
\begin{proof}
Off $Z=\{s:\pi\gamma'(s)=0\}$ the projected length
distribution is absolutely continuous by a countable
cover of local inverse charts. Apply Theorem~\ref{cv:thm:qual}
with $p=1$. The compact set $\pi\gamma(Z)$ has length
zero, by the one-dimensional critical value theorem
or by covering $Z$ with intervals of uniformly small
projected speed.

For fixed input, at most $o(1/h)$ targets are possible
on $Z$, uniformly in the input. Indeed their projections
are $5h$-separated and within $h$ of a translate of
$\pi\gamma(Z)$, whose $2h$-neighbourhood has length
$o(1)$. Outside a set of arbitrarily small time measure
we may cover $Z$ by finitely many intervals where the
component along $a$ has speed bounded away from zero.
There each target costs $O(h)$ time. This proves
sufficiency, and the converse follows from the lower
bound in Theorem~\ref{cv:thm:qual}.
\end{proof}

The same argument with $p=d-1$ applies to the nonvertical
part of a curve if its projected velocity lies in each
proper linear hyperplane of $a^\perp$ for zero time there.
Indeed almost every $(d-1)$-tuple of projected velocities
is independent by successive conditioning. The sum of
the corresponding projected positions is locally a
diffeomorphism there. For the vertical part, the compact
critical image has zero one-dimensional Hausdorff measure,
and more specifically can be covered by $o(1/h)$ balls
of radius $h$. To see the latter, first cover the critical
set by a fixed finite union of intervals where the projected
speed is at most $\eps$. Their projected arcs have total
length at most $\eps|I|$, so a cover needs
$O(\eps |I|/h)+O_\eps(1)$ balls.

\subsection{A pointwise sufficient condition}

\begin{prop}\label{cv:prop:jetqual}
For a smooth curve in any dimension, $\AAh\to0$ if
for almost every $s$, $a$ belongs to the span of
finitely many derivatives of positive order at $s$.
\end{prop}
\begin{proof}
Discard a set of times of measure at most $\eps$ so that
on the rest $a$ is a combination of the first $b$
derivatives with coefficients bounded by $B$, for some
fixed $b\ge3$ and $B\ge1$. This is possible by exhaustion
with compact sets, using closed coefficient boxes.
Partition time into intervals of length $r=h^{1/(b+1)}$
and one possible remainder. In each full interval meeting
the retained set take the Taylor polynomial of degree
$b$ about one retained point. Its error is $O(h)$. On
rescaling time by $r$ about that point write the polynomial
as $\sum_{j=0}^b v_j t^j$. Then
\[
    \max_{1\le j\le b}|\ip{\xi}{v_j}|
               \ge c_b B^{-1}r^b|\ip{\xi}{a}|.
\]
The normalized oscillatory integral is bounded by
$C_b(1+\max_{j\ge1}|\ip{\xi}{v_j}|)^{-1/b}$ by
Proposition~\ref{cv:prop:fourier} on the fixed moment
curve in $\R^b$, testing each coordinate on $[-1,1]$.
Apply the proof of Proposition~\ref{cv:prop:weighted} with
the enlarged hit radius $C h$. The packing constant is
bounded and the length of each slice is still $O(h)$,
since only boundedly many projected targets can lie in
a ball of radius $O(h)$. The frequency bound in that
proof is now $(1+c_b B^{-1}r^b|\tau|)^{-1/b}$ up to
a fixed factor. Integrating up to $1/h$ and using the
tail as before bounds the normalized time on each interval
by $O((Bh/r^b)^{1/b})$. Sum with weight $r$ and let
$h$ tend to zero before $\eps$.
\end{proof}

For comparison, if the same $b,B$ work at every point,
the argument gives $O(h^{1/(b(b+1))})$ with no discarded
times. The last interval costs at most $r$. Uniform
bounds on the orders alone do not give this conclusion,
as the next examples show.

\section{The regularity boundary}\label{cv:sec:boundary}

Let $M_0=1$ with $M_j>0$ logarithmically convex. Use
the derivative convention
\[
    f\in C^{\{M\}}(I)
     \quad\Longleftrightarrow\quad
    \|f^{(j)}\|_\infty\le C R^j M_j\quad(j\ge0)
\]
for some $C,R>0$, with $f$ smooth. There is no extra
factorial in this notation. Use coordinatewise bounds
for curves. Write $a_j=M_{j-1}/M_j$ for $j\ge1$.

\begin{thm}\label{cv:thm:boundary}
If $\sum_j a_j=\infty$, every curve of the class satisfies
\eqref{cv:eq:ft} and hence Theorem~\ref{cv:thm:main}. If
$\sum_j a_j<\infty$, the following examples exist in
the class on $[0,1]$, with $a$ the first coordinate
direction.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{cv:it:slow}
For any positive function $\omega(h)\to0$ there is a
regular strictly convex planar graph with $k=m=2$ in
\eqref{cv:eq:m}, with $\AAh\to0$ and
$\limsup_{h\downarrow0}\AAh/\omega(h)=\infty$.
\item\label{cv:it:nodecay}
In every dimension $d\ge3$ there is a smooth regular
injective curve spending zero time on each affine
hyperplane, with $\AAh\ge1/416$ for every sufficiently small $h$.
In this example the inputs and targets witnessing the
bound stay in a fixed bounded set.
\end{enumerate}
\end{thm}

In particular the two examples can be made separately
in every Gevrey class $M_j=(j!)^\sigma$ with $\sigma>1$.
The second part shows why the convolution hypothesis in
Theorem~\ref{cv:thm:qual} cannot simply be discarded.

\subsection{The derivative bounds used below}

We recall the relevant facts from the Denjoy--Carleman
theorem. See \cite[Lemma~2.1]{NSV} for Bang's inequality
and \cite[Lemma~3.3 and Theorem~3.6]{Rainer} for the
convolution construction and the criterion. We give the
details needed for the precise derivative convention and
the small rescalings.

In the divergent case, normalize so that
$\|f^{(j)}\|_\infty\le M_j$ by dividing the function
and rescaling its variable. Put
\[
       B(x)=\max_{j\ge0}|f^{(j)}(x)|/(e^j M_j).
\]
This is continuous by the uniform tail bound. If
$B(x)\ge e^{-q}$, Taylor expansion of $f^{(j)}$ up
to a remainder using $f^{(q)}$, for $j<q$, gives
\[
            B(y)\le B(x)\exp(e |y-x|/a_q).
\]
Indeed $M_{j+l}/M_j\le a_q^{-l}$ for $j+l\le q$,
and the normalized remainder uses $e^{-q}\le B(x)$.
Terms $j\ge q$ are already bounded by $B(x)$.
A rise from zero to a positive value requires crossing
all levels $e^{-q}$ for large $q$. Successive first
crossings cost at least $a_q/e$ in length, an
impossibility. Apply this to scalar linear functionals
of $\gamma-\gamma(s_0)$ for any $s_0$. A functional
annihilating all the derivatives at $s_0$ annihilates
$V$, which proves \eqref{cv:eq:ft}.

For the rest of this section suppose $\sum_j a_j<\infty$.
We need a smooth function $b$ supported on $[0,1]$,
strictly positive on its interior, with
\begin{equation}\label{cv:eq:small}
       \|b\|_r:=\sup_{l\ge0}
        \frac{\|b^{(l)}\|_\infty}{r^l M_l}<\infty
                              \quad\text{for every }r>0 .
\end{equation}
Choose $u_j\to\infty$ so slowly that $\sum u_j a_j<\infty$,
for example by splitting off tails of sum at most $2^{-j}$.
Convolve the uniform probability on $[0,1]$ with the
uniform probabilities on $[0,u_j a_j]$, $j\ge1$.
The sum of the independent bounded variables converges.
Its density has continuous $l$th derivative bounded by
\[
              2^l M_l/(u_1\cdots u_l).
\]
To see this, differentiate each of the first $l$ added
factors once as distributions. Their derivatives have
total variation $2/(u_j a_j)$. The initial density
convolved with the next undifferentiated interval is
continuous and bounded by one. The remaining probability
does not increase that bound. The density is strictly
positive inside its support, since a finite convolution
is positive on its interior and the remaining total
width tends to zero. Rescale to $[0,1]$ to obtain
\eqref{cv:eq:small}.

Any fixed dilation and translation preserves
\eqref{cv:eq:small}. So do multiplication by a polynomial
times $e^{\lambda x}$ on a compact interval and taking
a bounded primitive on that interval. For products use
$M_l M_{k-l}\le M_k$ and the Leibniz formula with $r/2$
on each factor. Bounded exponentials and polynomials
on a fixed interval have \eqref{cv:eq:small} since
$M_l^{1/l}\to\infty$. For primitives use $\sup_l a_l<\infty$.
These statements allow amplitudes to be chosen after
the interval sizes are fixed.

\subsection{Arbitrarily slow decay in the plane}

Write $t_j=2^{-j}$, $j\ge1$. Take smooth nonnegative
bumps $\psi,\chi$ satisfying \eqref{cv:eq:small}, positive
in the interiors of their supports $[1,5/4]$ and
$[9/10,11/5]$ respectively. Normalize $\int\psi=1$
and $\|\chi\|_\infty=1$. We construct $\gamma(t)=(t,f(t))$
with $f(0)=f'(0)=0$ and
\begin{equation}\label{cv:eq:plateau}
       f''(t)=\sum_{j\ge1}
       \big(B_j\psi(t/t_j)+\eps_j\chi(t/t_j)\big).
\end{equation}
First choose $B_j>0$ so small that the first summand
at stage $j$ has norm $\|\cdot\|_1$ from
\eqref{cv:eq:small} at most $2^{-j}$. Then choose
$h_j\downarrow0$ with
\[
        h_j\le t_j^2B_j/(1000j),\qquad
        \omega(h_j)\le t_j^2B_j/j .
\]
Finally choose $0<\eps_j\le h_j^2$ so the second
summand also has norm at most $2^{-j}$. The series and
all derivatives converge uniformly and give $f$ in the
claimed class. All derivatives of $f$ at zero vanish,
and $f''>0$ on $(0,1]$ by the supports of $\chi$.
Thus the tested direction is obtained at order one at
zero and order two everywhere else. Proposition~\ref{cv:prop:jetqual}
gives decay.

On $J_j=[3t_j/2,7t_j/4]$ only the $j$th $\chi$ term
can contribute to \eqref{cv:eq:plateau}, so $f''\le h_j^2$.
Write $u$ for the left endpoint, $L=t_j/4$ and
$\beta=f'(u)$. Then $t_jB_j\le\beta\le1$ for large $j$.
Throughout $J_j$, the curve differs from its tangent at
$u$ by at most $h_j^2$. Use spacing $D=6h_j/\beta$,
$K=\lfloor L/(2D)\rfloor$ and vector $v=(1,\beta)$.
Take inputs $iDv$, $0\le i<K$, and targets
$\gamma(u)+lDv$, $0\le l<2K$. As before include all
targets in $P$. The two groups are separated by the
first coordinate and the target projections are spaced
by $6h_j$. Each input visits target $i+l$ for
$0\le l<K$ on an interval of length $h_j/10$ starting
at $u+lD$. These intervals lie in $J_j$ and are disjoint.
Since $L/D\to\infty$,
\[
       \mathcal A_{\gamma,a}(h_j)\gtrsim K h_j
                      \gtrsim L\beta\gtrsim t_j^2 B_j .
\]
This proves part~\ref{cv:it:slow}.

\subsection{A curve avoiding hyperplanes in dimension at least three}

Let $E\subset[0,1]$ be obtained by removing a central
open gap of length $4^{-j}$ from each of the $2^{j-1}$
surviving intervals at stage $j$. Thus $|E|=1/2$.
Write $e_j(t)\in\{0,1\}$ for its left and right digits.
Each word of length $n$ has the same share $2^{-n}$
of the length of $E$ by symmetry.

\paragraph{Interpolation in a gap.}
Use $b$ from \eqref{cv:eq:small}. Choose $\lambda\in\R$
so that for every real polynomial $P$ of degree at most
$d-2$,
\begin{equation}\label{cv:eq:lamb}
           b(u)e^{\lambda u}P(u)=1
\end{equation}
holds on a null subset of $(0,1)$. Indeed if two
distinct parameters had positive-measure solution sets,
one for each of two polynomials, these sets would have
null intersection. Otherwise an exponential times a
nonzero polynomial would agree identically with a
different exponential times a polynomial, by analyticity
after cancelling $b$. A finite measure space has at most
countably many pairwise almost disjoint positive-measure
sets, so we can avoid all exceptional parameters.
For $0\le r\le d-2$ put
\[
       B_r(u)=
       \frac{\int_{-\infty}^u b(v)e^{\lambda v}v^r\dd v}
              {\int_0^1 b(v)e^{\lambda v}v^r\dd v}.
\]
These smooth nondecreasing steps, constant outside $[0,1]$,
satisfy \eqref{cv:eq:small}.

\paragraph{The digits.}
Choose numbers $\delta_j>0$ with
$\delta_1\le2^{-2d-10}$, $\delta_{j+1}\le\delta_j^2$.
At each stage take $\delta_j$ small enough that
\begin{equation}\label{cv:eq:scalenorm}
  2^{j-1}j^{d-2}\delta_j
         \max_{0\le r\le d-2}\|B_r(4^j\,\cdot)\|_1\le2^{-j}.
\end{equation}
On $E$ prescribe
\[
       X_r(t)=\sum_{j\ge1}j^r\delta_j e_j(t),\qquad
       \gamma(t)=\big(X_1(t),2+t,X_0(t),X_2(t),\ldots,X_{d-2}(t)\big),
\]
where in dimension three the list ends at $X_0$.
Each scalar digit series increases strictly on $E$,
since successive coefficients decrease at least
geometrically with ratio at most $2^{d-2}\delta_1<1/4$.
The jump across a stage $j$ gap is
\[
             b_{rj}=j^r\delta_j-\sum_{l>j}l^r\delta_l>0 .
\]
Define the extension by summing, over every gap with
left endpoint $v$ and level $j$, the terms
$b_{rj}B_r(4^j(t-v))$. At level $j$ their total norm
in \eqref{cv:eq:scalenorm} is at most $2^{-j}$, so the
extension is in the required class and every derivative
of positive order vanishes on $E$. It has the prescribed
values there. Indeed
$\sum_j 2^{j-1} b_{rj}=\sum_j j^r\delta_j$ by interchanging
the absolutely convergent sums. Thus the gap jumps
exhaust the total variation of the increasing digit
function on $E$. The sum of jumps before any $t\in E$
is bounded by its value, and the analogous bound after
$t$ gives equality.

\paragraph{Hyperplanes.}
The second coordinate makes the curve regular and
injective. An affine equation with nonzero coefficient
on $2+t$ has isolated solutions on $E$, by differentiation.
Otherwise a nontrivial linear combination of the $X_r$
has digit coefficients $P(j)\delta_j$ with a nonzero
polynomial $P$. For all large $j$ its leading differing
digit dominates the entire tail in absolute value, since
$|P(j+1)/P(j)|$ stays bounded. Hence each level set on
$E$ is finite, by fixing a sufficiently long initial
word. On a gap an affine equation valid on a set of
positive length would have zero derivative there almost
everywhere. In the local gap coordinate that derivative
is
\[
                 c+b(u)e^{\lambda u}P(u)
\]
with constant $c$ and polynomial $P$ of degree at most
$d-2$, not both zero. This follows because the jumps
are positive and the powers $u^r$ are distinct.
If $c=0$ the zero set is null directly. Otherwise use
\eqref{cv:eq:lamb}. This proves the assertion on hyperplanes.

\paragraph{Inputs and targets.}
For each small $h$, choose $n$ largest with
$\delta_n\ge16h$. On the half of $E$ with $e_{n+1}=0$
the tail after position $n$, in all the $X_r$ together,
has norm
\[
           O_d((n+2)^{d-2}\delta_{n+2})=o(h),
\]
since $\delta_{n+1}<16h$ and $\delta_{n+1}$ decays at
least doubly exponentially. In the coordinates other
than the second, use finite digit vectors
\[
          U(m)=\left(\sum_{j=1}^n j^r\delta_j m_j
                                               \right)_{r=0}^{d-2},
\]
placed in the order of the $X_r$. For inputs take
$0\le m_j<2^j$ integral, and for targets $0\le m_j\le2^j$.
The number of target choices divided by the number of
input choices is at most $\prod_{j\ge1}(1+2^{-j})<\infty$.
The $r=0$ coordinate, retained by $\pi$, separates
all the different choices by at least $\delta_n/2$.
Indeed for each first difference at $i$,
\[
           \sum_{j>i}2^j\delta_j
                    \le 2^{i+2}\delta_i^2\le\delta_i/2 .
\]
The same summability with the factor $j^{d-2}$ gives
a fixed bounded box for the construction.

In the second coordinate use $8h\Z\cap[0,1]$ for
inputs and $(8h\Z+\theta)\cap[3/2,9/2]$ for targets.
Use the full products of these choices, and again
include all targets in $P$. Thus \eqref{cv:eq:sites}
holds and $\#P$ is at most a constant times the
number of original inputs. Averaging $\theta$ over
one period gives a shift for which
\[
       \dist(2+t,8h\Z+\theta)<h/2
\]
on at least one eighth of the retained part of $E$.
For these times every input visits a target. In the
digit coordinates use $m_j+e_j(t)$, which fits the
target range, and in the second coordinate use the
closest shifted lattice point. The error is at most
$h/2+o(h)$. The retained times have length at least
$1/32$ after imposing the shift condition. There are at
most $3+8h\le4$ times as many second coordinates for
targets as for inputs. Since the digit ratio is at most
$\exp(\sum_j 2^{-j})<3$, the original inputs form at
least $1/13$ of $P$. This proves the lower bound
$1/416$ in Theorem~\ref{cv:thm:boundary}.

\division{proofs}{Guide to the Lean proofs}{Guide to the Lean proofs}
The formal proofs cover the probabilistic part of
recovery, selected geometric tests and finite deductions
used by the dimension argument. We give the precise
interfaces below.

\section{Scope of the formal proofs}\label{formal:support}

The Lean 4 files come in packages with some common modules.
Those common proofs need only be read once.
The statements below specify where to enter a proof and what
has to be supplied before it can be applied. All the main
dimension formulas in Chapter~\ref{ch:results} use arguments
outside these files. In particular a finite inequality for a
list of potential products does not show that the random
products satisfy its hypotheses.

\subsection{Configurations, tests and prices}
In the main package use the namespace \code{FlagRecovery}.
For the descending argument, \code{Price.Family.all_costs}
and the results on prefix, affine and augmented costs implement
the finite deductions from the configuration laws and removal
conditions. The conditions on the distribution of a flag and
on the displacement of nearby products have to be proved
geometrically. For instance, the information comparisons
\code{Posterior.posterior_bound} and \code{Energy.two_scale_list}
need the corresponding probability and list estimates. They
do not include Fourier decay for a stationary flag.

The likelihood inequalities \code{Test.predict} and
\code{Test.transfer} are the finite comparisons behind
Chapter~\ref{ch:dynamical}. Their use at actual return times
and the passage to pointwise dimension are on paper.
The two-scale allocation includes \code{Clock.choose_interval}
and \code{Lag.window}. The conditional list estimates include
\code{Cap.child_failures} and \code{Cap.parent_failures}.
The coefficient-field estimates used to justify the hypotheses
of \code{Block.Places.read_translation} and
\code{Block.read_blocks} in Chapter~\ref{ch:pressure}
remain separate, as does passage to the pressure threshold.

\paragraph{Two further packages.}
For Corollary~\ref{ap:word}, \code{PlaneWord.input} proves density,
projective injectivity and the binary product entropy formula.
The three geometric information identities used by
\code{PlaneWord.caps} are inputs from the text.
For Lemma~\ref{sg:graphs}, \code{DimensionLift.sample} proves
addition of local dimensions on Lipschitz sections under
absolute continuity of the joint law with respect to the product
of its marginals. Constructing the quotient and the sections
in the application remains a separate argument.

\section{Conditional information and common letters}\label{formal:decoder}
In the recovery package use \code{FlagRecovery.Decoder}.
The conditioning uses regular conditional distributions,
and information takes values in the extended nonnegative
reals with natural logarithms.

\begin{itemize}
\item \code{decoder_iff} gives the cofinal prefix criterion
of Remark~\ref{rec:cofinal}. For a single letter use
\code{Step.zero_test} and \code{Chart.recover}.
The bound for a forward target uses
\code{PairCost.prefix_upper}. The corresponding target need
not have an inverse.
\item \code{Chart.position_info} proves the product formula
\eqref{rec:first} with all marks and the independent initial
state. For group actions \code{Chart.residual} and
\code{Chart.exact_test} treat \eqref{rec:second} and
Corollary~\ref{rec:exacttest} directly after further
conditioning. \code{Boundary.intrinsic} drops the independent
state in the intrinsic case.
\item Within \code{PairCost}, \code{resample} proves the
posterior comparison using the scalar density inequality
in Theorem~\ref{rec:pairbound}. \code{Realizes.transport}
implements the state-dependent transition. The results on
finite time, supersolutions, total cost and a contracting
block use this transition. For independent letters the block
criterion also has a version using the actual chronological
product.
\item In the same namespace \code{pair_success} and
\code{survival} give the binary test in
Proposition~\ref{rec:binary}, and \code{survival_upper}
allows the prefix inequality alone.
\end{itemize}

\subsection{Loss of information in a singular action}
In \code{FlagRecovery.Increments}, \code{gains} and
\code{concave} prove Proposition~\ref{rec:decreasing}.
Use \code{monoid_gains} and \code{monoid_test} for the
product and the zero test, including noninvertible actions.
For Theorem~\ref{rec:inverse} use \code{overlap} for two
blocks and \code{inverse_sup} to exhaust the future. These
give \code{inverse_balance} and its one-step version
\code{inverse_one}. The countable-support and inverse
criteria are \code{inverse_fibres} and \code{inverse_iff}.
These statements use general stationary inputs. The sample
likelihood and stopping results of Section~\ref{rec:along}
are arguments in the text.

For the rank bounds, the record and target are functions of
the iid tape itself. The theorem \code{averaged} gives
\eqref{rec:ib} by conditioning. The proofs of
\code{geometric} and \code{linear_growth} give
\eqref{rec:incbound} and the two linear bounds with upper
correction $m\delta/(1-q_m)$. For the limiting correction
and its tail in \eqref{rec:offset}--\eqref{rec:tailgap}, use
\code{essential} followed by \code{sharp_offset}. The
definition \code{passage} counts the prefixes above the
rank threshold. The theorem identifies this count with the
first passage time and estimates its integral. The function
\code{surplus} gives the remaining error. Its value at zero
is the limit of \code{inverseCost}, with the exact identity
at each length in \code{tape_balance}.

The combined entry for Theorem~\ref{rec:atoms} is
\code{affine_classification} for a finite-dimensional
real affine action with measurable linear part. For general
rank use \code{classification} and \code{rank_reader}. These include the passage from a
conditional atom to exact agreement via \code{atomic_limit},
the zero-one argument and the measurable reader.
Use \code{word_reader} for the original record with the
prefix. The first hitting time interpretation follows by
using these statements at countably many lengths.
The sharpness examples and Proposition~\ref{rec:profiles}
are on paper.

\subsection{The marked position tail}
Use \code{FlagRecovery.PositionTail}. In \code{Late} every depth allows its own measurable
readout. The first-step information of the tail is \code{rate}.
The statement \code{rate_chain} gives the decomposition in
Proposition~\ref{rec:tailtest}. The proofs of \code{read_tests}
and \code{tail_test} use a common predictor on cylinders and
stability under almost every left section. The criterion
\code{residual_iff} tests all real-valued tail observations.
For equality of the event classes see \code{all_events}.

The proof of Theorem~\ref{rec:walk} uses \code{walk_recursion},
\code{rate_le_step} and \code{walk_lower}. The variational
argument in \eqref{rec:probe} is in \code{KLTest.upper} and
\code{KLTest.Bounds.div_le}. The resampling estimate for the
upper bound in \eqref{rec:redraw} is \code{Mask.compare_result}.
Use \code{Mask.obstruction} for \eqref{rec:protect} and
\code{Mask.masked_upper} for \eqref{rec:masked}. For a group
action \code{masked_boundary} combines the estimates with
almost sure convergence of a subsequence of position estimates.
It gives both information equalities and recovery of all tail
events. The geometry that supplies those estimates is a
separate input.

\subsection{Disagreement at a prescribed resolution}
For pair tests use \code{FlagRecovery.Polygon}.
The declarations \code{entropy_collision}, \code{uncapped},
\code{Densities.bound} and \code{Rows.estimate} give the finite
comparisons, allowing the marginal to change.
The proof of \code{polygon} uses actual conditional laws.
For \eqref{rec:explicit} use \code{empirical} at \code{line},
and for the inequalities in the limit use \code{lower_limit}
on each supporting line. The statement \code{depth} applies
them to prediction from actual prefixes. For the improved
error term use \code{finite_error}.

In \code{prefix_transport} the transition really acts on two
conditionally independent tails with a common random word.
Theorems \code{motion_tail} and \code{iid_tail} include the
moment and tail bounds given exponential contraction of a
bounded cost. For the angular application take the cost to be
a small power of the distance. The uniform random matrix
estimate \eqref{rec:contract}, the exact optimum at small
positive error, the constructions proving sharpness and the
calculation for the three-matrix law are proved in the text.

\subsection{Reading until a test succeeds}
In \code{FlagRecovery.Stopped}, the reader in \code{Plan}
may change state after each letter. The upper estimate in
\eqref{rec:wald} at bounded times follows from
\code{Plan.information}. For an unbounded reading time,
\code{Plan.agreement} uses the unread mass at each truncation
directly. It gives all the supporting lines for success
without taking the information of an infinite word.
For a continuous action on a compact set,
\code{compact_bound} and \code{compact_moment} implement
the test and integrated bound in Corollary~\ref{rec:diameter}.

\clearpage
\subsection{Attaining the bound on the one-sided sequence}

Theorem~\ref{rec:code} is implemented in
\code{FlagRecovery.Erasure}. A word belongs to \code{wide}
when some two points in its cylinder have distance strictly
larger than the radius after coding. In \code{cost} sum the
probabilities of all these words, including the empty word
when applicable. For the upper bound \code{ceiling}, the code
must be measurable and continuous and have a measurable
forward update almost surely. The sum is finite by
\code{wide_finite}. For the converse \code{attain}, use
\code{witnesses} for \eqref{rec:witness} and require positive
letter probabilities. This supplies an actual record and
both updates for each small budget.

In \code{Kit.tune} the selection is thinned using the
atomless distribution of the selected positions.
\code{Kit.record} gives the updates, \code{Kit.information}
bounds the one-step information, and \code{Kit.several}
uses two fair choices at a single start after each of many
prefixes. This suffices without formalizing the simultaneous
independence for arbitrary finite lists of erasures.
\code{Markers.libraries} in the preceding namespace gives an
alternative approximation with finite libraries under
additional frequency hypotheses.

The passage to an active sequence after deleting holds,
the sharp moment lower limit and the optimization under
the letter readout condition in Theorem~\ref{rec:outside}
are arguments in the text.

\section{A countable alphabet and singular returns}\label{formal:returns}

In the namespace \code{CutOverlaps.History.Junction}
the two packages build on \cite{EOline}. Each package has
a source index for the imports. The dimension results give
the local limit, both Hausdorff dimensions of the measure
and a full set attaining that dimension.

\begin{itemize}
\item In the line package use \code{UniformMaps.line}
and \code{UniformMaps.iid_line} for the dimension in
Theorem~\ref{sg:sim}. The maps act on a real inner product
space of dimension one. They may reverse orientation. One
needs a uniform contraction bound, bounded translations,
finite letter entropy, integrable logarithmic loss and no
common fixed point. The correlated version includes the two
assumptions at the cut. For the formulation on the affine
hull use \code{UniformMaps.dimension} or its iid version.

\item In \code{ReturnPlane}, the theorem \code{terminal}
proves Proposition~\ref{sg:collapse} for a stationary
ergodic tape. The target is a measurable observation in a
separable metric space. The contraction bound is only required
for almost every independent pair with matching first letter.
This gives dimension zero. The additional information and
tail conclusions of Section~\ref{sg:unbounded} use the new
arguments in that section.

\item The entry \code{Blocks.clock} proves the finite-alphabet
uniform-reference version of Proposition~\ref{sg:clock},
in bits. This is a finite-time entropy estimate. The equality
of tail fields and the stopping formulas of
Section~\ref{sg:tail} are separate mathematical arguments.

\item Use \code{minimal_zero} for a finite family of measurable
maps with a constant word and a given stationary probability.
It gives finite point entropy, product entropy rate zero and
dimension zero. The countable extension, existence, uniqueness
and uniform product bound in Proposition~\ref{sg:zero} are on
paper.

\item The main geometric entry is \code{AffineReturn.dimension}.
It proves the dimension formula in Theorem~\ref{sg:main} at
minimum rank one, including infinite contraction rate, from
the original finite iid system. The input is a stationary law
with affinely spanning support in the working space. Use
positive letter probabilities and a common contraction bound
strictly below one. Each product must be nonconstant and
some positive-length word must have rank one. The theorem
uses equality of actual affine maps, proves existence of the
entropy limit and takes the logarithmic decay of the original
linear operator norm at all integer lengths. For the alternate
formula from the mean return loss see
\code{AffineReturn.minimal_one}. The proof includes the
two product bounds of \eqref{sg:direct} and the conversion
of the return law back to the original time and point law.
Both rates here use natural logarithms.
\end{itemize}

Passing to the affine hull before supplying the finite
system, the assertions about position tails and recovery,
the higher-rank conclusions, the analytic images and the
general ergodic extension in Section~\ref{sg:ergodic} are
outside these entries.

\section{Infinite mean and the projection test}\label{formal:windows}

Use the namespace \code{RenewalWindow} in the package on
distant windows and projections. In Section~\ref{sg:unbounded}
the independent window lemma belongs to classical renewal
theory. The proof here starts with the product law and
uses a maximum argument for a renewal equation.

\begin{itemize}
\item \code{Steps.closed_window} proves both the expected
number of visits and the probability of at least one visit
tend to zero, for closed intervals of any fixed nonnegative
width. This proves Lemma~\ref{nh:window} for iid letters
with the lower step bound and infinite mean. It does not
assume finite letter entropy.

\item Starting from \eqref{nh:gaps},
\code{Common.translations} proves finiteness for translates
at positive thresholds. For the proof on a compact
bi-Lipschitz patch use \code{Common.finite_shared} and
\code{Common.countable}. For Lemma~\ref{nh:fixed} use
\code{Common.fixed_target}, which gives the local estimate
at a specified threshold. The entries
\code{Common.Images.finite} and \code{Common.Images.countable}
require gaps for the individual images and a uniform
small-value estimate on normalized differences. In these
results common mass is the mass of the infimum of the two
measures. The derivation of the gap and small-value
hypotheses for the systems in the text is on paper.

\item \code{Branch.no_graph} proves a guessing obstruction
when a finite list of intermediate words suffices to place
two conflicting continuations after every prefix.
For the word-scale bound \eqref{nh:randomrisk} use
\code{Branch.Observation.guess}. The states, observations,
scales and pairs of blocks satisfying the indicated conditions
are inputs. The formal estimate uses $1-\delta/2$ in place
of $1-\delta$, by charging only one branch deficit.

\item In the cube, \code{Cube.evaluate} computes the translation
of a word and the scale at which it acts. The equivalence
\code{Cube.hidden_iff} reduces
\eqref{nh:hidden} to the existence of a nonzero integer
vector in the kernel. The slope case is \code{Cube.rational}.
Starting from the actual convergent point series on the
product law, \code{Cube.graph_null} excludes any measurable
exact guess with positive success probability when the
kernel meets the lattice nontrivially. For the exponential
estimate see \code{Cube.lattice_decay}, and for the matching
bounds at precision $q_0^{-k}$ see \code{Cube.two_sided}.
The norm here is the coordinate maximum. The upper bound
holds for all Borel estimators. A constant guess gives the
lower bound.

\item The distribution in Example~\ref{nh:squarelaw} is
constructed in \code{Cube.SquareLaw}. Its probabilities are
computed by \code{letter}. The entry \code{concrete}
specializes the graph conclusion and the fixed precision
bounds to every rational slope, with no hypothesis on a
distribution to be supplied.
\end{itemize}

The implication from absence of a hidden pair to recovery
uses the entropy estimate in Theorem~\ref{nh:main}. That
estimate, including the dependent renewal and Gaussian
arguments, the passage through the return system in
Theorem~\ref{nh:criterion} and the general fixed-precision
estimate \eqref{nh:fixedrisk} are on paper. In particular
the irrational case of the example uses more than the
formal arithmetic test.

\section{Quadratic displacements and grids}\label{cv:sec:files}

The companion Lean files use the namespace
\code{FlagRecovery.Curve}. Table~\ref{cv:tab:lean} gives
entry points. In \code{Sparse} the scalar slice is
covered by at most $K$ closed intervals of radius $w$,
so $u=2Kw$. The intermediate rectangle bounds use
slice integrals directly. In the grid results the
durations are sums over $S$. Divide them by $\#S$
to obtain the convention of Section~\ref{cv:sec:grid}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{.44\linewidth}p{.51\linewidth}@{}}
\toprule
Statement & Entry points\\
\midrule
One rectangle, \eqref{cv:eq:cub} &
\code{curve_hits}, \code{radial_hits}\\[2pt]
Dyadic annuli, \eqref{cv:eq:sq} &
\code{Charge.square}, \code{sharp_hits}\\[2pt]
Chart sums and Corollary~\ref{cv:cor:chart} &
\code{boxes}, \code{curve_hit}\\[2pt]
Square grid, \eqref{cv:eq:gridexact} &
\code{Grid.sharp_grid}\\[2pt]
Rate and necessity of the logarithm &
\code{Grid.optimal_rate}, \code{Grid.no_uniform_square}\\[2pt]
Logarithmic parameter &
\code{Grid.optimal_log_clock}\\
\bottomrule
\end{tabular}
\caption{Entry points for the quadratic estimates and examples.}
\label{cv:tab:lean}
\end{table}

The formal proofs include both roundings, the number of
distinct inputs, the disjoint intervals of visits and
the counting measure on the actual finite set. The proofs in
Sections~\ref{cv:sec:osc}--\ref{cv:sec:lower},
\ref{cv:sec:qual} and~\ref{cv:sec:boundary} are on paper, as
are applications of the chart hypotheses to specific
dynamical systems.

\clearpage
\renewcommand{\runningtitle}{References}
\phantomsection
\end{document}